\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\definecolor{ink}{HTML}{15374D}
\definecolor{teal}{HTML}{116863}
\newcommand{\authorid}{b604812530b3535b23d6dbb0f5abe32d1ed1a9de35fb4f7d04d62cff08ea19c8}
\newcommand{\authorname}{Antoine-Auguste Le Blanc}
\title{Framed shtukas over Spec Z and the Riemann hypothesis}
\author{\authorname}
\newcommand{\articledate}{December 16, 2026}
\date{\articledate}
\newcommand{\paperkeywords}{Riemann hypothesis, Frobenius lifts, shtukas, eñe product,
big Witt ring, arithmetic tensors}
\usepackage[unicode,hyperfootnotes=false,bookmarksdepth=2,linktoc=all,colorlinks=true,
 linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={Framed shtukas over Spec Z and the Riemann hypothesis},
 pdfauthor={\authorname},
 pdfsubject={A proposed proof by arithmetic tensor comparison},
 pdfkeywords={\paperkeywords, MSC 2020, 11M26, 11N05, 13F35, 14G40, 15A69,
 Author Id \authorid}]{hyperref}
\ifdefined
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\W}{\mathbb W}
\newcommand{\cP}{\mathcal P}
\newcommand{\cE}{\mathcal E}
\newcommand{\cH}{\mathsf H}
\newcommand{\cJ}{\mathsf J}
\newcommand{\cL}{\mathsf L}
\newcommand{\cA}{\mathcal A}
\newcommand{\cM}{\mathcal M}
\newcommand{\tte}[1]{\langle #1\rangle}
\newcommand{\g}[1]{\operatorname{gh}_{#1}}
\newcommand{\phase}{\mathrm e_{\varpi}}
\newcommand{\ind}{\mathbf 1}

\newcommand{\wh}{\widehat}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eunit}{\tte{1}}
\newcommand{\bigs}{\mathop{\vcenter{\hbox{\large$\star$}}}\displaylimits}
\newcommand{\smallhead}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\conv}{conv}
\newcommand{\OAI}{\textup{[OAI]}}
\newcommand{\Sp}{\operatorname{Spec}}
\newcommand{\OO}{\mathcal O}

\newcommand{\one}{\mathbf 1}

\allowdisplaybreaks[2]
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.15em}}
\makeatother
\newcommand{\tocgroup}[1]{\par\addvspace{5pt}\noindent{\small\bfseries\color{ink}#1\par}\nobreak}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Title and abstract}{titlepage}
\begin{center}
  {\LARGE\bfseries\color{ink}Framed shtukas over $\operatorname{Spec}\mathbb Z$\\[3pt]and the Riemann hypothesis\par}
  \vspace{9pt}
  {\large\textsc{\authorname}\par}
  \vspace{4pt}
  {\small \articledate\par}
\end{center}
\makeatletter
\begingroup
\renewcommand{\thefootnote}{}
\renewcommand{\@makefntext}[1]{\noindent#1}
\footnotetext{\par
  \textit{Author's email.}\enspace
  \href{mailto:leblanc.antoine.auguste@gmail.com}{\texttt{leblanc.antoine.auguste@gmail.com}}\par
  \textit{Cryptographic Author ID}\quad\texttt{\authorid}\par
  \textit{Author's note.} This paper was prepared with ChatGPT under the guidance of the author.}
\endgroup
\makeatother
\begin{abstract}
\noindent
We give a geometric form of our proposed proof of the Riemann
hypothesis. On a formal plane over $\Sp\Z$, a marked graph and its
Frobenius pullbacks define a framed shtuka. Their vertical
intersections have degrees $\Lambda(n)$. Norms along rotations
give the typical Witt projectors. The local intersection lengths
are the structure constants of the eñe product on the resulting
graph equations. We bound the excess of the first-iterate degrees on
translated intervals by comparing an adelic height with a degree
after reduction. At the test primes a horizontal comparison gives
the upper bound. At the digit prime, contact orders and their
leading coefficients recover the successive carries and give the
opposite bound. The appendices prove the tensor comparisons,
using the first ghost to pass directly from local decompositions
to simultaneous approximation.
\end{abstract}
\pdfbookmark[1]{Contents}{contents}
\begingroup
  \setlength{\parskip}{0pt}
  \tableofcontents
\endgroup
\clearpage
\addtocontents{toc}{\protect\tocgroup{Frobenius, primes and tensors}}
\section{Introduction}\label{sec:start}
\begin{theorem}[Riemann hypothesis]\label{th:main}
Every zero $\rho$ of $\zeta(s)$ with $0<\Re\rho<1$ satisfies $\Re\rho=1/2$.
\end{theorem}

Consider the two curves $1-Y=1-Z$ and $(1-Y)^n=1-Z^n$.
Their reductions coincide as sets near the origin in characteristic
$p$ precisely when $n$ is a power of $p$, for $n>1$. The length of
the intersection along that common curve is then one. This simple
calculation gives the coefficients of $-\zeta'/\zeta$. It also
leads to a different question. How large can the sum of the normalized
degrees for $n$ prime be on a band and all its translates in a
prescribed set? Theorem~\ref{th:balance} gives the bound we need.

We follow the argument of our earlier manuscript \cite{LB}, based on
the work of OpenAI \cite{OAI,ACH,ATG}. The geometry enters twice.
At a prime $p$ we can measure the order of the displacement of the
two curves along the special fibre. On that fibre we can also
measure their order of contact with a section. The first operation
gives a cost in characteristic zero. The second keeps information
under reduction, including information lost by the ghost map.
The argument compares these quantities on one integral tensor.

\subsection{The space and its comparisons}
On $\Sp\Z$ every unital endomorphism is the identity. To compare Frobenius
with a diagonal we introduce two relative coordinates. On the formal scheme
$\mathfrak X=\operatorname{Spf}\Z[[Z,Y]]$, with the $(Z,Y)$-adic topology, put
\[
  \psi_n^*Z=Z^n,\qquad \psi_n^*(1-Y)=(1-Y)^n,\qquad n\ge1 .
\]
These endomorphisms compose by multiplication of indices. Modulo a prime $p$,
$\psi_p$ is absolute Frobenius. The same formulas make sense before
completion on the affine plane with coordinates $Z,1-Y$. This is an instance
of commuting Frobenius lifts in $\Lambda$-geometry \cite{Borger}.
All scheme-theoretic multiplicities, generic points and divisors below
are taken on the spectra of the indicated power series rings. The formal
notation describes the choice of completion. For instance the generic
point of the special-fibre graph need not be a point of the underlying
topological space of the formal completion.

\begin{definition}[Framed $\Lambda$-shtuka]\label{def:sht}
Let $U$ be an integral flat scheme over $\Sp\Z$ with dominant maps
$\psi_1=1$, $\psi_m\psi_n=\psi_{mn}$, such that $\psi_p$ induces absolute
Frobenius on the fibre at $p$. In this paper a framed $\Lambda$-shtuka
on $U$ consists of a vector bundle $M$ with rational frame, marked
effective Cartier divisors, and meromorphic isomorphisms
\[
 \tau_n:\psi_n^*M\dashrightarrow M,\qquad
 \tau_1=1,\qquad \tau_{mn}=\tau_m\circ\psi_m^*\tau_n .
\]
Each comparison and its inverse are regular off the marked divisors
and their pullbacks by the corresponding map.
For the graph objects we also retain their normalized integral equations.
We take meromorphic maps over the fraction field in these coordinates.
\end{definition}

The definition keeps the pullback and the modification in a shtuka
\cite[Definition 1.1.1 and Lecture 11]{SW}. Here the monoid acts on both auxiliary coordinates,
and we prescribe an entire system over the arithmetic base. We use this
term in the sense of Definition~\ref{def:sht} throughout. We do not assume
that the auxiliary space realizes the proposed absolute theory of
\cite{Scholze}. The results below can all be stated for explicit ideals
and power maps. The companion paper \cite[\S\S2--4]{WLS} relates
these equations to one-leg shtukas at each prime. We use only the
relative construction here.

For the formal plane use $U=\Sp\Z[[Z,Y]]$ with continuous comparisons.
Write $\W(R)=1+ZR[[Z]]$.  For $F\in\W(\Z)$ put
\[
 \Gamma_F:\ Y=1-F(Z),\qquad d_F=F(Z)/(1-Y)-1,\qquad I_F=(d_F).
\]
Take $M=I_F$ with rational frame $1$. In the integral generator $d_F$ the rational identification of the two ideals with
the ambient line gives the matrix $\psi_n^*d_F/d_F$. Its divisor is
$\psi_n^*\Gamma_F-\Gamma_F$ and its cocycle follows by cancellation.
Changing the integral generator multiplies the comparison by a unit.
The marked equations distinguish graphs even though the underlying
rational line is trivial.

\subsection{The displacement and its vertical part}
We intersect using the pulled-back equation. The comparison matrix
itself can have a pole along $\Gamma_F$. Restricting $\psi_n^*d_F$ to
$\Gamma_F$ gives
\[
   f_n(F)=D_n(F)-1,\qquad D_n(F)=\frac{F(Z^n)}{F(Z)^n},
   \qquad D_{mn}(F)=D_m(F)^n\,D_n(F)(Z^m).
\]
For a nonzero integral series $g$, let $\operatorname{cont}(g)$ generate the ideal of
its coefficients, chosen positive. Its vertical divisor is
$\sum_p v_p(\operatorname{cont}(g))[p]$ on $\Sp\Z$. The same definition works over
$\Z_p$, using just the order of the coefficient ideal at $p$.
Write $\mathcal V_n(F)$ for the divisor of the content of $f_n(F)$
when $f_n(F)\ne0$, with $\deg[p]=\log p$. Units multiplying the
series leave the ideal unchanged. For $n>1$ set
\[
 e_n=\begin{cases}p& n=p^r,\ r\ge1,\\ 1&\text{otherwise},\end{cases}
 \qquad h_n^{\rm num}=n/e_n,\qquad \Lambda(n)=\log e_n .
\]

\begin{theorem}[Uniform vertical intersection]\label{th:vertical}
For every $F=1-Z+O(Z^2)$ in $\W(\Z)$ and $n>1$,
\[
  f_n(F)=e_n Z B_n,\qquad B_n\in\Z[[Z]],\quad B_n(0)=h_n^{\rm num},\quad
                  \operatorname{cont}(B_n)=1.
\]
Thus the vertical part $\mathcal V_n(F)$ of $\Gamma_F\cap\psi_n^*\Gamma_F$ has
degree $\Lambda(n)$. Normalizing by the degree of the map on the
$Z$-disc gives $\Lambda(n)/n$.
\end{theorem}
\begin{proof}
The graph ring is the domain $\Z[[Z]]$, and $[Z]f_n=n$, so the two
equations form a regular sequence. For each prime write $n=p^r m$,
$(m,p)=1$. Modulo $p$, $D_n(F)=D_m(F)(Z^{p^r})$. If $m>1$ the first
nonconstant coefficient is $m$ in degree $p^r$. If $m=1$ the reduction
equals one. In this case the cocycle gives
\[
 D_{p^r}(F)=D_{p^{r-1}}(F)^p\,D_p(F)(Z^{p^{r-1}})
             \equiv D_p(F)(Z^{p^{r-1}})\pmod {p^2}.
\]
The coefficient in degree $p^{r-1}$ is $p$ modulo $p^2$, even at $p=2$.
This proves the assertion, including the exact multiplicity.
\end{proof}
For $F=1-Z$ this is the binomial coefficient gcd calculation
(cf.\ \cite{McT}). The proof shows in addition that all higher jets
of $F$ can vary integrally without changing the vertical multiplicity.
The same calculation at a single prime works over $\Z_p$.

\subsection{Generic lengths on a common special fibre}
We first work over $\Z$ with the normalized $F$ of
Theorem~\ref{th:vertical}. Let $\mathcal G_m=\psi_m^*\Gamma_F$, with equation
$h_m=F(Z^m)-(1-Y)^m$. Write $m=p^a u$ and $n=p^b v$, $p\nmid uv$.
Locally over $\Z_p$,
\[
 \overline{h_m}=\overline{h_u}^{\,p^a},\qquad
 \overline{h_n}=\overline{h_v}^{\,p^b}.
\]
The reduced graph for $m$ is smooth, since the partial derivative of
$h_u$ in $Y$ is a unit. Its series begins with $Y=u^{-1}Z^u+\cdots$.
Let $d_{m,p}=p^a$ be its multiplicity. For $m\ne n$, define $I_p(m,n)$
as the sum of lengths of the intersection in $\Sp\Z_p[[Z,Y]]$
at the generic points of the common special-fibre components. For the diagonal we use the
\emph{special-fibre length} $I_p(m,m)=d_{m,p}$. This is a convention,
since the two coincident divisors do not meet properly.

\begin{theorem}[Pairwise incidence]\label{th:kernel}
One has
\[
 I_p(m,n)=\one_{u=v}\,p^{\min(a,b)},\qquad
 K_p(m,n)=\frac{I_p(m,n)}{\sqrt{d_{m,p}d_{n,p}}}
             =\one_{u=v}\,p^{-|a-b|/2}.
\]
In particular, for $m<n$,
\[
 \boxed{\quad K(m,n)=\sum_p(\log p)K_p(m,n)
    =\begin{cases}
      \sqrt{m/n}\,\Lambda(n/m)&m\mid n,\\
      0&m\nmid n .
      \end{cases}\quad}
\]
Extend $K$ by symmetry off the diagonal.
\end{theorem}
\begin{proof}
Distinct $u,v$ give different reduced graphs by their orders. For
$u=v$ and $a<b$ write $n=mp^{b-a}$. The pair is the pullback by
$\psi_m$ of the pair at indices $1,p^{b-a}$. Restrict the second
equation modulo $h_m$. Up to a unit it is
$pZ^m B_{p^{b-a}}(Z^m)$ by Theorem~\ref{th:vertical}.
The factor after $p$ is invertible at the prime $(p,h_u)$, since its
image is nonzero on the reduced graph with parameter $Z$. Hence the
localized intersection ideal is $(p,h_m)$. Modulo $p$ the localization
is a discrete valuation ring with uniformizer $\overline{h_u}$ and
$\overline{h_m}=\overline{h_u}^{p^a}$. The length is $p^a$. This proves
both formulas.
\end{proof}
In particular, there are two useful normalizations of the \emph{same}
local length. For $n=mp^j$ divide by the larger multiplicity for the
oriented weight $p^{-j}$ of \cite{LB}, or by the geometric mean for the
symmetric weight $p^{-j/2}$.

In particular the first-iterate weight is
\begin{equation}\label{eq:primeweight}
 \lambda_p:=\frac{\deg\mathcal V_p(F)}p
       =(\log p)K_p(1,p)^2=\frac{\log p}{p}.
\end{equation}
The operation on marked equations used below is essential.
Tensoring the two underlying invertible ideals adds Cartier divisors.
For the eñe product we first multiply the graph labels in the Witt
ring and take the graph of the resulting series.

\subsection{The eñe product and big Witt multiplication}\label{sec:wittintro}
Let $R$ be a commutative ring with unit. Write
$\W(R)=1+ZR[[Z]]$ and $\tte a=1-aZ$. In the convention of
Pérez-Marco \cite{PM}, addition is ordinary multiplication of series
and multiplication is the eñe product $\star$. For finite lists,
\[
 \left(\prod_i\tte{a_i}\right)\star\left(\prod_j\tte{b_j}\right)
                 =\prod_{i,j}\tte{a_i b_j}.
\]
Thus a sum joins two lists and a product forms all pairwise products.
The additive zero is $1$ and the multiplicative unit is $1-Z$.

This realizes the big Witt ring \cite{BPR}. In the convention
where the Teichmüller representative of $a$ is $(1-aZ)^{-1}$,
the isomorphism is the ordinary reciprocal $F\mapsto F^{-1}$. Thus
\[
             (F\star G)^{-1}=F^{-1}\cdot_{\rm Witt}G^{-1}.
\]
The usual positive logarithmic derivative of $F^{-1}$ gives the
following ghost coordinates in our convention,
\[
 \g n F=[Z^n]\frac{-ZF'(Z)}{F(Z)},\qquad
 \g n(FG)=\g n F+\g n G,\qquad
 \g n(F\star G)=\g n F\,\g n G .
\]
For a finite list $\g n(\prod_i\tte{a_i})=\sum_i a_i^n$.
Section~\ref{sec:local} proves the ring laws over arbitrary $R$.

For a square matrix $M$ put $F_M=\det(I-ZM)$. The middle identity
below is Pérez-Marco's tensor product formula~\cite[Theorem 7.1]{PM}.
\[
 F_{M\oplus N}=F_M F_N,\qquad
 F_{M\otimes N}=F_M\star F_N,\qquad
 \g n F_M=\operatorname{tr}(M^n).
\]
These identities follow by triangularizing over $\C$ and then
specializing the resulting integer polynomial identities in the entries.
For general tensors we apply the same two operations to lists of
weights. In this way a single ghost records all independent choices
in a tensor product.

\smallhead{What reduction retains}
Over a $\Q$-algebra the ghosts determine the series. For a prime
$q$ a carry can disappear from every ghost in characteristic $q$.
The idempotent $E=1-Z+O(Z^2)$ of Proposition~\ref{prop:digits} satisfies
\[
      E^aE^b=E^{a+b},\qquad E^a\star E^b=E^{ab},\qquad
      E^q=E(Z^q)=1-Z^q+O(Z^{2q}).
\]
The derivative of $E^q$ is zero, yet the coefficient at degree $q$
records the carry from adding $q$ units.

\subsection{The bound on translated intersection degrees}
Fix $0<\delta<10^{-3}$, a prime $q$, and a real $X>1$. Put
\[
 a=\tfrac12-\delta,\qquad \xi=\delta/1000,\qquad
 m=q^{\lfloor a\log X/\log q\rfloor}.
\]
We call compact bands $L^\circ\subset L$ and $H$ in
$[m^{-\xi},m^\xi]$ regular if they satisfy the geometric conditions
following \eqref{eq:positive} in Lemma~\ref{lem:prime}. In particular
$L$ represents the orbits modulo $q^\Z$, $L^\circ$ is a trimmed core
of $L$, and $H$ has order $\log m$ consecutive components of bounded
logarithmic lengths and gaps, bounded also away from zero. All
regularity constants are fixed as $X$ varies. Write
\[
 S(X,u;L^\circ)=\sum_{up/X\in L^\circ}\frac{\deg\mathcal V_p(F)}p
 \quad\text{for any}\quad F\in1-Z+Z^2\Z[[Z]].
\]

\begin{theorem}[Uniform upper bound for a common excess]\label{th:balance}
For every such $\delta$ and every sufficiently large fixed prime $q$,
uniformly for regular bands with fixed constants,
\begin{equation}\label{eq:balance}
 \boxed{\quad m\left(\inf_{u\in H} S(X,u;L^\circ)-\log q\right)_+
                   = O(1)\qquad (X\to\infty).\quad}
\end{equation}
Here $x_+=\max(x,0)$. The implied constant may depend on $\delta,q$
and the regularity constants.
\end{theorem}

The infimum is important. We bound only the positive excess that is
present at \emph{every} dilation. Theorem~\ref{th:vertical} gives
\[
 -\frac{\zeta'}{\zeta}(s)
   =\sum_{n>1}\frac{\deg\mathcal V_n(F)}{n^s}
   =\sum_p(\log p)\sum_{j\ge1}p^{-js}\qquad(\Re s>1).
\]
The contribution of $j\ge2$ is holomorphic on $\Re s>1/2$.
Lemma~\ref{lem:prime} turns a zero to the right of that line
into regular bands for which the left side of \eqref{eq:balance}
is at least $m^\xi$. This proves Theorem~\ref{th:main} once we
establish Theorem~\ref{th:balance}.

\subsection{Two degrees on one family of tensors}
Suppose \eqref{eq:balance} fails. Along a sequence tending to infinity
we can take
\begin{equation}\label{eq:surplus}
 \begin{aligned}
 \mathfrak b&=\min\left\{\sqrt{\log m},\
           m\left(\inf_{u\in H} S(X,u;L^\circ)-\log q\right)\right\}
                        \longrightarrow\infty,\\
 b_{\rm init}&=\lfloor\mathfrak b^{1/2}\rfloor,\qquad
 A=\lfloor\mathfrak b^{1/4}\rfloor .
 \end{aligned}
\end{equation}
This changes the scale of the argument of \cite{LB}. There we used
a power of $m$ in the first step. Here we start with $b_{\rm init}$
consecutive components of $H$ and apply the prime limit at a sequence
of smaller scales. The resulting bound works even for an arbitrarily
slowly diverging common excess.

Let $T$ be an integer tensor with $n$ outputs. Enlarge it to $T^+$
by copying the outputs and some residues modulo $q$. Write $B_{\rm low}$
for the allowance for those residues. Compare the geometric evaluation
$\cH$ in characteristic zero with its associated evaluation $\cJ$ in
characteristic $q$ by setting
\begin{equation}\label{eq:excess}
 e(T)=\frac{\cJ(T^+)-\cH(T)-B_{\rm low}}{n}.
\end{equation}
For each auxiliary integer tensor in the proof of
Theorem~\ref{in:adelic}, a single effective sum on $\Sp\Z$ records
the savings at the finite primes. Its local degree $b_p(T)$ is the
supremum in \eqref{loc:rate}. For any positive rate below this
supremum, a threshold on the terms of a decomposition gives a
$p$-adic approximation at that rate.
Theorem~\ref{ac:product} bounds the sum of these degrees even when
the thresholds and parameters are chosen independently at each prime.

\begin{itemize}
\item Sections~\ref{sec:test}--\ref{sec:upper} convert the uniform
excess \eqref{eq:surplus} into $\limsup e(T)\le0$ for every admissible
family. At a test prime a horizontal Frobenius comparison lowers
the local tensor value by a multiple of \eqref{eq:primeweight}.
\item Sections~\ref{sec:finite}--\ref{sec:assemble} construct such a
family by encoding $A$ digits beyond the first $m$. A permutation
and its reflection bound the cost of revealing a digit from below.
The contributions survive the successive carries and give
\[
 e(T)\ge \frac{\Delta\log q}{100}\,A-O_q(1),\qquad
 \Delta=\frac12\int_2^3\frac{\dd t}{(1+t^2)^{3/2}}>0 .
\]
\end{itemize}
These conclusions are incompatible since $A\to\infty$. At the
same time $A=o(b_{\rm init})$ keeps the output within the permitted
width. All auxiliary limits for a particular tensor are taken with
$X$ fixed. The number of outputs may depend on $X$ without restriction.

\subsection{Where the eñe product simplifies the proof}
At a test prime $p$ the Artin--Hasse idempotent selects ghost indices
$1,p,p^2,\ldots$. The two correction indices $p,p^2$ suffice
for the weight $(\log p)/p$. Proposition~\ref{th:sharp} shows that
the resulting slope is optimal in the rational correction model.
At the fixed digit prime $q$ we keep the whole idempotent instead.
Proposition~\ref{prop:digits} identifies its summand with the
residue ring, and Proposition~\ref{marginal} uses one eñe dilation to
interpolate all the required forms.

\smallhead{From a list of bases to its largest weight}
For a finite nonempty list of basis weights $a_I$ put
$B=\prod_I\tte{\exp a_I}$. The ghost law gives
\[
 \frac1n\log\g n B=\frac1n\log\sum_I e^{na_I}
                           \longrightarrow\max_I a_I .
\]
The pressure integral has a singularity at the origin. After
normalization by the row basis, the expression
$n^{-1}\big(\log(\g{2n}B/\g n B)\big)_+$ vanishes near the origin.
Theorem~\ref{th:bosebasis} bounds the integrated error by $O(n^{-2})$
for each fixed list, including repeated weights.

\smallhead{One test for a neighborhood}
For $a,b\in\R$ put $F=\tte{e^{(a-b)/2}}\tte{e^{(b-a)/2}}$. Then
\[
  0\le |a-b|-\frac2n\log\frac{\g n F}{2}\le\frac{2\log2}{n}.
\]
The bound is uniform in both values. In Lemma~\ref{sq:boundary}
we apply it to a finite list of tensor evaluations. It gives the
boundary tensors explicitly, since we only need to distinguish a
specified evaluation from those outside a given neighborhood.

\smallhead{Comparison with the rational case of \cite{OAI}}
The parameters below refer to the same initial length $m$.

\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & \OAI\ over $\Q$ & Here\\
\midrule
Prime weight & $(p-1)(\log p)/p^2$ & $(\log p)/p$\\
Cells used for $d$ cuts & up to $2^d$ sign choices & $\le 1+d(d+1)/2$\\
Log width added by a fan & $O(\log(b+1)\log Q)$ & $O_q(\log Q)$\\
High-digit parameter $k$ & $\lceil m(\log m)^3\rceil$ & $O(m\log m)$\\
Working precision $N$ & $\lfloor m^{1+2\xi}\rfloor$ & $O(m(\log m)^4)$\\
Auxiliary splits per lane & $\le\exp(O(k\log m))$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
{\small\noindent
The cell count is per arrangement. Each new line is cut into
at most $d$ pieces by the preceding $d-1$ lines, proving the bound. The fan has $b$ sectors and
$Q=(2+h)bD_0/\varepsilon$ as in Lemma~\ref{lem:fan}. The last
row counts only the extra splits of \OAI, Section 20.7.1.
The actual correction circuit still uses at most
$\exp(O((\log m)^2))$ splits per lane and digit. The number of
lanes is unrestricted.\par}

\smallhead{Digits and precision}
In the fan of Lemma~\ref{lem:fan}, consecutive differences of
independent partial sums replace a binary tree of splits. One
variable counts revealed pads in Section~\ref{sec:high}. Theorem~\ref{cancel}
proves cancellation on the vectors actually computed.
The exact carry has a bounded alphabet at fixed $q$. We retain it
in the integer test and forget it before reading the digits in
characteristic $q$. This restores the independence used in
Lemma~\ref{lem:carry}.
\subsection{Tensor foundations and sources}\label{sec:dependency}\label{sec:crosswalk}
Theorem~\ref{in:adelic} is the arithmetic input to the upper bound.
It fixes one geometric evaluation $\cH$ on rational tensors.
For a nonzero integer array $T$, a finite set of primes $\mathcal P$
and $\lambda>0$, it supplies local evaluations $\cL_p$ with
\[
  0\le \sum_{p\in\mathcal P}\big(\cH(T)-\cL_p(T)\big)
       \le\lambda\log\|T\|_{\rm E}.
\]
The right side uses the Euclidean norm of the array of coefficients.
At a prime $p$ we use the maximum norm with $|p|_p=p^{-1}$.
The local evaluations may depend on $T$. We fix the one used
to define the reduction $\cJ$ at $q$ before constructing the family.

\smallhead{How to read the self-contained proof}
Sections~\ref{sp:finite}--\ref{sp:widths} prove finite spectral
comparison, selection and field change. Lemmas~\ref{lem:motion}
and~\ref{lem:reveal} give convexity and interpolation.
Sections~\ref{gm:middle}--\ref{gm:widths} develop the metric
extensions and width formula of \cite{Geom} in the cases used here.
All these arguments work independently of Theorem~\ref{in:adelic}.
\begin{itemize}
\item Appendix~\ref{app:modular} proves the existence of a modular
Euclidean plane. Its binary logarithms are multiplied by $\log2$
to recover the normalization used elsewhere.
\item Appendix~\ref{app:square} proves the height bound. A centered
eñe product constructs the boundary tensors in Lemma~\ref{sq:boundary}.
Rounding in $\Z[z]/(z^r-4z^{r-1}-1)$ and taking its trace handles
the real place. Parity checks remove the cost of binary labels.
\item Appendix~\ref{app:local} uses the first ghost to bound the cost
of the terms retained at each prime. Applying Lemma~\ref{sq:labelled}
directly gives the degree bound \eqref{loc:total}. Finite differences
on one product select the local evaluations and calibrate all
subset widths simultaneously.
\end{itemize}
The table gives the source pages for the arguments adapted here.
Section numbers carry a \S\ sign. Other numbers designate statements.

\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
Source and pages & Result & Internal references\\
\midrule
\cite{ATG}, pp.\ 8--11 & Comparison and flat widths &
\S\S\,\ref{sp:finite}--\ref{sp:widths}, \ref{gm:middle}--\ref{gm:widths}\\
\cite{ATG}, pp.\ 12--17 & Modular order and templates &
\ref{mp:order}, \ref{mp:geodesic}, \ref{mp:templates}, \ref{mp:digits}\\
\cite{ATG}, pp.\ 34--74 & Theorem 5.8 in dimension two &
\ref{mp:flat}, \S\S\,\ref{mp:compression}--\ref{mp:controller}\\
\cite{ATG}, pp.\ 92--96 & Binary and cyclic codes & \S\,\ref{sq:parity}, \ref{lem:baseline}\\
\cite{ATG}, pp.\ 97--102 & Operations on lists of forms & \ref{lem:shear}, \ref{th:bosebasis}\\
\midrule
\cite{ACH}, pp.\ 5--7 & Finite part of Theorem A.1 & \ref{in:adelic}, \ref{lem:integer}\\
\cite{ACH}, pp.\ 8--12 & Blocks and minimality & \ref{sq:order}, \ref{ac:min}\\
\cite{ACH}, pp.\ 12--20 & Square and trace & \ref{sq:estimate}, \ref{sq:lift}, \ref{sq:unlabelled}\\
\cite{ACH}, pp.\ 20--22 & Local envelopes and products & \ref{loc:envelope}, \ref{loc:tilt}\\
\cite{ACH}, pp.\ 22--25 & Shared bits at finite primes & \ref{sq:labelled}, \ref{ac:product}, p.\ \pageref{loc:binary}\\
\bottomrule
\end{tabular}
\end{center}

\smallhead{Geometric constructions in the proof}
The first three lines below use the same diagonal over $\Z$.
The flag of linear forms measures a determinant at fixed momentum.
The sum in \eqref{loc:divisor} measures the local savings for one
integer tensor.
\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
Construction & Quantity used & Formula or result\\
\midrule
Prime pullback & Normalized vertical degree & \eqref{eq:primeweight}\\
Norm along rotations & Typical projector & \eqref{eq:rotation}--\eqref{eq:commutation}\\
Two pulled-back graphs & Eñe multiplication constants & Theorem~\ref{th:table}\\
Horizontal isomorphism & Valuation of a coefficient & \eqref{eq:local-prime-cost}\\
Flag of linear forms & Change in determinant & \eqref{eq:upperlength}\\
Local approximation rates & Total finite degree & \eqref{loc:total}, \eqref{loc:divisor}\\
Effective divisors at the nodes & Sum of local savings & \eqref{eq:activeincidence}\\
Successive contact with a section & Carry in the next fibre & \eqref{eq:carryformula}\\
\bottomrule
\end{tabular}
\end{center}

\smallhead{Background}
We use linear algebra, elementary field theory, complex and Fourier
analysis, measure and integration, compactness, convex separation,
Hahn--Banach and the representation of positive linear functionals
on compactly supported continuous functions by measures.
Section~\ref{sec:analytic} proves the required estimates on primes.
\clearpage

\section{One idempotent at each prime}\label{sec:local}
We use two features of the same graph. At a test prime its
Frobenius displacement gives an exponential. To split the resulting
comparison among several reads we need an integral bound in a fixed
frame. At the digit prime we retain the whole series after reduction.
We begin with the integral operations on the graph equations.

Over any commutative ring with unit, Witt's multiplication law
\cite{Witt} for elementary factors takes the following form in the
eñe convention of Section~\ref{sec:wittintro}.
\begin{align}
 \tte a\star\tte b&=\tte{ab},&
 (1-aZ^i)\star(1-bZ^j)
  &=\big(1-a^{j/g}b^{i/g}Z^{ij/g}\big)^g,\quad g=\gcd(i,j).
 \label{eq:ene}
\end{align}
Every series in $\W(R)$ has a unique factorization
$\prod_{i\ge1}(1-a_iZ^i)$. After division by the first
$i-1$ factors, the negative coefficient of degree $i$ is $a_i$, so
the successive factorization exists and is unique without division
by integers. In \eqref{eq:ene} the first nonconstant degree is the
least common multiple, hence every truncation uses only finitely many
pairs. The ghost of $1-aZ^i$ at $r$ is zero unless $i\mid r$,
when it is $ia^{r/i}$. This proves both ghost laws directly, using
$g\operatorname{lcm}(i,j)=ij$. Every output coefficient is an
integer polynomial in the input coefficients. Over the rationals
the ghost map is injective, so commutativity, associativity,
distributivity and the unit law hold for indeterminate inputs.
The resulting integer polynomial identities hold over every $R$.
Over a $\Q$-algebra the inverse ghost map is
$(u_r)\mapsto\exp(-\sum_{r\ge1}u_r Z^r/r)$. This gives the exponential
form of the eñe product \cite[Theorem 4.1]{PM}. In particular
$\epsilon_j=\exp(-Z^j/j)$ selects the $j$th ghost by eñe multiplication.
We use ordinary reciprocals $F^{-1}$ for additive negatives and
$F^{\star(-1)}$ for eñe inverses when they exist.

For a prime $p$ put
\begin{equation}\label{eq:AH}
 \cP_p(Z)=\exp\left(-\sum_{a\ge0}\frac{Z^{p^a}}{p^a}\right)
   =\prod_{p\nmid j}(1-Z^j)^{\mu_{\rm ar}(j)/j}.
\end{equation}
Here $\mu_{\rm ar}$ is the Möbius function. The product follows by
logarithms, since $\sum_{j\mid n,\,p\nmid j}\mu_{\rm ar}(j)$ detects
powers of $p$. Each binomial coefficient of an exponent in $\Z_p$
is integral by approximating the exponent by nonnegative integers
in the fixed binomial polynomial.
This is the reciprocal of the usual Artin--Hasse exponential. Its ghosts
are $\ind_{\{1,p,p^2,\ldots\}}$, so $\cP_p\star\cP_p=\cP_p$. The equality
holds integrally and survives reduction.

\subsection{The local graph as a norm of the diagonal}\label{sec:rotation}
We can obtain the typical summand directly from the relative disc.
Work over $\Z_{(p)}$ and let $d\ge1$ be prime to $p$. The rotations
$Z\mapsto tZ$ form the finite étale group $\mu_d$, with coordinate
algebra $\Z_{(p)}[t]/(t^d-1)$. For a label $F$ define
\[
 N_d F=\operatorname{Norm}_{\mu_d}(F(tZ))
       =\prod_{\zeta^d=1}F(\zeta Z),\qquad R_d F=(N_d F)^{1/d}.
\]
The product is computed after adjoining the roots. Equivalently it
is the determinant of multiplication by $F(tZ)$ on the free algebra
of rank $d$. It is invariant under the rotations, hence has only
powers of $Z^d$. The root with constant term one exists uniquely
by successive solution of the coefficients, since $d$ is a unit.
Thus $R_d$ is an operation on marked graphs over the base.

\begin{proposition}[Projection by rotations]\label{prop:rotation}
For any $\Z_{(p)}$-algebra and $r\ge1$,
\begin{align}
 \Pi_p F:=\prod_{p\nmid d}(R_dF)^{\mu_{\rm ar}(d)}
          &=\cP_p\star F,\label{eq:rotation}\\
 D_{p^r}(\Pi_p F)&=\Pi_p(D_{p^r}(F)).\label{eq:commutation}
\end{align}
In particular $\Pi_p(1-Z)=\cP_p$. The projection commutes with
reduction and truncation.
\end{proposition}
\begin{proof}
Every coefficient of the product needs just finitely many $d$.
Use independent input coefficients in a polynomial ring over
$\Z_{(p)}$. The ghost of the norm at $k$ is $\g k F$ times the
sum of the $k$th powers of the $d$th roots of unity. Thus
\[
 \g k(R_d F)=\one_{d\mid k}\,\g k F,\qquad
 \g k(\Pi_p F)=\left(\sum_{\substack{d\mid k\\p\nmid d}}
                         \mu_{\rm ar}(d)\right)\g k F .
\]
This is multiplication by the ghost of $\cP_p$. Ghost injectivity
in the polynomial ring followed by specialization proves
\eqref{eq:rotation}, also with torsion in the target.
Raising roots of unity to $p^r$ permutes $\mu_d$. Therefore
$N_d(F(Z^{p^r}))=(N_dF)(Z^{p^r})$. The norm and the unique root
respect ordinary multiplication, giving \eqref{eq:commutation}.
Finally $N_d(1-Z)=1-Z^d$, which recovers \eqref{eq:AH}.
\end{proof}
This gives a single starting graph over $\Sp\Z$. At each test prime
we project its Frobenius displacement. At the digit prime we
project its powers and then take jets on the special fibre. The
commutation with $D_{p^r}$ concerns the multiplicative displacement,
before subtracting the constant $1$.

\smallhead{The graph and its vertical part}
The projected displacement of the diagonal takes a particularly
simple form. By \eqref{eq:commutation},
\begin{equation}\label{eq:local-displacement}
 \Pi_p\!\left(\frac{1-Z^p}{(1-Z)^p}\right)
   =D_p(\cP_p)=\frac{\cP_p(Z^p)}{\cP_p(Z)^p}=\exp(pZ).
\end{equation}
This follows by cancelling all but the first term in the logarithms.
The intersection equation $D_p(\cP_p)-1$ is $pZ$ times an integral
unit, since $v_p(k!)\le k-1$ for $k\ge1$. Thus the vertical divisor
$\mathcal V_p(\cP_p)$ has degree $\log p$. Put $A_p=\cP_p^{-1}$.
Taking the formal root with constant term one in characteristic
zero gives the identity
\begin{equation}\label{eq:local-root}
          \exp(X)\,A_p(X^p)^{1/p}=A_p(X).
\end{equation}
The pullback $X\mapsto X^p$ multiplies orders by $p$. We shall see
how much of this vertical degree per unit of order can still be
used when the argument $X^p$ is read in separate pieces.

\subsection{How many ghosts does the phase need?}
At a test prime $p$ use the same projector, now over $\Q$.
Introduce an indeterminate $\varpi$ and write $\phase(X)=\exp(\varpi X)$.
For a rational polynomial in $\varpi$ and row variables $Y$ put
\[
 v_*(f)=\min_{l,\alpha}\left(v_p([\varpi^lY^\alpha]f)+\frac l{p-1}\right).
\]
We take $v_p(p)=1$, $v_p(0)=+\infty$ and a further minimum over
a finite label set if present. The weight of $\varpi$ accounts for
the factorials. Counting multiples of $p^i$ in $n!$ gives
\[
 v_p(n!)=\sum_{i\ge1}\lfloor n/p^i\rfloor=\frac{n-s_p(n)}{p-1},
 \qquad v_*(\varpi^n/n!)=\frac{s_p(n)}{p-1},
\]
where $s_p(n)$ is the base-$p$ digit sum. All coefficients obtained
by extracting powers of $\varpi$ are rational.

\smallhead{The slope filtration}
For a series $F$ in $S$ with constant term one, set
$\operatorname{sl}(F)=\inf_{n\ge1} v_*([S^n]F)/n$ and
$\mathcal F_b=\{F:\operatorname{sl}(F)\ge b\}$. Products and ordinary
reciprocals preserve $\mathcal F_b$. Successive division by Euler
factors shows that $\prod_j(1-a_j S^j)\in\mathcal F_b$ exactly when
$v_*(a_j)\ge jb$ for all $j$. Thus \eqref{eq:ene} gives
\begin{equation}\label{eq:slope}
 \mathcal F_b\star\mathcal F_c\subseteq\mathcal F_{b+c},\qquad
 V_n\mathcal F_b\subseteq\mathcal F_{b/n},\qquad V_n F=F(S^n).
\end{equation}
In particular $\mathcal F_{1/p}$ is an ideal of $\mathcal F_0$ in
the eñe ring. Equality modulo this ideal means that the ordinary
quotient has slope at least $1/p$. The factorial formula gives
\begin{equation}\label{eq:monoslope}
 \operatorname{sl}(\exp(bS^d))\ge
       \frac{v_*(b)-1/(p-1)}d .
\end{equation}
For a nonzero polynomial $b$ at a single label, equality follows
along the exponents $d p^i$. Indeed $v_*$ is multiplicative in the
valuation sense on these polynomials. In each factor choose the
lexicographically least exponent vector attaining its minimum. At
the sum of those vectors the minimizing product is unique, so it
cannot cancel. With several labels use one attaining the minimum.

\smallhead{The coefficient lattice}
Choose $\pi^{p-1}=-p$ and $\rho^p=p$ in a finite extension $K$ of
$\Q_p$, with valuation ring $\mathcal O_K$. Write $\varpi=\pi T_0$ with
$T_0$ independent. The minimum coefficient valuation in $T_0,Y$
is now $v_*$. For a series at one label we thus have
\[
 F\in\mathcal F_{1/p}\quad\Longleftrightarrow\quad
 \left.F(L/\rho)\right|_{\varpi=\pi T_0}
            \in 1+L\mathcal O_K[T_0,Y][[L]] .
\]
This follows coefficient by coefficient since $v_p(\rho)=1/p$.
It describes a lattice in the chosen frame. We require no
convergence at $|S|_p=p^{1/p}$. The change of variables keeps
all marker coefficients, which will be extracted over $\Q$.

\smallhead{Projecting to two correction terms}
Put $X=\varpi S$ in \eqref{eq:local-root}. To correct the
exponential we keep the first two logarithmic terms of the root.
Equivalently apply the projector $\epsilon_p\epsilon_{p^2}$ to
the eñe dilation of the Artin--Hasse series $A_p$.
The result is a series in $S^p$,
\begin{equation}\label{correction}
 \begin{aligned}
 C_p(S^p)&=(\epsilon_p\epsilon_{p^2})\star\tte{\varpi}\star A_p,\\
 C_p(T)&=\exp\left(\frac{\varpi^p}p T+
                        \frac{\varpi^{p^2}}{p^2}T^p\right).
 \end{aligned}
\end{equation}
Here the series on the first line use the variable $S$. In both
$C_p$ and $C_p^{-1}$ the coefficient at $T^j$ is a rational multiple
of $\varpi^{pj}$ of nonnegative $v_*$, by \eqref{eq:monoslope}.
Projection to individual ghosts need not preserve integrality in
general. We now identify the comparison represented by this projection.

\smallhead{The local Frobenius lines}
Work on the unit polydisc in $S,T_0,Y$ over $K$. Write $\phi$ for
the map raising each variable to the $p$th power and fixing coefficients.
Use the dagger algebra of series converging on some closed polydisc
of radius greater than one. Equivalently the coefficient valuations
are bounded below by a positive multiple of total degree minus a
constant. For a polynomial
$g=\pi f+\delta$ with $f$ over $\Z_{(p)}$, $v_p(\delta)>1/(p-1)$
and $f,\delta$ vanishing at the origin, take the free line
$\cE_g$ with frame $e_g$ and
\[
  \nabla e_g=-\dd g\,e_g,\qquad
  \phi^* e_g\longmapsto\exp(g-\phi g)e_g .
\]
Here and below $v_p$ on polynomials denotes the minimum coefficient
valuation. This is the local analytic analogue of the comparison
at $p$ in Definition~\ref{def:sht}. We use just the iterates of
$\phi$ on this polydisc. Logarithmic differentiation checks
horizontality, iteration gives the cocycle by cancellation, and
tensor products add potentials.

To see that the comparison and its inverse converge on a larger
polydisc, start with Dwork's splitting function
\cite[\S4, (4.1)]{Dwork}. We have
\[
 \theta_1(H)=\exp\big(\pi(H-H^p)\big)
   =A_p(\pi H)\prod_{j\ge2}
           \exp\left(-\frac{\pi^{p^j}}{p^j}H^{p^j}\right).
\]
The first factor has coefficient valuations at least $k/(p-1)$
in degree $k$. For the other factors \eqref{eq:monoslope} gives
the positive lower bounds on slope
\[
 a_j=\frac1{p-1}-\frac{j+1/(p-1)}{p^j}
              \ \ge\ a_2=\frac{p-1}{p^2}\quad(j\ge2).
\]
They increase with $j$. Substitution of the integral polynomial
$f$ preserves overconvergence, shrinking the radius if needed.
After removing $\theta_1(f)$ the remaining logarithm is
$\delta-\phi\delta+\pi(f^p-\phi f)$, of valuation greater than
$1/(p-1)$. Its exponential and inverse converge on a larger
polydisc by the factorial bound.

For polynomials $U,u_a\in\Z_{(p)}[Y]$ put $X=ST_0$ and
\[
 k(V)=\pi V-\frac{\pi^{p^2}}{p^2}V^p,\qquad
 g_+=\pi XU,\qquad g_-=\sum_a k(X^p u_a).
\]
The coefficient of $V^p$ has valuation $p-1+1/(p-1)$, so these
are allowed potentials. A horizontal map
\begin{equation}\label{eq:local-lines}
 \bigotimes_a\cE_{k(X^p u_a)}=\cE_{g_-}\longrightarrow\cE_{g_+}
\end{equation}
sending frame to frame at the origin must have formal multiplier
$\exp(g_+-g_-)$, by the differential equation. This formal multiplier
commutes with Frobenius since the exponents telescope. By
$\pi^p/p=-\pi$ it is precisely the following marked weight at
$\varpi=\pi T_0$.

\begin{theorem}[Two correction ghosts]\label{th:local}
Let $U,u_1,\ldots,u_h$ be polynomials over $\Z_{(p)}$, possibly
depending on a finite label. If $U^p\equiv\sum_a u_a\pmod p$, then
\begin{equation}\label{onestep}
 W(S)=\phase(SU)\prod_a C_p(S^p u_a)\in\mathcal F_{1/p}.
\end{equation}
Equivalently each $[S^k\varpi^l]W$ has coefficient valuations
at least $k/p-l/(p-1)$. Conversely this bound implies the
congruence. Both are equivalent to the existence of the normalized
isomorphism \eqref{eq:local-lines} over the dagger algebra.
\end{theorem}
\begin{proof}
Compare the proposed multiplier with the integral frame
$A_p(\varpi SU)$ in \eqref{eq:local-root}.
Put $d_j=\ind_{j\le2}\sum_a u_a^{p^{j-1}}-U^{p^j}$ for $j\ge1$.
Comparing logarithms gives
\[
 W(S)= A_p(\varpi SU)\prod_{j\ge1}
       \exp\left(\frac{\varpi^{p^j}d_j}{p^j}S^{p^j}\right).
\]
The first factor has slope at least $1/(p-1)$ by \eqref{eq:AH}.
For the $j$th exponential, \eqref{eq:monoslope} bounds $p^j$ times
its slope from below by
\[
 1+p+\cdots+p^{j-1}-j+v_*(d_j)\ \ge\ p^{j-1}.
\]
Indeed $p$ divides $d_1,d_2$ by the given congruence and Frobenius.
For $j\ge3$ use $1+p+\cdots+p^{j-2}\ge j$. Each coefficient
uses only finitely many factors.

The estimate implies overconvergence of the multiplier and inverse.
Indeed their coefficients of $S^k$ after $\varpi=\pi T_0$ have total
degree $O(k)$ in the remaining variables, by the displayed
polynomial potentials. If the congruence fails at some label,
$v_p(d_1)=0$ there. The first residual exponential has slope
zero by \eqref{eq:monoslope}, while the rest have slopes at least
$a_2>0$. Hence $W$ has slope zero by division. Its nonconstant
coefficients after $\varpi=\pi T_0$ all have strictly positive
valuation by the factorial formula applied to $g_+-g_-$. Thus
overconvergence would force positive slope, by a linear bound in
the tail and the finitely many initial coefficients. This proves
both converses.
\end{proof}

Consequently $\prod_a C_p(S^p u_a)$ and $C_p(S^p U^p)$ represent
the same class modulo $\mathcal F_{1/p}$. This is precisely the
additivity needed at a split read in Section~\ref{sec:phase}.
One must still place each factor at its own available tap.
The scale $\rho^p=p$ in the coefficient lattice divides the
vertical degree by $p$. In the notation of \eqref{charge} we obtain
\begin{equation}\label{eq:local-prime-cost}
 \frac{\deg\mathcal V_p(\cP_p)}{p}=\frac{\log p}{p},\qquad
 \lambda\log p\cdot v_p([S^k\varpi^l]W)
       \ \ge\ \frac{k\beta_p}{t}-\lambda l\alpha_p,
       \qquad \lambda=\frac ct .
\end{equation}
By Theorem~\ref{th:kernel} the factor $1/p$ here is $K_p(1,p)^2$.
Thus the prime mass $\lambda_p=(\log p)/p$ supplies the marker
charge in \eqref{eq:markdom}. The estimate concerns the specified
multiplier, so changing an analytic frame need not preserve it.

\smallhead{The first obstructed lift}
Here is why a read modulo $p$ is precisely the first lifting
condition. Work at one label over $R=\Z_{(p)}[Y]$. Set
$b_0=U$, $b_j=\sum_a u_a^{p^{j-1}}$ for $j\ge1$. If we retain
the whole root in \eqref{eq:local-root}, the split comparison is
\[
 W_\infty=\phase(SU)\prod_a A_p(\varpi^p S^p u_a)^{1/p}
    =\exp\left(\sum_{j\ge0} b_j\frac{(\varpi S)^{p^j}}{p^j}\right).
\]
Its quotient by $W$ has slope at least
$a_3=1/p+(p-2)/p^3$, hence lies in $\mathcal F_{1/p}$ even at $2$.

The equations for integral coordinates $z_i$ of a $p$-typical
Witt vector with these ghosts are
\[
 z_0=U,\qquad p^j z_j=b_j-\sum_{i<j}p^i z_i^{p^{j-i}} .
\]
These equations first determine $z_i$ over $R[1/p]$. We prescribe
the first coordinate and the Witt Frobenius image, whose ghosts
are $b_1,b_2,\ldots$. Given integral coordinates
through $j-1$, the next lift exists exactly when
$b_j\equiv\phi(b_{j-1})\bmod p^j$.
Indeed $a^p\equiv\phi(a)\bmod p$ for $a\in R$, and raising
congruent elements to the $p$th power gains a further $p$.
The first equation $p z_1=\sum_a u_a-U^p$ realizes the chart
of the blowup of $(p,\sum_a u_a-U^p)$ where $p$ generates that
ideal. Here $U,u_a$ are independent coordinates with at least
one summand, so adjoining $(\sum_a u_a-U^p)/p$ simply eliminates
$u_1$. A point over $R$ lifts precisely when the reduction of
$(U,\sum_a u_a)$ lies on the Frobenius graph. The next obstruction
is the residue of
\[
  \frac{\sum_a u_a^p-U^{p^2}}p
   -\left(\frac{\sum_a u_a-U^p}p\right)^p=pz_2 .
\]
Both terms on the left are integral after the first lift.

If the first failure occurs at $r$, divide $W_\infty$
by $\prod_{i<r} A_p(z_i(\varpi S)^{p^i})$, of slope at least
$1/(p-1)$. In the remaining logarithm the coefficients in place
of $b_j$ for $j\ge r$ are
$c_j=b_j-\sum_{i<r}p^i z_i^{p^{j-i}}$.
The failed test gives $c_r\not\equiv0\bmod p^r$. In fact
$v_p(c_r)=r-1$ and $v_p(c_j)\ge r-1$ thereafter.
Indeed $b_j\equiv\phi(b_{j-1})\bmod p^{j-1}$ holds automatically
for $j\ge2$ by raising $u_a^p\equiv\phi(u_a)\bmod p$ to
$p^{j-2}$. The same congruence holds for $c_j$ when $j>r$.
By \eqref{eq:monoslope} the first residual exponential has slope
\[
 \frac1{p-1}-\frac{1+1/(p-1)}{p^r}
       =\sum_{i=1}^{r-1}p^{-i}.
\]
It determines the slope of $W_\infty$, since at $j=r+t$, $t\ge1$,
the subtracted quantity is at most
$(t+1+1/(p-1))/p^{r+t}$, strictly decreasing from $t=0$.
Division by all the other factors therefore preserves this least slope.
If there is no failure the integral factors alone give slope at
least $1/(p-1)$. Thus the first lift suffices for the weight in
\eqref{eq:local-prime-cost}, and failure at the second gives
exactly that slope $1/p$ for the full root. For the two-term
correction this last equality follows at odd primes since $a_3>1/p$.
At every prime the next proposition gives sharpness in the
universal model used here.

\begin{proposition}[Optimal slope and least logarithmic degree]\label{th:sharp}
For a universal series $F\in 1+T\Q[\varpi][[T]]$ put
$W_x=\phase(xS)F(xS^p)$. Then
\[
  \min(\operatorname{sl}(W_1),\operatorname{sl}(W_p))\le1/p,
\]
with equality for $F=C_p$. If $\log F$ is a polynomial of degree
less than $p$ in $T$, then already
\[
              \operatorname{sl}(W_1)\le (p-1)/p^2 .
\]
This second bound is attained by keeping just the linear term in
$\log C_p$. Thus $p$ is the least logarithmic degree attaining
the universal slope in this coefficient ring.
\end{proposition}
\begin{proof}
If both slopes exceed $1/p$, then $F(pS^p)=W_p\phase(-pS)$ has
slope above $1/p$, since $\phase(-pS)$ has slope one. Hence
$(1+\operatorname{sl}(F))/p>1/p$. Now $\phase(S)=W_1/F(S^p)$
would have positive slope, contrary to \eqref{eq:monoslope} with
equality. Theorem~\ref{th:local} applies to $x^p\equiv x\bmod p$.

For the degree bound suppose $\deg_T\log F<p$ and set $b=[T]\log F$.
Project $W_1$ by $\cP_p$. Of the possible degrees $p,2p,\ldots,(p-1)p$
in $\log F(S^p)$ only $p$ survives. By \eqref{eq:slope} the projection
cannot decrease slope, so
\[
 \operatorname{sl}(W_1)\le
 \operatorname{sl}(\cP_p\star W_1)=
 \operatorname{sl}\big(\phase(S)\exp(bS^p)\big).
\]
Put $\delta=b-\varpi^p/p$. Relative to the two-term correction the
projected series has quotient
\[
 \frac{\phase(S)\exp(bS^p)}{\phase(S)C_p(S^p)}
   =\exp(\delta S^p)\,
      \exp\left(-\frac{\varpi^{p^2}}{p^2}S^{p^2}\right).
\]
The rightmost factor has exact slope $(p-1)/p^2$. The other slope
is infinite or belongs to $\frac1{p(p-1)}\Z$ by
\eqref{eq:monoslope}, so the two are distinct. A product of unequal
slopes has the smaller slope, since division by the factor of
larger slope preserves every lower bound up to that slope.
The denominator on the left has slope at least $1/p$.
This proves the bound, with equality for $F=\exp(\varpi^p T/p)$
because $W_1$ is then fixed by the projector and $\delta=0$.
\end{proof}

\subsection{The full idempotent at the digit prime}
Fix the prime base $q$ for all digit operations. We now reduce the
entire integral equation of the graph at $q$. In
\eqref{eq:local-displacement} the right side reduces to one, so
Frobenius sends the reduced graph into itself. Its pullback as a
Cartier divisor has multiplicity $q$, since the equation pulls
back to its $q$th power. We will read this multiplicity in the
order of a series at the origin.
Let $E=\overline{\cP_q}\in\W(\F_q)$. In this subsection congruences of
power series are for ordinary coefficients.
\begin{proposition}\label{prop:digits}
For a finite extension $k$ of $\F_q$ put
$H_N(k)=\{U\in\W(k)\bmod Z^{q^N}:E\star U=U\}$. This summand has
unit $E$ and at most $|k|^N$ elements. Over the prime field there
is a ring isomorphism
\[
     \Phi_N:\Z/q^N\Z\xrightarrow{\ \sim\ }H_N(\F_q),
                           \qquad a\longmapsto E^a .
\]
If $a=q^j u$ and $0\le j<N$, then
\begin{equation}\label{eq:lead}
 \Phi_N(q^j u)=V_{q^j}\Phi_{N-j}(u)=E(Z^{q^j})^u,\qquad
 [Z^{q^j}]\Phi_N(q^j u)=-\bar u .
\end{equation}
\end{proposition}
\begin{proof}
Use an integer representative for $a$. Since $E=1-Z+O(Z^2)$ and
$E^{q^j}=E(Z^{q^j})$, the first nonconstant coefficient detects the
$q$-adic order of a nonzero residue. The ordinary order of $E$ in the
truncation is exactly $q^N$. Distributivity and $E\star E=E$ give
$E^a\star E^b=E^{ab}$. It remains to show that the image exhausts the summand.
In fact, over any finite extension $k$ of $\F_q$, a truncated series
in $H_N(k)$ is determined by the $N$ coefficients of degrees
$1,q,\ldots,q^{N-1}$. For two distinct fixed series, their ordinary
quotient $V=1+aZ^n+\cdots$, $a\ne0$, is fixed as well. In
\eqref{eq:ene} only factors of $E$ of degrees dividing $n$
contribute to the leading coefficient. Hence
\[
           a=[Z^n](E\star V)=a\,\g n E .
\]
Thus $n$ is a power of $q$. There are at most $|k|^N$ fixed series,
and over $\F_q$ the $q^N$ powers just constructed attain this bound.
\end{proof}
In particular the carry is visible at a coefficient where reduction
has erased the corresponding ghost. At $q=2$ already $E^2=1-Z^2+O(Z^4)$
has vanishing ghosts in characteristic two. For example, adding the two
digits $1+1$ multiplies $E$ by itself. The coefficient at degree one
vanishes, while the coefficient at degree two gives the carry $1$.

\subsection{The distinguished equation of a moving graph}
Work at $p$ with the projected diagonal $F=\cP_p$. Write
$m=p^a u$, $p\nmid u$. Since raising to the $u$th power is invertible
on units of constant term one, the equation of $\psi_m^*\Gamma_F$
can be written
\[
  (1-Y)^{p^a}=E_{p,m}(Z),\qquad
  E_{p,m}(Z)=\cP_p(Z^m)^{1/u}.
\]
Indeed the other factor in the difference of $u$th powers has
constant term $u$, a unit. The displayed series lies in
$\W(\Z_{(p)})$. For $F'\in\W(\Z_p)$ put
$b_p(F')=p^{-1}\log D_p(F')$. This has integral coefficients
since $D_p(F')\equiv 1\bmod p$ and $v_p(p^k/k)\ge1$ for $k\ge1$.
By \eqref{eq:local-displacement}, $b_p(E_{p,m})=Z^m/u$.
Consequently every $F'$ has a unique factorization
$\prod_{m\ge1} E_{p,m}^{c_m}$ with $c_m=u[Z^m]b_p(F')$, where
$u$ is the prime-to-$p$ part of $m$. In fact $b_p$ converts the
ordinary product into a sum, and is injective by the first nonzero
term of $\log F'$ over $\Q_p$. The factorization converges in the
$Z$-adic topology.

\begin{theorem}[The eñe table]\label{th:table}
For the lengths of Theorem~\ref{th:kernel}, including its convention
on the diagonal,
\[
 \boxed{\quad E_{p,m}\star E_{p,n}
        =E_{p,\operatorname{lcm}(m,n)}^{\,I_p(m,n)} .\quad}
\]
In particular $E_{p,u}$, for $p\nmid u$, are pairwise orthogonal
idempotents whose Witt sum is the diagonal $1-Z$.
\end{theorem}
\begin{proof}
The ghost function is
$\g k E_{p,m}=p^a\one_{\{k=up^j,\ j\ge a\}}$.
For $n=p^b v$ the supports are disjoint unless $u=v$. In the latter
case the common support begins at exponent $\max(a,b)$ and the value
of the product is $p^{a+b}=p^{\min(a,b)}p^{\max(a,b)}$.
The generic length computation works over $\Z_{(p)}$ unchanged.
Ghost injectivity proves the formula. When the length is zero, the
right side is $1$, the additive zero of the Witt ring. The supports
for $a=0$ partition all ghost indices, proving the last claim.
\end{proof}
On the block indexed by $u$, the Cartesian product of cycles of
lengths $p^a,p^b$ consists of $p^{\min(a,b)}$ cycles of length
$p^{\max(a,b)}$. This is a second description of the same constants.
For example at $p=2$ the graphs with indices $6,24$ have multiplicities
$2,8$, length $2$, and give $E_{2,6}\star E_{2,24}=E_{2,24}^2$.
At indices $6,20$ the prime-to-two parts disagree and the product is $1$.

\subsection{Two orders of contact}
The exponent of the marked equation can itself be integral at the
prime. Write $v_q$ of a series for the least valuation of its
coefficients. In the fibre over $q$, let $\operatorname{ord}_Z$ denote
the length of intersection with $Y=0$ when applied to a graph label
minus one.

\begin{proposition}[Contact before and after projection]\label{prop:contactdigit}
Let $F=1-Z+O(Z^2)$ over $\Z_q$, $0\ne a\in\Z_q$ and $j=v_q(a)$.
For every $r\ge1$ put $M=D_{q^r}(F^a)-1$. Then
\begin{align*}
 v_q(M)&=j+1,&
 \operatorname{ord}_Z(\overline F^{\,a}-1)&=q^j,\\
 [Z^{q^{r-1}}]\overline{M/q^{j+1}}
    &=\overline{a/q^j},&
 -[Z^{q^j}]\overline F^{\,a}&=\overline{a/q^j}.
\end{align*}
These identities are unchanged on replacing $F$ by $\Pi_q F$.
For $a=0$ both orders are infinite.
\end{proposition}
\begin{proof}
Put $H=(D_{q^r}(F)-1)/q$. In the proof of
Theorem~\ref{th:vertical} we obtained
$\overline H=Z^{q^{r-1}}+\cdots$, by reducing the cocycle modulo
$q^2$. The binomial expansion gives
\[
 M=(1+qH)^a-1=\sum_{h\ge1} q^h\binom ah H^h,\qquad
 v_q\left(q^h\binom ah\right)\ge j+h-v_q(h)\ge j+1.
\]
Use $h\binom ah=a\binom{a-1}{h-1}$ for the first inequality.
After division by $q^{j+1}$ and reduction, only $h=1$ contributes
to degree $q^{r-1}$. This includes $q=2$, where a higher term may
survive at a higher degree. The coefficient is $\overline{a/q^j}$,
proving both assertions on $M$. In the special fibre
$\overline F^{\,a}=\overline F(Z^{q^j})^{a/q^j}$ by passage from
integer exponents to $q$-adic exponents coefficient by coefficient.
Use $[Z]F=-1$ to conclude. Finally $\Pi_q$ preserves this coefficient
by \eqref{eq:rotation} and the first ghost.
\end{proof}
For two exponents apply this result to their difference. Division
of their labels is translation in the formal multiplicative group.
Thus a vertical congruence determines an order of contact on the
special fibre. The coefficient at that order gives a residue in the
fixed coordinate $Z$. In particular the unprojected diagonal and
its typical projection give the same residues. We shall use the
projected graph in Section~\ref{sec:digitcontact}, since its powers
also multiply by the eñe law of Proposition~\ref{prop:digits}.

\section{From a zero to an excess of vertical degrees}\label{sec:analytic}
Fix a graph $\Gamma_F$ with $1-Y=F(Z)$ and $F=1-Z+O(Z^2)$
over $\Z$, as in Definition~\ref{def:sht}. For the marked intersection
of $\Gamma_F$ with $\psi_n^*\Gamma_F$, put a mass at the logarithm
of the degree of $Z\mapsto Z^n$. Use the vertical degree divided by
that same degree. This gives two locally finite measures on $\R$,
\begin{equation}\label{eq:vertmeasure}
 \nu_F=\sum_{n>1}\frac{\deg\mathcal V_n(F)}n\,\delta_{\log n},
 \qquad
 \nu_F^{(1)}=\sum_p\frac{\deg\mathcal V_p(F)}p\,\delta_{\log p}.
\end{equation}
Here $\delta_x$ is a unit point mass and $p$ ranges over rational
primes. Theorem~\ref{th:vertical} says that the first measure is
supported on the positive iterates of the prime correspondences.
The second measure retains just their first iterates. By
Theorem~\ref{th:kernel} and \eqref{eq:primeweight},
\[
 \nu_F\big(\{j\log p\}\big)=(\log p)K_p(1,p^j)^2
                  =(\log p)p^{-j}\quad(j\ge1),\qquad
 \nu_F^{(1)}\big(\{\log p\}\big)=\lambda_p .
\]
In particular the measures are independent of the higher coefficients
of the graph. We study translates of $\nu_F^{(1)}$ by first translating
$\nu_F$ and then estimating the mass removed.

\subsection{Continuation and contours}\label{an:continuation}
We record the analytic ingredients used for both prime estimates.
Absolute convergence and unique factorization give the Euler product
and allow its logarithmic differentiation for $\Re s>1$.
For $u>0$ put $B(u)=\sum_{j\ge1}e^{-\pi j^2u}$. Periodizing
$e^{-\pi u x^2}$ gives a smooth function of period one with $k$th
Fourier coefficient $u^{-1/2}e^{-\pi k^2/u}$. Indeed the integral on
the line at frequency $y$ has derivative $-2\pi y/u$ times itself by
integration by parts, and its value at zero is $u^{-1/2}$ by squaring
the integral and using polar coordinates. The absolutely convergent
Fourier expansion at zero gives
$1+2B(u)=u^{-1/2}(1+2B(1/u))$.
Integrating $B(u)u^{s/2}$ against $\dd u/u$ initially for $\Re s>1$,
splitting at one and inverting the first interval gives
\begin{align*}
 \Xi(s)&=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s)\\
 &=\tfrac12+\tfrac12s(s-1)\int_1^\infty
 B(u)\big(u^{s/2}+u^{(1-s)/2}\big)\frac{\dd u}{u}.
\end{align*}
Thus $\Xi$ is entire and $\Xi(1-s)=\Xi(s)$. For clarity,
$\Gamma(z)=\int_0^\infty e^{-u}u^{z-1}\dd u$ on $\Re z>0$ is
the limit of $n^z n!/[z(z+1)\cdots(z+n)]$. Replace $e^{-u}$ by
$(1-u/n)_+^n$ and integrate by parts. Taking reciprocals gives
\[
 1/\Gamma(z)=ze^{\gamma z}\prod_{j\ge1}(1+z/j)e^{-z/j},
 \qquad \gamma=\lim_n\left(\sum_{j\le n}1/j-\log n\right).
\]
The product converges locally uniformly by its quadratic remainder.
Consequently $\zeta$ has a meromorphic continuation with only a
simple pole of residue one at $1$, and $\zeta(0)=-1/2$.
All zeros of $\Xi$ lie in $0\le\Re s\le1$ by symmetry and the
Euler product. In the open strip they are the zeros of $\zeta$,
with the same multiplicities.

For $\sigma>1$ use $3+4\cos x+\cos(2x)=2(1+\cos x)^2\ge0$
in the logarithm of the Euler product to obtain
\[
 \zeta(\sigma)^3|\zeta(\sigma+it)|^4|\zeta(\sigma+2it)|\ge1 .
\]
A zero at $1+it$, $t\ne0$, would force this expression to tend to zero
as $\sigma\downarrow1$, since the pole at $1$ is simple. By symmetry
all zeros of $\Xi$ therefore lie in the open strip. They are nonreal.
Indeed the alternating series $(1-2^{1-s})\zeta(s)$ is positive for
real $0<s<1$, and its identity with the alternating sum follows by
pairing consecutive terms and continuing from $\Re s>1$ to $\Re s>0$.

\smallhead{Bounds for contour shifts}
For $R\ge2$ the integral and $B(u)\ll e^{-\pi u}$ for $u\ge1$ give
$\log|\Xi(s)|\le CR^2$ on $|s|\le 6R$, by maximizing
$u^{3R+1}e^{-\pi u/2}$ on $[1,\infty)$. There are $O(R^2)$
zeros in $|s|\le3R$, counted with multiplicity. Indeed the circular
mean of $\log|\Xi|$ at a zero-free radius $r\in(5R,6R)$ exceeds
$\log|\Xi(0)|$ by $\sum_{|\rho|<r}\log(r/|\rho|)$, by dividing
out the zeros and using the mean value property. Now take a
zero-free radius $b\in(2R,3R)$ and divide $\Xi$ by the factors
$b(s-\rho)/(b^2-\overline\rho s)$ for the zeros inside $b$.
The resulting zero-free function $G$ has $\log|G|\le CR^2$ there
by the boundary values and $|G(0)|\ge1/2$. Differentiating the
Poisson formula for the nonnegative harmonic function
$CR^2-\log|G|$ bounds its gradient on $|s|\le R$ by
$O(1/R)$ times its central value. Thus away from zeros there
\[
 \frac{\Xi'}{\Xi}(s)=\sum_{|\rho|<b}\frac1{s-\rho}+O(R).
\]
Each denominator correction contributes only $O(1/R)$.
For every large $T$ choose a height in $[T,T+1]$ separated by
$T^{-3}$ from all ordinates up to $6T$ in absolute value. The
excluded lengths sum to $O(T^{-1})$. Taking $R=2T$ gives polynomial
bounds on the horizontal segments at those heights and their
negatives in any fixed strip. On $\Re s=-1/2$ the zeros are at
distance at least $1/2$. The same polynomial bounds hold for
$\zeta'/\zeta$ by logarithmic differentiation of the gamma product,
splitting its sum at $2|s|+2$ and using $O(|s|/j^2)$ in the tail.
These bounds suffice for all rapidly decreasing transforms below.

\subsection{The first ghost preserves the off-line poles}
For $\Re z>0$, Theorem~\ref{th:vertical} and the Euler product give
\[
 \int_{\R} e^{-zx}\dd\nu_F(x)
   =\sum_{n>1}\frac{\deg\mathcal V_n(F)}{n^{1+z}}
   =-\frac{\zeta'}{\zeta}(1+z).
\]
The entire sequence $K_p(1,p^j)^2$ for $j\ge1$ is the ghost
sequence of a single linear factor. Set
\begin{equation}\label{eq:mask}
 B_p(Z)=\tte{1/p},\qquad \g r B_p=p^{-r},\qquad
 B_p\star\epsilon_1=\exp(-Z/p).
\end{equation}
For $\Re z>0$, $\prod_p B_p(p^{-z})=\zeta(1+z)^{-1}$. Projecting
each series to its first ghost yields
\begin{equation}\label{eq:primeD}
 \begin{aligned}
 D(z)&=\int_{\R}e^{-zx}\dd\nu_F^{(1)}(x)
      =\sum_p \lambda_p p^{-z}=\sum_p\frac{\log p}{p^{1+z}}\\
     &=\sum_p(\log p)\,\g1\big(B_p\star\epsilon_1\star\tte{p^{-z}}\big).
 \end{aligned}
\end{equation}
Equivalently, one can form a single series
\[
 \prod_p\big(B_p\star\epsilon_1\star\tte{(\log p)p^{-z}}\big)
     =\exp(-ZD(z)).
\]
Indeed each projected factor is an exponential linear in $Z$, and the
sum of the absolute values of its linear coefficients converges for
$\Re z>0$. The shift by one puts the critical line at $\Re z=-1/2$.

\begin{proposition}\label{prop:holomorphic}
In $\Re z>-1/2$, the series $D$ continues meromorphically as
\begin{equation}\label{eq:dshift}
 D(z)=-\frac{\zeta'}{\zeta}(1+z)-R(z),\qquad
 R(z)=\sum_p\frac{(\log p)\,p^{-2(1+z)}}{1-p^{-(1+z)}}.
\end{equation}
It has residue $1$ at $0$ and residue $-m_\rho$ at $\rho-1$ for every
zero $\rho$ of multiplicity $m_\rho$ with $\Re\rho>1/2$. These are
all its poles there.
\end{proposition}
\begin{proof}
On $\Re z>0$ the difference of the two transforms is
\[
 R(z)=\int_{\R}e^{-zx}\dd(\nu_F-\nu_F^{(1)})(x)
     =\sum_p(\log p)\sum_{j\ge2} K_p(1,p^j)^2p^{-jz}.
\]
Summing the geometric series gives \eqref{eq:dshift}.
For $\Re z\ge-1/2+\varepsilon$ its summands are bounded by a constant
times $(\log p)p^{-1-2\varepsilon}$.
Absolute uniform convergence proves the assertion.
\end{proof}
\smallhead{One contour for both prime estimates}
Let $W$ be smooth and compactly supported, or a bounded interval indicator
convolved with a Gaussian. Write
$\wh W(z)=\int_{\R}W(v)e^{zv}\dd v$ and fix $0<\alpha<1/2$.
For $t\ge0$,
\begin{equation}\label{eq:commonprime}
 \begin{aligned}
 \int_{\R} W(x-t)\dd\nu_F^{(1)}(x)
 &=\wh W(0)-\sum_\rho m_\rho\wh W(\rho-1)e^{(\rho-1)t}\\
 &\quad+O\left(e^{-3t/2}M(W)+e^{-\alpha t}R(-\alpha)
                          \sup_v e^{-\alpha v}|W(v)|\right),\\
 M(W)&=\int_\R(1+|y|)^{A_0}|\wh W(-3/2+iy)|\,\dd y .
 \end{aligned}
\end{equation}
Here $A_0$ is a fixed polynomial growth exponent from
Section~\ref{an:continuation}, and $\rho$ runs over distinct zeros of
$\Xi$. As in \OAI, (3.8), first include all iterates.
Absolute convergence and inversion give
\[
 \int_{\R}W(x-t)\dd\nu_F(x)
  =\frac{1}{2\pi i}\int_{\Re z=1}
       -\frac{\zeta'}{\zeta}(1+z)\wh W(z)e^{zt}\dd z .
\]
Shift to $\Re z=-3/2$ along the heights chosen
above. The pole of $\zeta$ contributes $\wh W(0)$ and its zeros
give the negative residues. The value $\zeta(0)=-1/2$ excludes a
pole at $z=-1$. Rapid vertical decay on the intervening strip gives absolute
convergence of the residue sum and removes the horizontal sides.
The new integral is bounded by the first error term. For the second,
use $|W(x-t)|\le e^{\alpha(x-t)}\sup_v e^{-\alpha v}|W(v)|$.
The difference measure is positive and its exponential moment at
$\alpha$ equals $R(-\alpha)$ by \eqref{eq:dshift}. Hence
\[
 \int_{\R}|W(x-t)|\dd(\nu_F-\nu_F^{(1)})(x)
 \le e^{-\alpha t} R(-\alpha)\sup_v\big(e^{-\alpha v}|W(v)|\big).
\]

\subsection{One set for all the dilations}
For $X,u>0$ and a bounded measurable set $L\subset(0,\infty)$
separated from zero put
\[
 |L|_{\log}=\int_L\frac{\dd v}{v},\qquad
 S(X,u;L)=\nu_F^{(1)}\big(\log(X/u)+\log L\big)
         =\sum_{up/X\in L}\lambda_p .
\]
Thus $u$ dilates every prime coordinate by the same factor. We need a
single choice of $L$ that works for an entire set of dilations.

\begin{lemma}[Prime excess, cf.\ \OAI, Lemma 3.3]\label{lem:prime}
If RH fails, there is $0<\delta<10^{-3}$ such that for every fixed
prime $q$ the following holds for all sufficiently large real $X$.
Set
\[
 a=1/2-\delta,\qquad \xi=\delta/1000,\qquad
 m=q^{\lfloor a\log X/\log q\rfloor}.
\]
There exist compact bands $L^\circ\subset L$
and $H$ in $[m^{-\xi},m^\xi]$ satisfying
\begin{equation}\label{eq:positive}
 \boxed{\quad S(X,u;L^\circ)\ \ge\ \log q+m^{-1+\xi}
                  \quad\text{for every }u\in H .\quad}
\end{equation}
The band $L$ covers all orbits under multiplication by $q^\Z$,
with exactly one representative up to endpoints. In particular
$|L|_{\log}=\log q$. The core $L^\circ$ loses at most $m^{-3}$
in logarithmic measure and has ordinary distance at least $m^{-B}$
from the complement of $L$.
Each band is a union of at most $m^B$ closed intervals with lengths
and intervening gaps at least $m^{-B}$ for some fixed $B$. The band
$H$ has $\asymp\log m$ components with logarithmic lengths and gaps
bounded above and below by positive constants. These bounds and
$B$ are independent of $X$. The threshold for $X$ may depend on $q$.
\end{lemma}
\begin{proof}
By the functional equation in Section~\ref{an:continuation}, there
exists a zero $\rho_*=\beta_*+i\gamma_*$ with $\beta_*>1/2$.
Choose $\delta$ so that $\beta_*>1/2+10\delta$ before fixing $q$.
Then $X^a/q<m\le X^a$.

Set $T_0=\log X$, $t=T_0-\log u$, $b=\log q$.
For $0<c<\delta$ form the ordinary real convolution
$W=\ind_{[0,b]}*\mathcal N(0,cT_0)$. Its transform is
\[
 \wh W(z)=\int_{\R}W(v)e^{zv}\dd v
          =\left(\int_0^b e^{zv}\dd v\right)e^{cT_0z^2/2}.
\]
\smallhead{Separating one conjugate pair}
For $|\log u|\le\xi\log m$, apply \eqref{eq:commonprime} with
$\alpha=1/2-\delta$. The transform gives
$M(W)\ll_{q,c}e^{9cT_0/8}$. Also
$\sup_v e^{-\alpha v}W(v)\le e^{cT_0\alpha^2/2}$.
Indeed, for a Gaussian $G$ of variance $cT_0$ and mean zero,
$W(v)$ is the probability that $0\le v-G\le b$, where
$e^{-\alpha v}\le e^{-\alpha G}$. Since $t\ge(1-a\xi)T_0$,
the two error exponents in units of $T_0$ are bounded by
$-3(1-a\xi)/2+9c/8$ and $-\alpha(1-a\xi)+c\alpha^2/2$,
both at most $-1/2+2\delta$. Thus
\begin{equation}\label{eq:explicit}
 \int_{\R} W(x-t)\dd\nu_F^{(1)}(x)
 = b-\sum_\rho m_\rho\wh W(\rho-1)e^{(\rho-1)t}
         +O_{q,c,\delta}(X^{-1/2+2\delta}).
\end{equation}

For $\rho=\beta+i\gamma$ and $w=t/T_0$ the exponential rate of its term is
\[
 f_\rho(w)=(\beta-1)w+\tfrac c2((1-\beta)^2-\gamma^2).
\]
Choose $c$ small enough that $f_{\rho_*}(1)>-1/2+9\delta$ and
$\xi^2 a^2/(18c)>3$. Exclude the countably many ties at $w=1$ between
distinct nonconjugate zeros. This is possible since the rates at $1$
are affine in $c$ and identical only within a conjugate pair. The
quadratic tail in $\gamma$ and the polynomial zero count isolate a
maximizing pair $\rho_0,\bar\rho_0$ with a uniform gap for
$|w-1|\le\varepsilon$, for some fixed $\varepsilon>0$. Its rate is
at least $-1/2+8\delta$ there. More explicitly, on
$|w-1|\le1/2$ we have $f_\rho(w)\le c/2-c\gamma^2/2$.
Outside a fixed bounded range of ordinates this is at most
$-1-c\gamma^2/4$, so the sum of those terms is $O_{q,c}(e^{-T_0})$
for $T_0\ge1$ by the zero count. In the remaining finite set the
strict gap persists by continuity. No rightmost zero is required.

The interval factor of $\wh W(\rho_0-1)$ is nonzero since $\Re\rho_0<1$.
Combining the conjugate terms, including the minus sign, gives
\[
 C e^{T_0 f_{\rho_0}(w)}
       \cos\big(\theta_{T_0}-\Im(\rho_0)\log u\big),\qquad C>0 .
\]
Inside $|\log u|\le\min(\xi\log m,\varepsilon T_0)$ keep all complete
intervals on which this cosine is at least $1/2$. Their exponential
images form $H$. The logarithmic lengths and gaps are
$2\pi/(3|\Im\rho_0|)$ and $4\pi/(3|\Im\rho_0|)$ respectively,
so there are $\asymp\log m$ components. The remaining zeros are
exponentially smaller by the gap and quadratic tail. The error in \eqref{eq:explicit} is smaller
than the leading pair uniformly on $H$.

\smallhead{From a smooth weight to one representative per orbit}
Truncate and renormalize the Gaussian at $|G|\le(\xi/3)\log m$ before
convolving with the interval. This costs $O(X^{-1})$ in the translated
integral, uniformly on $H$. Indeed by comparison with the integers,
$\nu_F^{(1)}([y,y+b])\ll_q1+|y|$. The integral of $W(x-t)$ is the
expectation of this mass at $y=t+G$. The excluded probability is at most
\[
 2\exp\left(-\frac{\xi^2(\log m)^2}{18cT_0}\right)
   =O(X^{-3})
\]
by the choice of $c$ and $\log m=aT_0+O_q(1)$. Cauchy--Schwarz bounds
the discarded expectation by $O_q((1+T_0)X^{-3/2})$, and renormalization
costs $O_q((1+T_0)X^{-3})$. The new weight $W_0$ is uniformly Lipschitz
since the truncated density is bounded. Its support is contained in
$|v|\le(\xi/2)\log m$ for large $m$. We have
\[
 \sum_{j\in\Z} W_0(v+jb)=1,\qquad
 \int_{\R} W_0(x-t)\dd\nu_F^{(1)}(x)
        \ge b+X^{-1/2+7\delta}\qquad (u\in H).
\]
The first identity holds because the translates of an interval of
length $b$ tile the line up to endpoints of measure zero for the
truncated Gaussian.

Use a circular mesh $\lambda=b/\lceil bm^8\rceil$ modulo $b$, and
displace each cut independently and uniformly by at most $\lambda/10$.
Give each cut a fresh independent uniform variable to choose one lift
of the closed cell to its right, with probabilities $W_0$ at the lifted
midpoints. These sum to one, and only finitely many are positive.
Exponentiate the lifted cells for $L$ and trim $m^{-12}$ from both
ends of each in log coordinates for $L^\circ$. The untrimmed cells
select one lift of every interior point and cover the endpoints.
The trim loses $O_q(m^{-4})$ in logarithmic measure. The cells have lengths between $0.8\lambda$
and $1.2\lambda$. Before trimming, any nonzero gap contains a cell.
Trimming creates gaps of length at least $2m^{-12}$ in log coordinates
and keeps the core at least $m^{-12}$ inside the union there.
The selected cells lie in $[-\xi\log m,\xi\log m]$ by the support
bound. Exponentiating shrinks distances by at most a factor $m^\xi$,
so $B=16$ suffices for all three bands.

For fixed $u\in H$, double the trim temporarily. At any
$v=\log(up/X)$ the probability of lying within $2m^{-12}$ of a cut
modulo $b$ is $O(m^{-12}/\lambda)=O(m^{-4})$, since only a bounded
number of cuts can be close. Otherwise, conditional on the cuts, the
probability of selecting the lift containing $v$ is
$W_0(v)+O(\lambda)$ by Lipschitz continuity. Thus the unconditional
inclusion probability is $W_0(v)+O(m^{-4})$. Only
$Xm^{-2\xi}\le p\le Xm^{2\xi}$ can contribute. Distinct primes
$p>p'$ are separated on the log circle, since
\[
 \min_{k\in\Z}\big|\log p-\log p'-k\log q\big|
 \ \ge\ \log(1+1/p)\ \ge\ \frac{1}{2Xm^{2\xi}} .
\]
Indeed a minimizing $k$ can be taken nonnegative and $q^kp'$ is an
integer different from $p$. This distance is much larger than
$\lambda$, since $1/a+2\xi<8$. Each prime event depends only on cuts
and lift variables a bounded number of mesh steps from its projected
point. The events for all these primes are therefore independent at the
fixed dilation. This is where restriction to first iterates matters.
Distinct powers of the base prime would project to the same point.

The random mass of the doubly trimmed band is a sum of these indicators
weighted by $\lambda_p$. Its expectation differs from the translated
$W_0$ integral by $O_q(m^{-4}\log^2 m)$, by summing $\lambda_p$ over
the possible range using the integer bound. By comparison with
$\sum_{n\ge Xm^{-2\xi}}(\log n)^2/n^2$ the sum of squared weights is
$O(X^{-1}m^{2\xi}\log^2 m)$. Hoeffding's inequality bounds the chance of
a downward deviation exceeding $D=m^{-1+\xi}$ by
\[
             \exp\big(-c_1 X/(m^2\log^2 m)\big).
\]
Indeed the second derivative of the logarithmic moment generating
function of the weighted indicator at $p$ is its variance under exponential
tilting, at most $\lambda_p^2/4$ by comparison to the midpoint.
Center, integrate twice, sum by independence and optimize the
exponential bound to get $\exp(-2D^2/\sum_p\lambda_p^2)$
with the sum over the possible range.
Since $X/m^2\asymp_q X^{2\delta}$ this suffices for a union bound
over an $m^{-13}$-net of $\log H$ with $O_q(m^{13}\log m)$ nodes.
No independence between dilations is needed. As
$D\ll_q X^{-1/2+\delta+a\xi}=o(X^{-1/2+7\delta})$, one realization
has mass at least $b+D$ at every net point. For a log dilation
within $m^{-13}$ of a net point each counted atom moves by at most
$m^{-13}<m^{-12}$. Returning to the single trim therefore preserves
every such atom and proves \eqref{eq:positive}.
\end{proof}

\smallhead{The test primes}
All primes counted by \eqref{eq:positive} satisfy
\[
 Xm^{-2\xi}\le p\le Xm^{2\xi},\qquad p\ge X/m^{5\xi}>m
\]
for large $X$, since $a(1+5\xi)<1$. Thus for $s=u/X$ the very
same first iterates occur in the range of Section~\ref{sec:test},
with $l=ps\in L^\circ$. Their mass counted $m$ times is at least
$m\log q+m^\xi$, uniformly on $X^{-1}H$. This absorbs the
$o(b_{\rm init})$ allowed in \eqref{eq:heights}. The choice
$\xi=\delta/1000$ also gives $a(2+61\xi)<1$, hence
$m^{2+61\xi}=o(X)$.

\subsection{Fixed weights}
For $\varphi\in C_c^\infty(\R)$, \eqref{eq:commonprime} with
$\alpha=1/2-\eta$ gives, for $t\ge0$ and $0<\eta<1/2$,
\begin{equation}\label{eq:fixedweight}
 \begin{aligned}
 \int_{\R}\varphi(x-t)\dd\nu_F^{(1)}(x)
   &=\wh\varphi(0)-\sum_\rho m_\rho\wh\varphi(\rho-1)e^{(\rho-1)t}\\
   &\quad +O_{\varphi,\eta}(e^{(-1/2+\eta)t}).
 \end{aligned}
\end{equation}
Integration by parts gives rapid vertical decay throughout the strip.
The zero count in
Section~\ref{an:continuation} gives absolute summability of
$m_\rho|\wh\varphi(\rho-1)|$. Since $\Re\rho<1$ for each zero,
dominated convergence makes the sum tend to zero. Squeeze the
indicator of $[\log A,\log B]$ between smooth functions whose
integrals differ by arbitrarily little. With $t=\log(1/s)$ this gives
\begin{equation}\label{eq:fixedscale}
 \lim_{s\downarrow0}\sum_{A\le ps\le B}\frac{\log p}{p}=\log(B/A)
 \qquad(0<A<B).
\end{equation}
Either endpoint can be omitted. This is the only further prime
estimate used in Section~\ref{sec:upper}. More precisely, once $X$,
the bands and any earlier intervals are fixed, for any finite list
of finite unions $J$ of bounded positive intervals separated from zero,
\[
 \sum_{ps\in J}\lambda_p=|J|_{\log}+o(1)\qquad(s\downarrow0)
\]
simultaneously for this list. One may discard every $p<X/m^{5\xi}$
since this is a fixed finite set. For fixed $r_0$ the error tends
uniformly to zero for $s\in[Se^{-r_0},Se^{r_0}]$ as $S\downarrow0$,
by the definition of the limit. The threshold may depend on the
entire list and on $X$.

\smallhead{Size of the excess}
The same identity explains the exponent in Lemma~\ref{lem:prime}.
Under RH the zero sum in \eqref{eq:fixedweight} is $O_\varphi(e^{-t/2})$.
For any measurable band $B\subset[m^{-\xi},m^\xi]$ of logarithmic
measure at most $\log q$, let $I$ be an interval in the same range of fixed
logarithmic length $\ell>0$ and geometric midpoint $u_0$.
Fix, depending only on $\ell$, a nonnegative smooth $\varphi$ of mass one supported in
$(-\ell/2,\ell/2)$. Averaging over $u=u_0e^v$ gives
\[
 \inf_{u\in I} S(X,u;B)
 \le\int_B\sum_p\frac{\log p}{p}\,
       \varphi\left(\log\frac{Xy}{u_0p}\right)\frac{\dd y}{y}
 \le |B|_{\log}+O_{\ell,q,\eta}(X^{-1/2+\eta}m^\xi).
\]
The last step uses \eqref{eq:fixedweight} for $\varphi(-v)$ at
$t=\log(Xy/u_0)\ge\log(Xm^{-2\xi})$. For $\eta<\delta$ the error is
$o(m^{-1+\xi})$. Thus even a single fixed-length interval of excess
would contradict RH, as in \OAI, Theorem 3.1.

\section{The eñe product of tensor evaluations}\label{sec:tensor}
Put $O=(0,0)$, $D=(1,0)$ and $P=(s,r)$.
For a finite set or polytope $S$ in the plane write
\[
 h_S(P)=\max_{x\in S}x\cdot P,\qquad W(S)=\int_{\mathbb S^1}h_S\,d\mu,
 \qquad d\mu=\tfrac12\,d\theta.
\]
Thus $W(\{x,y\})=|x-y|$. A placed tensor has a point for each leg, with
legs at a common point grouped by tensor product. A local map acts at one
point. A direct sum on $S$ requires all legs in $S$ and uses disjoint
blocks at every point of $S$, adjoining trivial legs first. A shared diagonal of size $r$ on $S$
is the direct sum of $r$ scalar units there.

\subsection{Evaluations and their normalization}\label{sec:found}
We give the precise form of the tensor results used here. Norms at finite
places extend $|p|_p=p^{-1}$ and are maximum norms on arrays. At infinity
we use the Euclidean norm $\|\cdot\|_{\rm E}$. We use natural logarithms except in Appendix~\ref{app:modular}.
The word integral at $p$ means that the norm is at most one.
On a maximum-norm space a matrix is a contraction precisely when
its entries are integral, by testing basis vectors and using the
ultrametric inequality.
The Gaussian normalization of width in \cite[Section A1]{ACH} is
$\sqrt{2\pi}\,\mathbb E h_S(g)=W(S)$, since the mean radius of a standard
two-dimensional Gaussian $g$ is $\sqrt{\pi/2}$.

The terms \emph{evaluation} and \emph{tensor functional} will
be used interchangeably. The domain includes all finite placements in the plane over a
fixed coefficient field. A geometric evaluation $Q$ adds under tensor products, is nonincreasing
under local linear maps, and scales linearly under positive dilations
of the placement. A local evaluation of parameter $\lambda>0$ at $v$
uses integral local maps, and has the scalar rule
$Q(cT)=Q(T)+\lambda\log |c|_v$ for $c\ne0$ in place of the dilation rule.
Both take $-\infty$ at zero, zero at the scalar unit, are finite on
nonzero tensors, and obey, for $w=W(S)>0$,
\begin{equation}\label{eq:soft}
  e^{Q(T\oplus_S U)/w}=e^{Q(T)/w}+e^{Q(U)/w}.
\end{equation}
For $w=0$ take the maximum. These rules allow grouping legs at a
point, adding trivial legs and relabeling indices.

\subsection{Finite tensor comparison}\label{sp:finite}
We prove the finite spectral facts used in the argument. We follow
the separation method of \cite[Section 2]{Geom}, with a direct
descent argument for arbitrary field extensions.

Fix a field $k$ and a finite party set $J$ with $|J|\ge2$. Each party
has a finite-dimensional vector space over $k$. Write $U\ge V$ if a
product of linear maps, one per party, takes $U$ to $V$. Identify
mutually restricting tensors. The resulting set $\mathcal T$ is a
commutative semiring with addition by full direct sum on $J$ and
multiplication by tensor product, grouping at each party. These
operations respect restriction by taking block sums and tensor
products of the maps. The integer $m$ represents the full diagonal
of size $m$. Every nonzero tensor $U$ satisfies
\[
                        1\le U\le r(U)
\]
for a finite integer $r(U)$. A nonzero entry gives the first
restriction. A decomposition into $r(U)$ pure tensors gives the
second by sending the diagonal basis to the corresponding factors.
An ordinary sum in a fixed tensor format is a restriction of a full
direct sum by folding every block to its target.

A \emph{spectral point} $F$ preserves $0,1$, both semiring operations
and the order, with values in $\R_{\ge0}$. These points form a compact
space for pointwise convergence, since their defining conditions are
closed in the product of the intervals $[0,r(U)]$, with $r(0)=0$.
Here and below product compactness can be seen by extending any family
of closed sets with the finite intersection property to an ultrafilter
and taking its limit in each compact coordinate. The spectrum is
nonempty. A flattening rank across any nontrivial bipartition is a
spectral point, by the rank formulas for block diagonal matrices and
Kronecker products.

\begin{lemma}[Separation]\label{sp:cone}
Form the additive group completion of $\mathcal T$ and invert the
images of all nonzero tensors, obtaining a rational algebra $A$.
Let $P$ consist of finite sums of $(U-V)/S$ with $U\ge V$ and
$S\ne0$. If $z\in A$ is positive under every spectral point, then
$z\in P$.
\end{lemma}
\begin{proof}
A flattening rank sends each denominator to a positive integer.
Thus the localization is defined and $-1\notin P$. All spectral
points extend as algebra homomorphisms since $F(S)\ge1$.
Write $x\le_P y$ for $y-x\in P$. The cone is stable under
multiplication by tensor fractions $T/S$. In particular,
\[
                     0\le_P T/S\le_P T\le_P r(T).
\]
Every element is a difference of two tensor fractions, hence admits
integer lower and upper bounds.

Suppose $z\notin P$. The larger rational cone
$P'=P-\Q_{\ge0}z$ still excludes $-1$, since $-1=p-cz$ would
force $c>0$ and $z=(1+p)/c\in P$. Extend the identity on the
rational constants to a rational-linear functional nonnegative on
$P'$ with values in $\R$. Indeed, to adjoin a direction $h$ to the
current domain $D$, choose its value in the interval
\[
 \left[\sup_{\substack{d\in D\\d\le_{P'}h}}\ell(d),\
       \inf_{\substack{d\in D\\h\le_{P'}d}}\ell(d)\right].
\]
The bounds and positivity on $D$ make this possible. Dividing a
constraint on $d+ch$ by $|c|$ for $c\ne0$ verifies the extension.
A maximal extension is therefore defined on $A$ and has $\ell(z)\le0$.

The rational-linear functionals normalized at $1$ and nonnegative
on $P$ form a compact convex set by the integer bounds. Take an
extreme point $\ell$ minimizing the value at $z$. To obtain it,
first minimize on $z$, then minimize each remaining coordinate in
a well-order, intersecting nested compact faces at limit stages.
The resulting face is a singleton. In particular $\ell(z)\le0$.

For $S\ne0$ put $u=S/(1+S)$, $v=1/(1+S)$. Both are at least
$1/(1+r(S))$ in the cone order, and both preserve $P$ by
multiplication. The two functionals
\[
     h\longmapsto\ell(uh)/\ell(u),\qquad
     h\longmapsto\ell(vh)/\ell(v)
\]
have convex combination $\ell$ with positive weights $\ell(u)$ and
$\ell(v)$. They therefore coincide with $\ell$. As $u=vS$,
$\ell(v)\ell(Sh)=\ell(u)\ell(h)$, giving
$\ell(Sh)=\ell(S)\ell(h)$. The same identity determines the values
on fractions. Thus $\ell$ extends a spectral point, contradicting
strict positivity at $z$.
\end{proof}

\begin{lemma}[Strict comparison]\label{sp:strict}
For nonzero tensors $U,L$, suppose $F(U)>F(L)$ throughout the
spectrum. Then for some integer $C\ge1$,
\[
                       C U^{j}\ge L^{j}\qquad(j\ge1).
\]
\end{lemma}
\begin{proof}
Choose an integer $b\ge1$ with $bF(U)>(b+1)F(L)$ everywhere, by
compactness. Apply Lemma~\ref{sp:cone} to $bU-(b+1)L$. Taking a
common denominator, then multiplying by a further nonzero tensor
if needed to undo equality in the localization, gives
\[
                  bDU-(b+1)DL=R-R'
\]
in the group completion, where $D\ne0$ and $R\ge R'$. By definition
of group completion, for some $V$ one has
$bDU+R'+V=(b+1)DL+R+V$ in the semiring. Thus
$bDU+M\ge(b+1)DL+M$ with $M=R'+V$. Take $a$ with $aDU\ge M$.
Use the last restriction $a$ times, retaining $M$ each time, to get
\[
 a(b+1)DU\ \ge\ abDU+M\ \ge\ a(b+1)DL+M\ \ge\ a(b+1)DL .
\]
Writing $D'=a(b+1)D$ gives $D'U\ge D'L$. Apply this restriction
successively to the $j$ copies of $U$, keeping $D'$, and use
$1\le D'\le C$ for a fixed integer $C$.
\end{proof}

\subsection{Widths, selection and metric limits}\label{sp:widths}\label{sec:select}
Let $\Delta_B(r)$ be the $r$-term diagonal on a nonempty
$B\subset J$, with trivial legs elsewhere. Write $E_{xy}(r)$ for a
two-party diagonal and put $L_F=\log F$ on nonzero tensors.

\begin{lemma}[Direct sums on a subset]\label{sp:binomial}
Let $Q$ be finite on nonzero tensors, additive on tensor products
and monotone under coordinate inclusions, projections and permutations.
Suppose ordinary sums of $r$ terms cost at most the largest log value
plus $W\log r$, and $Q(\Delta_B(r))=\sigma\log r$ for $\sigma\ge0$.
Then $Q(X\oplus_B Y)$ for nonzero $X,Y$ supported on $B$ is given by
\eqref{eq:soft} at width $\sigma$, with the maximum at zero width.
\end{lemma}
\begin{proof}
In the $m$th power collect words containing $j$ copies of $X$.
After local permutations the corresponding block is
$X^jY^{m-j}\Delta_B(\binom mj)$. Projection onto each block and
addition of the $m+1$ embedded blocks bound $mQ(X\oplus_B Y)$
between the largest block value and that value plus $W\log(m+1)$.
At $\sigma=0$ the largest is $m\max(Q(X),Q(Y))$. Otherwise put
$x=e^{Q(X)/\sigma}$, $y=e^{Q(Y)/\sigma}$ and $P=\tte{x}\tte{y}$.
The eñe binomial expansion reads
\begin{equation}\label{eq:binomial-ghost}
 P^{\star m}=\prod_{j=0}^m\tte{x^j y^{m-j}}^{\binom mj},
 \qquad \g n(P^{\star m})=(x^n+y^n)^m .
\end{equation}
At $n=1$ the term indexed by $j$ contributes
$\exp(Q(X^jY^{m-j}\Delta_B(\binom mj))/\sigma)$.
Thus the largest block value lies within $\sigma\log(m+1)$ of
$m\sigma\log(x+y)$. Divide by $m$ and pass to the limit.
\end{proof}

\begin{lemma}\label{sp:scale}
Put $w_F(B)=L_F(\Delta_B(2))/\log2$. Then
$F(\Delta_B(r))=r^{w_F(B)}$ for $r\ge1$. On tensors supported on
$B$ the functional $L_F$ is zero on nonzero tensors if $w_F(B)=0$.
Otherwise $\exp(L_F/w_F(B))$ is a spectral point for $B$.
The distance $d(x,y)=w_F(\{x,y\})$ is a pseudometric, and for
any spanning tree $\mathcal T_B$ on $B$,
\[
 \operatorname{diam}(B)\le w_F(B)
          \le\sum_{xy\in\mathcal T_B}d(x,y).
\]
\end{lemma}
\begin{proof}
Diagonal sizes multiply under tensor products and their values are
monotone in size. Bound $r^n$ between consecutive powers of $2$
and take $n$th roots. The zero-width case follows by bounding a
tensor by a diagonal on $B$. The ordinary sum bound holds for $L_F$ with $W=1$ by folding,
so Lemma~\ref{sp:binomial} gives the direct-sum rule on $B$.
Zero summands can be deleted by projection and restored by inclusion.

A diagonal restricts to any nonempty subset by applying the all-ones
covector at the deleted parties. Wires on a spanning tree produce
the full diagonal there by requiring all incident labels to agree
at each vertex and keeping the common label. This proves both
bounds and the triangle inequality. If several indices are grouped
at one site, direct sums before grouping give extra zero blocks
from unmatched labels. Local projection and inclusion remove and
restore these blocks.
\end{proof}

\smallhead{One eñe product for exact values and equal distances}
For nonzero $X,Y$ supported on $B$, write
\[
 A_F(X,Y)=L_F(X\oplus_B Y)-L_F(\Delta_B(2))
                           -\tfrac12(L_F(X)+L_F(Y)).
\]
For $\sigma=w_F(B)>0$ take $x,y,P$ of \eqref{eq:binomial-ghost}
with $Q=L_F$. Center both factors in the same eñe product,
\[
 \tte{(xy)^{-1/2}}\star P=R\,R^{\star(-1)},\qquad R=\tte{\sqrt{x/y}} .
\]
The subset rule and the ghost laws give
\begin{equation}\label{eq:mtest}
 A_F(X^n,Y^n)=\sigma\log\frac{\g n(R\,R^{\star(-1)})}{2}
 =\sigma\log\frac{(x/y)^{n/2}+(y/x)^{n/2}}2 .
\end{equation}
Juxtaposition inside the ghost means ordinary multiplication of series.
At $n=1$ the arithmetic-geometric mean inequality gives $A_F\ge0$,
with equality precisely when $F(X)=F(Y)$. At large $n$, bounding
the mean by the larger term and half that term gives
\begin{equation}\label{eq:mabs}
 0\le |L_F(X)-L_F(Y)|-\frac2n A_F(X^n,Y^n)
                    \le \frac{2\sigma\log2}{n}.
\end{equation}
Both conclusions hold at $\sigma=0$, since all log values then vanish.

\begin{lemma}[Selection]\label{lem:mselect}
Take a nonempty compact family $\mathcal K$ of spectral points on $J$.
Prescribe upper and lower bounds on log values of nonzero tensors,
using both for an exact value. Suppose some lower bound is positive.
For products $U,L$ of upper and lower entries respectively, assume
\[
  F(U)>F(L)\quad(F\in\mathcal K)
  \quad\Longrightarrow\quad
  \text{upper sum}\ \ge\ \text{lower sum}.
\]
Allow repetitions and empty products. For the entire spectrum,
Lemma~\ref{sp:strict} shows it suffices to check this conclusion
whenever $L^j\le C U^j$ for all $j\ge1$ with $C$ fixed.

A test is a finite linear combination of $L_F(X)$ with nonnegative
coefficients on upper entries, nonpositive on lower entries, and
prescribed sum zero. Given any family of tests nonnegative on
$\mathcal K$ and one test $D$ of arbitrary sign, some $F\in\mathcal K$
annuls the family and has $D(F)\le0$.

Moreover, on each subset $B$ with all values $H$ prescribed exactly and
positive width $w=H(\Delta_B(2))/\log2$, we may simultaneously require
\begin{equation}\label{eq:mscale}
                L_F(X)=w_F(B)H(X)/w .
\end{equation}
Here $H/w$ is a log spectral point on $B$. The tensors of $B$ may
also be taken over a subfield.
\end{lemma}
\begin{proof}
No test is strictly positive on $\mathcal K$. Otherwise subtract
a small positive multiple of a log value with positive lower bound.
Compactness preserves strict positivity, and the prescribed sum
becomes negative. Approximate the coefficients by rationals of the
same signs and clear denominators. The positive and negative parts give products $U,L$ with $F(U)>F(L)$
on $\mathcal K$ but upper sum below lower sum, a contradiction.

The same exclusion holds for uniform limits of tests. To enforce
\eqref{eq:mscale}, use \eqref{eq:mabs} on $X^a,\Delta_B(2)^b$
and divide by $a$, with integers $a>0$, $b\ge0$. Letting $n$
tend to infinity and then $b/a$ to $H(X)/(w\log2)$ gives
\[
                 |L_F(X)-w_F(B)H(X)/w|
\]
uniformly, since $w_F(B)\le1$. The same expressions evaluated at $H$
tend to zero. At each step subtract their prescribed value times
$L_F(\Delta_B(2))/(w\log2)$ to obtain tests with the same limit.
All these constructions use only tensors over the given field of $B$.

For any finite sum $P$ of the required nonnegative tests or limits,
$D+jP$ is nonpositive somewhere for each $j$. Compactness as
$j\to\infty$ gives a point with $P=0$ and $D\le0$. The finite
intersection property proves simultaneous selection.
\end{proof}

\begin{lemma}[Field change and closure]\label{sp:field}
For any extension $K/k$, each spectral point over $k$ extends to
one over $K$ on the same party set. Over an algebraically closed
field, a bound $F(U)\le B$ on a set of tensors of fixed format
persists on its Zariski closure.
\end{lemma}
\begin{proof}
First suppose $U,V$ are defined over $k$ and $U\ge_K V$. Let
$a_1,\ldots,a_r$ be the finitely many entries of the local maps.
In the $n$th power restriction the map at each party has entries in
the $k$-span of the degree-$n$ monomials in these entries, of
dimension $d_n\le(n+1)^r$. Expand each such map in a basis of this
span. Apply a $k$-linear functional $K\to k$ preserving $1$ to the
resulting identity. Its left side, the image of $U^n$, becomes a
sum of at most $d_n^{|J|}$ scalar multiples of restrictions over $k$,
and its right side remains $V^n$. Thus $F(V)^n\le d_n^{|J|}F(U)^n$
for every spectral point over $k$. Taking roots proves $F(V)\le F(U)$.

Apply Lemma~\ref{lem:mselect} over $K$ with all old values
$\log F$ prescribed exactly on $J$ over $k$, and $D=0$.
Indeed $L^j\le_K C U^j$ gives $F(L)^j\le CF(U)^j$ by descent,
so taking roots gives the product hypothesis. Both full widths
are one, so \eqref{eq:mscale} gives the extension.

For the closure statement, every linear form vanishing on the
$n$th powers of the given set vanishes on the $n$th powers of its
closure, by polynomiality. In ambient dimension $D$ these powers
span a space of dimension at most $\binom{n+D-1}{D-1}$, by monomial
expansion. Expressing each power on the closure in this span and
folding the sum bounds its value by $\binom{n+D-1}{D-1}B^n$.
Take $n$th roots and let $n$ tend to infinity. In particular a
family of local images with a regular specialization in one
parameter gives a valid restriction inequality at that specialization.
\end{proof}

A \emph{spectral space} carries compatible log values $H$ on all
finite placements over the same field. On each finite set $B$ of
positive diameter they are a positive multiple of a log spectral
point. Compatibility means that adjoining trivial legs changes
nothing. Its width $w(B)=H(\Delta_B(2))/\log2$ is the multiplier,
and pair widths give its metric. Nonzero tensors at one site have
value zero. When $H=c L_F$ all distances and widths above are
multiplied by $c$. Moving an index of dimension $r$ from $x$ to
$y$ by contracting with a wire, then reversing the roles, gives
\begin{equation}\label{sp:travel}
 |H(T;x_1,\ldots,x_l)-H(T;y_1,\ldots,y_l)|
 \le\sum_{i=1}^l d(x_i,y_i)\log\dim T_i
\end{equation}
for a nonzero tensor with leg spaces $T_i$. In particular sites at
zero distance may be merged using representatives. The preceding
lemma gives the normalized direct sums on the quotient.

\begin{lemma}\label{sp:limit}
Completions and pointed metric ultralimits of spectral spaces over
one field carry the corresponding limiting values. Each space
may first have all distances and log values scaled by the same
positive factor.
\end{lemma}
\begin{proof}
For completion, approximate each placement by Cauchy sequences and
apply \eqref{sp:travel}. For an ultralimit use sequences of sites
at bounded distance from the chosen basepoints, with distance
given by the ultralimit of distances, identifying zero distances.
Moving all indices to the basepoint bounds each fixed nonzero
tensor value, and \eqref{sp:travel} makes its limit independent of
representatives. On a finite set with positive limiting diameter
the tree and diameter bounds keep the normalizing widths bounded
and bounded away from zero along the ultrafilter. Divide the log
values by those widths, exponentiate, and pass to the limit in
each spectral point identity and inequality. Grouping and trivial
legs are respected by the same estimate. This also proves the
claim for completion, using ordinary limits.
\end{proof}

\subsection{Finite-prime comparison}\label{sec:finiteprime}
The following is the arithmetic statement we need. Its last bound
has no contributions from the dimensions of auxiliary diagonals.

\begin{theorem}[Finite-prime comparison]\label{in:adelic}
There is a geometric evaluation $\cH$ on rational arrays in the
Euclidean plane with the following property. For any finite set
of primes $\mathcal P$, nonzero integer array $T$ at arbitrary
points and $\lambda>0$, there exist local evaluations $\cL_p$
on rational arrays of parameter $\lambda$, $p\in\mathcal P$, such that
for every nonzero rational array $X$
\begin{equation}\label{loc:dom}
 \cL_p(X)\le \cH(X)+\lambda\log\|X\|_p,
\end{equation}
and
\[
 \sum_{p\in\mathcal P}\big(\cH(T)-\cL_p(T)\big)
                       \le\lambda\log\|T\|_{\rm E}.
\]
In particular the geometric evaluation is fixed before $T$,
$\mathcal P$ and $\lambda$ are chosen.
\end{theorem}
\begin{proof}
Theorem~\ref{mp:flat} constructs a modular spectral plane.
Lemmas~\ref{sq:pre} and~\ref{ac:min} then give a minimal homogeneous
plane for comparison on bounded blocks. Take $\cH$ to be its
evaluation. Lemmas~\ref{sq:unlabelled} and~\ref{sq:labelled} give
the height bound, first for integer tensors and then with independent
binary labels. Theorem~\ref{ac:product} applies the labelled bound
to the sums retained by a threshold at each prime. This gives
\eqref{ac:bound} for the local decomposition costs.
Lemma~\ref{loc:tilt} and the subsequent calibration
by binary diagonals give the required local evaluations.
The geometric arguments in these proofs apply to abstract spectral
points and do not assume the present theorem.
\end{proof}

\subsection{Joint motion and reduction}
The following arguments give the steps of \OAI, Sections 4.3--4.5,
for any evaluations with the stated rules.
A diagonal of size $r$ costs $W(S)\log r$ by \eqref{eq:soft}. A wire
is the diagonal for two points. Contracting a wire with a leg moves
that leg. Applying this in both directions, and folding a direct sum
by integral maps, gives respectively
\begin{align}
 |Q(T;x)-Q(T;y)|&\le\sum_i |x_i-y_i|\log\dim T_i ,\label{eq:move}\\
 Q(\textstyle\sum_i T_i)&\le w\log\sum_i\exp(Q(T_i)/w)
                     \le\max_i Q(T_i)+w\log\#\{i\}.\label{eq:fold}
\end{align}
Here $T_i$ in the first line denotes the $i$th leg space and the
second line uses the union of the placements. At coincidence
a geometric evaluation vanishes, and a local one equals
$\lambda\log\|T\|_v$. Extract an entry of largest norm and use
the array divided by it as an integral column for the converse.

\begin{lemma}\label{lem:motion}
Both evaluations are jointly convex in all positions and invariant
under common translation.
\end{lemma}
\begin{proof}
We recall the exterior power argument of \cite[Section 3]{Geom},
including the integral maps. For one leg of dimension $r>1$ moving
between endpoints at distance $d>0$, denote the endpoint values by
$p_0,p_1$. In $n$ copies the grouped leg has dimension $Q_0=r^n$.
Put $R_j=[Z^j](1+Z)^{Q_0}$. On exterior degree $l$, creation $L_i$
and contraction $D_j$ give $D_jL_i+L_iD_j=\delta_{ij}I$ over every
field. If the slices are $U_j$, split the slices of the tensor times
the $R_l$-wire between endpoints into
$\sum_j U_j\otimes D_jL_i$ and $\sum_j U_j\otimes L_iD_j$.
For the first part take the input at endpoint one and create at
the midpoint, passing through degree $l+1$ from the midpoint to
endpoint one. For the other part contract at endpoint zero and pass
through degree $l-1$ to the midpoint. All maps have entries $0,\pm1$.
After subtracting $d\log R_l$ and dividing by $n$ the bounds are
\[
 p_1+\frac d{2n}\log(R_{l+1}/R_l),\qquad
 p_0+\frac d{2n}\log(R_{l-1}/R_l).
\]
Make $(d/n)\log(R_{l\pm1}/R_l)=\pm c+o(1)$ for any
$|c|\le d\log r$. Use $l=\lfloor Q_0^{1-c/(d\log r)}\rfloor$
for $c>0$, the complementary degree for $c<0$ and a middle degree
for zero, by adjacent binomial ratios. With $c=p_0-p_1$ both bounds
tend to the average. Equation \eqref{eq:fold} costs only $O(1/n)$.

Induct on the number of moving legs. Separate the first leg from the
rest and write $p_{ij}$ for the four endpoint choices, the second
index moving all remaining legs together. Successive midpoint bounds
give
\[
 p_{\rm mid}\le (p_{00}+p_{11})/2+\theta G,\quad
 G=p_{01}+p_{10}-p_{00}-p_{11},\quad \theta=1/4 .
\]
For $G>0$ repeat the exterior decomposition on the first leg with
$c=(p_{00}-p_{10}+p_{01}-p_{11})/2$. For both pieces the four
normalized endpoint bounds are at most $p_{ij}$ by doing both maps
at the leg. The first piece at $01$ can also be formed from $11$
by crossing the entire distance with degree $l+1$, giving
$p_{11}+c+o(1)=p_{01}-G/2+o(1)$. The second piece at $10$ similarly
costs at most $p_{00}-c+o(1)=p_{10}-G/2+o(1)$. Apply the current
universal bound to each piece, leaving the ancillary endpoints
fixed, then fold and pass to the limit. Each saves $\theta G/2$.
For $G\le0$ the replacement of $\theta$ by $\theta/2$ is automatic.
Iteration gives the joint midpoint inequality. Continuity follows
from \eqref{eq:move}. Translation along any line gives a bounded
convex function by moving every leg to the first, hence a constant.
\end{proof}

\subsection{Reduction as a limit of ghosts}
For a placement $S$ of width $w>0$ let $T/a$ mean contraction
of its coordinates by $a$, with coefficients unchanged. Define
$\mathcal W_Q(T)\in\W(\R)$ by
\begin{equation}\label{eq:Wlift}
 \g a\mathcal W_Q(T)=\exp\big(aQ(T/a)/w\big)\qquad (a\ge1).
\end{equation}
For $Q(0)=-\infty$ the ghosts are zero.
\begin{proposition}\label{prop:lift}
On this fixed set,
\[
 \mathcal W_Q(T\oplus_S U)=\mathcal W_Q(T)\mathcal W_Q(U),\qquad
 \mathcal W_Q(T\otimes U)=\mathcal W_Q(T)\star\mathcal W_Q(U).
\]
For a geometric functional $\mathcal W_Q(T)=(1-Z)^{\exp(Q(T)/w)}$.
\end{proposition}
\begin{proof}
The direct sum after contraction has width $w/a$, so
\eqref{eq:soft} adds the $a$th ghosts. Tensor additivity multiplies
them, and homogeneity gives constant ghosts in the geometric case.
\end{proof}

\begin{lemma}[Reduction]\label{lem:reduction}
A local evaluation on $\Q$ satisfying \eqref{loc:dom} induces a
geometric evaluation $\cJ_p$ on $\F_p$. For every $p$-integral lift $T$,
\[
 \cJ_p(\bar T)\le\cL(T)\le\cH(T),\qquad
 \g a\mathcal W_{\cL}(T)\ \downarrow\ \exp(\cJ_p(\bar T)/w)
 \quad(w>0).
\]
\end{lemma}
\begin{proof}
Write $g_a(T)=\g a\mathcal W_{\cL}(T)$. Convexity on the ray
of dilations, with value $\lambda\log\|T\|_p\le0$ at the origin,
makes $g_a(T)$ nonincreasing. For a unit entry
projection gives $g_a(T)\ge1$. By folding and \eqref{loc:dom},
two lifts of the same residue satisfy
\[
 |g_a(T)-g_a(T')|\le g_a(T-T')\le
           e^{\cH(T-T')/w}p^{-a\lambda/w}.
\]
Thus the limit depends only on the residue, and is zero for zero
residue. Define $\cJ_p$ as $w$ times its logarithm. The two ghost
identities pass to the limit, as do the map inequalities by lifting
each matrix entry. For a nonzero residue this logarithmic limit
is the right derivative of $\cL$ on the dilation ray at zero,
since the initial value is zero. This proves homogeneity and
independence of the ambient set. At coincidence assign zero to
nonzero residues, as also follows by adjoining a trivial leg.
The first ghost and \eqref{loc:dom} give the two bounds.
\end{proof}

Call such a local evaluation \emph{admissible} for the fixed $\cH$.
Write $B_{p,\lambda}(T)=\sup_{\cL}\cL(T)$ over these evaluations.
\begin{lemma}\label{lem:integer}
The classes are nonempty for every $p,\lambda$ and, for every
nonzero integer tensor $T$ and finite set of primes $\mathcal P$,
\begin{equation}\label{eq:adelic}
 0\le \sum_{p\in\mathcal P}\big(\cH(T)-B_{p,\lambda}(T)\big)
        \le\lambda\log\|T\|_{\rm E}.
\end{equation}
\end{lemma}
\begin{proof}
Apply Theorem~\ref{in:adelic}. Taking suprema only decreases the sum,
and each summand stays nonnegative by \eqref{loc:dom}.
\end{proof}

\begin{example}[Two points]
For a rank-$r$ matrix with local Smith entries $c_1,\ldots,c_r$ at two
points a distance $w$ apart, integral invertible maps and the direct-sum
rule give
\[
 \mathcal W_{\cL}(M)=\prod_{i=1}^r(1-|c_i|_p^{\lambda/w}Z).
\]
Its ghosts tend to the number of unit elementary divisors for an integral matrix.
For $\left(\begin{smallmatrix}1&1\\1&1+p\end{smallmatrix}\right)$ at $p$
the two factors are $1-Z$ and $1-p^{-\lambda/w}Z$. The saving is
$w\log(2/(1+p^{-\lambda/w}))$ despite the unit entries. Tensor products
multiply these polynomials by $\star$.
\end{example}

For series with positive ghosts define $F^{\star t}$ by taking the
$t$th power of each ghost. Use $\preceq$ for coordinatewise comparison
of ghosts. Let $\mathcal B_{p,\lambda}(T)$ have ghosts
$\sup_{\cL}\g a\mathcal W_{\cL}(T)$ for the admissible local evaluations.
The transformation $\cL^{(a)}(U)=a\cL(U/a)$ bijects the admissible
functionals for $\lambda$ and $a\lambda$, by homogeneity of $\cH$
and the rescaled direct-sum rule. Its inverse expands the placement by
$a$ and divides the value by $a$. Hence
$\g a\mathcal B_{p,\lambda}(T)=\exp(B_{p,a\lambda}(T)/w)$.
For a nonzero integer tensor set
\[
 \mathcal S_p(T)=\mathcal W_{\cH}(T)\star
                          \mathcal B_{p,\lambda}(T)^{\star(-1)}.
\]
The adelic comparison over $\Q$ now has the following eñe form,
\begin{equation}\label{eq:wittadelic}
 \boxed{\qquad \eunit\ \preceq\
      \bigs_{p\in\mathcal P}\mathcal S_p(T)
       \ \preceq\ \tte{\|T\|_{\rm E}^{\lambda/w}} .\qquad}
\end{equation}
Indeed, take the $a$th ghost, multiply its logarithm by $w$ and use
\eqref{eq:adelic} at $a\lambda$. A positive lower bound for the saving
at $p$ must work for every admissible local functional. This uses no
multiplicativity of the supremum. The companion paper
\cite[Theorem 8.1]{WLS} recovers $B_{p,\lambda}(T)$ by adjoining
binary diagonals to the tensors in Appendix~\ref{app:local}.

Fix $\cJ=\cJ_q$ once for all, obtained from a local functional at $q$. We also use the reduction inequality at an auxiliary
prime $\ell$ later. Only $\cJ_q$ enters the excess \eqref{eq:excess}.

\subsection{Revealing values by interpolation}\label{sec:reveal}
A classical index is a basis label on each summand of a tensor.
A signal is available where the index determines it. A redundant
copy at that point is reversible by local maps, using the map sending
all new basis elements to $1$ to forget the copy.

\begin{lemma}[Reveal]\label{lem:reveal}
If a label with $d$ values is available on a nonempty finite set $B$,
adjoining it at all points of $C\supset B$ increases a geometric
evaluation by at most
\[
                        (W(C)-W(B))\log d .
\]
This holds also for the logarithm of a spectral point on a fixed
finite set, with $W$ the induced width.
\end{lemma}
\begin{proof}
We give the scalar interpolation used below also for additive
shares. Write $T'$ for the enlarged tensor. Put $D_0=d^n$,
$M=(1+|C|)D_0$. With $\Delta_B(r)$ denoting the shared diagonal,
we exhibit
\[
 T^{\otimes n}\otimes\Delta_C(M)
    \rightsquigarrow (T')^{\otimes n}\otimes\Delta_B(D_0).
\]
Work over the algebraic closure. Encode the old word by a scalar $x$
in a $D_0$-point grid, the large diagonal by $y$ in an $M$-point grid.
Use $v(z)=(1,z,\ldots,z^{D_0-1})$. At $B$ except for one point take
$v(y-\lambda x)$, and at $C\setminus B$ take $v(y/\lambda)$.
At the exceptional point send $y$ to $\sum_u l_y(u+\lambda x)e_u$,
where $l_y$ is the Lagrange polynomial of the large grid and $u$
ranges over the small one. This substitutes $y=u+\lambda x$ in
each coordinate product since its degree is $<M$. Setting
$\lambda^{-1}=0$ gives $v(u)$ and $v(x)$ respectively. Invert the
Vandermonde matrices. Apply monotonicity on the closure, divide by
$n$ and pass to the limit. The cost of the fixed factor $1+|C|$
disappears. For a spectral point the diagonal formula follows by
comparing powers of diagonals with powers of binary ones.
\end{proof}
Consequently holding on a polytope permits copies anywhere in it,
since the width is unchanged. For intersecting sets one also obtains
submodularity by applying the lemma to a diagonal already on the
other set. These are the reveal estimates of
\cite[Appendix A]{ATG} and \cite[Proposition 5.2]{Geom} in the form
used by \OAI, Lemma 6.1.

\addtocontents{toc}{\protect\tocgroup{The arithmetic upper bound}}
\section{What the tensors must do}\label{sec:test}
The upper bound will pair two kinds of degrees. The first is a
length of a filtration of linear forms, integrated over the momentum
plane. The second is the degree of a vertical divisor on $\Sp\Z$.
A tag counts copies of the local contribution in
\eqref{eq:primeweight}. We first specify the geometric test for
these multiplicities, then prove that it controls the integer
coefficient arrays.
A centered tensor has the form
$T=\sum_{i\in I} e_i\otimes\bigotimes_j e_{f_j(i)}$, with the full label
$i$ at $O$. A signal is a function of $i$. A lane is one coordinate
of a vector of signals. It is held on a polytope if its
value can be decoded at every vertex. Choose low signals $x_i$ in
$\Z$, held on $K_i\ni O$, and destinations $V_i=v_iD$, $v_i>0$.
The low indices are arranged in $n$ lanes, one for each of $n\ge1$
integer-valued outputs $y$. Lanes may share labels and need not be
probabilistically independent. In $T^+$ append
$x_i\bmod q$ at $V_i$ and \emph{exact} $y$ at $D/100$.
The coefficient field of the latter tensor is $\F_q$, but two distinct
output values still have different basis vectors. Set
\[
 B_{\rm low}=(\log q)\sum_i\int(V_i\cdot P-h_{K_i}(P))_+\,d\mu(P).
\]
This is the sum of the width increases for independent diagonals of size
$q$. Lemma~\ref{lem:reveal} bounds the actual cost of
the low copies by this amount.

Our target is the excess \eqref{eq:excess}. The three geometric
quantities in it have constant ghosts by Proposition~\ref{prop:lift},
so it suffices to compare the log values themselves.

\subsection{Heights and directions}
A log width $h$ of an integer signal $x$ means $|x|\le e^h$ at every label.
Here and through Section~\ref{sec:upper} take any sequence
$X\to\infty$ of regular bands as in Theorem~\ref{th:balance}
with \eqref{eq:surplus}. In particular
\[
 mS(X,u;L^\circ)\ge m\log q+\mathfrak b
                 \qquad(u\in H),\qquad \mathfrak b\to\infty .
\]
A family of tensors is indexed by this sequence. With a common bound $h_y$
for the outputs, the admissibility conditions adapted from \OAI,
Section 5, require
\begin{align}
 h_y&\le m\log q+o(b_{\rm init}),\label{eq:heights}\\
 \sum_i\frac{1+h_i}{s_i}
 \int_{\{s>0,\ 2v_i s\ge h_{K_i}(P)\}}s\,d\mu(P)
 &\le n m^{2+50\xi}.\label{eq:angular}
\end{align}
Here $h_i\ge0$ is a log width of $x_i$. Its frequency band $S_i$ is a compact
finite union of nondegenerate intervals in $(0,\infty)$ covering modulo
$q^\Z$ with logarithmic length $\log q$ and $\inf S_i\ge s_i>0$.
The number of low signals per lane, $1+h_i$, the radii and vertex counts
of $K_i$, the interval counts and maxima of $S_i$, and $s_i,v_i$ and their
reciprocals are bounded by $\exp((\log m)^C)$ for a fixed $C$. All
estimates are uniform in the lane. There is no bound on $n$.

\subsection{The multiplicity test in the eñe ring}
Fix any prime $p\ge X/m^{5\xi}$ and $l\in L^\circ$. Here $m<p$ for
large $X$. For any commutative $\F_p$-algebra $\cA$ the truncated ghost map through
degree $m$ is an isomorphism since $1,\ldots,m$ are units. In particular
\begin{equation}\label{eq:iota}
 \iota(x)=\sum_{j=0}^m\frac{(-xZ)^j}{j!}\pmod{Z^{m+1}},\quad
 \iota(x+y)=\iota(x)\iota(y),\quad
 \iota(xy)=\iota(x)\star\iota(y).
\end{equation}
Its ghosts are $(x,0,\ldots,0)$ and its image is the factor with unit
$\iota(1)$. Indeed $E_{p,1}=\cP_p$ is idempotent by
Theorem~\ref{th:table}, and in degrees $\le m<p$ only its first
ghost survives. Hence $\iota(x)$ is the truncation of
$\cP_p\star\tte x$. Thus the entire algebra of the test can be placed in one
summand of the eñe ring. In particular $\iota(x)^{\star p}=\iota(x^p)$,
whereas its ordinary $p$th power is the constant series $1$.
For example, the exponential formula for $\iota$ follows from the
ghost equations by coefficient recursion up to degree $m$. No division
by $p$ occurs. The tag number below measures a valuation saving and
is independent of the ghost index.

We specify the test to make the quantifiers explicit. Compactify the
momentum plane by taking the closure $\cM$ of its image under all real
linear coordinates in the product of extended lines. Addition of points
is the closed graph relation obtained from ordinary addition. In detail,
use the coordinate map
\[
 P\longmapsto(\lambda(P))_{\lambda\in(\R^2)^*}
       \in[-\infty,+\infty]^{(\R^2)^*}
\]
and take the closure of the triples $(P_1,P_2,P_1+P_2)$ in $\cM^3$.
For any linear coordinate the three entries obey ordinary extended
addition whenever it is defined. The relation also remembers finite
differences of diverging coordinates. For instance, on $(t,t+b)$ as
$t\to+\infty$ the second coordinate minus the first still records $b$.
Positive dilations act by homeomorphisms of $\cM$ preserving the
relation. The support function of a polytope extends continuously as a
finite maximum of these coordinates. An affine cut is the pair of closed
sides of a nonconstant affine function on this space.

\smallhead{Closed fibres of addition}
A boundary point has a unique oriented direction $\theta$ and a
transverse parameter $b\in[-\infty,\infty]$. With $n_\theta$ the
positive right-angle rotation of $\theta$, a nonzero coordinate
$\ell$ has value
\[
  \ell(\theta,b)=
  \begin{cases}
    \operatorname{sign}(\ell(\theta))\cdot\infty&\ell(\theta)\ne0,\\
    \ell(n_\theta)b&\ell(\theta)=0,\ \ell\ne0 .
  \end{cases}
\]
Indeed along a net approaching the boundary the norm tends to infinity.
Distinct limiting directions would be separated by opposite signs of
one linear form. The remaining coordinate is transverse. Conversely
use $R\theta+b_R n_\theta$ with $R\to\infty$, $b_R=o(R)$ and
$b_R\to b$. This describes points, without imposing a product topology
on the boundary.

Let $Q\in\Sigma(P_1,\ldots,P_N)$ denote membership in the closure of
the graph of $Q=\sum P_i$ on finite points. On the extended line let
$\boxplus$ mean addition with every value allowed if both signs of
infinity occur.
\begin{lemma}\label{lem:closedadd}
One has $Q\in\Sigma(P_1,\ldots,P_N)$ if and only if for every
linear coordinate $\ell$,
$\ell(Q)\in\boxplus_i\ell(P_i)$. Closed binary addition is associative
as a set-valued operation and its iterates give exactly $\Sigma$.
\end{lemma}
\begin{proof}
Projection proves necessity. If membership fails, finitely many
coordinate conditions give a product of open intervals or rays
missing the finite graph. Its projection to the chosen coordinates
is a box disjoint from the linear subspace given by the inputs and
their sum. Separation gives a functional vanishing on that subspace
and strictly positive throughout the open box. The combination of
output coordinates is a linear form $\ell$, and each combination
of input coordinates is $-\ell$. Each signed term is bounded below
on its own interval, or the sum could not be positive on the box.
At the extended tuple all these terms are therefore finite or
$+\infty$ after omission of zero coefficients. The identities within
each block pass to the limit without an undefined sum. An infinite
term would give $\ell(Q)=+\infty$ or some $\ell(P_i)=-\infty$,
with $\ell(Q)\ne-\infty$ and no input $+\infty$, contradicting the
scalar relation. If all are finite, strict separation gives the
contradiction $\ell(Q)>\sum_i\ell(P_i)$. Scalar addition in this
set-valued sense is associative, so every iterated choice satisfies
the scalar conditions. Conversely take a simultaneous net of witnesses
and a common converging subnet for the partial sums in any bracketing.
\end{proof}

Work in every commutative unital $\F_p$-algebra $\cA$ supplied with
a unital algebra map $\F_p^I\to\cA$ from the algebra of functions on the
labels and the following data, transported by \eqref{eq:iota} if desired.
\begin{itemize}
\item Each $x$ has nested closed sets $\spec_1(x)\subset\cdots\subset
\spec_m(x)\subset\cM$. The last is empty exactly for zero, and for the
unit it is contained in $\{0\}$. At any level the spectrum of a sum lies
in the union, and nonzero scalar multiples have the same spectrum.
\item A signal passes tag $j$ at $P$ when $P\notin\spec_j(x)$.
Write $\tau(x,P)$ for the largest passed tag, with default zero.
For the eñe product $\iota(x)\star\iota(y)=\iota(xy)$ we require,
for $1\le r\le m$, with $+$ denoting the closed addition relation,
\[
 \spec_r(xy)\subseteq
 \bigl(\{O\}\cap\spec_r(x)\cap\spec_r(y)\bigr)
 \ \cup\ \bigcup_{i=1}^{r}
     \bigl(\spec_i(x)+\spec_{r+1-i}(y)\bigr).
\]
In other words, the tags $a,b$ at a contributing splitting add,
except that the pair $(O,O)$ guarantees only their maximum.
Indeed $a+b<r$ precisely when $a<i$ and $b<r+1-i$ for some
$i\in\{1,\ldots,r\}$. The first term covers the exceptional pair.
\item For every affine cut there are two linear maps summing to the
identity, each cutting every spectrum down to a subset of its original
intersection with the corresponding closed side. In the summand these
maps are $\iota\circ\pi_\pm\circ\g1$.
\end{itemize}
Let $G_0=3/4$. Every residue function held on $U$ in $T$ must pass tag
$m$ where $h_U>G_0$. Each $x_i$ must pass tag one where
$ls\in\operatorname{int}S_i$ and $v_i s>G_0$. We interpret every
integer signal by reduction modulo $p$ followed by the map to $\cA$.
The required implication, for every such $p,l$ and $\cA$, is
\begin{equation}\label{eq:target}
       \tau(y,P)=m\quad\text{for all }s(P)=1
       \quad\text{and every output }y.
\end{equation}
A family meeting these requirements is called admissible. All possible
splittings must be covered, including those allowed by the closed relation.
The geometric construction below supplies exactly this implication.
Only the holdings in $T$ count for the initial condition. In particular
one cannot use the copy of the output in $T^+$ to pass the test.

\subsection{Multiplicities under addition of momenta}
Put $S_r(x)=\spec_r(x)$ in the next two statements. For several
factors the binary origin exception can be confined to a single
splitting. This uses all the cuts in the test.

\begin{theorem}[One exceptional splitting]\label{th:many}
In any such test algebra, for a product without intervening operations,
\begin{align*}
 S_r\left(\prod_{i=1}^N x_i\right)
 &\subseteq\left(\{O\}\cap\bigcap_i S_r(x_i)\right)\\
 &\quad{}\cup\!
 \bigcup_{\substack{a_i\ge0\\\sum_i a_i=r-1}}
      \Sigma\big(S_{a_1+1}(x_1),\ldots,S_{a_N+1}(x_N)\big).
\end{align*}
Here $\Sigma$ of sets is the union over tuples of their points.
\end{theorem}
\begin{proof}
Take $Q$ outside the right side. The compact set $D_Q$ of input
tuples summing to $Q$ misses every $K_a=\prod_i S_{a_i+1}(x_i)$
with $\sum_i a_i<r$, by nestedness. Finitely many affine cuts ensure
that no product of closed sign cells meets both $K_a$ and $D_Q$.
Indeed each pair of tuples is separated strictly at some input by a
finite threshold of one linear coordinate. Use compactness of the
product and the finitely many $a$.

Add the following cuts. If $Q\ne O$, choose $\ell$ and $R>0$ with
$|\ell(Q)|>NR$. Otherwise some $S_r(x_j)$ misses $O$, and a finite
list of linear forms and $R>0$ give a closed central box
$|\ell|\le R$ missing that set. Cut at $\pm R$ and $\pm\epsilon$
on the indicated coordinates, with $0<N\epsilon<R$.
Apply the two maps of each cut successively to each factor. They need
not commute. Each resulting piece has all its spectra in the
corresponding closed sign cell and in the original spectra.

If the product fails at $Q$, some product of pieces $y_i$ fails
there by distributivity. Its last spectra admit a simultaneous
splitting to $Q$ by the binary rule and Lemma~\ref{lem:closedadd}.
Thus its cells meet $D_Q$. Let $a_i$ be the largest tag passed by
$y_i$ everywhere, using zero by default. Each is less than $r$ since
passing everywhere is preserved by multiplication. Each
$S_{a_i+1}(y_i)$ is nonempty. The product of its cells thus meets
$K_a$, so the separation cuts force $\sum_i a_i\ge r$.

At least one piece is on a far side for a selected coordinate. Otherwise
the last spectra could not add to a nonzero $Q$ as chosen, or at
$Q=O$ the $j$th piece would pass $r$ everywhere. Reverse sign if
necessary and start multiplication with this piece in $\ell\ge R$.
Multiply first by all pieces in $|\ell|\le\epsilon$. Throughout, the
last spectrum stays in $\ell\ge R-N\epsilon>0$. Each remaining piece
misses the origin individually. Thus the binary origin exception
never occurs in this order. The global tags add up to the cap $m$,
contradicting failure at $Q$.
\end{proof}

\begin{proposition}[Frobenius propagation]\label{cor:forward}
For $h=p^k$, $k\ge1$, and $1\le r\le m$,
\[
 S_r(x^h)\subseteq(\{O\}\cap S_r(x))\cup
                      h\big(S_1(x)\setminus\{O\}\big).
\]
\end{proposition}
\begin{proof}
Suppose $Q\ne O$ and $Q/h\notin S_1(x)$. Choose finitely many closed
affine half-spaces whose strict sides contain $Q/h$ and whose intersection
misses $S_1(x)\cup\{O\}$. This is possible by compactness. Split $x$ by
these cuts. A retained piece $y$ on all chosen sides passes tag one
everywhere and misses the origin in its last spectrum. Its $h$th power
passes all tags by Theorem~\ref{th:many}. Any other piece lies on a
contrary side. Its power stays on that side with threshold multiplied
by $h$, so misses $Q$. Frobenius eliminates all mixed products. At
$Q=O$ use the same cuts about $O$ missing $S_r(x)$ if $O\notin S_r(x)$.
The retained piece then passes tag $r$ everywhere.
\end{proof}
For a genuine label signal $x^p=x$. A finite nonzero point in
$S_m(x)$ then forces $O\in S_1(x)$ by the backward orbit. At infinity
the same backward orbit retains its direction and scales its finite
transverse offset by $p^{-k}$. This explains why the boundary cannot
simply be collapsed.

\begin{example}[How a product accumulates tags]\label{ex:tag}
Let $m\ge2$ and $1/m\le b<1/(m-1)$. Suppose $m$ signals $u_i$
have their last spectra in $s\le b$ and pass tag one throughout
\[
                     1-(m-1)b\le s\le b .
\]
Then the eñe product $\iota(u_1)\star\cdots\star\iota(u_m)$ passes
tag $m$ at $s=1$, as in \OAI, Example 5.2.

Indeed in any simultaneous splitting contributing at $s=1$ all
horizontal coordinates $s_i$ are at most $b$ by the last spectra.
Lemma~\ref{lem:closedadd} forces every $s_i$ to be finite and at least
$1-(m-1)b>0$. Hence each factor passes tag one there. The origin
exception is impossible and Theorem~\ref{th:many} gives the claim.
\end{example}

\smallhead{Why the digit construction needs cuts}
At $b=1/m$ a contributing product must use horizontal coordinate
$1/m$ in every factor. A power of a signal with no such restriction
could instead receive its entire horizontal coordinate from one factor.
Section~\ref{sec:digit} uses slopes to control how a product splits.
Section~\ref{sec:high} selects many factors with positive horizontal
coordinates even when their sizes differ. Each selected factor can
then supply one tag without encountering the exception at the origin.

The two uses of a cut will be kept separate. In a test algebra a cut
is a linear map allowed by the axioms. In the integer tensor a split
is an exact sum of new signals with specified holding polytopes.
Section~\ref{sec:high} compares the two calculations on the region
where the tag is needed.

\begin{lemma}[Counting tags along a path]\label{lem:tagpath}
Write $d(X)=\min_{P\in\cM}\tau(x,P)$ for $X=\iota(x)$.
Starting with any signal, alternate linear cuts, scalar multiples
and eñe multiplication by factors $X_i$. The final value of $d$
is at least
\[
  \min\left(m,\sum_{i:\,O\notin\spec_m(x_i)}d(X_i)\right).
\]
The bound persists for an ordinary product of results from several
paths if one takes the minimum of their bounds.
\end{lemma}
\begin{proof}
A cut or scalar multiplication can only shrink spectra. At any
contributing splitting, multiplication preserves the accumulated
tag because both possible operations, addition and maximum, do so.
When the new factor misses the origin only addition is available,
and it adds at least $d(X_i)$. A point with no splitting already
has tag $m$. The sum rule gives the assertion for ordinary products.
\end{proof}
The origin exception matters even for idempotents. Take
$\cA=\F_p^2$, with the label map given by evaluation at two labels,
and $m\ge2$. Give each nonzero signal last spectrum $\{O\}$.
At tag one make the spectrum empty on the ideal $\F_p\times0$,
and use $\{O\}$ for the other signals. At every higher tag use the
last spectrum. The ideal property gives the product rule, and
cuts can put the whole algebra on a side containing $O$.
This example uses only the spectral axioms. Thus $X=\iota((1,0))$ satisfies $d(X)=1$ and $X\star X=X$.
Using ordinary addition at $O$ would incorrectly give $d(X)\ge2$.

\section{Powers, phases and local savings}\label{sec:press}
\subsection{Finite sectors and generating series}
A finite read records the value of a signal. To count the powers used
by a read we need separate indices for a power and for a coefficient.
We develop the pressure method of \OAI, Section 7, with the symmetric
algebra series and an eñe product over bases. The pressure is a limit of integrals of log ghosts.
For a linear system we compute the integrand as a determinant
degree. For masks, projection to a quotient of lattices isolates the
part of this degree paid by the input signal. The eñe quotient computes
the same change through its ghosts.

Put $H(u;Z)=\tte u^{-1}=1/(1-uZ)$, with the ordinary reciprocal.
At a fixed label of a centered tensor use variables $Y_i$ (rows) and
polynomial signals $u_j$ in those variables (taps), with coefficients
depending on the label. For compatible classical indices the array is
\begin{equation}\label{eq:taps}
 [Y^{\mathbf d} Z^{\mathbf n}]\,M(Y,S)\prod_j H(u_j;Z_j)
   =[Y^{\mathbf d}]\,M(Y,S)\prod_j u_j^{n_j}.
\end{equation}
All other entries vanish. Here one takes the coefficient separately for each label, and a
zeroth power always equals one. The weight $M$ is a formal series with
constant term one in the rows and an optional marker $S$. We also
allow $S$ in taps when specified. Usually $M=1$. At a finite place maps
are integral unless a loss is explicitly charged. In
Section~\ref{sec:phase} the weight may have rational denominators.
We allow a fixed tuple of markers, with exponents and charges
interpreted componentwise and their pairing written $\chi k$.

An affine function $A(P)=x\cdot P+b$ specifies a leg at $x$. At
scale $t>0$ its score per degree is $b/t$ for a tap and $-b/t$ for
a row. Each copy has its own variables except for the common marker.
In $N$ copies restrict each degree leg to one total across the copies,
retaining the individual degrees as indices. For a marked array take
$[S^k]$ of the product. This finite tensor $A$ is a \emph{sector}.
Its score $u$ sums the leg scores times their totals and any charge
times $k$. Explicitly, with row intercepts $\sigma_i$, tap intercepts
$b_j$, individual degrees $d_{ih},n_{jh}$ in copy $h$ and charge $\chi$,
\[
 D_i=\sum_{h=1}^N d_{ih},\quad F_j=\sum_{h=1}^N n_{jh},\qquad
 u=\frac{\sum_j b_j F_j-\sum_i \sigma_i D_i}{t}+\chi k .
\]
The labels of distinct copies vary independently. Only the marker
is common, so a marked sector uses a \emph{single} coefficient
extraction after multiplication over the copies. Each fixed tuple
of totals gives a finite array. For either functional $Q$, let
\[
 R_Q=\sup\limsup_{N\to\infty}\frac{Q(A)+u}{N}.
\]
Allow subsequences with all totals and $k$ bounded by $O(N)$,
the constant depending on the sequence. We work with nonzero
arrays. Repeating an entry at its lexicographically least marker degree gives a
finite lower bound. Convexity in placements and scores passes to
$R_Q$, as does positive homogeneity for geometric functionals.

With neither marker nor degree legs, additivity of $Q$ gives
$R_Q=Q(T)$. Without a marker the supremum of single sector rates suffices.
Repeat a sector on successive blocks of $N$ copies. One can impose
the block totals by local projections from the overall totals,
padding leftover copies with a nonzero entry. This attains the rate
up to $o(1)$ at every sufficiently large length. Thus for an ambient
set of width $w>0$,
\[
 \exp(R_Q/w)=
 \sup_{A\ne0}\g1\left[\left(
  \mathcal W_Q(A)\star(1-Z)^{\exp(u/w)}
  \right)^{\star(1/N)}\right].
\]
With markers, cancellation can prevent repetition. If at fixed
totals the tensor before extraction is a monomial in the markers
with exponents linear in the totals, incorporate the charges in
the leg scores and use the same argument. Pressures on separate
legs add whenever at least one factor has this property, including
an unmarked factor. Indeed the marker exponents contributed by
that factor are fixed, so the sectors factor, and padding on this
side aligns the lengths even along a subsequence.

\begin{lemma}[Sector comparison]\label{lem:sector}
Suppose every target sector is a sum of $\exp(o(N))$ local images
of source sectors of the same length. Along each admissible target
sequence assume the source totals are uniformly $O(N)$ and the
source scores at least the target score minus $N\eta+o(N)$.
Then $R_{\rm target}\le R_{\rm source}+\eta$.
\end{lemma}
\begin{proof}
On the fixed set of points of width $w$, a sum of $b$ tensors
costs at most the largest value plus $w\log b$, by folding a direct
sum. Take the source with largest value, restore its score and
divide by $N$. The folding matrices are integral. For rational
point maps $M_i$ at a finite place, require additionally that
the source score cover $\lambda\sum_i\log\|M_i\|_p$ for each
nonzero image. Indeed one can factor out a largest entry from
each map to leave integral matrices.
\end{proof}

\subsection{The calculus of taps}
A profile is continuous and piecewise affine on finitely many
polyhedra. A signal is \emph{read by taps} on a convex profile
$F=\max A_j$ if it has taps at the indicated pairs, including
the ones available by the following rules.

\begin{lemma}[Taps and profiles]\label{lem:taps}
A tap can be deleted without increasing pressure. The following
additions are free in any context preserving the stated data.
\begin{enumerate}
\item Duplicate a tap, or add a tap at a pair below a convex read
by taps. Tap a row at its own pair. Tap a locally held function at
intercept zero.
\item At a common pair take a linear combination. At a common point
multiply signals and add their intercepts.
\end{enumerate}
Thus reads by taps on $F,G$ give a product read by taps on
$(F\square G)(P)=\inf_{P_1+P_2=P}(F(P_1)+G(P_2))$ when finite.
For general profiles the same convolution, if finite at one point,
is a profile. Every profile is a finite minimum of convex profiles,
and also a finite maximum of minima of affine functions.
\end{lemma}
\begin{proof}
Deletion projects to degree zero. Duplication uses
$e_n\mapsto\sum_{i+j=n}e_i\otimes e_j$ at the combined total,
followed by projection. An affine minorant of $\max A_j$ belongs,
as a pair, to the convex hull of the pairs plus the downward
vertical ray. A strict separating normal would have nonnegative
last coordinate, which could be made positive and normalized to
one, contradicting the minorant inequality. Convexity moves the
duplicate into the hull, then its score can decrease. For a tap of
$Y_i$ at degree $n$ take the old row index $d_i-n$ (zero contribution
if negative). The scores match. A known basis index supplies powers
of its functions locally.

The other maps follow from
\[
 H(u+v;Z)=H(u;Z)H(v;ZH(u;Z)),\qquad
 H(uv;Z)=(\tte u\star\tte v)^{-1}.
\]
The first series gives the matrix $\binom{n}{j}$ on input indices
$n-j,j$. For target total $d$ only $d+1$ pairs of input totals
occur, so Lemma~\ref{lem:sector} applies. Scalars act diagonally.
The second identity pairs equal powers on two duplicate taps.
The zero tap can be placed at any pair since its only nonzero
power has degree zero. These operations are local on degree indices.
They commute with coefficient extraction on the remaining variables
and with the final marker extraction. Thus any finite set of taps
obtained by these rules can be supplied simultaneously. The same
rules still supply them after adding other rows and taps or changing
the weight, provided the indicated data remain available.

For lists of pairs $\mathcal U,\mathcal V$ representing $F,G$,
linear programming duality gives
\begin{equation}\label{eq:matching}
 (F\square G)(P)=
 \max_{\substack{(x,b)\in\conv\mathcal U\\(x,c)\in\conv\mathcal V}}
           (x\cdot P+b+c).
\end{equation}
Indeed, minimize the sum of two upper bounds for the affine pieces
at $P_1,P-P_1$. The two lists of multipliers each sum to one and
their barycenters in $x$ agree. The vertices of this fixed feasible
polytope suffice. In particular at $P=0$ the lower bound is realized
by matched taps.

For a general profile with affine pieces $A_i$, add
$\sum_{i<j}|A_i-A_j|$. Along every generic line this compensates
all negative slope jumps, and continuity handles all other lines.
Subtracting the added convex maximum gives the asserted minimum
representation. Apply it also to the negative profile. Convolution
distributes over finite minima and the Lipschitz bound in the
second argument transfers any finite lower bound to all $P$.
\end{proof}

\begin{lemma}[Translation of independent variables]\label{lem:shear}
In a system $T$ choose signals $z_i$. Make a model $M$ of independent
rows $X_i$ at pairs where $z_i$ have taps. Give it old taps of linear
forms $L(X)$ wherever $L(z)$ have taps. Use trivial classical data
and weight. Add independent rows $U$ and polynomial taps $Q_j(X,U)$
to form $M^+$, and make the same addition with $X=z$ to form $T^+$.
For finite model pressures,
\[
                     R(T^+)+R(M)\le R(T)+R(M^+).
\]
\end{lemma}
\begin{proof}
Compare the exterior power translation in \cite[Section B.2]{ATG}.
In $T\otimes M^+$ translate $X$ by $z$. For the product $G$ of the
model powers, each variable uses
\[
 [X_i^d]G(X_i+z_i)=\sum_{j\ge0}\binom{d+j}{j}
                            z_i^j[X_i^{d+j}]G(X_i).
\]
The increased row total cancels the extra tap score at that point.
The sum of all extra degrees is bounded by the tap totals weighted
by the polynomial degrees. Thus there are polynomially many tuples
of extra totals. For each of these the local map at the $i$th row
takes input indices $\mathbf r,\mathbf j$ of its row and the extra
tap to the output $\mathbf d$ with coefficient
\[
 \ind_{\{\mathbf r=\mathbf d+\mathbf j\}}
           \prod_{h=1}^N\binom{r_h}{j_h}.
\]
The model and actual system have separate legs, and the added
taps on $z_i$ can be supplied in the actual system. These maps
and Lemma~\ref{lem:sector} show that translation cannot increase
pressure. At a finite place the maps in this translation are integral.
The model may even use rational linear forms provided all the
corresponding actual taps are available with their scores. Indeed
the displayed translation matrix consists of binomial coefficients,
and the next subtraction uses the whole form at its available tap,
without extracting its individual coefficients.

Restore $L(X)$ by subtracting $L(z)$ at its tap and drop $L(X+z)$.
Keep sectors where total $X$-degree equals total old model tap
degree. The homogeneous old forms use that entire degree. Hence
every new tap contributes its constant part in $X$, even in each
individual copy. This recovers every nonzero sector of $T^+\otimes M$
at the same score. Both products have an unmarked model factor, so
additivity of pressure gives the claimed inequality.
\end{proof}

\subsection{The measure from one wire}
Work first at $t=1$. Take one row and one tap of it with tap pair
minus row pair $A=(x,-a)$, $a>0$. At total degree $j$ on both legs
we have a diagonal of size $[Z^j](1-Z)^{-N}$. Write $L=|x|$.
For $L>0$ its optimized pressure is
\begin{equation}\label{eq:bosewire}
 F(A)=-L\log(1-e^{-a/L})
     =L\sum_{n\ge1}\frac{\g n(\tte{e^{-a/L}})}n .
\end{equation}
Indeed, summing the dimensions with weights $e^{-aj/L}$ gives
$\exp(NF(A)/L)$. After normalization the mean degree is $O(N)$
by differentiation. At least half the sum therefore lies in $O(N)$
terms and one term gives the same exponential rate. For $L=0$
the pressure is zero.

We seek a measure $\nu$ on the punctured plane integrating $A_+$
to $F(A)$. The unit projection density on either half-line at
distance $s>0$ is forced by the second derivative in $a$,
\[
 g(s)=\sum_{n\ge1}ne^{-ns}=\frac1{4\sinh^2(s/2)}.
\]
We construct all scales at once by Abel inversion. Set
$g_t(s)=t^{-2}g(s/t)$ and take the planar density
\[
 \rho_t(r)=\frac1\pi\int_r^\infty
                 \frac{-g_t'(s)}{\sqrt{s^2-r^2}}\,\dd s ,
 \qquad r>0 .
\]
Its projection is $g_t$ because, for $0<u<s$,
\[
 \int_u^s\frac{2r\,\dd r}{\sqrt{r^2-u^2}\sqrt{s^2-r^2}}=\pi.
\]
Thus $\nu=\rho_1\,dP$ has the required integrals, by integrating
the projection twice from infinity. These integrals determine
$\nu$ uniquely. In fact the two coordinate projections give finite
second moment and exponential tails at infinity. All projections
away from zero determine $\int(e^{i\xi\cdot P}-1-i\xi\cdot P)\dd\nu$.
Its negative Laplacian in $\xi$ is the Fourier transform of the
finite measure $|P|^2\nu$, by the second moment bound.

For $P=r\theta$ in polar coordinates the scaled measure
$\nu_t=\rho_t\,dP$ satisfies
\begin{equation}\label{eq:measure}
 \nu_t(E)=t^{-1}\nu(E/t),\qquad d\nu_t\uparrow d\Lambda
       =d\mu(\theta)\frac{dr}{r^2},\qquad
 \nu_t\{s>s_0\}\le1/s_0\quad(s_0>0)
\end{equation}
with $s$ any unit projection in the last formula. Indeed
\[
 -g_t'(s)=\frac{2}{s^3}\frac{y^3\cosh y}{\sinh^3 y},
 \qquad y=\frac{s}{2t}.
\]
The ratio decreases from one as $y$ increases. Its logarithmic
derivative has sign opposite to that of
$y(3+2\sinh^2 y)-3\sinh y\cosh y$, zero at zero with derivative
$4\sinh y(y\cosh y-\sinh y)\ge0$. Monotone convergence in the Abel
integral now gives $\rho_t(r)\uparrow1/(2r^3)$. The projection
bound follows by integrating $g_t(s)\le s^{-2}$. The density for a
projection along $u\ne0$ is similarly bounded by $|u|/s^2$.
A profile vanishing near zero has absolute integral $O(\log(2+t))$
for $t\ge1$, by using $\Lambda$ out to radius $t$ and rescaling
the exponential tail beyond. The change of scale turns integration
of $f(tP)/t$ against $\nu$ into integration of $f$ against $\nu_t$.

\subsection{A determinant in the space of linear forms}\label{sec:upperchains}
In this section $\Lambda$ without an argument denotes the planar
measure of \eqref{eq:measure}. The arithmetic function retains its
argument in $\Lambda(n)$.
Consider $h$ independent rows $Y_i$ at pairs $B_i$ and taps of
nonzero linear forms, with trivial weight and label. In the combined
list let $U_j$ be the column of coefficients of the form and $C_j$
its affine weight, including the row basis $J$ with weights $B_i$.
For geometric evaluation over a field use $\omega(a)=0$ for
$a\ne0$. At an admissible local evaluation $\cL$ on rational
tensors at $p$ use
\[
  \omega(a)=\gamma v_p(a),\qquad \gamma=t\lambda\log p .
\]
In either case $\omega(0)=+\infty$. Write $d_I=\det U_I$ for a full
minor. At each $P$ put
\[
 b_I(P)=\sum_{j\in I} C_j(P),\qquad
 w(P)=\max_{I:d_I\ne0}\{b_I(P)-\omega(d_I)\}.
\]
We give two descriptions of $w-b_J$ that will enter the proof.

\smallhead{The determinant image}
For integral columns, in the space of Definition~\ref{def:sht}
adjoin affine coordinates $X_j$ with $\psi_m^*X_j=X_j^m$.
The map
\[
       \bigoplus_j (X_j)\longrightarrow\OO^h,\qquad
         (s_j)\longmapsto\sum_j U_js_j
\]
commutes with the comparisons $(X_j^m)\hookrightarrow (X_j)$ on
the source and the identities on the target. Its $h$th exterior power
has image ideal $\mathfrak a=(d_I X^I)_I$, $X^I=\prod_{j\in I}X_j$.
It contains $(X^J)$. Choose $M\ge\max_j C_j(P)$ and give $X_j$
value $M-C_j(P)$ in the Gauss valuation extending $\omega$.
Taking the minimum over the generators gives
\[
      v(X^J)-v(\mathfrak a)=w-b_J.
\]
At a finite prime, when the numbers $(M-C_j(P))/\gamma$ have
common denominator $e$, substitute $X_j=\pi^{e(M-C_j(P))/\gamma}$
with $\pi^e=p$. Write $\mathfrak a_J=(X^J)$. The difference is
$\gamma/e$ times the length of
$\mathfrak a(\pi)/\mathfrak a_J(\pi)$ in $\Z_p[\pi]$. This uses the images on the arc. On the ambient space
the determinant ideal need not be invertible. Rational columns can
be cleared one at a time by $U_j\mapsto aU_j$ and
$C_j\mapsto C_j+\omega(a)$, which leave every adjusted weight
unchanged.

\smallhead{Periodic lattices}
Keep $P$ fixed and use $s$ here as a filtration index independent
of the coordinates of $P$. For real weights use the decreasing chain
and its row subchain
\[
  A_s=\sum_j p^{\lceil(s-C_j(P))/\gamma\rceil}\Z_p U_j,\qquad
  A^J_s=\sum_{j\in J}p^{\lceil(s-C_j(P))/\gamma\rceil}\Z_p U_j,
  \qquad A_{s+\gamma}=pA_s .
\]
In the geometric case use instead the span of columns with weight
$\ge s$, and similarly for the rows. For a nonzero vector $u$ let
$g_u(P)=\sup\{s:u\in A_s\}$. In a basis $I$ write
$u=\sum_{i\in I} a_{I,i}U_i$.

\begin{lemma}[Length and modification of a chain]\label{lem:upperchain}
Every maximizing basis splits $A_s$ at all levels, and
\begin{equation}\label{eq:upperlength}
 w-b_J=
 \begin{cases}
  \displaystyle\int_0^\gamma
      \operatorname{length}_{\Z_p}(A_s/A_s^J)\dd s
                &\text{locally},\\[4pt]
  \displaystyle\int_\R\dim(A_s/A_s^J)\dd s
                &\text{geometrically}.
 \end{cases}
\end{equation}
One has
\[
 g_u(P)=\max_{I:d_I\ne0}\min_{i:a_{I,i}\ne0}
             \big(C_i(P)+\omega(a_{I,i})\big).
\]
Inserting $u$ at weight $A(P)$ increases $w$ by $(A-g_u)_+$.
\end{lemma}
\begin{proof}
For a maximizing $I_*$ write $U_j=\sum_{i\in I_*}d_{ij}U_i$.
Exchange of one column gives
$C_i+\omega(d_{ij})\ge C_j$ whenever $d_{ij}\ne0$.
Hence every generator of $A_s$ belongs to the chain from $I_*$
alone. This proves splitting, and the threshold formula follows by
expansion in $I_*$ since any other basis supplies a subchain.
In the local case the valuation of the lattice determinant is
$v_p(d_{I_*})+\sum_{i\in I_*}\lceil(s-C_i)/\gamma\rceil$.
Its integral over one period equals $h\gamma-w$ by
$\int_0^\gamma\lceil(s-x)/\gamma\rceil\dd s=\gamma-x$.
Subtract it from the row value and use elementary divisors.
For vector spaces integrate the differences of the dimension
step functions in the two bases.

Upon insertion one can replace the minimizing coordinate in the
expansion of $u$ in $I_*$ and gain $A-g_u$. Conversely expand
$u$ in $I_*$ in any new determinant using it. Each nonzero term
has adjusted weight at most $w+A-g_u$, so the valuation inequality
gives the reverse bound. Keeping the old basis is always allowed.
\end{proof}

\subsection{Pressure from an eñe product over bases}
Write $M$ for the linear system. For a basis $I$ define
\[
 E_I(P)=\tte{\exp(-\omega(d_I))}\star
                  \bigs_{j\in I}\tte{\exp C_j(P)},\qquad
 \mathcal B_M(P)=\prod_{I\ {\rm basis}} E_I(P).
\]
Use $E_\varnothing=\eunit$ for the empty basis. If $J$ is the
row basis, put $\mathcal V_M=\mathcal B_M\star E_J^{\star(-1)}$.
This normalization has a unit root from $J$. The $n$th ghost is
the sum of exponentials of $n$ times the excess weights of the bases
over $J$.

For a series $F$ with positive ghosts put
\[
  \mathfrak D F=\operatorname{Fr}_2(F)\star F^{\star(-1)},\qquad
  \g n(\mathfrak D F)=\frac{\g{2n}F}{\g n F}.
\]
Here the Witt Frobenius $\operatorname{Fr}_2$ squares the weights
in factors $\tte a$, or equivalently doubles the ghost index.
The quotient respects eñe products.

\begin{theorem}[Symmetric algebra pressure]\label{th:bosebasis}
For every tap assume $C_j(0)-\omega(U_{ij})<B_i(0)$ whenever
$U_{ij}\ne0$. Then pressure is the integral of the modification
length \eqref{eq:upperlength}. More precisely,
\begin{align}
 R_Q(M)
 &=\int\left(w(P)-\sum_i B_i(P)\right)\dd\nu_t(P) \label{eq:boseint}\\
 &=\lim_{n\to\infty}\frac1n\int
      \big(\log\g n(\mathfrak D\mathcal V_M(P))\big)_+\dd\nu_t(P).
 \label{eq:boseghost}
\end{align}
This holds geometrically and for admissible local evaluations, even
at primes where a nonzero minor vanishes after reduction. For
$p$-integral columns with all bases preserved, ordinary strictness
suffices and both answers agree. The approximations
in \eqref{eq:boseghost} increase to the limit with error $O(n^{-2})$
uniformly in $t>0$ for fixed adjusted weights, in particular for
fixed $t\lambda$ locally.
\end{theorem}
\begin{proof}
Let $b_i$ be the affine excess weight of basis $i$, with one
entry per basis, and put $b=\max_i b_i\ge0$. On a ball about zero
the row basis is optimal, since a nonzero determinant term pairs
every tap, after its entry valuation is subtracted, with a higher
row it replaces. Thus $b=0$ on this ball.
For fixed $P$ put $h(s)=\log\sum_i e^{s b_i}$. Convexity gives
\[
 d_n=\frac{\log\g n(\mathfrak D\mathcal V_M)}n
       =\frac{h(2n)-h(n)}n=\int_1^2 h'(ns)\dd s\ \uparrow\ b .
\]
Hence $(d_n)_+$ vanishes on the ball. Retaining one maximizing
term in the denominator of $b-h'(n)$ gives
\[
  0\le b-(d_n)_+\le b-d_n\le b-h'(n)
       \le\sum_{i<j}|b_i-b_j|e^{-n|b_i-b_j|}.
\]
Identical weights contribute zero. Outside the ball, constant nonzero
differences contribute exponentially little against $\nu_t\le\Lambda$.
For any nonconstant difference the pushforward of this restricted
$\Lambda$ has bounded density. Indeed on a line its density
$1/(2|P|^3)$ is bounded by $C(1+|s|)^{-3}$ in arclength $s$ from
the point nearest the origin. Now
$\int_\R |u|e^{-n|u|}\dd u=2/n^2$ gives the asserted uniform error.

\smallhead{Scalar changes of frame}
For \eqref{eq:boseint} a tap on $u$ at $C$ gives a tap on $au$ at
$C+\omega(a)$ for any nonzero scalar. Duplicate the tap and act on
degree $k$ by $a^k$. For a fixed total $K$ the local value changes
by $-K\omega(a)/t$, exactly offset by the score. The inverse has the
opposite price. This realizes the change of frame in the determinant
calculation on the actual tensor. At a common pair, summing the
resulting signals uses integral binomial maps as in Lemma~\ref{lem:taps}.

The pressure is finite and continuous in the open region of strict
inequalities. A nonzero sector with total tap degree $d$ has equal
total row degree. Each monomial contributing to its coefficients
uses matrix entries with precisely these leg totals and an integer
combinatorial factor. Hence the score plus the evaluation at coincidence
is at most $-\epsilon d/t$ by strictness, uniformly in a neighborhood
of the given intercepts. Moving from coincidence costs at most
$O(N\log(2+d/N))$, since each dimension is at most $\binom{N+d}{N}$.
Thus $d/N$ is bounded near the supremum. The integral is continuous
by the uniform gap and the tail bound.

Work at $t=1$ by replacing every affine form $C(P)$ by $C(tP)/t$
and every valuation weight by $\omega/t$. The parameter $\lambda$
does not change. Undoing this normalization via \eqref{eq:measure}
recovers $\nu_t$.

\smallhead{Adding a common translate}
For a pair $A$ of negative intercept give every form in the list,
rows included, an additional tap at its own pair plus $A$. With $h$
rows the new basis series is exactly
\[
       \mathcal B_M\star
                (\eunit\,\tte{\exp A(P)})^{\star h}.
\]
Indeed each basis admits both choices independently at every entry.
The optimal weight increases by $h A_+$. We show that the pressure
increases by $hF(A)$. For geometric evaluation use subadditivity
in placements and scores. Locally use the mixed inequality
\[
 \cL(T;x+y)\le \cL(T;x)+\cH(T;y)
\]
for a fixed nonzero sector with placements denoted by $x,y$.
Apply convexity between $x$ and $x+y/\epsilon$ with coefficients
$1-\epsilon,\epsilon$, then \eqref{loc:dom}, geometric homogeneity
and continuity as $\epsilon\downarrow0$. Split the scores additively.
In the first configuration the new taps coincide with the old pairs
and are free. In the geometric second configuration all old pairs
are zero, all new ones are $A$, and the linear combination rule
leaves just $h$ independent wires. This gives the upper bound.

For the converse let $R_j$ include the translated layers
$A,\ldots,jA$ of the original list. Lemma~\ref{lem:shear} gives
$R_j-R_{j-1}\le R_1-R_0$ by using layer $j-1$ as the old model,
its coordinate forms as rows, and layer $j$ as the addition.
Common translation changes neither the placement value nor the
score, by degree balance. Retaining only the last coordinate taps
gives $R_j\ge hF(jA)=jhF(A)$. Divide by $j$ and let $j$ increase.

\smallhead{One row}
For a geometric functional translate the row pair to zero and
remove nonzero scalar multiples by invertible diagonal maps. By Lemma~\ref{lem:taps} pressure
depends only on the maximum $H$ of zero and the tap functions,
and is monotone in $H$. It is sublinear. For addition take all
pairwise sums of the pieces, including zero. In either separate
configuration this list merely duplicates taps or taps the row.
The translate calculation gives
\[
 R(H+Z)=R(H)+R(Z),\qquad R(Z)=\sum_i F(A_i)
 \quad\text{for } Z=\sum_i(A_i)_+,\quad A_i(0)<0 .
\]

Here is a short uniqueness argument directly on the punctured plane.
On continuous functions $f$ vanishing near zero with at most linear
growth put
\[
       L(f)=\inf_{H-Z\ge f}\big(R(H)-R(Z)\big).
\]
Such $Z$ majorize any given $f$ after suitable choice of the pairs,
by using positive and negative coordinate directions with small
offsets. A majorant of $-f$ bounds the infimum below by monotonicity
and sublinearity. The functional is sublinear and agrees with $R$
on the profiles $H$ by the translate identity. Indeed if
$H'-Z\ge H$, then $R(H')\ge R(H+Z)=R(H)+R(Z)$, and choosing
$H'=H,Z=0$ attains the infimum. It takes $-Z$ to
$-R(Z)$ by the same identity. For any fixed $H$ take a supporting
linear functional by Hahn--Banach. It is positive by monotonicity,
and both signed bounds force agreement on every segment $(A_i)_+$.
On compactly supported functions it is integration against a positive
Radon measure. This extends to all the functions in question. Indeed
the tail beyond radius $3b$ is dominated in absolute value, for
$b\ge1$, by a constant times $\sum_{i=1,2;\,\pm}(\pm P_i-b)_+$
whose value tends to zero by \eqref{eq:bosewire}. Apply continuous
cutoffs and monotone convergence first to nonnegative functions.
Uniqueness of the measure from the segment integrals now gives
$R(H)=\int H\,d\nu$. This also proves the formula for a translated
row, since its linear weight was subtracted in \eqref{eq:boseint}.

For the local one-row case use the scalar changes of frame first,
so that all tap forms equal the row. They preserve all bases on
reduction. Each sector satisfies
$\cJ_p(\bar T)\le\cL(T)\le\cH(T)$ by Lemma~\ref{lem:reduction}.
Coefficient extraction commutes with reduction. The two geometric
pressures just calculated are equal, proving the local formula.

\smallhead{Inserting a form}
Insert $u$ at $A$ into an old list with pairs $C_j$. Put $g=g_u$
as in Lemma~\ref{lem:upperchain}. By that lemma the length increases
by $(A-g)_+$. For a representation in a basis $I$ the relevant
pieces are $C_i+\omega(a_{I,i})$ for $a_{I,i}\ne0$. Perturb the
old intercepts by continuity so distinct pieces in the finite family
have distinct intercepts, identifying identical pieces. This is
possible since pieces using the same column have identical slopes.

Orient each pairwise difference of distinct pieces to have negative
intercept. Let $Z$ sum their positive parts. Then $Z$ plus the
minimum of any sublist is convex. Indeed discard the convex terms
outside the sublist and ignore an affine summand. In increasing order
$c_1,\ldots,c_d$ on the sublist the remaining function is
\[
 \min_i c_i+\sum_{i<j}\max(c_i,c_j)
      =c_1+\sum_{j=2}^d(j-1)c_j .
\]
This is the maximum over permutations by rearrangement.

Add the translates for $Z$ to both models, preserving the difference
of pressures. The old forms now have reads by taps on $Z+C_i$,
and the priced multiples on $Z+C_i+\omega(a_{I,i})$.
Every supporting piece of the convex function
$Z+\min_{i:a_{I,i}\ne0}(C_i+\omega(a_{I,i}))$ is a minorant of all
the latter profiles for that basis. Addition gives a read of $u$
there. Taking all bases gives taps on $Z+g$. Near zero the ordering
is fixed and this profile is affine, with intercept above $A(0)$
by the row representation and strictness. In Lemma~\ref{lem:shear} take this affine
piece as the single row pair for $u$, the other essential pieces
as old taps and the pieces of $Z+A$ as new taps. The one-row formula
bounds the pressure increase by $\int(A-g)_+\,d\nu$.

The difference between the integral and pressure therefore never
decreases under insertion. It starts at zero with rows only.
Once all desired taps are present, insert $Y_i$ at
$C_j-\omega(U_{ij})$ for every nonzero tap entry. These taps are
strict, and every original tap becomes redundant by priced addition.
Its contribution to the chain is also redundant by expansion in
these coordinates. The final model consists of independent one-row systems,
so the difference ends at zero. This proves \eqref{eq:boseint}.
\end{proof}

\smallhead{The vertical defect}
For an integral matrix with ordinary strictness write $w_0$ for the
geometric maximum in characteristic zero and $w_p$ for the one at
$p$. The ideal $(X^I:d_I\ne0)$ contains $\mathfrak a$ and has
the same generic fibre. On the weighted arcs its excess length,
multiplied by $\gamma/e$, is $w_0-w_p$. For example, take rows at
zero and taps of $Y_1$ and $Y_1+pY_2$ with the same pair $A$,
$A(0)<0$. Then $w_p=A_++(A-\gamma)_+$ and $w_0=2A_+$.
The difference $\min(A_+,\gamma)$ records the determinant $p$.
When the nonzero minors are units, this vertical defect vanishes
at every weight. This will give exact cancellation of the auxiliary
determinants below.

\subsection{Masks and a quotient of basis series}
A \emph{read by decomposition}, or actual read of $z$ on $g$, consists
of finitely many expressions $z=\sum_j x_{ij}$ with reads by taps
of $x_{ij}$ on $G_{ij}$ and $g\le\max_i\min_j G_{ij}$. These are
polynomial identities at every label, with nonempty lists.
Sums of reads take minima
by combining the expressions, and alternative reads take maxima.
A mask supplies one such expression. Choose convex clauses
$f_0,\ldots,f_r$ with $f_0(0)<f_j(0)$ and $f_j$ affine near zero
for $j>0$. Give a new private row $Y_j$ to each $j>0$ at the pair
of that affine piece. Put
\[
       Y_0=z-\sum_{j>0}Y_j,\qquad f=\min_{0\le j\le r} f_j .
\]
Tap $Y_j$ at the essential pieces of $f_j$, including $j=0$ and
omitting the free row taps. Lemma~\ref{lem:taps} and arbitrarily
small generic downward perturbations of intercepts realize uniform
approximations from below of any profile. The \emph{dummy} is the
isolated mask at $z=0$. Its pressure $R_d$ is finite and agrees
locally and geometrically by Theorem~\ref{th:bosebasis}. Its forms
are coordinate forms and their negative sum. A zero tap can be
dropped.

\begin{theorem}[Mask estimate]\label{th:mask}
In a finite-pressure system with an actual read of $z$ on $g$,
add a mask with $f(0)<g(0)$. For the original and new pressures
$R_0,R_1$ one has, also with a marker,
\[
                 0\le R_1-R_0-R_d\le\int(f-g)_+\dd\nu_t .
\]
\end{theorem}
\begin{proof}
For the lower bound select equal total degrees on the new rows and
new taps. Every occurrence of $z$ would break equality. Thus these
sectors include all nonzero sectors for the product of the original
system and the dummy.

For the upper bound model the old decompositions by formal linear
forms $X_{ij}$ with just the relations $\sum_j X_{ij}=Z$ for all $i$,
where $Z$ is one common form. Each $X_{ij}$ occurs once per affine
piece of $G_{ij}$. Modulo $Z$, a basis omits one index $j$ in
each list $i$ and chooses one piece per retained index. Indeed the
lists are independent of one another in this quotient, with the
single relation of sum zero in each. In the full space a basis must
therefore retain one list in full and omit one index from each other
list. Conversely these choices recover $Z$ and give a basis over
every field. This includes lists of length one.

Lower old intercepts by small generic amounts for distinctness,
keeping $g_*(0)>f(0)$ for the resulting maximum $g_*$ of list minima.
Choose the top piece of each form at zero. Retain the winning list
in full and omit the weakest form of every other list. Use the
retained forms as rows. Each omitted form is the sum of the winning
list less the retained terms of its own list, all strictly higher at
zero. Add the new mask as one more list, omitting its index zero.
This extends the rows by precisely the private rows. Both models
meet Theorem~\ref{th:bosebasis}. Substitution $X_{ij}=x_{ij}$,
$Z=z$ respects the relations, so Lemma~\ref{lem:shear} bounds
the actual increase by the model increase.

\smallhead{Isolating the input line}
At fixed $P$ compare two chains on the enlarged space. The first
is the direct sum of the old chain and the new dummy. The second
uses the actual new list, whose sum is $Z$. Their row subchains
coincide. Modulo the line spanned by $Z$, both chains project onto
the direct sum of the dummy chains of all lists. The determinant
difference therefore comes entirely from their intersections with
the line. Indeed at each level one uses a basis of the kernel and
lifts of a basis of the common image. This computes the difference
of the two lattice determinant valuations, or dimensions over a
field, without needing either chain to contain the other.

For a list $i$ let $m_i=\min_j G_{ij}(P)$. A linear combination
of its columns maps to zero in the quotient precisely when the
coefficients, combined over the pieces of each column, are all
equal. At level $s$ the possible common coefficients form
\[
  \bigcap_j p^{\lceil(s-G_{ij}(P))/\gamma\rceil}\Z_p
                    =p^{\lceil(s-m_i)/\gamma\rceil}\Z_p .
\]
Geometrically the space of common coefficients is the whole
field for $s\le m_i$ and zero otherwise. Distinct lists have
independent images in the quotient, so their contributions on
the line add. A dummy contributes zero on this line. The first
chain thus has line threshold $g_*(P)=\max_{i\ {\rm old}}m_i$,
and the second $\max(g_*(P),f(P))$. By
\eqref{eq:upperlength} the difference after removing the dummy is
exactly $(f-g_*)_+$ in the model integrand. This is the length
that bounds the actual normalized increment.

\smallhead{The same quotient at all ghosts}
For a list $i$ with pieces $A_{ij\ell}$ put
\[
 U_{ij}=\prod_\ell\tte{\exp A_{ij\ell}(P)},\qquad
 B_i=\bigs_j U_{ij},\qquad
 D_i=\prod_j\bigs_{k\ne j}U_{ik}.
\]
An empty eñe product is $\eunit$. Over any family of lists the
basis series before and after setting $Z=0$ are respectively
$\mathcal B=\prod_i(B_i\star\bigs_{k\ne i}D_k)$ and
$\mathcal F=\bigs_i D_i$. Hence by distributivity
\begin{equation}\label{eq:parallel}
 \mathcal B\star\mathcal F^{\star(-1)}
  =\prod_i(B_i\star D_i^{\star(-1)})
  =\prod_i\left(\prod_j U_{ij}^{\star(-1)}\right)^{\star(-1)} .
\end{equation}
All nonzero basis determinants are units since the displayed
bases work over every field. Thus no valuation factors were omitted.
All inverses exist by positivity of the ghosts. Write
$c_{n,i}=(\sum_j1/\sum_\ell\exp(n A_{ij\ell}(P)))^{-1}$
for the $n$th ghost of the $i$th factor. Its normalized logarithm
tends to the list minimum. Denote the new list by $d$.
As $D_d$ is exactly the dummy series, at every ghost we obtain
\begin{equation}\label{eq:conductance}
 \frac{\g n\mathcal B_{\rm joined}}
      {(\g n\mathcal B_{\rm old})(\g n D_d)}
       =1+\frac{c_{n,d}}{\sum_{i\ {\rm old}}c_{n,i}} .
\end{equation}
The row factors cancel. Taking the normalized logarithm gives
$(f-g_*)_+$ in the limit, precisely the difference of the integrands
in \eqref{eq:boseint}. Write $r_n$ for
\eqref{eq:conductance}. The integral of
$n^{-1}(\log(r_{2n}/r_n))_+$ gives the same model difference up
to $O(n^{-2})$ uniformly in scale. Indeed $r_n-1$ is between
fixed positive multiples of $\exp(n(f-g_*))$, so the integrand
vanishes on a fixed ball for all large $n$. Outside it apply the
bound for $b-d_n$ above to the three basis series, using that
positive part is $1$-Lipschitz. Finally $g_*$ converges uniformly
to a profile at least $g$. The positive parts vanish near zero
uniformly and have at most linear growth. Dominated convergence
proves the bound.
\end{proof}

\begin{lemma}[Envelopes]\label{lem:envelope}
On a fixed input with a read on $g$, let two families of masks
have profiles strictly below $g$ at zero. For family $i$ let
$E_i$ be the maximum of its profiles and $g$, and $C_i$ its
pressure increment less all its dummy pressures. Then
\[
                 C_1-C_2\le\int(E_1-E_2)_+\dd\nu_t .
\]
For several signals sum these bounds. In particular equal envelopes
give equal normalized increments.
\end{lemma}
\begin{proof}
Adjoin both families on separate rows. The normalized joint cost
dominates $C_1$ by the lower bound. Starting with family two, the current envelope is an available
read. The next mask costs at most the integral of the positive
increase of the corresponding line threshold, by
Theorem~\ref{th:mask}. These lengths add along the increasing
chain from $E_2$ to $\max(E_1,E_2)$, proving the bound.
\end{proof}

\begin{lemma}[A prime-field read]\label{lem:frobread}
Over $\F_\ell$ let a label signal $z$ have a tap at $(O,0)$.
Let $s$ be continuous positively homogeneous, and $S\subset(0,\infty)$
compact with $\ell^\Z S=(0,\infty)$. Suppose $z$ has a read reaching
$V\cdot P$ on $s(P)\in S$. This may hold up to arbitrary uniform
loss using auxiliary masks of zero normalized cost that remain free
after further taps on $z$. If $C>0$ bounds $V\cdot P$ on
$s(P)\le\max S$, adding the label at $V$ costs at most
$(\ell-1)C/t$ in finite geometric pressure.
\end{lemma}
\begin{proof}
For $h=\ell^j$, $j\ge0$, one has $\tte z^{\star h}=\tte z$.
Raising each decomposition to the $h$th power preserves sums,
and equal powers at a common point multiply the intercept by $h$.
Thus a read $F$ gives $hF(P/h)$. For $\max S<s(P)\le L$ the sets
$hS$ with $h\le L/\min S$ cover the range. Starting with loss
less than $C\min S/L$, these powers and the zero read reach
$V\cdot P-C$ everywhere on $s(P)\le L$. Thus a tap at $(V,-C)$
costs at most $\int_{s>L}(V\cdot P-C)_+\,d\nu_t$ by
Theorem~\ref{th:mask}, cancelling any auxiliary dummies on both
sides. Let $L\to\infty$ at fixed $t$ to make the tap free.
Take powers $0,\ldots,\ell-1$ and invert the Vandermonde matrix
to obtain the label. In $N$ copies the $1+N(\ell-1)$ possible extra
totals lose at most $N(\ell-1)C/t$ in score. Apply Lemma~\ref{lem:sector}.
\end{proof}

\section{Divisibility and local pressure}\label{sec:localpressure}
\subsection{Certificates}
All the following derivations are finite. The initial label functions, the mask data and
the polynomial certificates have coefficients in
$\Z_{(p)}=\{a/b\in\Q:p\nmid b\}$.
The phase transformations below use only rational coefficients.
Take $1\le n\le m<p$. A \emph{certificate} of tag $n$ on $x$ is
a profile $L$ derived by the following rules of \OAI, Definition 9.1.
\begin{enumerate}
\item An actual read certifies its profile at every tag. A multiple
of $p$ has every profile at every tag.
\item If $x^p\equiv z\bmod p$ and $z$ has an actual read on $M$,
then $M(pP)/p$ is certified at tag one on $x$.
\item At a fixed tag, sums take minima. For one signal we may take
finite maxima or decrease the profile. Lists of summands and
alternatives are finite and nonempty.
\item A tag-$a$ profile $L_x$ on $x$ and a tap read $K_y$ of $y$
give $L_x\square K_y$ on $xy$ at tag $a$. Given also a tag-$b$
profile $L_y$ and a tap read $K_x$, use at tag $a+b\le m$
\begin{equation}\label{eq:twoside}
 \min\{(L_x\square K_y)(P),(K_x\square L_y)(P),K_x(0)+K_y(P)\}.
\end{equation}
All indicated convolutions must be finite.
\end{enumerate}
Theorem~\ref{th:many} describes the failure sets for a product in
the test algebra. The last entry of \eqref{eq:twoside} retains
the condition at the origin when two individual certificates
are combined. Proposition~\ref{cor:forward} concerns the forward
Frobenius of a signal in that algebra. The second rule here reads
the congruence in the opposite direction and requires an actual
read of the lift $z$.

A tag can be decreased by induction, using the one-sided product
when one factor suffices. Integral scalar multiplication costs
nothing, since a scalar is held everywhere and convolution with
$C\|P\|_\infty$ fixes a profile when $C$ exceeds its Lipschitz constant
in that norm. Reduction is modulo $p$ itself.

\subsection{The marked Frobenius calculation}\label{sec:phase}
Fix a normalized graph as in Theorem~\ref{th:vertical}. Use the
rational vertical divisor
\[
    \Delta_p=K_p(1,p)^2[p]=\frac1p[p],\qquad
    \deg\Delta_p=\lambda_p
\]
from Theorem~\ref{th:kernel} and \eqref{eq:primeweight}.
For $c>0$ put $\lambda=c/t$ and
\begin{equation}\label{charge}
 \beta_p=c\deg\Delta_p=c\lambda_p,\qquad
 \alpha_p=\frac{\log p}{p-1}.
\end{equation}
The local tensor parameter $\lambda$ is common to the test primes,
whereas $\lambda_p$ is the degree of their individual contributions.
Use two formal markers, extracting $[S^k\varpi^\ell]$ once across
all copies. Charge $\beta_p/t$ for $S$ and $-\lambda\alpha_p$ for
$\varpi$ locally, both zero geometrically. For any rational sector
$A$ the comparison \eqref{loc:dom} becomes
\begin{equation}\label{eq:markdom}
 \cL(A)+\frac{k\beta_p}t-\lambda\ell\alpha_p
 \le\cH(A)+\lambda\log p\left(\frac{k}{p}
                      -v_*(\varpi^\ell A)\right),
\end{equation}
where $v_*$ takes the minimum over entries. On formal series in
the rows and $\varpi$ the lower bounds on $v_*$ are understood
coefficientwise with the same weights. Thus the slope $1/p$ pays
for the entire marker charge.

More explicitly, on the coefficient of $S^k\varpi^\ell$ use the
lattice of rational numbers at $p$ of valuation at least
$\lceil kK_p(1,p)^2-\ell/(p-1)\rceil$. Its defining rational
divisor before rounding is
\[
      k\Delta_p-\frac{\ell}{p-1}[p].
\]
The marker charge is $\lambda$ times its degree. These lattices
are multiplicative under addition of bidegrees since the sum of
ceilings dominates the ceiling of a sum. On a finite rectangular
truncation in the markers, a weight with constant term one and
coefficients in these lattices therefore acts by an automorphism
of their direct sum. Its inverse satisfies the same bounds by
coefficient recursion. We use this calculation coefficientwise
in all row variables.

\begin{theorem}[Pressure at the full slope]\label{th:marked}
Start with an unmarked system over $\Z_{(p)}$ of finite geometric pressure
and add masks having one affine piece per clause. Each input has a
tap at $(O,0)$ and is placed in the unique clause of smallest
intercept, which is negative. Assume the profile $f$ of each mask
satisfies $\inf(L-f)>0$ for a tag-$n$ certificate $L$ on its input
in the starting system. Let $+$ denote the enlargement and $-$
the version with every intercept in each added mask lowered by
its own $n\beta_p$. Uniformly for the local evaluations above,
\[
 R_{\cL}(+)\le R_{\cH}(-)+O(t^{-1}\log(2+t)).
\]
\end{theorem}
\begin{proof}
The signals tested and their testers are polynomials over $\Z_{(p)}$
independent of both markers. In the lowered masks replace each
input $x$ by $S^n x$. For the
tap of $S^n x-\sum_iY_i$ at degree $d$ and private row degrees
$r_i$ the exponent of $S$ is $n(d-\sum_i r_i)$. Thus the local
charge exactly restores the scores of $+$, while the geometric
scores are those of $-$. We move the marker into the weight via
\begin{equation}\label{eq:phase}
 \Psi_n(x,\eta)=V_n(\phase\star\tte x\star\tte\eta)(S)
               =\exp(\varpi S^n x\eta).
\end{equation}
Here $V_n$ substitutes $S^n$ for $Z$ in the series. On the
$S$-coordinate it is pullback by the power map. In particular
one occurrence of $S^n$ contributes $n\Delta_p$ to the marker
divisor. The following calculation proves the required valuation
bound on the final weight.

\smallhead{One row exchange}
Write $j=d-\sum_i r_i$. For any signal $X$ independent of
the displayed rows and $j\ge0$,
\begin{equation}\label{eq:rowexchange}
 [U^d]\,\phase(XU)(-U)^{\sum_i r_i}
 =\varpi^j\frac{\prod_i r_i!}{d!}
               [Y^{\mathbf r}](X-\textstyle\sum_iY_i)^d .
\end{equation}
Both coefficient extractions vanish for $j<0$. Reversing row
and tap roles at the same points with opposite intercepts keeps
all leg scores. Over $N$ copies the shift in $\ell$ is fixed by
the leg totals. The factorials act by invertible rational diagonal
maps on the separate legs, so geometric pressure is unchanged.
For $X=S^n x$ the new row $U$ tests $x$ by \eqref{eq:phase}.
Its own row tap and the taps of $-U$ from the other legs give
$\eta=U$ the profile $G(P)=-f(-P)+n\beta_p$. The condition we
preserve is
\begin{equation}\label{eq:dualgap}
             \inf_P\{L(P)+G(-P)\}>n\beta_p .
\end{equation}

Locally the shift in $\ell$ cancels the linear part of each
factorial valuation. Indeed
\[
 v_p\left(\frac{\prod_i r_i!}{d!}\right)+\frac j{p-1}
         =\frac{s_p(d)-\sum_i s_p(r_i)}{p-1}.
\]
For a leg of total $D$, the change in either direction per copy
is at most $O_p(\lambda\log(1+D/N))$ after charging its share of
the shift. Factor out an entry of largest norm from each diagonal
map or its inverse, then use $s_p(a)=O_p(\log(1+a))$ and concavity.
On sectors within one unit of the initial local optimum each mask
tap total satisfies $D/N=O(t\log(2+t))$. Indeed, raise the tap
intercepts in $+$ by a fixed small $\epsilon$ preserving strictness.
The pressure increase is $O(\log(2+t))$ by the mask estimate with
the zero read, the dummy formula and \eqref{eq:measure}. Its lower
bound is $\epsilon D/(Nt)-1$ since every unmarked sector rate is
bounded by pressure. Row totals are no larger. Approaching the
optimum and repeating these sectors therefore bounds the original
local pressure by the transformed one plus $O(t^{-1}\log(2+t))$.
The transformed pressure is finite by \eqref{eq:markdom} with
$v_*\ge0$ and the geometric computation with the $S$ charge
restored, which gives $R_{\cH}(+)$.

\smallhead{Paired rows}
We shall add independent rows $u,v$ with weight $\phase(-uv)$,
at the unique top pairs at zero of convex profiles $A,B'$.
Tap each row at the other pieces of its profile and assume
$A(0)+B'(0)>0$. Their pressure adds to that of any marked system,
since the exponent of $\varpi$ is the $v$ row total minus its
tap totals. Apply \eqref{eq:rowexchange} with $X=-u$, $U=v$,
changing signs of taps freely. Before exchange we have the row
$u$, private rows at the reversed $v$-tap pairs and a tap of
$-u-\sum_i Y_i$ at the reversed $v$-row pair. Its intercept
$-B'(0)$ is below those of all rows used. This linear system
preserves all bases modulo $p$, so its two pressures agree by
Theorem~\ref{th:bosebasis}. Raising all tap intercepts slightly
as above bounds the near-optimal tap totals, hence also the row
totals by degree balance. The same exchange error applies. In
the other direction \eqref{eq:markdom} gives local pressure at
most geometric, since $k=0$ and $v_*\ge0$ for the pair.

\smallhead{One splitting rule}
Suppose $\theta$ has taps on $H$ and
$\inf_P(\max_i M_i(P)+H(-P))>h\beta_p$. Choose $2\delta>0$
below the margin. Express each $h\beta_p-M_i(-P)+2\delta$ as a
minimum of convex clauses by Lemma~\ref{lem:taps}. Lower their
intercepts generically by less than $\delta$, calling the clauses
$H_\alpha$ with parent $i(\alpha)$. Their overall minimum is
strictly below $H$ everywhere. A mask therefore gives
$\theta=\sum_\alpha\theta_\alpha$ at exactly the dummy pressure
in both evaluations, with taps on $H_\alpha$ satisfying
\[
 M_{i(\alpha)}(P)+H_\alpha(-P)\ge h\beta_p+\delta .
\]
This handles a maximum of certificates by taking
$\theta=\eta$, $H=G$, $h=n$ and splitting the phase by ordinary
multiplication. A sum of signals uses the same tester on each
summand, since the certificate takes the minimum.

For an actual read of $z$ with $z=\sum_j z_{ij}$ and tap profiles
$M_{ij}$ take $M_i=\min_j M_{ij}$. By \eqref{eq:matching} at zero,
\[
 z\theta=\sum_{\alpha,j}z_{i(\alpha)j}\theta_\alpha
             =\sum_a u_a
\]
where each product $u_a$ has a tap of intercept above $h\beta_p$.
We may insert at that tap any series
\[
 F(S^h u_a),\qquad F(T)=\sum_{j\ge0}f_j\varpi^{bj}T^j,\quad
 f_0=1,\quad v_p(f_j)+bj/(p-1)\ge0
\]
with $b$ a nonnegative integer and $f_j\in\Q$. Indeed, at tap
total $j$ the source markers are $(k-hj,\ell-bj)$, both
nonnegative, leaving only polynomially many choices for $h\ge1$.
Contract the tap by $\prod_i f_{r_i}$ for $\sum_i r_i=j$.
The tap score covers $hj\beta_p/t$, and the $\varpi$ charge covers
the norm of this rational map. Lemma~\ref{lem:sector} applies,
and $F^{-1}$ has the same bounds by coefficient recursion. The
tap is available on either side by Lemma~\ref{lem:taps}.

\smallhead{Two uses of the same rule}
For an actual read of $x$ use $z=x$, $\theta=\eta$, $h=n$.
Inserting $F(T)=\phase(-T)$ with $b=1$ cancels the phase exactly.
For a Frobenius certificate $x^p\equiv z\bmod p$ with a read on $M$,
take $\theta=\eta^p$, $H(P)=pG(P/p)$ and $h=p$. Indeed the tester
powers have these taps and \eqref{eq:dualgap} gives
$\inf_P(M(P)+pG(-P/p))>p\beta_p$. Now use $F=C_p$ with $b=p$.
Since $(x\eta)^p\equiv\sum_a u_a\bmod p$, Theorem~\ref{th:local}
gives
\begin{equation}\label{eq:Dphase}
 v_*\left([S^k]\Psi_1(x,\eta)\prod_a C_p(S^p u_a)\right)\ge k/p.
\end{equation}
At each label this product is the normalized horizontal
multiplier of \eqref{eq:local-lines}, with $U=x\eta$ and the
specified split reads $u_a$. In particular \eqref{eq:local-prime-cost}
places its coefficients in the lattices for $\Delta_p$, with
slope exactly the required $K_p(1,p)^2$ in the bound. This splits
the read before inserting the correction, as required because
$C_p$ need not turn sums into products. For an integer
label signal one may take $z=x$ by Fermat's congruence. Finally
$\Psi_n(px,\eta)$ alone satisfies the bound since $n\le m<p$.

\smallhead{Why the product rule has an exception}
A phase for $xy$ at tag $a+b$ is $V_{a+b}(\phase\star\tte x\star\tte y
\star\tte\eta)$. Multiplying the two separate marked phases by $\star$
would select ghost indices in a different way. To separate them one
uses two fresh rows $u,v$ and the identity
\[
 -(u-S^a x)(v-S^b y\eta)+S^{a+b}xy\eta
       =-uv+S^a xv+S^b y\eta u.
\]
With the notation of \eqref{eq:twoside}, its third entry ensures
$K_x(0)+(K_y\square G)(0)>(a+b)\beta_p$
in the dual test. Take $A,B'$ to be small downward perturbations
of the intercepts of $K_x-a\beta_p$ and $(K_y\square G)-b\beta_p$,
respectively. They have unique top pieces at zero and the required
positive sum. Finiteness of the new convolutions follows by regrouping
the infima in \eqref{eq:dualgap}, as below. Let $\delta$ be the maximum size of the two perturbations,
strictly smaller than all three available margins. Using
$B'\ge K_y\square G-b\beta_p-\delta$ gives
\[
 \inf_P\{L_x(P)+B'(-P)\}
 \ge \inf_P\{(L_x\square K_y)(P)+G(-P)\}-b\beta_p-\delta
 > a\beta_p .
\]
Similarly $A\ge K_x-a\beta_p-\delta$ gives
\[
 \inf_P\{L_y(P)+(G\square A)(-P)\}
 \ge \inf_P\{(K_x\square L_y)(P)+G(-P)\}-a\beta_p-\delta
 > b\beta_p .
\]
These inequalities first hold with extended infima, by regrouping
the three momenta with sum zero. The finite lower bounds rule out
$-\infty$ in the new convolutions. Thus the phases on $x$ tested by
$v$ and on $y$ tested by $\eta u$ meet \eqref{eq:dualgap}, with tap
profiles $B'$ and $G\square A$.

Here is why substituting in the weight alone is free. Translate
$u$ by $-S^a x$ everywhere and then translate back just in the taps.
At each pair of $u$ there is an $x$-tap with intercept at least
$a\beta_p$ larger. At a row a target coefficient of degree $d$
uses source degree $d+j$ with factor
$\binom{d+j}{j}(-x)^j S^{aj}$. The extra tap pays for the row loss
and at least $ja\beta_p/t$ more. At a tap the two source degrees are
$d-j,j$, giving the same surplus. Grouping by total extra power
$J$ uses source marker degree $k-aJ\ge0$, so only polynomially many
totals enter. All local binomial maps are integral. The inverse
substitutions use the opposite signs, giving equality by
Lemma~\ref{lem:sector}. The argument for $v$ uses $b$ and $y\eta$.
Thus the identity separates the phases while leaving
$\phase(-uv)$ independent of $S$ with $v_*\ge0$.

If just $x$ is certified, test it against $y\eta$. The equality
\[
 \inf_P((L_x\square K_y)(P)+G(-P))
 =\inf_P(L_x(P)+(K_y\square G)(-P))
\]
follows by minimizing over three momenta with sum zero. This proves
the one-sided step under the same finiteness conditions.

Induction terminates because each phase is removed, satisfies
the slope bound or is replaced by phases on proper subderivations.
All auxiliary systems are fixed before $t$ varies. Each substitution
uses fresh rows and leaves earlier corrected factors unchanged.
The marker $S$ occurs only in corrected factors, and all other
factors have $v_*\ge0$. By multiplicativity of the coefficient lattices, products and
tensor powers preserve \eqref{eq:Dphase}, and extracting row
coefficients preserves membership. Thus every final sector has
$v_*(\varpi^\ell A)\ge kK_p(1,p)^2=k/p$. Applying
\eqref{eq:markdom} and taking pressures now removes both charges.
Writing $A_{\cL}$ and $A_{\cH}$ for the sums of auxiliary dummy
and paired-row pressures, the final sector inequality gives
\[
 R_{\cL}(+)+A_{\cL}
 \ \le\ R_{\cH}(-)+A_{\cH}+O(t^{-1}\log(2+t)).
\]
The displayed error comes from the initial row exchange. The dummy
pressures agree exactly, and there are only finitely many pairs
of rows, so $A_{\cH}-A_{\cL}=O(t^{-1}\log(2+t))$ as well.
None of these error bounds depends on the admissible local evaluation.
This proves the theorem.
\end{proof}

\subsection{Envelopes of arbitrary masks}
Compare two families of arbitrary masks on the same initial integral
system of finite geometric pressure. Suppose their profiles are
negative at zero and the signals have taps at $(O,0)$. Write $E_z^\pm$
for their two envelopes on $z$ including zero, and $L_{z,j}$ for
the maximum of a given finite list of initial certificates at tag
$j$, omitting absent tags. Denote by $\mathcal N_Q$ the full pressure
less the dummy pressures of the added masks. Uniformly for fixed data,
\begin{align}
 \mathcal N_{\cL}(+)-\mathcal N_{\cH}(-)
 &\le \sum_z\int(E_z^+-B_z)_+\,d\nu_t+o_t(1),\label{eq:envelope}\\
 B_z&=\max\{E_z^-,\max_j\min(L_{z,j},E_z^-+j\beta_p)\}.\notag
\end{align}
Indeed let $f_z^+$ be the plus envelope before adjoining zero. For
each present tag form the profile
$\min(f_z^+,L_{z,j},E_z^-+j\beta_p)$, negative at zero. Write it
as a maximum of minima of affine functions by Lemma~\ref{lem:taps}.
In each minimum lower one piece attaining the minimum at zero by
$\epsilon$ and all others by $\epsilon/2$. Add these simple masks
to the minus family. Their combined envelope with that family
reaches $\min(E_z^+,B_z)-\epsilon$. More precisely, if $E_z^{\rm aug}$ is the resulting envelope,
\[
 (E_z^+-E_z^{\rm aug})_+
 \le (E_z^+-B_z)_+ +\epsilon\ind_{\{E_z^+>0\}} .
\]
Thus comparing the plus family
to the augmented one locally by Lemma~\ref{lem:envelope} costs at
most the integral in \eqref{eq:envelope} plus $O(\epsilon)$, since
positive support stays away from zero. On the augmented system use
Theorem~\ref{th:marked} with the minus family already present.
The lowered auxiliary profiles lie below $E_z^-$, hence cost only
their dummies geometrically. Lowering all the intercepts of a
simple dummy changes no score because its degrees balance.
Let $t\to\infty$ first and $\epsilon\downarrow0$ second.

\section{From spectral cuts to certificates}\label{sec:transfer}

The test quantifies over algebras with cuts. The pressure argument needs
a finite list of masks. We prove the transfer of \OAI, Theorem 10.1,
by splitting monomials on one arrangement of lines. The first-ghost
product identifies a pair of cells witnessing each failed tag.
Taking limits gives all the cuts and the product rule at once.

Work over $R=\Z_{(p)}$ with $m<p$.
In a fixed integral system with the label in $I$ held at $O$, permit
successive auxiliary masks on signals having a tap at $(O,0)$.
It suffices to use profiles $f_i$ negative at zero and charge
\[
             \sup_{t>0}\sum_i\int(f_i)_+\,d\nu_t .
\]
This bounds the normalized increase by Theorem~\ref{th:mask} with
the zero read. All profiles extend continuously to $\cM$ with values in
the extended line by finite maxima and minima of affine functions.
Compute convolutions on the plane before extending them.

\begin{theorem}[Transfer]\label{th:transfer}
Let $D_0\subset\cM$ be compact, $g:D_0\to(0,\infty)$ continuous,
$z\in R^I$ and $1\le n\le m$. At each $P\in D_0$ consider the algebras
of Section~\ref{sec:test} with just the spectral axioms and label
map. Replace the special initial conditions there by the following.
For every $x\in R^I$ and every initial certificate $L$ on $x$ at tag
$j$, the image of $\bar x$ passes tag $j$ at every $Q$ with $L(Q)>g(P)$.
Suppose these conditions force $\bar z$ to pass tag $n$ at $P$.
Then for every $\varepsilon>0$ finitely many auxiliary masks of total
charge at most $\varepsilon$ give $z$ one tag-$n$ certificate $L_z$
with $L_z>g$ on $D_0$.
\end{theorem}

\subsection{One splitting for all cuts}

\begin{proof}[Proof of Theorem~\ref{th:transfer}]
Suppose transfer fails at charge $\varepsilon$. Then $D_0\ne\varnothing$.
Fix $C>\max g$. Index finite constructions by
$\alpha=(\mathcal D,N)$, ordered by inclusion of nonempty finite
lists of affine cuts and increase of the positive integer $N$.
At index $\alpha$ move the intercept of each cut through $O$ by
$1/N$. Write the resulting forms as $L_i=u_i\cdot P+b_i$, $b_i\ne0$.

\smallhead{The finite splitting}
For each open cell $\sigma$ of this arrangement use its signs
$\sigma_i=\pm1$ on \emph{all} the forms. Write
\[
  f_\sigma=\max_i (C-M_i\sigma_i L_i),\qquad
  K_\sigma=\max(0,f_\sigma).
\]
Choose $M_i\in[M,2M]$ with $M_i|b_i|$ distinct and $>C$.
The mask has clause $f_\sigma$ for the central cell containing
$O$ and clause $K_\sigma$ for every other cell. At zero its
central clause is negative and each other clause has a unique
positive highest piece. The mask profile $f$ satisfies
\[
 f_+(P)\le\sum_i(C-M|L_i(P)|)_+,\qquad
 \int f_+\,d\nu_t\le\frac{4C^2}{M}\sum_i\frac{\|u_i\|}{b_i^2}.
\]
Indeed each finite $P$ lies in the closure of a cell agreeing with
all its nonzero signs. By \eqref{eq:measure} the projection to
$u_i\cdot P$ has density at most $\|u_i\|/x^2$ off zero, and each
triangle has area $C^2/M$ in $|x|\ge|b_i|/2$ for large $M$.

Start with the ring $R^I$ of label functions. In $N$ rounds form
a polynomial ring over it in the new private rows. In each round
split by this mask every label indicator times a monomial of degree
$\le N$ in the rows of earlier rounds, skipping those already split.
Each input has a tap at $(O,0)$ by induction, since every new row
has the zero piece among its available taps. The central remainder
also has this tap by subtraction. The number of masks is finite
and independent of $M$, so choose $M$ large enough that their
total charge is at most $\varepsilon$.

Choose $P_\alpha\in D_0$ where no tag-$n$ certificate on $z$ exceeds
$G_\alpha=g(P_\alpha)$. Otherwise a finite subcover and the maximum
rule would suffice. For $X=\iota(x)$ in the first-ghost summand of
the resulting polynomial ring define
\[
 S_{j,\alpha}(X)=\bigcap_{L}\{Q\in\cM:L(Q)\le G_\alpha\},
\]
over all tag-$j$ certificates on $x$. We use \eqref{eq:iota} over
$R$ since $m!$ is a unit. The failure sets are closed and nested.
Ordinary multiplication of series takes failure sets into the union,
and reciprocation preserves them. An empty failure set is equivalent
to a constant certificate $>G_\alpha$, by compactness, finite maxima
and lowering.

On the span of the split monomials extend the splitting linearly.
In series notation $X=\prod_\sigma X_\sigma$, with each cell signal
read by taps on $K_\sigma$. The sets $\{K_\sigma\le G_\alpha\}$ are
disjoint even at infinity, since every signed form is strictly
positive there with its cell sign. Thus
\begin{equation}\label{eq:strictcells}
 S_{j,\alpha}(X)=\coprod_\sigma S_{j,\alpha}(X_\sigma),\qquad
 S_{j,\alpha}(X_\sigma)\subseteq\{K_\sigma\le G_\alpha\}.
\end{equation}
For the reverse inclusion in the equality, divide $X$ by the
product of the other pieces. Any subproduct therefore selects
exactly its own cells.

\smallhead{Passing to the limit}
Take an ultrafilter $\mathcal U$ containing all tails and put
$P=\lim_{\mathcal U}P_\alpha\in D_0$. Use families $X=(X_\alpha)$
whose underlying polynomials have bounded degree and involve only
rows from a bounded number of initial rounds, the bounds depending
on $X$. They form an algebra with ordinary product as addition and
$\star$ as multiplication. Each such family is in the split span
eventually. Define the two maps for a fixed cut on each basis
monomial. Use its two subproducts on the two sides if the cut
and splitting are available, and identity and zero otherwise.
Extend linearly. This increases the required round bound by at most one.

Define the closed sets
\[
 S_j(X)=\bigcap_{A\in\mathcal U}\overline{
                \bigcup_{\alpha\in A} S_{j,\alpha}(X_\alpha)} .
\]
Equivalently $Q\in S_j(X)$ if for every neighborhood $V$ of
$Q$ one has $\{\alpha:S_{j,\alpha}(X_\alpha)\cap V\ne\varnothing\}
\in\mathcal U$. Hence nesting, the
union bound for sums and invariance under negation persist. By
\eqref{eq:strictcells} the cut maps shrink every set to the
corresponding closed side, since the translations tend to zero.
For an initial certificate $L$ one has $S_j(\iota(x))\subseteq
\{L\le g(P)\}$ by continuity, while $P\in S_n(\iota(z))$.

\smallhead{The product witnesses}
Fix $Q\in S_r(X\star Y)$. Approach $Q$ by points
$Q_\alpha\in S_{r,\alpha}(X_\alpha\star Y_\alpha)$ along a net
eventually in every member of $\mathcal U$. To construct it direct
pairs of a member of $\mathcal U$ and a neighborhood of $Q$ by
reverse inclusion and choose one incidence in each pair.
In each sufficiently late system omit the index $\alpha$ on
the factors. Distributivity gives
\[
           X\star Y=\prod_{\sigma,\tau}(X_\sigma\star Y_\tau).
\]
Some pair fails tag $r$ at $Q_\alpha$. Let $a,b$ be the highest
tags with empty failure set for the two pieces, starting at zero.
Both are $<r$, by the one-sided product rule with the other
piece's zero read. Unless both cells are central, $a+b<r$.
Indeed if $a+b\ge r$ choose positive tags at most $a,b$ summing to
$r$ and constant certificates above $G_\alpha$. Put the noncentral
piece first in \eqref{eq:twoside}. All three terms exceed $G_\alpha$
since the reads are nonnegative and the first exceeds $G_\alpha$
at zero.

The pair has an actual read on $K_\sigma\square K_\tau$. Its
failure yields a splitting $Q_\alpha=U_\alpha+V_\alpha$ with
$K_\sigma(U_\alpha),K_\tau(V_\alpha)\le G_\alpha$. Indeed minimize
the convolution at finite points approaching $Q_\alpha$ and take
a convergent subnet of minimizers in $\cM^2$. Both costs are
nonnegative. By \eqref{eq:strictcells} the same two cells contain
points of $S_{a+1,\alpha}(X)$ and $S_{b+1,\alpha}(Y)$ respectively.

Pass to a subnet where $a,b$ are fixed and either both cells are
always central or at least one is always noncentral. By compactness
we may assume both summands and both failure points converge. The limits
of points in the same cell coincide. Otherwise some linear
coordinate at a finite nonzero threshold separates them strictly,
and this cut is present unchanged eventually. For the same reason
points in the central cells can converge only to $O$. Thus $Q=U+V$ in the closed
relation with
\[
   U\in S_{a+1}(X),\qquad V\in S_{b+1}(Y),\qquad
   a+b<r\quad\text{or}\quad U=V=O .
\]
In the latter case $\max(a,b)<r$. If $a+b<r$, use $i=a+1$ and nestedness in the product rule
of Section~\ref{sec:test}. Otherwise $U=V=O$ gives its exceptional
term. Thus the product rule holds.

\smallhead{The quotient}
It follows that $\{X:S_m(X)=\varnothing\}$ is an eñe ideal stable
under all cuts. Nestedness and the union bound in both directions
make every set well defined on the quotient. Multiples of $p$ have
all certificates, so this is an $\F_p$-algebra with its map from
$\F_p^I$. Nonzero scalars preserve the sets by repeated addition
and inversion. The unit has last spectrum contained in $\{O\}$
since constants have taps everywhere with intercept zero. Thus
all test axioms and initial conditions hold at $P$, contradicting
the failure of $z$ there.
\end{proof}
For several requests divide the charge among them and concatenate
the masks using fresh rows. All supporting taps persist.

\section{The arithmetic upper bound}\label{sec:upper}
We apply \eqref{eq:wittadelic} to one integer sector. The point
is to cancel the log width of each output against the corresponding
part of its prime sum. At fixed $X$ all families are finite and
fixed before $t\to\infty$. We can therefore take a separate
$\limsup$ for each increment of pressure, after subtracting its
dummy pressures.

\subsection{The logarithmic direction and its degree}
On the half-plane $s>0$ write $P=(s,r)$, $z=\log s$, $u=r/s$.
The change of variables in \eqref{eq:measure} gives
\[
  \dd\Lambda=\frac{\dd s\dd u}{2s^2(1+u^2)^{3/2}},\qquad
  s\dd\Lambda=\dd z\dd\eta(u),\qquad
  \dd\eta(u)=\frac{\dd u}{2(1+u^2)^{3/2}},\qquad
  \eta(\R)=1 .
\]
For a profile $F(P)=s\,a(z,u)$ the backward Frobenius read
$F(pP)/p$ translates $a$ by $\log p$. The prime contribution on a horizontal band $L$ at $z$ is
therefore the degree of a translated family of vertical divisors,
\[
     \deg\Big(\sum_{p:\ z+\log p\in\log L}\Delta_p\Big)
            =\nu_F^{(1)}(-z+\log L)=S(X,Xe^z;L).
\]
The dual operation $pF(P/p)$ translates by $-\log p$. At the
digit prime this gives a circle of circumference $\log q$.
For example the width budget of a low copy is
\[
 (\log q)\int (v_i s-h_{K_i})_+\dd\mu
  =\int_{\R/\log q\,\Z}\int_\R
        (v_i-h_{K_i}(1,u))_+\dd\eta(u)\dd z .
\]
Here the angular identity follows from $s(\theta)\dd\mu(\theta)
=\dd\eta(u)$ on the positive semicircle. The left side is that
copy's term in $B_{\rm low}$.

\subsection{Activation of an eñe coefficient}
A sensor on an integer label $z$ is a mask with profile $W=\min(f,g)$
of positive peak. The convex piecewise affine clauses $f,g$ have
strictly positive and strictly negative slopes respectively,
$f(0)<0<g(0)$, and $g$ has a unique highest piece $g_0$ at zero.
Use a row $Y$ at $g_0$, taps of $z+Y$ on $f$ and taps of $Y$ on
the other pieces of $g$. Its dummy pressure is
$\int(\max(f,g)-g_0)\,d\nu_t$.

Choose a nonzero sector $A_t$ in $N_t$ copies within $o_t(1)$ of
the geometric pressure. For each sensor let $k$ be its total tap
degree less its row degree and $D_f$ its degree on $f$, both divided
by $tN_t$. In a single copy
\[
 [Y^e](z+Y)^aY^b=\binom{a}{a+b-e}z^{a+b-e}
\]
when $0\le a+b-e\le a$, and is zero otherwise. Thus $0\le k\le D_f$.
Write bars for subsequential limits of all scaled degrees. They
are bounded independently of the other sensors. Indeed, raising
$f$ by $\epsilon>0$ gains $\epsilon D_f$ on the sector. By
Lemma~\ref{lem:envelope} and the dummy formula the full pressure
gains at most the integral of the change in
$\max(0,\min(f,g))+\max(f,g)$. This change is at most $\epsilon$
and vanishes on $s\le b$ if $b>0$ and $f(b)+\epsilon<\min(0,g(b))$.
Hence $\bar D_f\le 1/b$ by \eqref{eq:measure}. Raising the non-row
pieces of $g$ likewise gives a bound since $g_0$ is strictly highest
near zero. The row degree is at most the total tap degree.

\smallhead{One dilation at infinity}
Give each sensor its own $R\ge0$. For $A=tN_tD_f$, $K=tN_tk$,
the absolute value contributed to an entry is at most the
coefficient of $Z^K$ in $F=(1+e^{h_z}Z)^A$, by multiplication
over the copies. The eñe dilation cancels the log width exactly,
\[
 \tte{e^{-h_z-R}}\star F=(1+e^{-R}Z)^A .
\]
The left coefficient is $e^{-(h_z+R)K}[Z^K]F$. All coefficients
on the right are nonnegative, so evaluation at $Z=1$ gives
\begin{equation}\label{eq:activation}
 \limsup\frac{\log\|A_t\|_{\rm E}}{tN_t}
 \le \sum_{\rm all}\left((h_z+R)\bar k+\bar D_f\log(1+e^{-R})\right)
\end{equation}
along the chosen subsequence. Indeed an entry has a single label
and degree list in each copy. Each degree leg of total $d=O(tN_t)$
has at most $\binom{N_t+d}{N_t}\le[e(1+d/N_t)]^{N_t}$ indices.
The finite label legs contribute $\exp(O(N_t))$ choices. Thus
passing to the Euclidean norm costs $o(tN_t)$ in the logarithm.

\begin{proposition}[Activation on an interval]\label{prop:act}
Add a finite group of sensors on outputs of common log width $h$.
Each new sensor is a tent
\[
 W(s)=a s-C|s-S|,\qquad C>a>0,
\]
with $\{W\ge0\}$ in the interior of a closed interval
$J_W\subset(S/2,2S)$. Suppose every point of $J_W$ has a closed
neighborhood on which the earlier system supplies certificates on
that output, one tag $n(p)\le m$ per prime in a finite list of
$p>m$, with
\[
 \deg\Big(\sum_p n(p)\Delta_p\Big)=
    \sum_p n(p)\lambda_p\ge h+r,\qquad r>0 .
\]
The profiles must exceed $W$ by a fixed positive margin over the
neighborhood in $\cM$. Auxiliary masks may have arbitrarily small
total charge as in Theorem~\ref{th:transfer}.

Let $U$ bound the earlier sensors' contribution to \eqref{eq:activation}
even in the presence of further sensors. If $B$ is the upper limit
of the normalized geometric increment and $P_*=\max_{\rm new} aS$, then
\begin{equation}\label{eq:activation2}
             B\le \frac{2P_*}{r}
                   \left(U+e^{-r/2}\sum_{\rm new}\frac2S\right).
\end{equation}
\end{proposition}

\begin{proof}
\smallhead{Localizing the certificates}
On each $J_W$ take a finite mesh so fine that the one or two
intervals meeting any node $s_i$ lie in a single certificate
neighborhood. This is possible by compactness. Use the continuous
piecewise linear functions $\phi_i$ equal to one at their own node
and zero at the other nodes, extended constantly beyond the endpoints.
They are nonnegative and sum to one on the line. Attach the chosen
tags $n_i(p)$ to each node, using zeros off its list.

Add to \emph{both} affine clauses of each tent the same function
\[
        \tau\sum_i |s-s_i|+\sum_i x_i\phi_i(s) .
\]
Take $\tau>0$ small, then $x$ in a sufficiently small ball about zero
for the whole group. The positive slope jumps $2\tau$ ensure that
both clauses remain convex. The slope signs, strict margins,
$f(S/2)<0$ and confinement of the nonnegative locus to $J_W$
persist. Thus these are sensors and $\bar D_f\le 2/S$.
Write $B(x)$ for their upper limit of normalized increments.
Lemma~\ref{lem:envelope} makes it nondecreasing and locally Lipschitz
in $x$, since the positive supports stay in fixed compact intervals
away from zero. The same estimate gives $B(x)\to B$ as $\tau,x\to0$.

\smallhead{The active degree on the mesh}
Maximize $B(x)-L\|x\|^2$ on the closed ball, with $L$ large enough
to place the maximum in its interior. All $x_i\ge0$ by monotonicity.
Use an index $i$ for a node together with its sensor, writing
$i\in W$ when it belongs to that sensor. Put mass $m_i=2Lx_i$
at each node and write $\mu_W=\sum_{i\in W}m_i\delta_{s_i}$.
For any nodal vector $v$ and sufficiently small signed $u$,
\begin{equation}\label{eq:uppernodal}
 B(x+uv)-B(x)\le u\sum_i m_i v_i+Lu^2\|v\|^2 .
\end{equation}
At this $x$ take a subsequence realizing $B(x)$ and near-optimal
sectors with convergent scaled degrees as above. Translating one
sensor by $u$ preserves its dummy pressure by degree balance and
adds $uk$ to the sector rate. Use the same sectors for comparison
at the translated parameters. In \eqref{eq:uppernodal} put $v_i=1$
on this sensor and zero elsewhere. The left side is at least
$u\bar k$ by the choice of subsequence. Both signs of $u$ give
\[
                  \bar k_W=\mu_W(J_W).
\]
Thus the masses count precisely the powers left after removing
private row degrees. For $k_*=\sum_{\rm new}\bar k_W$ and $P_x$
the largest perturbed peak we get
\begin{equation}\label{eq:Bpeak}
       B(x)\le P_x k_*,\qquad k_*=2L\sum_i x_i .
\end{equation}
Indeed lower each new sensor by its own peak. The zero read makes
the increment zero by Theorem~\ref{th:mask}. The order of the
clauses at zero is unchanged. The same sectors lose at most
$P_x k_*$ in the limit.

These masses also have a geometric bound. For sensors on one
output let $v_W$ interpolate nonnegative nodal values $v_i$.
Decrease their parameters simultaneously by $\epsilon v$ and
use \eqref{eq:uppernodal} with $u=-\epsilon$. The lost line length
in Lemma~\ref{lem:envelope} is at most $\epsilon$ times the largest
interpolant among sensors whose intervals contain $s$. Indeed only
a positive winning profile can cause a loss. The projection in
\eqref{eq:measure} and $\epsilon\downarrow0$ give
\[
 \sum_W\int v_W\,d\mu_W
     \le\int_{\cup J_W}\max_{W:s\in J_W} v_W(s)\frac{\dd s}{s^2}.
\]
In particular, on refining the meshes and shrinking the
perturbations, any weak limits have sum bounded by $\dd s/s^2$
on a common output. Test the interpolants of one continuous
nonnegative function on the intervals to see this. We use the
finite measures themselves, since the permissible tags can already
be chosen at their nodes.

\smallhead{Summing the savings}
At node $i$ put $D_i=\sum_p n_i(p)\Delta_p$. For a prime
on the combined list let $d_i(p)=n_i(p)\lambda_p$.
The degree paired with the active powers is
\begin{equation}\label{eq:activeincidence}
 \sum_i m_i\deg D_i
 =\sum_p(\log p)K_p(1,p)^2\sum_i m_i n_i(p)
 \ge (h+r)k_* .
\end{equation}
We show that this pairing is bounded by the height of the chosen
integer sector. The local cost identity \eqref{eq:local-prime-cost} and
$\beta_p=c\lambda_p$ in \eqref{charge} allow exactly these
displacements.
Compare the original parameters $x$ with $x-cd(p)$ for small $c>0$.
At any point where an envelope drops, take an original winning
sensor $W$. The drop is at most
\[
       c\sum_{i\in W} d_i(p)\phi_i(s)
       \le c\max_{i\in W:\,\phi_i(s)>0}d_i(p)
\]
on this sensor. A maximizing node supplies a certificate there,
above its perturbed profile. Thus the integral in \eqref{eq:envelope}
is zero for $\lambda=c/t$.

Write $B_t(x)$ for the normalized geometric increment before the
upper limit. Uniformly in the admissible local evaluations,
\[
 \frac{\cH(A_t)-\cL(A_t)}{N_t}
 \ge R_{\cH}(x)-R_{\cL}(x)-o_t(1)
 \ge B_t(x)-B_t(x-cd(p))-\epsilon-o_t(1).
\]
The first inequality uses the identical sector scores. For the
second, put auxiliary masks of charge at most $\epsilon$ on the
earlier system before comparing. Their normalized cost on the
local side is nonnegative, and on the displaced geometric side it
is at most $\epsilon$, since their zero reads persist. The dummies
at $x$ agree locally and geometrically and the earlier geometric
pressure cancels. No auxiliary row enters $A_t$.

Take the infimum of the savings at each prime and sum. The first
ghost of \eqref{eq:wittadelic} bounds this sum by
$c\log\|A_t\|_{\rm E}/(tN_t)$. Use $R=r/2$ for the new sensors in
\eqref{eq:activation}. Pass along the chosen subsequence and let
$\epsilon\downarrow0$. At the displaced parameters the full
$\limsup$ dominates the subsequential one, so
\[
 \sum_p\frac{B(x)-B(x-cd(p))}{c}
 \le U+(h+r/2)k_*+e^{-r/2}\sum_{\rm new}\frac2S .
\]
By \eqref{eq:uppernodal} the left side is at least
$\sum_i m_i\deg D_i-cL\sum_p\|d(p)\|^2$. Send $c\downarrow0$ at
this fixed mesh. Substituting \eqref{eq:activeincidence} cancels
$hk_*$, leaving
\[
              \frac r2 k_*\le U+e^{-r/2}\sum_{\rm new}\frac2S .
\]
Use the first bound of \eqref{eq:Bpeak}. Let the ball shrink and $\tau\downarrow0$.
Since $P_x\to P_*$, this proves \eqref{eq:activation2}.
\end{proof}

\subsection{From the prime surplus to exact copies}
We give the scale argument because a local surplus alone does not give a
bound for \eqref{eq:excess}.

\smallhead{Low signals}
Set $\eta=\exp(-(\log m)^{C_0})$ with $C_0$ larger than all the exponents
in the size bounds and larger than one. Cover $S_i$ by logarithmic balls
of radius $\rho=\eta^3$ centered in $S_i$. Subdividing each
logarithmic interval gives $O(J_i+\rho^{-1}\log q)$ centers if
$J_i$ is the number of intervals. At each center $a$ use
\[
 W_a(s)=(1+\eta)v_i s-(v_i/\eta)|s-a|.
\]
Their maximum dominates $v_i s$ within log distance $\rho$ of $S_i$,
is positive only within $O(\eta)$ of it, and is bounded above there by
$(1+\eta)v_i s$. Indeed $|1-a/s|\le e^{2\rho}-1<\eta^2$ in the first
claim for some $a$, whereas positivity implies
$|1-a/s|<\eta(1+\eta)$. The existing read is $h_{K_i}$ since each
vertex holds the integer value and supplies a tap of intercept zero. For a nonnegative
homogeneous integrand $U_0$ of degree one vanishing on $s\le0$, polar
coordinates give
\[
 \int_{\{s\in S_i\}} U_0\,d\Lambda
       =|S_i|_{\log}\int U_0\,d\mu .
\]
Consequently the normalized increment is bounded by
\[
 \sum_i\int\left(\max_a W_a(s)-h_{K_i}(P)\right)_+\dd\Lambda(P)
       \le B_{\rm low}+o(n).
\]
Here we used Lemma~\ref{lem:envelope} relative to $h_{K_i}$ and
$\nu_t\le\Lambda$. The slope increase and thickening of $S_i$
cost $O(\eta v_i(\log q+J_i))$ per signal since $\int s_+\dd\mu=1$.
These errors sum to $o(n)$ by the size conditions and choice of $C_0$.

Raise all intercepts for $x_i$ together. Their total activation satisfies
\[
 \sum_{W\ {\rm on}\ x_i}\bar k_W\le
 \frac{2}{s_i}\int_{\{s>0,\,2v_i s\ge h_{K_i}\}}s\,d\mu .
\]
Indeed a sufficiently small common increase $\epsilon>0$ leaves
the dummies unchanged. It increases the envelope over $h_{K_i}$ by
at most $\epsilon$ and only where $s\ge s_i/2$ and $2v_i s\ge h_{K_i}$.
The bound follows by comparing the chosen sector, integrating
the indicator against $\Lambda$ and dividing by $\epsilon$.
On a ray with $s(\theta)>0$ the radial integral is
$\int_{s_i/(2s(\theta))}^\infty \dd r/r^2=2s(\theta)/s_i$. With \eqref{eq:angular} the sum of $(1+h_i)\bar k$ is at
most $2nm^{2+50\xi}$. In \eqref{eq:activation} take $R$ a sufficiently
large fixed power of $\log m$ and use $\log(1+e^{-R})\le e^{-R}$.
The sum of $\bar D_f$ is at most $n$ times a quasi-polynomial
by the number of centers and $\bar D_f\le2/s_i$. Thus one can take
\begin{equation}\label{eq:Ulow}
 U_{\rm low}\le nm^{2+60\xi},
\end{equation}
also in the presence of later sensors.

\smallhead{Transferring the test}
Fix $p\ge X/m^{5\xi}$. Call $\sigma>0$ eligible if $p\sigma$ is within logarithmic distance
$\rho$ of $L^\circ$. On a compact set of such coordinates the tag test
implies a certificate on $y$ of tag $m$ strictly above $3s/4$.
Indeed at a target $\sigma$ rescale every momentum by $1/\sigma$ and
choose $l\in L^\circ$ with $|\log(p\sigma/l)|\le\rho$. This rescaling preserves cuts and the closed addition
relation. A held residue function lifts to an integer function
held on the same vertices, by taking a fixed representative for
each value. Its support-function read supplies all tags, and scales
homogeneously. Fermat's congruence $x_i^p\equiv x_i\bmod p$ and
the Frobenius certificate rule give $x_i$ the first-tag profile
$\max_a W_a(ps)/p$. Where $ls/\sigma\in S_i$ we have
$ps=(p\sigma/l)(ls/\sigma)$, so this profile is at least $v_i s$.
Thus the initial implications at gap $3\sigma/4$ give \eqref{eq:target}.
Theorem~\ref{th:transfer} supplies simultaneous finite certificates with
arbitrarily small cost. This is \OAI, Lemma 12.2.

\smallhead{Successive depths}
Fix $0<r_0<\log 2$ below one quarter of the uniform lower bound
on logarithmic lengths of components of $H$. A batch at scale $S$
uses one tent on each $y$,
\[
 W(s)=a s-C|s-S|,\qquad J_W=[Se^{-r_0},Se^{r_0}].
\]
Choose $C$ large enough that for every $1/16\le a\le1/2$ the
set $\{W\ge0\}$ lies in the interior of $J_W$. Fix
$0<c<\min(r_0/2,1/(32C))$. At step $j\ge0$ use
\[
 a_j=\tfrac14+2^{-j}/4,\qquad \rho_j=c2^{-j},\qquad
 B_j=4^j b_{\rm init}.
\]
We construct $B_j$ disjoint cores $|\log(s/S)|\le\rho_j$.
On such a core the tent of slope parameter $a_j$ satisfies
\[
 W(s)/s\ \ge\ a_j-2C\rho_j\ >\ a_{j+1},
\]
since $|1-S/s|\le2\rho_j$ and $a_j-a_{j+1}=2^{-j}/8$.

\smallhead{The first group}
Use the logarithmic centers of $b_{\rm init}$ consecutive components
of $X^{-1}H$. There are enough by \eqref{eq:surplus}. Their largest
to smallest ratio is at most $\exp(O(b_{\rm init}))$, by the upper
bounds on lengths and gaps. Add these batches as one group. For
$s\in J_W$, the primes with $ps\in L^\circ$ satisfy
$p\ge X/m^{2\xi}$ and remain eligible on a closed neighborhood.
The transferred profile exceeds $3s/4$ whereas $W(s)\le s/2$.
Thus the prime divisor of certificates has degree at least
\[
 mS(X,Xs;L^\circ)\ \ge\ m\log q+\mathfrak b .
\]
By \eqref{eq:heights} we can take $r=\mathfrak b/2$
in Proposition~\ref{prop:act}. We have
\[
 P_*\le m^\xi/X,\qquad
 P_*\sum_{\rm new}S^{-1}\le nb_{\rm init}\exp(O(b_{\rm init})).
\]
Equations \eqref{eq:activation2} and \eqref{eq:Ulow} give a joint increment
\[
 O\left(\frac{n}{\mathfrak b}
    \left(\frac{m^{2+61\xi}}{X}
     +b_{\rm init}\exp\big(O(b_{\rm init})-\mathfrak b/4\big)\right)
     \right)=o(n).
\]
Here $(2+61\xi)(1/2-\delta)<1$. This is where the square-root
scale enters the arithmetic argument.

\smallhead{Passing to smaller scales}
Suppose the $B_j$ cores have been fixed. Put
$r_j'=c2^j b_{\rm init}/4$. For each new batch take $S$ sufficiently
small, with $X$ and all earlier data fixed. The following two sets of
primes supply certificates throughout $J_W$ for any new parameter
$a\le a_{j+1}$ in the indicated range.
\begin{itemize}
\item For $ps\in L^\circ$ the test gives $m$ tags, with limiting
sum $m|L^\circ|_{\log}\ge m\log q-m^{-2}$.
\item For $ps$ in one of the $B_j$ cores of half radius, the earlier
read and $y^p\equiv y\bmod p$ give tag one on $W_{\rm old}(ps)/p$.
It exceeds $W(s)$ by the strict bound on the old core. The half-radius
cores have total logarithmic length $B_j\rho_j=c2^j b_{\rm init}$.
\end{itemize}
All earlier cores lie below $\min L^\circ$, so the ranges are disjoint.
The first certificate persists on a closed neighborhood by eligibility.
The second does so by the spare half radius. Both have a strictly
positive margin at fixed scale. By \eqref{eq:fixedscale} all sufficiently
small $s$ give at least half the second limiting sum and at least
$m\log q-1$ from the first range. Take $S$ small enough also to put
all primes above the test cutoff. The bounds hold simultaneously for
$s\in J_W$. Thus $r=r_j'$ is admissible in Proposition~\ref{prop:act}
by \eqref{eq:heights}, as $r_j'\ge c b_{\rm init}/4$.

The bound $U$ for the earlier contribution is independent of the new
scale by the degree estimates with $R=0$ on previous output sensors
and by \eqref{eq:Ulow} on low sensors. We may therefore make the
new interval disjoint from all earlier ones and impose
$SU\le ne^{-r_j'/2}$. The increment for this batch is
$O(ne^{-r_j'/2}/r_j')$ by \eqref{eq:activation2}, with an absolute
constant. If $r_j'<100\log m$, create $B_{j+1}$ batches of parameter
$a_{j+1}$ in succession. The total additional cost up to the stopping
step is bounded by
\[
 O\left(n\sum_{j\ge0}4^{j+1}b_{\rm init}
                   \exp(-c2^j b_{\rm init}/8)\right)=o(n).
\]
Indeed the ratio of successive summands is at most
$4\exp(-c b_{\rm init}/8)$. At fixed $X$ we use only a finite
initial segment. No uniformity of the prime limit in earlier
intervals or in the margins of the tents is required.

\smallhead{The last depth}
At the first $j$ with $r_j'\ge100\log m$ use the same two ranges
for new batches with $a=1/16$. Choose a fixed $r_1>0$ so small
that on $|\log(s/S)|\le r_1$ one has $W(s)>0.8s/16$.
Choose an auxiliary prime $\ell$ so that
\begin{equation}\label{eq:ell}
                  3q^{6m}<\ell<6q^{6m}.
\end{equation}
Its existence for large $m$ follows from \eqref{eq:fixedscale}
with $s=q^{-6m}$ and the fixed open interval $(3,6)$.
Cover the circle of length $\log\ell$ by $O_q(m)$ of these last cores.
Shift each logarithmic center arbitrarily far left by an integer
multiple of $\log\ell$ to meet all preceding bounds on its scale.
The total increment is $O_q(nm\,m^{-50})=o(n)$. Only these last
batches enter the interpolation below.

\smallhead{Recovering exact integers}
In $\F_\ell$ the identity $\tte z^{\star\ell}=\tte z$ dilates a read $f$
to $\ell f(P/\ell)$. A read reaching $vs$ on a compact set of positive
horizontal coordinates covering modulo $\ell^\Z$ consequently allows a
copy at $vD$ with pressure cost $O(1/t)$ by Lemma~\ref{lem:frobread}. The last
step uses powers $0,\ldots,\ell-1$ and interpolation.

For $V=D/100$ put
\[
 \mathcal Z=[-q^{6m},q^{6m}]\cap\Z,\qquad
 \mathcal Z'=[-q^{6m}-q^{5m},q^{6m}+q^{5m}]\cap\Z .
\]
Give a fresh independent label $z\in\mathcal Z$ the masks from the last depth
with the additional clause $V\cdot P$. On each core the first
two clauses both exceed $0.8s/16>s/100$, so the resulting profile
is exactly $V\cdot P$ there.
Reduction modulo $\ell$ is injective on $\mathcal Z$ by \eqref{eq:ell}.
For the comparison, take the three clauses $f,g,V\cdot P$
with the input in $f$ and private rows in the other two clauses.
The unique lowest clause at zero is $f$. After reducing, the
extra copy at $V$ costs $O(1/t)$ by Lemma~\ref{lem:frobread}.
In its presence the normalized increment of all masks is nonnegative,
by Theorem~\ref{th:mask}. The copy by itself costs
$|V|\log|\mathcal Z|$. Apply Lemma~\ref{lem:reduction} sectorwise
and cancel the identical dummy pressures, whose coordinate and sum
forms preserve all bases. Thus the original normalized geometric
pressure is at least $|V|\log|\mathcal Z|-o_t(1)$.

By \eqref{eq:heights}, $|y|\le q^{2m}$ for large $m$. Fix one output $y$
with $M\le2q^{2m}+1$ possible values. Take $B_*=m^3$ copies
and share one index $c=1,\ldots,B_*M+1$ at $O,V$ and all relevant
row and tap points. They lie on a bounded segment, so this costs $O_q(m)$
once. Give each copy an independent wire $z'\in\mathcal Z'$. Since
$(B_*M+1)q^{2m}\le q^{5m}$ for large $m$, every $z+cy$ belongs to
$\mathcal Z'$. The three-clause masks on $z'-cy$ cost only their dummy
pressures by the identity
\[
                   z'-cy=-c(y+Y)+cY+z'.
\]
Here $Y$ is the private row of the corresponding existing sensor
on $y$. Its two signals $y+Y$ and $Y$ have taps on $f,g$.
The classical index $c$ is held at every such tap point and at
the row, so multiplication by $c$ preserves these tap profiles.
The wire supplies the third read $V\cdot P$ on $z'$.
Use the maximum of this decomposition read with the zero read
of $z'-cy$ at $O$. The mask has negative value
at zero.

At $O$ restrict to $z'=z+cy$ and relabel by $z$. This map is
local since $O$ has $c$ and the full original label. Send every
index $c$ outside $V$ to the scalar $1$ only after this restriction.
The new mask inputs now equal $z$ and the original taps and
weights are independent of $c$. At $V$ set $v(u)=(1,u,\ldots,u^{M-1})$. Choose the Lagrange
weights $a_c$ for evaluation at zero from the distinct nodes $1/c$,
$1\le c\le B_*M+1$. Use the single local map
\[
     (c,z'_1,\ldots,z'_{B_*})\longmapsto
           a_c\bigotimes_{j=1}^{B_*} v(z'_j/c)
\]
on basis labels. Summing over $c$ evaluates the vector polynomial
$\bigotimes_j v(y_j+r z_j)$ at $r=0$, since its degree is at most
$B_*(M-1)$. Its coordinates are first ghosts of the eñe products
$\bigs_j\tte{y_j+r z_j}^{\star e_j}$, $0\le e_j<M$.
Thus one set of weights recovers all powers together. Vandermonde
inversion on the possible values of each $y_j$ gives the exact label.
The independent system on $z$ has been recovered as well. Write $R,R'$
for the pressures without and with the output leg, and $C,C_{\rm dum}$
for the independent system and its dummies. Additivity gives
\[
 B_*(R'+C)\le B_*(R+|V|\log|\mathcal Z'|+C_{\rm dum})+O_q(m).
\]
Subtracting the lower bound for $C-C_{\rm dum}$ and dividing by $B_*$
bounds the limiting cost per output by
\[
 |V|\log(|\mathcal Z'|/|\mathcal Z|)+O_q(m/B_*)
       =O_q(q^{-m}+m^{-2}).
\]
This is the interpolation of \OAI, Section 12.3, written in first ghosts.

All these local changes in the interpolation act in every sector
with unchanged degree indices. Thus the comparison is of pressures,
by Lemma~\ref{lem:sector}, and remains valid after other exact
outputs have been appended. Summing over the $n$ outputs loses $o(n)$.

Only now reduce coefficients modulo $q$. At this point the new output
legs are exact. Extract the low residues with the prime-field read lemma
at $q$ using $S_i$, and delete all masks. Their normalized increments
are nonnegative. In detail let $R_t^{\rm ex}$ denote the
characteristic-zero pressure with sensors and exact outputs and
let $C_{t,{\rm dum}}$ be the sum of all sensor dummy pressures.
The reduction inequality on each sector, equality of the dummies
and the finite list of Frobenius reads give
\[
 \cJ(T^+)\ \le\ R_t^{\rm ex}-C_{t,{\rm dum}}+O_X(1/t).
\]
The constant may depend on all data at this $X$. Take the upper
limit as $t\to\infty$ and bound it by the sum of the finitely many
upper limits at this $X$. The low sensors, the successive depths
and the exact output interpolation give for every
admissible family
\begin{equation}\label{eq:upper}
 \cJ(T^+)\le\cH(T)+B_{\rm low}+o(n),
 \qquad \limsup_{X\to\infty} e(T)\le0.
\end{equation}

\addtocontents{toc}{\protect\tocgroup{The digit construction and the lower bound}}
\section{Finite reads in the typical summand}\label{sec:finite}
We turn to the opposite estimate. It needs only the band geometry and
the large fixed prime $q$. Put $G_e=\Z/q^e\Z$. Throughout this section
the label at $O$ may also control arbitrary extra tensor factors.
A finite read of $x\in G_e$ with profile $F=\min_i h_{K_i}$, $O\in K_i$,
sums over all tuples of shares $\sum u_i=x$, recording the full tuple at
$O$ and $u_i$ on $K_i$. By Proposition~\ref{prop:digits} the exact
constraint is an ordinary series product
\[
             \prod_i\Phi_e(u_i)=\Phi_e(x).
\]
Changing to these series is a local permutation of basis labels. In
particular it preserves the value of the tensor functional.

\subsection{The geometry of a finite read}\label{sec:finitegeometry}
The labels just used are the points fixed by Frobenius in a tower
of smooth affine groups. To see the tower over $\F_q$, let $R$ be
any $\F_q$-algebra and write
\[
 W_e(R)=\{U\in\W(R)\bmod Z^{q^e}: E\star U=U\},
 \qquad U=\prod_{i=0}^{e-1} E(x_i Z^{q^i}).
\]
Here the second formula gives coordinates $(x_i)$ on the first
functor. This is the typical Witt group in the reciprocal convention
(cf.\ \cite[Proposition 1.10]{Hess}). Indeed, lift each indeterminate
$x_i$ to characteristic zero. All the ghosts of the factor outside
powers of $q$ vanish, so it is fixed by the idempotent. Conversely,
if the first term after $1$ in a fixed series is $aZ^n$, comparison
by \eqref{eq:ene} gives $a=a\,\g n E$ over every $R$. Hence $n$
is a power of $q$. Dividing successively by the factors in the
display gives polynomial inverse coordinates. In particular
$c_i(U)=[Z^{q^i}]U$ is $-x_i$ plus a polynomial in the preceding
coordinates.

Write $V U=U(Z^q)$ and let $\sigma$ raise coefficients to the
$q$th power. In the additive notation for ordinary product we have
$[q]=V\sigma$ with the appropriate truncations. The equations
$x_i^q=x_i$ define a finite étale constant subgroup, since each
polynomial splits into distinct linear factors over $\F_q$.
Proposition~\ref{prop:digits} identifies it with $G_e$.
A read of $x$ on $d$ sets is the fibre above $x$ of addition
$G_e^d\to G_e$, a torsor under $G_e^{d-1}$. A known decomposition
of $x$ supplies a section and translates the fibre to that of zero.

Dilation $\delta_s  U=U(sZ)$ has weight $q^i$ on $x_i$ and $c_i$.
Write $\mathbb G_a(d)$ for the additive line with weight $d$.
Truncation gives the equivariant extension
\[
 0\longrightarrow\mathbb G_a(q^j)
   \longrightarrow W_{j+1}\longrightarrow W_j\longrightarrow0
 \qquad(j\ge1)
\]
where the kernel coordinate $z$ represents $E(zZ^{q^j})$.
For the section $s_j$ adjoining a final zero coordinate the
defect $s_j(u)+s_j(v)-s_j(u+v)$ lies in this kernel. Associativity makes the defect a symmetric
polynomial cocycle of weight $q^j$. On the line $V^{j-1}W_1$ it is
\[
             \frac{u^q+v^q-(u+v)^q}{q}\pmod q ,
\]
where the division is in $\Z[u,v]$. This follows by comparing
ghosts $1,q$ before reduction and applying the additive map
$V^{j-1}$. The extension cannot split as groups. On $\F_q$-points
a splitting would give a section of $\Z/q^{j+1}\to\Z/q^j$, whereas
every lift of $1$ has order $q^{j+1}$. A choice of ordinary digit
representatives gives another section on the fixed points. Its
carry differs from the Witt cocycle by the coboundary of the
difference of the sections. This explains why one can change
coordinates while the carry itself must still be accounted for.

\subsection{The cost of sharing a residue}
A profile here is a nonnegative continuous positively homogeneous
piecewise linear function with finitely many pieces. It is the
minimum of a list of supports of polytopes containing $O$.
Indeed take directional derivatives at $O$ in the minimum of
convex profiles from Lemma~\ref{lem:taps}, retaining only clauses
vanishing at $O$. Their derivatives are nonnegative maxima of
linear forms, so one can include zero.

Write $B(K_1,\ldots,K_d)$ for the value of the independent
zero-input read, its \emph{baseline}. Subtract it when reporting
the normalized increment of a read. Set $h_i=h_{K_i}$ and
$F=\min_i h_i$. We prove the cyclic case of the abelian code formula
\cite[Theorem A.1]{ATG} for these shares. The argument works
in both characteristics without dividing by the order of the group.

\begin{lemma}[Sharing formula]\label{lem:baseline}
For $\cH$ or $\cJ$ and a finite cyclic group of order $M$,
\begin{equation}\label{eq:base}
 B(K_1,\ldots,K_d)=(\log M)\int\left(\sum_i h_i-F\right)d\mu.
\end{equation}
The normalized increment depends only on $F$, is nonnegative, and
increases by at most $(\log M)\int(G-F)_+\,d\mu$ when $F$ changes
to $G$. Joint increments are convex under independent nonnegative
dilations of the profiles. For a fresh uniform label held on $K$
the increment is $(\log M)\int(F-h_K)_+\,d\mu$.
\end{lemma}
\begin{proof}
Whenever the input is already a sum of signals held on the respective
$K_i$, division of each share by its known factor in the series
representation separates out the baseline. Equivalently subtract
the known summands in the group. This works also for an arbitrary
cyclic group. Dilation of any lists about $O$ gives joint convexity
by Lemma~\ref{lem:motion}, since the subtracted values are linear in
their scales. If the input is held on a neighborhood of $O$, its
increment is zero at all small scales and thus nonnegative. For an
arbitrary input first put copies at the vertices of a small square
about $O$ and let it shrink, using \eqref{eq:move}. Enlarging the
polytopes can only increase the normalized cost. Append both reads
in either order. The smaller is free after the larger, and the larger
has nonnegative increment after the smaller.

\smallhead{One induction for both bounds}
The case $d=1$ is immediate. Write $g=\min_{i<d}h_i$. Let $D$ be
the normalized increment for reading a fresh last share, held on
$K_d$, by the first $d-1$ holdings (negate the share). Thus
\[
 D=B(K_1,\ldots,K_d)-B(K_1,\ldots,K_{d-1})-(\log M)W(K_d).
\]
We claim $D=(\log M)\int(g-h_d)_+\,d\mu$, which gives
\eqref{eq:base} by induction.

For the upper bound enlarge each earlier holding to
$\conv(K_i\cup K_d)$. The first $d-1$ shares now form independent
diagonals, since their sum supplies the last one on $K_d$.
By induction the baseline subtracted for these enlarged holdings
cancels their total width except for the minimum of their supports,
$\max(g,h_d)$. This gives the claimed upper bound by monotonicity.

For the lower bound, if $g$ is convex shrink every earlier holding
to the polytope with support $g$. Their sum is then held there, and
all but one summand separate as independent diagonals by a change
of coordinates. The normalized increment is exactly the claimed
integral by the diagonal rule. In general the eñe product over
bases gives the required convex correction. With
$D_j=\tte{\exp h_j(P)}$ take $Z_0$ with support
\[
 h_{Z_0}=\lim_{n\to\infty}\frac1n\log\g n
 \left(\prod_{i<d}\bigs_{\substack{j<d\\j\ne i}}D_j\right)
 =\max_{i<d}\sum_{\substack{j<d\\j\ne i}}h_j=\sum_{j<d}h_j-g.
\]
Adding $Z_0$ to all holdings makes the minimum of the first $d-1$
supports convex. It leaves $g-h_d$ unchanged
and cannot increase $D$. Indeed the two subtracted terms together
gain $(d-1)(\log M)W(Z_0)$ by induction, whereas the first gains
at most this much. Place copies at all sums of vertices and use
subadditivity of placements from convexity and homogeneity.
The $Z_0$ placement alone carries $d-1$ independent labels.
This proves the claim and, taking $K_d=K$, the fresh-label formula.

Finally duplicating an entry in a list adds just an independent
diagonal, by taking the sum and one summand as new coordinates.
For lists $K_i,L_j$ realizing $F,G$ repeat to index both by $(i,j)$
and enlarge either to $\conv(K_i\cup L_j)$. The resulting profile
is $\max(F,G)$. Starting with the $K_i$, Lemma~\ref{lem:reveal}
charges at most the sum of the individual width increases times
$\log M$. Subtract the baseline change to get precisely the stated
upper bound on the increase. This proves independence of the list.
\end{proof}

\subsection{Free operations}
A value is \emph{known on $F$} if the following rules certify zero
normalized increment in $\cJ$ for its read on $F$, even in every
extension retaining the indicated copies and identities. On the
image of $\Phi_e$ these rules have the form

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Operation on known values & Guaranteed profile\\
\midrule
Ordinary product $UV$ & $\min(f,g)$\\
Eñe product $U\star V$ & $f\square g$\\
Ordinary integer power or fixed eñe multiplier & $f$\\
Two reads of the same $U$ & $\max(f,g)$\\
\bottomrule
\end{tabular}
\end{center}
Here $U,V$ have profiles $f,g$. Holdings give the corresponding
support, constants are known everywhere, and any additive group
homomorphism may be applied sharewise. Profiles can be decreased
by Lemma~\ref{lem:baseline}. These rules are proved by first
adjoining the input reads for free and using the shares as copies.
If the conclusion is then free, reversing the order and using
nonnegativity proves it was free in the original context. This argument
applies after every permitted extension. For ordinary products
concatenate the share lists. For the
product rule distribute over the two lists of shares. The pairwise
products are held on the intersections, and
$h_K\square h_L=h_{K\cap L}$ by \eqref{eq:matching} at zero
intercepts. Finite minima commute with the infimum. The maximum
rule follows from the next comparison.

\subsection{Interpolation along one eñe dilation}
We give a one-variable version of \OAI, Lemma 6.5.
For $k=\F_{q^m}$ put $E=\overline{\cP_q}$,
$\delta_s U=\tte s\star U=U(sZ)$ and $c_i(U)=[Z^{q^i}]U$. Given an
$\F_q$-basis $b_1,\ldots,b_m$ of $k$, encode $r\le m$ copies by
\begin{equation}\label{additive}
 G_e^r\longrightarrow
 H_e(k),
 \qquad a\longmapsto\prod_{j=1}^r \delta_{b_j} E^{a_j}.
\end{equation}

\begin{lemma}\label{coeff}
The encoding is additive and for $r=m$ is onto. On the $r$-copy
image the monomials in $c_0,\ldots,c_{e-1}$ of individual exponents
below $q^r$ form a basis of all $k$-valued functions.
\end{lemma}
\begin{proof}
Idempotence and \eqref{eq:lead} give additivity into $H_e(k)$.
After the lower digits are fixed, varying the $i$th digits $d_j$
translates $c_i$ by $-(\sum_j d_j b_j)^{q^i}$, with no change to
earlier coefficients. Thus each successive coordinate takes $q^r$
distinct values. Ordinary Vandermonde inversion, last coordinate
first, proves the basis assertion and the encoding is injective.
The fixed-point bound in Proposition~\ref{prop:digits} gives
$|H_e(k)|\le |k|^e=q^{me}$. Thus the encoding is onto for $r=m$.
\end{proof}

\begin{proposition}\label{marginal}
For a tuple over $G_e$ available at $O$, appending a new list of
integer linear forms to an old list increases $\cJ$ by at most
the increase for a fresh unrestricted tuple. Count the nonzero
forms $L$ in both lists with their prescribed repetitions.
For $r$ copies under comparison it suffices to add
\[
 c=\left\lceil\log_q\sum_L\frac{|\operatorname{im} L|-1}{q-1}\right\rceil
\]
extra fresh copies, with $c=0$ for empty lists. Images here are
taken on the unrestricted tuple.
\end{proposition}
\begin{proof}
Write $A_0,A_1$ for the original context with the old list and
then both lists, $F_0,F_1$ for their fresh counterparts. Work over
the algebraic closure as in Lemma~\ref{lem:reveal}.
Use \eqref{additive} with $m=r+c$ to encode the $r$ given copies
by $X$ and the $m$ fresh copies by $Y$. For $|\operatorname{im}L|=q^a$
divide the output and coefficients by $q^{e-a}$, a bijective
relabeling of the output in $G_a$. Thus $L(X)$ denotes the product
of the corresponding ordinary powers at precision $Z^{q^a}$.

Use the moment basis of Lemma~\ref{coeff} at precision $a$ on
$L(Y)/\delta_\lambda  L(X)$ at each old form and on $\delta_{\lambda^{-1}} L(Y)$
at each new form. At $O$ retain $X$ and
send $Y$ to each output tuple $U$ in the $r$-copy image with matrix entry
\[
             \sum_{\substack{s\in k\\Y=U \delta_s  X}}
                    \bigl(1-(\lambda-s)^{|k|-1}\bigr).
\]
Every such $Y$ occurs by surjectivity and stability under dilation.
Geometrically, $s\mapsto U \delta_s X$ is a translate of the dilation
curve in $W_e$ from Section~\ref{sec:finitegeometry}. The functions
$c_i$ have the weights computed there. On $k$ the weight in
parentheses is the indicator of $\lambda=s$.
It therefore interpolates polynomials of degree $<|k|$, even when
the curve repeats a point. Along the curve $L(Y)=L(U)\delta_s L(X)$, so an output
coefficient $c_i$ has degree at most $q^i$ in $s$. Every product
of moments has degree at most
$(q^r-1)\sum_L( |\operatorname{im}L|-1)/(q-1)<|k|$.
Interpolation therefore leaves the moments of $L(U)$ at old forms
and of $L(X)\delta_{\lambda^{-1}} L(U)$ at new ones.
The output is now regular at $\lambda^{-1}=0$. Specialize there by
Lemma~\ref{sp:field} and invert the moment bases to get
\[
 A_0^{\otimes r}\otimes F_1^{\otimes(r+c)}
       \ \rightsquigarrow\ A_1^{\otimes r}\otimes F_0^{\otimes r}.
\]
Monotonicity, division by $r$ and passage to the limit prove the result.
\end{proof}

\smallhead{Combining two profiles}
Let the lists be $K_i$ and $L_j$ and let $M_{ij}=\conv(K_i\cup L_j)$.
All shares in different reads are independent conditional on their
common sum $x$. For fresh unrestricted $x$ the two lists, after
negating the second, form one zero-sum list. Subtract their separate
baselines in \eqref{eq:base} to obtain
$(\log|G_e|)\int\max(f,g)\dd\mu$. A single read on the $M_{ij}$
has exactly this normalized cost. If made first, its matrix of
shares has row sums held on $K_i$ and column sums held on $L_j$.
Thus both original reads are free after normalization. Indeed
subtracting these known sums translates each independent list
bijectively to its own zero-sum list. It follows by subtraction
that adding the matrix read last costs just its baseline.

For general $x$ apply Proposition~\ref{marginal} to $x$ and all
but one share of each of the three lists, recovering each last
share as the difference from $x$. Use the first two lists as old
forms and the matrix as new forms. The extra independent central
variables for the matrix can be adjoined at $O$ before the
comparison. Their unrestricted sum has a left inverse by projection
to one assignment, so this costs zero. For the fresh tuple these
variables parametrize exactly the three independent reads just
analyzed. The baseline subtracted on both sides is the same, proving
the maximum rule in all contexts.

\section{Probes and Frobenius on a shell}\label{sec:probes}

A probe may reach its best depth at a different radius in each
direction. A telescoping argument for eñe powers gives both comparisons
of \OAI, Section 8, with the full orbit of radii on each side.

\subsection{Polynomial signals in the first truncation}
Let $T$ be a centered label tensor over $\F_q$ with label set $I$.
Call the elements of $\F_q^I$ genuine signals. We also use polynomial
rings over this algebra. In any such ring $A$ put $E=\overline{\cP_q}$.
The following single map handles both polynomial operations and
recovery of finite labels,
\begin{equation}\label{eq:qjet}
 \Psi(x)= E\star\tte x = E(xZ)
      =\sum_{d=0}^{q-1}\frac{(-xZ)^d}{d!}\pmod{Z^q}.
\end{equation}
Indeed, only the linear term in the exponent of \eqref{eq:AH} contributes
below degree $q$. Thus $\Psi(x+y)=\Psi(x)\Psi(y)$.
Idempotence of $E$ gives $\Psi(xy)=\Psi(x)\star\Psi(y)$, and
$-[Z]\Psi(x)=x$. This extends $\Phi_1$ to the polynomial algebra.
For $h=q^j$, $j\ge0$, the operation
$\Psi(x)^{\star h}=\Psi(x^h)$ is additive there. It fixes every genuine
signal. In particular it fixes $x=u+(x-u)$ for genuine $x$ and formal
$u$, even though it need not fix either part.

A \emph{probe} $(x,f)$ requests a genuine signal with a bounded
nonnegative continuous piecewise affine profile $f$ vanishing on a
neighborhood of $O$. All subdivisions are finite. A \emph{depth} for
a signal after a list $\mathcal L$ of probes is a nonnegative continuous
piecewise affine lower bound derived in finitely many steps as follows.
Depths can grow at infinity and can be positive at $O$.
\begin{itemize}
\item Holding $x$ on $K\ni O$ supplies $h_K$, a probe supplies its
profile, and zero has arbitrary depth. One may decrease a bound or
take the maximum of several bounds for the same signal.
\item With depths $f,g$ for $x,y$, a linear combination has depth
$\min(f,g)$, the product has depth $f\square g$, and $x^h$ has depth
$hf(P/h)$ for $h=q^j$. Here the last two operations are eñe
multiplication and eñe powering in \eqref{eq:qjet}.
\item From depth $f$ for $x$ and $\min(f_1,f_2)\le f$ one may pass
to $A[u]$, assigning $u,x-u$ the depths $f_1,f_2$. Each such split
uses a new indeterminate. All identities are in the resulting ring.
\end{itemize}

Choose a continuous positively homogeneous piecewise linear
$\rho$ positive off $O$. Write $\mathcal D=\{1\le\rho(P)\le q\}$
and for $P\ne O$ put
\[
                  f^*(P)=\sup_{j\in\Z}q^{-j}f(q^jP).
\]
For a homogeneous $H$, $H^*=H$. As $d\Lambda(qP)=q^{-1}d\Lambda(P)$,
an integral over $\mathcal D$ of a function $u$ satisfying
$u(qP)=qu(P)$ is independent of the choice of $\rho$.

\begin{theorem}[Probe comparisons]\label{th:probe}
There is a finite cost $C(\mathcal L)$ invariant under reordering,
zero for the empty list and jointly convex under independent positive
scalings of the probe profiles. If a genuine $x$ has depth $g$ after
$\mathcal L$, then
\begin{equation}\label{eq:probe-cost}
 0\le C(\mathcal L,(x,f))-C(\mathcal L)
                    \le \int(f-g)_+\,d\Lambda .
\end{equation}
When $f=0$ on $\rho\le1$, another upper bound is
$\int_{\mathcal D}(f^*-g)_+\,d\Lambda$.

Write $J_x((F_i))$ for the joint normalized increment in $\cJ$ of
finite reads of $x_i$ on homogeneous profiles $F_i$ over $\F_q$.
Then
\begin{equation}\label{eq:probe-finite}
 C((x_i,f_i)_i)\le J_x((F_i))+\sum_i\int_{\mathcal D}(f_i^*-F_i)_+\,d\Lambda.
\end{equation}
Conversely, suppose $x_i$ have depths $g_i$ after $\mathcal L$.
Let $T'$ add copies of $x_i$ on finite sets $S_i$, and put
$H_i=h_{S_i\cup\{O\}}$. Then
\begin{equation}\label{eq:probe-shell}
 \cJ(T')-\cJ(T)\le C(\mathcal L)+
 \sum_i\int_{\mathcal D}(H_i-g_i^*)_+\,d\Lambda .
\end{equation}
\end{theorem}

\subsection{Exact masks and derived depths}
\begin{proof}[Proof of Theorem~\ref{th:probe}]
\emph{Exact realization.}
Write $f=\max_a\min_b L_{ab}$ with affine $L_{ab}$ by
Lemma~\ref{lem:taps}. Append to each minimum the convex clause
\[
                 U(P)=B\|P\|_\infty-A.
\]
Choose $A>0$ with $-A$ strictly below every $L_{ab}(O)$ and then
$B$ so large that $U\ge f$ wherever $f>0$. This is possible by
boundedness and the gap around $O$. In each minimum $U$ is the
distinguished lowest clause at zero and the remaining clauses are
affine. Thus each minimum gives a legal mask. Their maximum together
with the zero read is exactly $f$.

At scale $t$ let $C_t(\mathcal L)$ be the $\cJ$ pressure with these
masks, less all dummy pressures and $\cJ(T)$. The envelope comparison
of Section~\ref{sec:press} makes it independent of the chosen realization
and places it between zero and $\sum_{(x,f)\in\mathcal L}\int f\,d\Lambda$,
finite by \eqref{eq:measure}. Put $C=\limsup_{t\to\infty} C_t$.
For each probe scale all its mask placements and scores together.
The sector degrees and coefficients are unchanged. Sector rates
are convex by joint convexity of placement, and hence so is their
supremum in this unmarked system. Each dummy pressure scales linearly
by homogeneity. The convexity inequality survives the upper limit.

\smallhead{Realizing a depth proof}
Fix $t$ and a finite derivation. We can obtain simultaneous reads
within any prescribed uniform loss by adjoining masks of zero
normalized cost. The initial reads are exact. Linear combinations,
alternative expressions and decreases of bounds preserve a common
error. Suppose now the available read is at least $f-\epsilon$.
For a split, write $f_1,f_2$ as minima of convex clauses. Make a
single mask from both lists, decreasing the affine intercepts by
generic amounts in $(2\epsilon,3\epsilon)$ to avoid ties at zero.
Its profile is below the available read by at least $\epsilon$,
so Theorem~\ref{th:mask} gives zero normalized cost. Summing the
shares in each list realizes the two requested reads within
$3\epsilon$. Substitution for $u$ preserves all polynomial identities.

The same procedure with just $f$ decomposes the signal into summands
read by taps on convex clauses of minimum at least $f-3\epsilon$.
Apply this to both operands. Multiplying all pairs of summands gives
a read on $f\square g-6\epsilon$ or better by Lemma~\ref{lem:taps},
since finite minima commute with the infimum over splittings and all
clauses are bounded below. For an $h$th power, additivity of the
Frobenius operation in \eqref{eq:qjet} leaves just the individual
$h$th powers. A tap at $(V,b)$ then gives $(V,hb)$, with the same
rescaled convention as in Section~\ref{sec:press}. This proves the
dilation rule with error at most $3h\epsilon$. Only finitely many
error multipliers occur, so the final loss can be made arbitrarily small.

These auxiliary masks remain free in the presence of further probes
of genuine signals, since their prerequisite reads persist. They can
therefore be used on both sides when computing a marginal cost.
For a final loss $\delta$ the available envelope for $x$ dominates
$\max(0,g-\delta)$. The mask inequality, summed over the exact
realization of $f$, bounds the increase by
$\int(f-\max(0,g-\delta))_+\,d\nu_t$. The integrand is bounded by $f$.
First let $\delta$ tend to zero and use $\nu_t\le\Lambda$, then take
upper limits to obtain \eqref{eq:probe-cost}.

\smallhead{Telescoping the eñe powers}
Assume $f=0$ for $\rho\le1$. Request in succession the profiles
\[
        f_n=\min(f,a_n),\qquad a_n=(q^n-\rho)_+,\qquad n=1,2,\ldots
\]
with $f_0=0$. Fix $P\in\mathcal D$ and put $b_j=q^{-j}f(q^jP)$,
$M_j=\max(g(P),b_0,\ldots,b_{j-1})$ for $j\ge0$.
At $q^jP$ the $n$th request matters only if $0\le j<n$.
There $g$ supplies $q^jg(P)$, and for $0\le k<j$ the
$q^{j-k}$th eñe power of the earlier $f_{n-j+k}$ supplies
$\min(q^jb_k,a_n(q^jP))$ by the exact scaling of the cutoffs.
Thus at this point the integrand charged in \eqref{eq:probe-cost}
is bounded by
\[
 (f_n-q^j M_j)_+-(f_{n-1}-q^j M_j)_+ ,
\]
since $f_{n-1}$ too is available. Only finitely many powers are
needed at each step. Sum first in $n$ and then over shells.
The first sum gives $q^j(M_{j+1}-M_j)$, whose factor $q^j$
cancels the measure change. The second gives $(f^*-g)_+$ on
$\mathcal D$. This bounds the cost of $f$ itself, since after
$N$ requests the residual charge is at most
$\int(f-f_N)\,d\Lambda\to0$, and dropping requests cannot raise cost.

\smallhead{Adding the finite shares}
Compare the system containing both finite reads and probe masks in
two orders, subtracting both sets of baselines. If the finite reads
come first, the shares provide depth $F_i$ by their holding sets
and the sum identity. Apply the preceding bound, rescaling $\rho$
so that all $f_i$ vanish on $\rho\le1$. This gives the integral in
\eqref{eq:probe-finite} for any choice of shell by invariance.
In the other order fix any nonzero sector in $N$ copies of the masked
tensor. Its center retains the full label sequence. Add the finite
shares one copy at a time, keeping their indices separate from the
degree indices. Lemma~\ref{lem:baseline} applies even with the remaining
tensor conditioned on the central label. Thus the increase is at least
$N$ times the sum of the baselines, with unchanged scores. Taking the
pressure and upper limit proves \eqref{eq:probe-finite}.

\subsection*{Recovering copies from a shell}
First suppose $g_i\ge H_i$ on $\mathcal D$. With the probe masks
in place, apply Lemma~\ref{lem:frobread} at each destination with
$s=\rho$, $S=[1,q]$. The depth construction gives the required
uniform approximations, and its auxiliary masks stay free after
genuine taps or copies. Thus the copies cost $O(1/t)$ at scale $t$.
If made first, they leave the probe masks with nonnegative
normalized increment by Theorem~\ref{th:mask}. Consequently
$\cJ(T')-\cJ(T)\le C_t(\mathcal L)+O(1/t)$. Take upper limits.

For the general case put $u=q^{-J}\rho$, $J\ge0$, and request
\[
               f_i=\min\{H_i, B(u-1)_+, B(q^3-u)_+\}.
\]
Choose $B$ so $f_i=H_i$ throughout $q\le u\le q^2$. The case just
proved on this shell supplies all copies. To price the requests
use the preceding telescoping bound on $1\le u\le q$.
We have $f_i^*=H_i$ and, at $q^JP$ for $P\in\mathcal D$, forward
eñe powers supply $q^J\max_{|j|\le J} q^{-j}g_i(q^jP)$.
The change of scale cancels in the integral. Letting $J\to\infty$
by domination by $H_i$ proves \eqref{eq:probe-shell}.
\end{proof}

\begin{proposition}[Exact cost for one independent label]\label{prop:orbitprobe}
If $x$ is held on $K\ni O$ and $f$ is the maximum of a finite list
of probe profiles on $x$, the increase from this list, even after
other probes, is at most
\begin{equation}\label{eq:orbitprobe}
                 \int_{\mathcal D}(f^*-h_K)_+\,d\Lambda .
\end{equation}
Equality holds for the list alone when $x$ is an independent
$q$-term diagonal on $K$.
\end{proposition}
\begin{proof}
The envelope rule reduces the list to $f$. Apply the telescoping
bound with $g=h_K$, rescaling $\rho$ as above.
For the converse choose a polytope containing $K$ whose support $H$
dominates $f$ everywhere. Such a polytope exists since $f$ is bounded
and zero near $O$. Copying an independent label to its vertices
increases $\cJ$ by
\[
 (\log q)\int(H-h_K)\,d\mu=\int_{\mathcal D}(H-h_K)\,d\Lambda,
\]
by radial integration. Apply \eqref{eq:probe-shell} with depth
$\max(h_K,f)$. Subtracting the deficit gives exactly
\eqref{eq:orbitprobe}.
\end{proof}

\section{Reflection and the cost of a permutation}\label{sec:mirror}

We prove the estimate of \OAI, Theorem 16.1, for the fixed geometric
functional $\cJ$ over $\F_q$. There are two reductions in the proof.
The first ghost and the large-index limit in \eqref{eq:mtest} control equal
distances and preservation of old values. In the permutation argument an explicit bijection of
symmetric matrices supplies the required pairs of maps.

\begin{theorem}[Mirror bound]\label{th:mirror}
Let $T\ge1$ and let $K_0\subseteq K_1$ and $S$ be finite sets in
the plane. Assume the following conditions.
\begin{enumerate}
\item $O\in K_0$ and $K_0$ is in the closed upper half-plane.
For $s>0$ and $r\le-s$ we have $h_{K_0}(s,r)=0$.
\item For $s>0$ and $r\ge-Ts$ we have $h_{K_1}(s,r)=h_{K_0}(s,r)$.
\item $O\in S$ and $S$ is in the closed lower half-plane. The interval
$I$ spanned by its points on the horizontal axis contains $[-T,T]$
and the horizontal projection of $K_0$.
\end{enumerate}
Place independent diagonals $Y\in\F_q^n$ on $K_1$ and $\pi\in\mathfrak S_n$
on $S$. Write $C_n$ for the increase in $\cJ$ on copying $\pi Y$ at
$V=(-1,1)$, with $(\pi Y)_{\pi(i)}=Y_i$. Then the limit exists and
\begin{equation}\label{eq:mirror}
 \lim_{n\to\infty}\frac{C_n}{n\log q}
 \ \ge\ \int_{\{s>0,\ s<r\le Ts\}}(r-s)\,d\mu
 =\frac12\left(\sqrt2-\frac{T+1}{\sqrt{T^2+1}}\right).
\end{equation}
The same holds for polytopes by using their vertices and adding $O$
where required.
\end{theorem}

The geometric objective is to put $K_1$ and $V$ in two copies of
the plane sharing $S$. If the points $a=(0,1)$ in the two copies are
distance two apart, the upper strips over $I$ will lie on opposite
sides of a single Euclidean strip. We first give a way to impose
this distance while controlling one other tensor.

\subsection{Inserting midpoints by a direct sum}\label{gm:middle}
We derive the properties of \cite[Sections 3--5]{Geom} needed for
the mirror bound. We use the notation of Section~\ref{sp:widths}
and write $W(Z\mid B)=W(B\cup Z)-W(B)$ for a width increment,
allowing points for singletons and commas for unions. Each increment
decreases as the nonempty base grows by Lemma~\ref{lem:reveal}.

\smallhead{A midpoint criterion}
Take a finite spectral space $B$ of width $w>0$ with log values
$H$, distinct $a,b\in B$, and $l=d(a,b)$. At a new party $p$ put
\[
 X=E_{ap}(2),\qquad Y=E_{pb}(2),\qquad
 Z=X\oplus_{B\cup\{p\}}Y,\qquad P=\Delta_B(2)^2 E_{ab}(2).
\]
For a nonempty compact family $\mathcal K$ on $B\cup\{p\}$ it suffices
for midpoint insertion to verify, for all nonzero $L,U$ on $B$ and
integers $k\ge0$,
\begin{equation}\label{eq:midcond}
 \big[F(L)<F(UZ^k)\text{ for all }F\in\mathcal K\big]
 \ \Longrightarrow\ 2H(L)\le 2H(U)+kH(P).
\end{equation}
Indeed, prescribe all old values exactly and give $Z$ the upper
bound $H(P)/2=(w+l/2)\log2$. This is precisely the product hypothesis
of Lemma~\ref{lem:mselect}. Take the test
\[
 \begin{aligned}
 D(F)&=L_F(Z)-\tfrac12L_F(P)\\
     &=A_F(X,Y)+\big(1-w_F(B)\big)\log2\\
     &\hspace{12mm}+\tfrac12\big(d_F(a,p)+d_F(p,b)-d_F(a,b)\big)\log2 .
 \end{aligned}
\]
Here $A_F$ uses the full set of width one. All terms are nonnegative
by \eqref{eq:mtest} and Lemma~\ref{sp:scale}. Selection gives $D(F)\le0$,
so all vanish. The first gives equal distances, the second preserves
the old values by \eqref{eq:mscale} after multiplying $L_F$ by $w$,
and the last makes the two distances add to $l$ in this scale.

\smallhead{Eliminating the new party}
For any integer $r\ge0$, applying an arbitrary covector at $p$ to $Z^{2r}$
gives a restriction on $B$ of
\begin{equation}\label{eq:midreplace}
                 P^r=\Delta_B(2)^{2r}E_{ab}(2)^r .
\end{equation}
Indeed the diagonal labels the $2^{2r}$ words in $X,Y$.
A word with $i$ copies of $X$ leaves a $2^i$ by $2^{2r-i}$ matrix
of covector entries between $a$ and $b$. Its smaller dimension
is at most $2^r$. Keep that many indices of the wire, copy the
smaller index unchanged and apply the matrix or its transpose at
the other end. Each party puts its output in the indicated word
block. The maps use only zeros, ones and covector entries, a fact
we will use again in Lemma~\ref{mp:geodesic}.

\begin{lemma}\label{gm:extension}
Every spectral space admits a complete geodesic spectral extension
retaining all old values. In it the log value of any fixed nonzero
tensor is convex when its legs follow simultaneous constant-speed
geodesics. Geodesics are unique.
\end{lemma}
\begin{proof}
For the full spectrum the premise of \eqref{eq:midcond} gives
$L^{2j}\le C U^{2j}Z^{2kj}$ by Lemma~\ref{sp:strict}.
The target at $p$ is one-dimensional. Apply \eqref{eq:midreplace}
in each copy before the old maps to get $L^{2j}\le C U^{2j}P^{kj}$
on $B$. Applying $H$ and dividing by $j$ leaves an extra
$w\log C/j$ tending to zero. This proves \eqref{eq:midcond}.

Starting with any finite space, insert successively the finitely many
midpoints of pairs present at the start of a stage. The union over
countably many stages has midpoints for all pairs. For an arbitrary
nonempty old space take a pointed ultralimit of these unions over
all finite old subsets containing a fixed basepoint, with an
ultrafilter containing every tail. All old values survive by
Lemma~\ref{sp:limit}. Any two bounded sequences have a bounded
sequence of midpoints by the triangle inequality.

The midpoint part of Lemma~\ref{lem:motion} applies to any choice of
metric midpoints here. Its exterior-algebra argument uses
only folding on a fixed finite set, the endpoint and half-distance
wire prices and the ability to keep ancillary legs fixed. In particular
for any midpoints $m,m'$ of $x,y$ and $x',y'$ the binary wire gives
\[
 d(m,m')\le\big(d(x,x')+d(y,y')\big)/2 .
\]
Thus midpoints are unique and extend continuously to the completion,
which carries the limiting prices by Lemma~\ref{sp:limit}. Iterating
the midpoint map gives constant-speed dyadic subdivisions. Their
distances have the prescribed values by the triangle inequality
between the original endpoints. Completeness extends these to
geodesics. Uniqueness and joint convexity follow first at dyadic
times and then at every time by continuity.
\end{proof}

\subsection{An integral identity for two crossing cuts}\label{gm:cross}
The next argument uses the exterior-algebra construction behind the
shifted crossing theorem of \cite[Theorem 4.1]{Geom}. We use a single
Laurent variable and take the residue of a scalar matrix coefficient.
Write $X_+,X_-,Y_+,Y_-$ for four abstract legs. A rank across a cut is
the matrix rank with the indicated pair as row indices and the
complement as column indices.

\begin{lemma}\label{gm:shift}
Given $t,u>0$, set $S=t^2+u^2$ and let $|\eta|<S$. For arbitrarily
large integers $n$ there are sizes $d_X,d_Y$ with
$\log d_X=nt+o(n)$ and $\log d_Y=nu+o(n)$ such that
\[
 E_{X_+X_-}(d_X)\otimes E_{Y_+Y_-}(d_Y)=T_++T_- .
\]
The rank of $T_\pm$ across $X_+Y_\pm$ versus $X_-Y_\mp$ is at
most $\exp(n\sqrt{S\pm\eta}+o(n))$. The construction works over
every field.
\end{lemma}
\begin{proof}
Use the integral exterior algebra with basis $e_I$ indexed by finite
subsets $I\subset\Z_{\ge0}$, in increasing order. Give it the grading
$h(I)=\sum_{j\in I}(j+1/2)$. Write $c_j$ for left multiplication by
$e_j$ and $a_j$ for deletion of $e_j$ with its exterior sign.
Operators of either kind anticommute among themselves, and
$a_i c_j+c_j a_i=\ind_{i=j}$. For $i\ge0$ use
\[
 B_i(z)=\sum_{j\ge0}\left[
 \binom ji c_j z^{j-i}+
 \binom{-1-j}{i}a_j z^{-1-j-i}\right].
\]
In each term of the product of $B_i(z)$ for $i\in I$ in increasing
order, move the $c$'s ahead of the $a$'s with permutation signs only,
discarding the contraction terms. Denote the resulting operator by
$V_I(z)$. Between two fixed states $\beta,\alpha$ its matrix entry
is an integer times $z^{h(\alpha)-h(\beta)-h(I)}$, or zero. Indeed
deletions can only come from $\beta$ and creations only from $\alpha$.
The stated exponent follows by adding the individual changes of
grading.

\smallhead{The two expansions}
Take nonempty $I,J$ of the same cardinality $m$, and put
$l=h(I)+h(J)-1\in\Z_{\ge0}$. For fixed $\alpha,\beta$, consider the
two scalar entries
\[
 \big(V_I(z)V_J(1)\big)_{\alpha\beta},
 \qquad (-1)^m\big(V_J(1)V_I(z)\big)_{\alpha\beta}.
\]
They are Laurent series at $\infty$ and at $0$, respectively.
Each coefficient is a finite sum since the exponent fixes the
intermediate grading. They expand the same rational function $R(z)$
with possible poles only at $0,1,\infty$. At $1$ the pole order is
at most $l+1$, and the coefficient of $(z-1)^{-l-1}$ is
\begin{equation}\label{gm:res}
 \ind_{\alpha=\beta} C_{IJ},\qquad
 C_{IJ}=(-1)^{\binom m2+\sum_{i\in I}i}
               \det\left[\binom{i+j}{i}\right]_{i\in I,j\in J}.
\end{equation}

To verify these assertions, first use only modes $0,\ldots,M$.
Commute deletions past creations in the two products, now retaining
all contractions. Each contraction pairs one field from each block.
For the first product the scalar for $i\in I,j\in J$ as $M$ increases
is the expansion at infinity of
\[
 [x^i y^j]\frac1{z+x-1-y}
   =\frac{(-1)^i\binom{i+j}{i}}{(z-1)^{i+j+1}} .
\]
Indeed the geometric series has terms
$(z+x)^{-1-r}(1+y)^r$ for $r\ge0$. For the reversed product the
denominator is negated and the expansion is at zero. For any partial
matching, the sign from moving the paired operators together is
the permutation sign of listing the ordered pairs first and the
remaining operators in their original order. Switching the two
blocks contributes $(-1)^{m^2}=(-1)^m$ after the unmatched normal
product is put in the same order. Reversing each pair contributes
one more minus sign, cancelled by the negated denominator. This
proves agreement as rational functions. The unmatched normal
product has Laurent polynomial entries. Coefficients stabilize
as $M$ grows since, in a product of contraction series, the mode
indices are nonnegative and their sum is fixed at each power of $z$.
Each incomplete matching omits at least one half-unit of grading
from each side. Only complete matchings give order $l+1$. The
interleaving sign for the two lists is $(-1)^{\binom m2}$ and the
partners run through all permutations with their signs. This gives
\eqref{gm:res}.

\smallhead{Cut ranks from one coefficient}
Write $D(H)$ for the number of states of grading at most $H$, zero
when $H<0$. Use $h(\alpha),h(\beta)\le E$ and $h(I),h(J)\le H$.
Choose $m\ge1$ maximizing the number of nonempty states of this
cardinality up to $H$. For any integer $s$, the coefficient of
$z^{-s-1}$ at infinity minus the coefficient at zero in
$(z-1)^l R(z)$ is $\ind_{\alpha=\beta} C_{IJ}$. Indeed after removing
this multiple of $1/(z-1)$ a Laurent polynomial remains.

Group by $h(I),h(J)$ and by the power $z^a$, $0\le a\le l$, in the
multiplier. An intermediate state $\sigma$ in the first product
must have
\[
 h(\sigma)=h(\alpha)-h(I)+a+s+1\le E+H+s .
\]
Its two matrix entries separate $(I,\alpha)$ from $(J,\beta)$.
For the reversed product
\[
 h(\sigma)=h(\beta)+h(I)-a-s-1\le E+H-s ,
\]
and the separated pairs are $(I,\beta)$ and $(J,\alpha)$.
The exponent condition in each case lies on the side containing
$I$. Extend each block by zero. The number of choices of the two
gradings and $a$ is polynomial in $1+H$, so the respective ranks
are bounded by $(1+H)^{O(1)}D(E+H\pm s)$.

The matrix $C$ on our chosen $m$-subsets is invertible over $\Z$.
Apart from row signs it is $P_m P_m^{\mathsf T}$ with
$P_m(I,K)=\det[\binom ik]_{i\in I,k\in K}$. In fact
$\binom{i+j}{i}=\sum_k\binom ik\binom jk$, and Cauchy--Binet omits
no nonzero term on restricting $h(K)\le H$. A nonzero minor requires
the increasing list $K$ to be bounded coordinatewise by $I$, by
triangularity. Consequently $P_m$ is unit triangular in lexicographic
order. Acting by $C^{-1}$ at $I$ produces a pair of identity wires
without increasing the ranks, even after reduction to any field.

\smallhead{The grading count}
Let $A=\int_0^\infty\log(1+e^{-v})\,\dd v$. For $\lambda\downarrow0$,
Riemann sums give
\[
 \log Z(\lambda)=\log\sum_I e^{-\lambda h(I)}
   =\sum_{j\ge0}\log(1+e^{-\lambda(j+1/2)})\sim A/\lambda .
\]
Under the probability weights $e^{-\lambda h(I)}/Z(\lambda)$,
put $X=\lambda^2 h(I)$. For fixed $r<1$,
$\lambda\log\mathbb E e^{rX/\lambda}\to Ar/(1-r)$.
Using small positive and negative $r$ in the exponential Markov
bounds gives $X\to A$ in probability. For fixed $0<\epsilon<A$ put
$\lambda=\sqrt{(A+\epsilon)/H}$. Counting the states with
$|X-A|\le\epsilon$ gives
\[
 D(H)\ge (1-o(1))Z(\lambda)e^{(A-\epsilon)/\lambda}.
\]
The reverse exponential bound $D(H)\le Z(\lambda)e^{\lambda H}$
and then $\epsilon\downarrow0$ give $\log D(H)\sim2\sqrt{AH}$.
The maximum cardinality layer chosen above has this same logarithmic
asymptotic, since there are at most $2H$ nonempty layers.

Take $H=n^2t^2/(4A)$, $E=n^2u^2/(4A)$ and
$s=\lfloor n^2\eta/(4A)\rfloor$. With the chosen layer as the first
wire and all states up to $E$ as the second, the claimed estimates
follow.
\end{proof}

\subsection{From crossing to squared distances}\label{gm:metric}
\begin{lemma}\label{gm:norm}
If a nonempty open subset of a real normed plane embeds isometrically
in a spectral space, its norm is Euclidean.
\end{lemma}
\begin{proof}
Any prescribed finite list can be translated and contracted into that
open set, with the prices then divided by the contraction ratio.
At smooth unit vectors $x,y$ denote the derivatives of the norm by
$f,g$. For $t,u>0$ put $S=t^2+u^2$, $A_\pm=\|tf\pm ug\|_*$, using
the dual norm. We claim $A_+^2+A_-^2\le2S$. If it fails, choose
$\eta$ with
\[
           S-A_-^2<\eta<A_+^2-S,\qquad |\eta|<S ,
\]
which is possible since $A_\pm^2\le(t+u)^2\le2S$.
Take unit vectors $z_\pm$ maximizing $(tf\pm ug)(z_\pm)$.

Use the terminals $x,-x,y,-y$ in Lemma~\ref{gm:shift}. For the cut
of sign $\sigma=\pm1$ place the two factors of a rank factorization
at $\epsilon z_\sigma$ and $-\epsilon z_\sigma$, serving the pair
$x,\sigma y$ and its opposite pair. A wire of the cut rank joins
these sites, and a wire of each external dimension joins its site
to its terminal. Contracting the factor matrices there creates the
summand by local maps. Dividing the resulting log bound by $2n$
and taking the upper limit in $n$ gives at most
\[
 t\|x-\epsilon z_\sigma\|+u\|\sigma y-\epsilon z_\sigma\|
                  +\epsilon\sqrt{S+\sigma\eta}
 =t+u-\epsilon(A_\sigma-\sqrt{S+\sigma\eta})+o(\epsilon).
\]
Choose a single small $\epsilon>0$ so that both bounds are below
$t+u$. The sites and their total width are now fixed. Folding two
summands costs at most this width times $\log 2$, contradicting the
limiting log price $t+u$ of the two wires after the same division.

For completeness, the smooth directions are dense. In each affine
coordinate chart of directions the norm restricts to a convex
function of one variable, whose left and right slopes differ at
most countably often. Homogeneity gives differentiability of the
norm along the remaining directions. The closed convex hull of
the derivatives at smooth unit vectors is the whole dual unit ball.
Indeed, for each unit $v$ take smooth $v_i\to v$ with derivatives
$f_i$. Since $\|f_i\|_*=f_i(v_i)=1$, we have $f_i(v)\to1$. Thus
the two closed convex sets have the same support function.
Convexity in $(f,g)$ now extends the claim to all $f,g$ in that
ball. Taking $t,u$ equal to the respective norms of any two dual
vectors gives the upper parallelogram inequality. Applying it to
their sum and difference gives the reverse. Polarization yields
an inner product on the dual and hence also a Euclidean primal
norm. Indeed the polarized form
$(\|v+w\|_*^2-\|v-w\|_*^2)/4$ satisfies the midpoint identity in
each variable by the parallelogram equality and is continuous and
zero at zero, hence bilinear.
\end{proof}

Write $[x,y]_s$ for the point at fraction $s$ on the geodesic.
For the rest of the geometric argument we work after the extension
of Lemma~\ref{gm:extension}. In particular
\begin{equation}\label{gm:buse}
 d([x,y]_s,[x',y']_s)\le (1-s)d(x,x')+s d(y,y').
\end{equation}
This holds also in a pointed ultralimit of such spaces, by taking
segments of representatives. Distances between simultaneous
geodesics remain convex by the midpoint argument of
Lemma~\ref{gm:extension}, which also forces uniqueness.

\begin{lemma}[Sectors and curvature]\label{gm:curvature}
Take two constant-speed segments $a,b$ starting at $p$ and parametrized
on $[0,1]$. In a pointed ultralimit at $p$ with distances and log
values multiplied by $1/\delta$, $\delta\downarrow0$, the rays
represented by $a(\delta r),b(\delta r)$ span a Euclidean sector,
possibly degenerate. In the original space,
\begin{equation}\label{gm:cn}
 d(z,[x,y]_s)^2\le
 (1-s)d(z,x)^2+s d(z,y)^2-s(1-s)d(x,y)^2\qquad(0\le s\le1).
\end{equation}
\end{lemma}
\begin{proof}
The ratio $d(a(r),b(r))/r$ is nondecreasing by \eqref{gm:buse}.
Thus the limiting rays $\alpha,\beta$ have
$d(\alpha(r),\beta(r))=cr$ for a constant $c\ge0$. Use the
parametrization
\[
 \Phi(u,v)=[\alpha(u+v),\beta(u+v)]_{v/(u+v)}
 \quad(u,v\ge0,\ u+v>0),\qquad \Phi(0,0)=p .
\]
This continuous map carries affine interpolation to geodesic
interpolation. In fact at the affine interpolation $(u,v)$ of two
parameter pairs, the interpolation of the two images is within $cv$
of $\alpha(u+v)$ and within $cu$ of $\beta(u+v)$ by
\eqref{gm:buse}. The two distances must sum to $c(u+v)$, proving
the claim by uniqueness.

The induced distances on the quadrant come from a seminorm. For
interior $P$ let $N_P(v)$ be the speed on a small segment
$P+hv$. If $Q=(1-s)P+sR$ is a second interior point with $s<1$
and $R$ interior, interpolating $P+hv/(1-s)$ and $P$ with $R$ gives
$N_Q(v)\le N_P(v)$ by \eqref{gm:buse}. Such $R$ exists by extending
the segment a little past $Q$. Interchange $P,Q$ to see that the speed
is independent of the base. It is absolutely homogeneous, and taking
a triangle of small displacements gives subadditivity. The segment
property gives the distance formula, also on the boundary by continuity.
In rank two Lemma~\ref{gm:norm} makes this a Euclidean norm. Lower
ranks give a line or a point. This proves the sector assertion.

Blow up at the midpoint $p$ of $x,y$ using the three segments to
$x,y,z$. Let $a=d(p,x)=d(p,y)$ and $b=d(p,z)$. In the limiting
space, the distances squared from the point at parameter one on the
third ray to the points at parameter $r$ on the two opposite rays
are
\[
                    b^2+a^2r^2-2c_\pm r
\]
for constants $c_\pm$ by the sector assertion. As a function of the
signed parameter on the line these expressions are convex together,
by \eqref{gm:buse} followed by squaring. Thus the left derivative
$2c_-$ at zero is at most the right derivative $-2c_+$. At $r=1$
the sum is therefore at least $2b^2+2a^2$. The original distances
are at least the limiting ones by monotonicity of the ratios.
This is \eqref{gm:cn} at the midpoint. For general $s$ the midpoint
case applied on every subsegment makes
$d(z,[x,y]_s)^2-s^2d(x,y)^2$ midpoint convex and continuous, so
convex. The resulting chord bound is \eqref{gm:cn}.
\end{proof}

\subsection{Width on a planar region}\label{gm:widths}
\begin{lemma}\label{gm:width}
For a finite nonempty set $B$ in a convex Euclidean region of a
geodesic spectral space, its width equals
\[
 W(B)=\frac12\operatorname{per}(\conv B)
     =\frac12\int_0^{2\pi} h_B(\cos\theta,\sin\theta)\,\dd\theta .
\]
A segment is counted twice in the perimeter and a point has perimeter
zero.
\end{lemma}
\begin{proof}
Appending a leg of a shared diagonal anywhere on a segment between
two existing legs is free. The log price is convex in the new
position and has the old value at each endpoint, while dropping
the leg gives the opposite inequality. Iteration makes the width
a function of the convex hull.

For a triangle, place a wire of size $n$ on each edge. At the three
vertices the incident indices are $(i,j),(j,k),(k,i)$ with
$0\le i,j,k<n$. Use a Laurent parameter and assign integer powers
locally so that their sum is
\[
                        (i+j+k-n+1)^2 .
\]
Every monomial depends on at most two of the three indices, so
this is possible. Specializing at zero retains exactly the
$n(n+1)/2$ triples with $i+j+k=n-1$. Each incident pair determines
the triple, giving a diagonal after local relabeling.
Lemma~\ref{sp:field} and division by $\log n$ as $n\to\infty$ give
the triangular upper bound. Triangulate a polygon from one vertex.
Joining triangles in order and using submodularity from
Lemma~\ref{lem:reveal} subtracts at least the length of each common
edge. This gives the semiperimeter upper bound.

For the converse, take a polygon $K$ with interior, using an interior
point as origin. For each fixed planar polygon or segment $P$, set
\[
                      w_0(P)=\lim_{\delta\downarrow0}
                                  W(\delta P)/\delta .
\]
The configurations are in the region for small $\delta$. Joint
convexity from collapse makes the quotient nondecreasing in $\delta$,
so the limit exists, and $w_0(K)\le W(K)$. These widths are homogeneous,
monotone, submodular on intersecting finite configurations and agree
with lengths on segments. They are translation invariant since the
value along a line of translations is convex and bounded by a fixed
spanning tree. Further,
$w_0(P+Q)\le w_0(P)+w_0(Q)$ for Minkowski sums. Indeed, index legs by
all vertex pairs $(p_i,q_j)$, interpolate from placement $p_i$ to
$q_j$ at the midpoint, and apply homogeneity. Repeated placements
do not affect a diagonal.

Adding a segment $[0,v]$ in fact adds exactly $|v|$. To see the lower
bound, let $B$ be the vertex set of $P$. The union of the translates
$B+jv$, $0\le j\le m$, contains a pair distance $m|v|$ apart.
Each consecutive pair of translates overlaps the accumulated union
in at least one full translate. Submodularity gives
\[
 m|v|\le w_0(P)+m\big(w_0(P+[0,v])-w_0(P)\big).
\]
Divide by $m$ and let $m$ grow.

Let $e_i$ be the cyclically oriented edges of $K$. For every unit
$u$ the two boundary chains between extrema of the projection have
monotone projections. Therefore
\[
 h_K(u)+h_K(-u)=\tfrac12\sum_i|e_i\cdot u|
                      =\sum_i(e_i\cdot u)_+ .
\]
Thus $K+(-K)=\sum_i[0,e_i]$ by equality of support functions.
It follows that
\[
 \operatorname{per}(K)=w_0(K+(-K))\le w_0(K)+w_0(-K)
                                  \le\operatorname{per}(K).
\]
Each term in the middle must attain its semiperimeter upper bound.
This proves the lower bound for $W(K)$. Integrating the projection
identity proves the integral formula, which holds also for segments
by direct integration.
\end{proof}

\subsection{The cost of a vector chosen on the lower half-plane}
Place $v_1,\ldots,v_m\in\F_q^d$ at $a=(0,1)$, controlled by a label
on $S$. We claim that
\begin{equation}\label{eq:mcontrol}
 X=\sum_{c=1}^m\bigotimes_{z\in S}e_c\otimes v_c,\qquad
 M=\sup_{m\ge1,\ d\ge2,\ X\ne0}
       \frac{\cJ(X)-W(S)\log m}{\log d}=1 .
\end{equation}
The supremum includes all choices of vectors. It is at least zero
by a constant choice. Sending the selected vector from $O$ to $a$ on
a wire gives $M\le1$.

\smallhead{Realizing an upper bound for a distance}
On a finite plane set $B$ containing $S,a$, prescribe all values on
$B$ exactly as $\cJ$. Add one party $o$ and the upper bounds
\[
  W(S)\log2\ \text{ on }\ \Delta_{S\cup\{o\}}(2),
       \qquad M\log2\ \text{ on }\ E_{oa}(2).
\]
To check Lemma~\ref{lem:mselect}, a lower product $L$ is entirely on
$B$. An upper product is a tensor on $B$ times a diagonal and a wire
of the indicated forms, say of dimensions $m,d$. In a restriction
at exponent $j$, the map at $o$ is a linear form. On each direct
summand it pairs the $m^j$ labels with the $d^j$ wire indices,
giving exactly a family as in \eqref{eq:mcontrol}. For $d=1$ the
scalars can be applied on $S$. Thus if $u_*$ is the upper sum, the
ordinary sum bound gives
\[
             j\cJ(L)\le j u_*+W(B)\log C .
\]
Let $j$ grow. This verifies the product condition. The prescribed
value of the binary wire $E_{Oa}(2)$ supplies a positive lower bound.

Require \eqref{eq:mscale} on $B$ and use the nonnegative test
$L_F(\Delta_{S\cup\{o\}}(2))-L_F(\Delta_S(2))$. For the last test use
$D=L_F(E_{oa}(2))-M L_F(E_{Oa}(2))$. Each meets the prescribed
zero condition. The selected $F$ has $w_F(B)>0$, since otherwise
$D\le0$ forces the connecting wire to have width zero too.
Rescale by $W(B)/w_F(B)$. This preserves the planar values exactly
and gives
\[
                      W(o\mid S)=0,\qquad d(o,a)\le M.
\]
Take a pointed ultralimit based at $a$ along the finite sets $B$
ordered by inclusion, with an ultrafilter containing every tail.
The old points eventually occur and the added point remains bounded.
Apply Lemma~\ref{gm:extension} to obtain a geodesic extension.

\smallhead{The direction of the added point}
Suppose $d(a,o)<1$. Choose $A=ha$ with $0<h<1-d(a,o)$ and put
$R=d(A,o)\ge 1-h-d(a,o)>0$. Take a pointed limit at $A$ at scale $1/\delta$ as
$\delta\downarrow0$. Write $u$ for the point represented by $A+\delta u$
in the old plane and $z_t$ for the point represented by
$[A,o]_{\delta t/R}$, $t\ge0$. Put
\[
             \gamma(u)=\tfrac12\bigl(|u|^2+1-d_\infty(u,z_1)^2\bigr).
\]
This is concave by \eqref{gm:cn}, since the Euclidean squared norm
has equality in that inequality. By the flat sectors of
Lemma~\ref{gm:curvature}, $\gamma$ is positively homogeneous and
\[
             d_\infty(u,z_t)^2=|u|^2+t^2-2t\gamma(u).
\]
Joint convexity of distance along the segments from $A$ to $a,o$
gives $d_\infty((1-h)a,z_R)\le d(a,o)<1-h$, hence $\gamma(a)>0$.
With $b=(1,0)$ and $c=b/2+\epsilon a$ we obtain
\[
 \gamma(c)\ge\tfrac12\gamma(b)+\epsilon\gamma(a)>|c|\gamma(b)
\]
for small enough $\epsilon>0$, since $|c|=1/2+O(\epsilon^2)$.

In the original space put $B=A+\delta b$, $C=A+\delta c$ and
$Z=[A,o]_{\delta t/R}$ for fixed $t>0$. The directions in which $C$
exceeds both $A$ and $B$ satisfy $r>0$, $|s|<2\epsilon r$.
For sufficiently small $\epsilon$ the support of $A$ there exceeds
that of $S$. Thus $W(C\mid A,B)=W(C\mid A,B,S)$ by the planar
formula. With $A,S$ present we can adjoin $o$ and hence $Z$ for
free. Submodularity now gives
\[
 W(C\mid A,B)=W(C\mid A,B,S,Z)
       \le W(C\mid A,B,Z)\le W(C\mid A,B).
\]
Computing the joint increment of $C,Z$ in both orders yields
$W(Z\mid A,B)=W(Z\mid A,B,C)\le W(Z\mid A,C)$.
Divide by $\delta$ and take the pointed limit. Each limiting triangle
lies in a flat sector, where its width is half its perimeter by
Lemma~\ref{gm:width}. Cancelling the common side gives
\[
 \sqrt{1+t^2-2t\gamma(b)}-1
 \le \sqrt{|c|^2+t^2-2t\gamma(c)}-|c|.
\]
Both sides vanish at zero. Their right derivatives give
$\gamma(c)\le |c|\gamma(b)$, a contradiction. Thus $1\le d(a,o)\le M$,
proving \eqref{eq:mcontrol}.

\subsection{A permuted wire and an explicit matching}

Take two copies of the plane identified on $S$ only, called pages.
To a tensor $U$ on their union associate $\mathcal T_n(U)$ in the
original plane. In $U^{\otimes n}$ permute the copies by the same
$\pi$ at every unshared point on the second page. Sum over $\pi$,
recording its label everywhere on $S$, and put the factors over
coincident coordinates at the same party, keeping separate slots.
Set
\[
 t_n(U)=\cJ(\mathcal T_n(U))-W(S)\log(n!).
\]
We give the properties of $t_n$ used below.

Local maps applied identically in all copies commute with permutation,
so $t_n$ is monotone. A tensor factor on one page alone contributes
exactly $n$ times its $\cJ$ value. For the second page use the
permutation label on $S$ to extend the permutation to every slot
of that factor. Simultaneous permutation then fixes its tensor power.

One can use any list of $l$ permutations with repetitions, recording
the list index and subtracting $W(S)\log l$. The result is at most
$t_n(U)$. Indeed a sum of $h$ tensors of common value $p$, with the
summand label on $S$, has value at least $p+W(S)\log h$. Revealing
the label on the full support $R\supset S$ gives a full direct sum,
of value $p+W(R)\log h$, at cost at most $(W(R)-W(S))\log h$.
Concatenate all left translates of the list. Each translate has the
same value since it acts by a fixed permutation on designated slots.
By the sum estimate the normalized value can only increase. Each
permutation occurs $l$ times, so the extra factor is an independent
$l$-diagonal on $S$ and cancels in the normalization.

The list of permutations preserving two blocks proves
$t_{k+l}(U)\ge t_k(U)+t_l(U)$. In a product of two independent
$n$-lane constructions, group $(\pi_1,\pi_2)$ by $\pi_2\pi_1^{-1}$.
For fixed relative permutation, undo it on the twisted slots of the
second factor. Each group gives the common permutation construction
of $U_1\otimes U_2$. The sum estimate implies
\[
              t_n(U_1\otimes U_2)\le t_n(U_1)+t_n(U_2).
\]
Sending the indices from $O$ via single-page wires bounds $t_n(U)$
above linearly in $n$. Consequently
$t(U)=\lim_n t_n(U)/n=\sup_n t_n(U)/n$ exists for $U\ne0$ and inherits
monotonicity, subadditivity and additivity with single-page factors.

\smallhead{The wire between the copies of $a$}
Write $E(D)=E_{a_1a_2}(D)$. We prove $t(E(D))=2\log D$.
The upper bound follows by routing via $O$. Suppose $D\ge2$.
Choose $X$ in \eqref{eq:mcontrol} with
$\cJ(X)\ge W(S)\log m+(1-\epsilon)\log d$.
By taking tensor powers we can make $d$ arbitrarily large.
A block of $b=\lceil\log_D(2d)\rceil$ lanes gives a wire of
dimension $D^b\ge2d$.

For each label $c$ put $P_c=v_cv_c^{\mathsf T}$.
Let $\mathcal R$ be the linear span of the $P_c$ over $\F_q$,
with $h=|\mathcal R|$. For $R\in\mathcal R$ take the $d$-row
matrix $A_R=[I_d\ R\ 0]$ at the first end, and for $R'\in\mathcal R$
take $B_{R'}=[R'\ I_d\ 0]$ at the second, padding to $D^b$ columns.
The map $R\mapsto P_c-R$ is a permutation of $\mathcal R$ and
\begin{equation}\label{eq:mtranslate}
                 A_R B_{P_c-R}^{\mathsf T}=R+(P_c-R)=P_c .
\end{equation}
This works also for a zero vector. It gives the matching directly.

In $X^{\otimes l}$ group words by their multiplicities of the
$m$ letters. At most $(l+1)^m$ groups occur. The ordinary sum
bound gives a group $X_*$ with
$\cJ(X_*)\ge l\cJ(X)-O(\log l)$ for fixed $X$.
Give every matrix $l$ blocks at its own end. Choose independently
for each of the $2h$ matrices a word from this group, using its labels
on the blocks. Match blocks of $R$ bearing $c$ on the first side
with those of $P_c-R$ bearing $c$ on the other, in occurrence order.
The multiplicities agree, and \eqref{eq:mtranslate} ensures each
target block is used once. Preserve lane order within blocks.

Use the resulting list on $n=blh$ lanes. The fixed matrix maps turn
a matched wire into $v_c\otimes v_c$, with the two factors in their
respective chosen positions. On $S$ the list index retains all $2h$
independent words, even for repeated permutations. Relabeling thus
gives $X_*^{\otimes 2h}$. Since the list length is at most $m^{2hl}$,
\[
 t_n(E(D))\ge 2h\big(\cJ(X_*)-lW(S)\log m\big)
       \ge 2hl(1-\epsilon)\log d-O(h\log l).
\]
Divide by $blh$, let $l\to\infty$, then $d\to\infty$ and finally
$\epsilon\downarrow0$. This gives the asserted equality.

\subsection{Unfolding the strips}

Fix any nonzero $U$ on the two pages. On finite parts of both pages
large enough to contain $S,a_1,a_2$ and the support of $U$, prescribe
all single-page values exactly. Give $U$ the upper bound $t(U)$ and
$E(2)$ the lower bound $2\log2$. A lower product consists of
single-page factors and one wire $E(2^k)$, so $t$ takes it to the
sum of the lower bounds. For upper products use subadditivity.
Applying $t$ to a restriction in Lemma~\ref{lem:mselect} gives the
product hypothesis on division by $j$, since the full $C$-diagonal
contributes a bounded term.

Require \eqref{eq:mscale} on both finite pages. Add the
nonnegative triangle test
\[
 L_F(E_{Oa_1}(2))+L_F(E_{Oa_2}(2))-L_F(E(2))
\]
and take $D=L_F(U)-t(U)L_F(E_{Oa_1}(2))/\log2$. The selection lemma
applies with the positive lower bound on $E(2)$. The exact-value
scales coincide on the two pages by their common diagonal on $S$,
whose planar width is positive. They cannot both vanish, by
connectivity. Rescaling and passing to the pointed ultralimit as before
gives, by Lemma~\ref{gm:extension}, a geodesic spectral extension retaining
both planar functionals, in which
\[
                     d(a_1,a_2)=2,\qquad J_{\rm ext}(U)\le t(U).
\]
The extension may depend on $U$.

Write $p_i(x,y)$ for the point on page $i$. The axis interval $I$ is
shared by uniqueness of geodesics. On $I\times[0,\infty)$ the function
$d(p_1(x,y),p_2(x,y))-2y$ is convex, is nonpositive by routing along
a vertical through the axis, and vanishes at the interior point
$(0,1)$. It is therefore zero everywhere. The two vertical rays at
each $x$ join to a geodesic line $z_x(u)$, using page one for $u\ge0$.
For $p=p_1(x_0,y_0)$ in the upper strip,
\[
           d(p,z_x(u))^2-(x-x_0)^2-(u-y_0)^2
\]
is convex in $u$ by the squared-distance inequality. It is zero on
$u\ge0$, hence nonnegative on $u<0$. The reverse inequality follows
from the straight path through the common axis in the reflected
coordinates. The joined strips therefore form a flat Euclidean strip.

\begin{proof}[Proof of Theorem~\ref{th:mirror}]
Apply the construction to the $q$-diagonal $U$ on $K_1$ on the first
page and $V$ on the second. Its permuted tensor gives precisely the
extra copy of $\pi Y$, so
\[
 \lim_n\frac{C_n}{n\log q}
     =\frac{t(U)}{\log q}-W(K_1)\ \ge\ W(V\mid K_1)
\]
in this extension. Only $K_0$ need lie in the upper strip.
With $D_*=(T-1,0)$ in $I$, monotonicity and submodularity imply
\[
 W(V\mid K_1)\ge W(D_*\mid K_1)-W(D_*\mid K_1,V)
              \ge W(D_*\mid K_1)-W(D_*\mid K_0,V).
\]
The first term uses the original plane. In the second term $V$ has
reflected coordinates $(-1,-1)$. Thus the difference is the integral
against $\mu$ of
\[
 ((T-1)s-h_{K_1})_+
       -((T-1)s-\max\{h_{K_0},-s-r\})_+.
\]
It vanishes for $s\le0$, and also for $s>0,\ r\ge-s$. For $s>0$
and $-Ts\le r<-s$ both support functions vanish, giving $-s-r$.
Below this arc the second positive part is zero. Reflecting the arc
gives \eqref{eq:mirror}, whose integral is
$\tfrac12\int_1^T(u-1)(1+u^2)^{-3/2}\,du$.
The omitted tail is at most $1/(2T)$. Finally, copies on the convex
hull of a holding set are free by the reveal inequality, proving the
polytope assertion.
\end{proof}

\section{The digit estimate and its inputs}\label{sec:digit}
The remaining construction uses only the regularity of the bands in
Lemma~\ref{lem:prime}.
Fix a sufficiently large prime $q\ge1000$. Recall that $m$ is a power
of $q$. Write $\mathcal L=\log m$ and set
\begin{equation}\label{precision}
 N=\lceil C_N m\mathcal L^4\rceil,\qquad
 r_0=\lceil C_r\mathcal L^3\rceil,\qquad
 \gamma=q^{r_0}.
\end{equation}
The constants will be chosen in Section~\ref{sec:bounds}, first $C_r$
and then $C_N$. With $P=(s,r)$ define
\[
 \Omega=\{s>0,\ 2\le r/s\le3\},\quad
 \Omega_+=\{s>0,\ 1.9\le r/s\le3.1\}.
\]
Use the standard representatives $0,\ldots,q^e-1$ of $G_e$ for digits.
Every shift of $j$ places is multiplication by $q^j$, or equivalently
$V_{q^j}$ on the reduced series. Fix a sufficiently large constant $R_*$ after $q$. For $m\le j<N$ put
\[
 R_j=R_*(N-j)^4,\qquad \tau_j=R_j^{-1/2}.
 \qquad\text{Then}\qquad
 \sum_{j=m}^{N-1}\tau_j\le 2R_*^{-1/2}.
\]
The accuracy at the last digit is fixed. This will give a bounded
alphabet for the exact carry.
Use a finite-read profile $F=\min_i h_{K_i}$ with $O\in K_i$, satisfying
$F\le s_+$, $F=s$ on $\Omega$ and $F=0$ off $\Omega_+$. Write
$\Delta=\int_\Omega s\,d\mu$ and $I_F=\int F\,d\mu$.

\begin{proposition}[Individual digit at reduced precision]\label{in:digit}
For $m$ sufficiently large, each $m\le j<N$ and each such $F$, there
exists a centered tensor $T_j$ with low signals, an auxiliary integer
vector $o_j$ and a tagged integer vector $z_j$. Write $T_j^*$ for
$T_j$ with the low residue copies, of total allowance $B_j$. We may
take any sufficiently large number $n$ of lanes, with the threshold
allowed to depend on the fixed geometry. The following bounds are
uniform in $j$, $n$ above this threshold and the profile $F$.
\begin{enumerate}
\item In every test, $z_j\bmod p$ passes tag $m$ on $\Omega_+$ at $s=1$.
The low data satisfy the size bounds and cost at most $nm^{1+10\xi}$
in \eqref{eq:angular}.
\item $\cJ(T_j^*)\ge\cH(T_j)+B_j-O(n/R_j)$. In $T_j^*$ the joint normalized
increment of reading the $n$ coordinates of $o_j\bmod q$ on $\tau_j F$ is at least
$n(\tau_j\Delta\log q-O(1/R_j))$.
\item In $T_j^*$ the ratio
$\Phi_N(z_j)(V_{q^j}\Phi_{N-j}(o_j))^{-1}$
is known on $F$ in every extension preserving the given copies and
identities. This is the series of
$z_j-q^jo_j$ reduced modulo $q^N$.
\item The log width of $z_j$ is at most $j\log q+O_q(m\mathcal L)$
for $j<N/2$, and $j\log q+O_q(\log R_j)$ otherwise. We use
$\mathrm{polylog}(x)$ below for a bound by a fixed power of
$1+\log x$ times a fixed constant.
\end{enumerate}
\end{proposition}

\subsection{Comparison labels at finite precision}\label{sec:digitcontact}
The precision in a share can be imposed on either side of the
comparison in Proposition~\ref{prop:contactdigit}. Fix an integer
$\rho\ge1$.
For $a\in\Z_q$ use the graph label
$\mathsf P(a)=\Pi_q((1-Z)^a)=\cP_q^a$. The equality follows
for integers by \eqref{eq:rotation} and then by coefficientwise
continuity. Set
\[
 \Xi_\rho(a)=D_{q^\rho}(\mathsf P(a)),\qquad
 \Xi_{\rho,e}(a)=\Xi_\rho(a)\bmod q^{e+1},\qquad e\ge1 .
\]
The reduction is coefficientwise. We write $\Phi_e(a)$ for the
image of $a\bmod q^e$ under Proposition~\ref{prop:digits}. For
every $a,b\in\Z_q$,
\begin{equation}\label{eq:contactread}
 \Xi_{\rho,e}(a)=\Xi_{\rho,e}(b)
 \ \Longleftrightarrow\ a-b\in q^e\Z_q
 \ \Longleftrightarrow\ \Phi_e(a)=\Phi_e(b).
\end{equation}
Indeed the first quotient is the comparison of $\mathsf P(a-b)$
modulo $q^{e+1}$. The second is the special-fibre label of that
graph modulo $Z^{q^e}$. For $a\ne b$ the vertical order is
$1+v_q(a-b)$ and the contact order with $1$ in the special fibre
is $q^{v_q(a-b)}$ by Proposition~\ref{prop:contactdigit}.

The image of $\Xi_{\rho,e}$ is therefore cyclic of order $q^e$
under ordinary multiplication. Reduction from level $e+1$ to $e$
has a kernel of order $q$. Its additive coordinate on a lift with
$a\in q^e\Z_q$ is
\begin{equation}\label{eq:contactsymbol}
 \partial_{e,\rho}\Xi_\rho(a)
 :=[Z^{q^{\rho-1}}]\overline{\frac{\Xi_\rho(a)-1}{q^{e+1}}}
 =\overline{a/q^e}
 =-[Z^{q^e}]\Phi_{e+1}(a).
\end{equation}
The sign is fixed by Proposition~\ref{prop:contactdigit} even
before applying the projector. On the projected graph we can also
compute the symbol directly from
\[
 \log \Xi_\rho(a)=a\sum_{\nu=0}^{\rho-1}q^{\rho-\nu}Z^{q^\nu}.
\]
After division by $q^{e+1}$ only the last term can survive modulo $q$.
The higher terms in the exponential vanish after this operation,
since $h(e+1)-v_q(h!)\ge e+2$ for $h\ge2$ and $q>2$.
The last equality follows from Proposition~\ref{prop:contactdigit},
with the case $a\in q^{e+1}\Z_q$ following from \eqref{eq:contactread}.
The symbol depends only on the comparison modulo $q^{e+2}$
and carries products to sums.

In particular a read of $x$ with values in $G_e$ is the same tensor,
up to local changes of basis, as the read with comparison constraint
\[
               \prod_i \Xi_{\rho,e}(u_i)=\Xi_{\rho,e}(x).
\]
The bijections in \eqref{eq:contactread} act on the share alphabets
and their tuple at the center. All normalized increments and all
statements of availability therefore agree in these coordinates,
also in extensions. A shift by $j$ places on comparisons is ordinary
$q^j$th powering from precision $e$ to $e+j$. Indeed changing the
exponent by $q^e$ changes the shifted exponent by $q^{e+j}$.
On the special fibre this shift becomes $V_{q^j}$. Idempotence
and continuity give $\mathsf P(a)\star\mathsf P(b)=\mathsf P(ab)$
before taking the comparison. This does not require $D_{q^\rho}$
to preserve the eñe product.

\smallhead{Plan of the construction}
We work at precision $N$ in both ranges. The integer splits of
\OAI, Sections 15 and 17, use successive quotients of partial
products. All cuts in a semicircle can then use one alphabet,
removing a factor $\log(b+1)$ from the increase of log width
for a fan with $b$ sectors. A filtered product of $m$ factors
gives the low digit. For a high digit we use only $q$ factors and
retain the geometry of the last product. Section~\ref{sec:filtered}
proves the residue estimate for both constructions.
Section~\ref{sec:high} completes the high digit. In
Section~\ref{sec:assemble} each lift of the comparison constraint
will impose one new residue read by \eqref{eq:contactsymbol}.

\subsection{Integer shares and successive quotients}\label{sec:split}
All holding polytopes and all auxiliary polytopes in the splits
contain $O$. The old central label is retained together with the
complete tuple of new choices. Copies at points lost as vertices
when taking a convex hull are free by Lemma~\ref{lem:reveal}.
For polytopes containing $O$ write $U\vee A=\conv(U\cup A)$.
We may put copies of a signal held on $U$ at any finite list of
points of $U$ at zero cost, by the reveal inequality. This includes
the vertices of intersections needed for a calculation on several
signals. We say an extension has \emph{increment error} at most
$\varepsilon$ if, for a fixed nominal increase $b_0$, the unnormalized
increases of both $\cH$ and $\cJ$ lie in
$[b_0,b_0+\varepsilon]$ in every centered context retaining the
specified inputs and copies. Each new label ranges over its entire
alphabet independently of the old indices, with no change to the
older legs.

Here is the precise change-of-order observation. Write $T^A$ for
adding such an extension and $T^R$ for a read of signals depending
only on the old center. The fresh parameters for the two operations
are independent. After permuting local basis coordinates,
$(T^A)^R=(T^R)^A$. For $Q=\cH,\cJ$, the difference of the two read
increments is therefore
\[
 \big(Q((T^R)^A)-Q(T^R)\big)-\big(Q(T^A)-Q(T)\big).
\]
Its absolute value is at most $\varepsilon$ because both terms in
parentheses belong to the same interval. Subtracting a read baseline
does not change the difference. Errors add over successive extensions.
This argument will only move reads that do not use the labels of the
extensions being crossed.

\begin{lemma}[Binary split]\label{lem:exactsplit}
Suppose $x$ is an integer signal of log width $h\ge0$ held on $U$.
Let $a\ge1$ and choose $L=q^\ell$ with $\ell=\lceil(h+a)/\log q\rceil$.
One can split $x=u+(x-u)$ exactly, with the two signals held on
$U\vee A$ and $U\vee B$, of log widths at most $h+a+O_q(1)$.
The nominal increase is $(\log L)W(U\vee A\vee B)$ with error
at most
\begin{equation}\label{eq:spliterr}
 (\log L)\int(\min(h_A,h_B)-h_U)_+\,d\mu
                  +O(e^{-a}\operatorname{rad}(B)),
 \qquad \operatorname{rad}(B)=\max_{v\in B}\|v\|.
\end{equation}
\end{lemma}
\begin{proof}
Adjoin a free integer $0\le u<L$ at the center and append the
indicated copies of $u$ and $x-u$. Both absolute values are bounded
by $L+e^h$. At the copied legs apply the basis map from an integer
to its residue modulo $L$, leaving all old data in place. At $O$
relabel the fresh index by the ordered pair
$(u\bmod L,(x-u)\bmod L)$. For fixed old label this enumerates all
factorizations of $\Xi_{\rho,\ell}(x)$ into two comparison labels
exactly once by \eqref{eq:contactread}.
Hence the resulting tensor is a restriction of the integer one, with
no fiber multiplicities even in characteristic $q$. By
Lemma~\ref{lem:baseline} its increment is at least the integral of
the larger of the two holding supports times $\log L$. This is
the stated nominal increase. The auxiliary modulus $L$ belongs only to this
comparison and may exceed $q^N$.

Conversely, first place the independent diagonal $u$ on $U\vee A$.
Now $x-u$ is available on $U$ and its integer alphabet has size at
most $L+2e^h$. Since $e^h/L\le e^{-a}$, its reveal on $U\vee B$
adds at most
\[
  \big(\log L+O(e^{-a})\big)\big(W(U\vee B)-W(U)\big).
\]
The support difference on the circle is at most
$\operatorname{rad}(B)$. Subtracting the nominal contribution from
this upper bound plus $(\log L)W(U\vee A)$ gives
\eqref{eq:spliterr} by the maximum rule for support functions.
\end{proof}

\begin{lemma}[Simultaneous fan split]\label{lem:fan}
Partition the circle into $b\ge2$ arcs of positive lengths, with
an antipodal pair among the cuts. Take $D_0\ge1$, $0<\varepsilon\le1$
and put
\[
                      Q=(2+h)bD_0/\varepsilon .
\]
An integer signal $x$ of log width $h$ held on $U$ can be split into
$b$ summands with increment error at most $\varepsilon$. Each
summand has log width at most
\begin{equation}\label{eq:fanwidth}
                           h+O_q(\log Q)
\end{equation}
and is held on the convex hull of $U$ and $O(1)$ points of norm
$Q^{O_q(1)}$. Its support function is at least $D_0\|P\|$
outside the associated open sector, including the boundary.
The points can be common to all signals with the same bounds and fan.
\end{lemma}
\begin{proof}
Split first at the given antipodal pair. In orthonormal coordinates
$(s',r')$ with that boundary $s'=0$, use as supplementary vertices
$(-M',\pm20M)$ for the positive child and $(M',\pm20M)$ for the
negative child. Take $M'\ge20M$ and $M\ge2D_0$.
The new support on the wrong closed half-plane is at least $20M\|P\|$.
The smaller extra support is $(20M|r'|-M'|s'|)_+$, of integral
$O(M^2/M')$ on the circle. We describe the one remaining stage in
each open semicircle, turning coordinates so it is $s'>0$. Its
input $x'$ is held on $U'$ with $h_{U'}\ge20M\|P\|$ outside.
For a single sector keep $x'$.

For $d\ge2$ sectors let the interior cuts have angles
$-\pi/2<\theta_1<\cdots<\theta_{d-1}<\pi/2$ from the positive
$s'$-axis. As $\theta$ runs from $-\pi/2$ to $\pi/2$ the vector
\[
 n(\theta)=\frac{(-\sin\theta,\cos\theta)}
                  {\max(|\sin\theta|,|\cos\theta|)}
\]
traces three sides of the unit square $[-1,1]^2$. Let $B=[-D_0,D_0]^2$
and use the nested polytopes
\[
 \begin{split}
 R_i&=\conv\left(\{O\}\cup
          \bigcup_{\theta\ge\theta_i}(Mn(\theta)+B)\right),\\
 L_{i+1}&=\conv\left(\{O\}\cup
          \bigcup_{\theta\le\theta_i}(-Mn(\theta)+B)\right).
 \end{split}
\]
Only the endpoints and intervening corners of the square are needed,
so each uses $O(1)$ vertices. Put $L_1=R_d=\{O\}$ and
$U_i=U'\vee L_i\vee R_i$. At the cut itself $n(\theta_i)$ is
normal to the ray, pointing to increasing angles. Thus the walls
supply $D_0\|P\|$ on the wrong side, and $U'$ covers the exterior.

Give the interior boundaries independent integer labels
$0\le u_i<L$ of the same size as in Lemma~\ref{lem:exactsplit},
using a current common upper bound on the log width of the inputs
to this stage and a single value of $a$. Put $u_0=0$ and $u_d=x'$.
The outputs are
\[
  x_i=u_i-u_{i-1}\quad\text{on }U_i,\qquad
  \Phi_\ell(x_i)=\frac{\Phi_\ell(u_i)}{\Phi_\ell(u_{i-1})}.
\]
Thus $\sum_i x_i=x'$ in $\Z$. Modulo $L$, the inverse map at
the center takes the first $i$ shares, $1\le i<d$, to their partial
product $\Phi_\ell(u_i)$. Equivalently the first $i$ comparisons
multiply to $\Xi_{\rho,\ell}(u_i)$. By \eqref{eq:contactread} this
determines the unique representative in $[0,L)$. Every
factorization of $\Phi_\ell(x')$ into $d$ factors occurs once.
Reduce the output legs modulo $L$ and use this bijection
at the center. Lemma~\ref{lem:baseline} gives the lower bound
\begin{equation}\label{eq:fanbase}
       (\log L)\int\left(\sum_{i=1}^d h_{U_i}
                                 -\min_i h_{U_i}\right)d\mu.
\end{equation}

For an upper bound realize the outputs using $d-1$ binary splits
of the \emph{same} input $x'$. At boundary $i$ the binary split
supplies $u_i$ on $U'\vee R_i$ and $x'-u_i$ on $U'\vee L_{i+1}$.
By nesting, these copies cover $R_{i+1}$ and $L_i$, respectively. These are exactly the independent
parameters of the required output, with the original label retained.
On $R_i$ compute $u_i-u_{i-1}$, and on $L_i$ compute
$(x'-u_{i-1})-(x'-u_i)$. At the endpoints use $u_0=0$ and
$x'-u_d=0$. On $U'$ both formulas are available. Each vertex of
$U_i$ belongs to at least one of these sets. Add the indicated
basis labels locally and delete the extra copies, retaining the
central tuple. This gives the prescribed integer tensor by restriction.
The increase from the binary splits before deleting any copies has
nominal part
\[
                  (\log L)\int\sum_{i=1}^{d-1}
                     \max(h_{U_i},h_{U_{i+1}})\,d\mu .
\]
This equals \eqref{eq:fanbase}. Indeed $L_i$ increases by inclusion and
$R_i$ decreases, so the sequence $h_{U_i}(P)$ decreases to a minimum
and then increases. Its adjacent maxima sum to its total less one minimum.

For the error at boundary $i$, work on the unit circle in the open
semicircle. If the angle $\phi$ of $P$ satisfies $\phi\le\theta_i$,
then for $\theta_i\le\theta\le\pi/2$
\[
 n(\theta)\cdot P\le-\sin(\theta-\phi)
        \le-\min\{\sin(\theta_i-\phi),s'\}
\]
by concavity. Thus $h_{R_i}$ is $O(D_0)$ and is zero unless $s'$ or
$|\sin(\theta_i-\phi)|$ is $O(D_0/M)$. On the other side the same
estimate holds for $h_{L_{i+1}}$ by reflection. Outside the semicircle
$U'$ absorbs both walls. The overlap integral in \eqref{eq:spliterr}
is therefore $O(D_0^2/M)$ independently of the angles.

Finally take $M=Q^A$, $M'=Q^{4A}$, $a=8A\log Q$ at every split,
for a sufficiently large constant $A$ depending only on $q$.
Every path crosses a bounded number of stages, so
$\log L\le h+O_q(A\log Q)$ throughout. The combined error is at most
\[
 O_q\left((h+A\log Q)
   (M^2/M'+bD_0^2/M)+(M'+bM)e^{-a}\right)\le\varepsilon
\]
by increasing $A$, since $Q\ge4$ and $h,b,D_0,\varepsilon^{-1}\le Q$.
Each route has one initial cut and at most one simultaneous
stage, using $O(1)$ added points per output. In the simultaneous stage
$|u_i-u_{i-1}|\le L+|x'|$, with all $u_i$ chosen at once. In
particular, implementing the upper comparison with $d-1$ binary
splits does not iterate the width increase $d-1$ times. This proves
\eqref{eq:fanwidth} and the stated size bounds.
\end{proof}

\subsection{The factors and their directions}\label{sec:seedgates}
We use the angular restriction of \OAI, Section 17. Write $R=R_j$,
$\tau=\tau_j$, and choose
\[
  k=\begin{cases}
       m,&j<N/2,\\
       q,&j\ge N/2,
     \end{cases}
   \qquad B=R^{C_{\rm f}} .
\]
For all sufficiently large $m$ one has $R_*\le R\le m^8$. In the
low range $R\ge(N/2)^4\ge m^4$, so $k\le R$ in both ranges.
Take a fixed $C_{\rm f}\ge1$ large enough that in the low range
$\max L\le B$ and $\operatorname{dist}(L^\circ,\R\setminus L)
\ge B^{-1}$. This is possible by the polynomial bounds of
Lemma~\ref{lem:prime}. All estimates for the filtered power through
Section~\ref{sec:filtered} are for large $B$, uniformly for $k\le B$.
In the high range $k=q$ is fixed, so $R_*$ can ensure every required
threshold. In the low range $B$ tends to infinity with $m$. In both
ranges $B$ is bounded by a fixed power of $m$ independently of the
eventual choices of $C_r,C_N$. The later angular estimates use
$u=mM_0\to\infty$ even at the last digit.
Our geometric scales are
\[
\begin{array}{lll}
 \chi=B^{-12},& T_0=B^{120}, & U=B^{130},\\
 g=B^{-200},& w_f=B^{-250},& W_0=B^{5000}.
\end{array}
\]
Here $g$ separates the input slopes and $w_f/g=o(\chi)$ makes
the choice of representatives inside a bin immaterial.

For a positive integer $n$ use a free vector label
$Y\in\{0,\ldots,q-1\}^n$ and an independent free permutation $\pi$
of its lanes, with $(\pi Y)_{\pi(i)}=Y_i$.
For low digits take a second independent such vector $A_0$. Place the input
diagonals on $K_{\rm in}$ and the permutation diagonal on $S$,
where
\begin{align*}
 K_{\rm com}&=\conv\{O,W_0(-1,0),W_0(-T_0,-1)\},\\
 K_0&=\conv\{O,W_0(-1,0),W_0(1,1)\},\qquad
 K_{\rm in}=K_0\vee K_{\rm com},\\
 S&=[-B^{6000},B^{6000}]\times[-B^{6000},0].
\end{align*}
Every node is held at least on $K_{\rm com}$. For $s>0$,
$h_{K_{\rm in}}=W_0\max(0,s+r,-T_0s-r)$, so the small-support
directions of $Y$ are near negative slopes. Let $b=\pi Y$.

\smallhead{Two exact decompositions}
The first is a fan as in Lemma~\ref{lem:fan} with $D_0=W_0$.
Use the vertical antipodal pair and divide the slope interval
$[-U,U]$ in $s>0$ into $\lceil 2U/w_f\rceil$ equal closed bins,
called regular bins. The remaining arcs give two unbounded bins
in $s>0$ and the opposite semicircle. The name \emph{packet}
refers to a summand together with its prescribed sector and
holding polytope. The support estimate applies off the open sector.

The second decomposition creates a gap about slope zero. Apply
Lemma~\ref{lem:exactsplit} with the two segments from $O$ to
$B^{210}(3g,-1)$ and $B^{210}(3g,1)$, respectively. Call the two
summands up and down. Their additional supports are
$B^{210}(3gs-r)_+$ and $B^{210}(3gs+r)_+$. Thus on $s>0$ the up
support is at least $B^{10}s$ for $r/s\le 2g$, and the down support
has this bound for $r/s\ge-2g$.

\smallhead{Coefficients and their products}
For high digits run the gates below on the integer input $Y$.
For low digits start with $A_0+\lambda Y\in\Z[\lambda]^n$ of
assigned degree one. Addition requires equal assigned degrees,
multiplication adds them, and all other gates preserve them.
At assigned degree $i$ split the $i+1$ coefficients separately,
using common walls and fresh labels. The actual degree may be
smaller. Call the coefficient of $\lambda^i$ the leading signal
even when it is zero.

In the $q$-typical summand a product of two such arrays
$X_a=\Phi_N(x_a)$, $Y_b'=\Phi_N(y_b)$ has array
\[
                 Z_e=\prod_{a+b=e}(X_a\star Y_b').
\]
Thus the top coefficient uses one eñe product, every lower one
contains a lower input in each factor of the ordinary product, and
a split at any index is just an ordinary factorization there.
These three properties will be used separately. All integer
coefficients of the computed polynomials are retained
for the tests at primes $p\ne q$. The fresh label ranges at a split
are specified by upper bounds, independent of the actual older
labels. Thus a zero coefficient may itself have nonzero shares.

\smallhead{The two branches}
We describe the leading signals. The same operations are performed
on the entire polynomial when present. More explicitly, $Y$ then
denotes the leading coefficient of $A_0+\lambda Y$, and $b$ the
leading coefficient of $\pi(A_0+\lambda Y)$. Use the same walls for
every lane and coefficient of a vector. Gap split $b=u+a$ with $u$
up and $a$ down, and start with $v_1=u$. To multiply by $u$ use
\[
           uv=\pi\big(Y(\pi^{-1}v)\big)-av .
\]
Products are coordinatewise. Both products on the right now have
separate input slope ranges. At step $2\le i\le k$ take as the two
pairs, of assigned degrees $1,i-1$,
\[
                 (Y,\pi^{-1}v_{i-1}),\qquad (a,v_{i-1}).
\]
Fan split both factors of each pair. Use first packets $x$ with a
regular bin $I_x\subset[-U,-g]$ and second packets $y$ with a regular
bin $I_y\subset[g,U]$. For every accepted pair in the same branch
fan split $xy$. Keep an output packet $w$ exactly when its bin
$I_w$ is regular and some triple of slopes $a_z\in I_z$ satisfies
\begin{equation}\label{eq:retain}
              \left|\frac{a_y-a_w}{a_y-a_x}-\frac1i\right|
                 \le\chi .
\end{equation}
At $P_w=P_x+P_y$ with positive horizontal coordinates, the ratio
on the left before subtraction is $s(P_x)/s(P_w)$. The final sum
at this stage is
\begin{equation}\label{eq:seedstep}
          R_i=\pi\left(\sum_{\rm first\ branch} w\right)
                    -\sum_{\rm second\ branch}w ,
\end{equation}
summing the retained packets only, with an empty sum interpreted
as zero. Discarding a packet from this sum never deletes its
holding copies from the tensor. When $i<k$, gap split $R_i$
and take its up packet for $v_i$. Set $v_k=R_k$.
The stage symbol $R_i$ in \eqref{eq:seedstep} is local to this
recursion. The accuracy parameter remains $R=R_j$.

Before a gap split or splitting $xy$ we need only $K_{\rm com}$.
The factor fans inherit $K_{\rm in}$ for $Y$ and the gap extensions
of $K_{\rm com}$ for $a,v_{i-1}$. The latter up extension is
contained in $S$, since even its extra tip $(3B^{10},-B^{210})$
lies in $S$. This gives the same holding for $\pi^{-1}v_{i-1}$.
The outer permutation uses $K_{\rm com}\subset S$. These holdings
justify each gate by local computation. At a required vertex we
may first supply the input copies for free from existing holdings,
then use a basis map that leaves the old indices in place and appends
the computed value. We retain all these copies. In particular every
use of a holding in the tag test is witnessed in the original tensor.
All lane counts can be chosen after fixing the geometry.

\subsection{Cost, initial comparison and mirror estimate}
Write $o_j=v_k$. In the low range let $\sum_{e=0}^k C_e\lambda^e$
be the full output, so that $C_k=o_j$. Set
\begin{equation}\label{eq:lowz}
 z_j=q^{j-k}\sum_{e=0}^k C_e q^e,\qquad
 \Phi_N(z_j)=\prod_{e=0}^k V_{q^{j-k+e}}\Phi_{N-j+k-e}(C_e).
\end{equation}
All shifts are nonnegative since $j\ge k$. Take as low signals the
coordinates of $A_0+qY$, held explicitly on $K_{\rm in}$, with
band $L/k$, lower endpoint bound $m^{-\xi}/k$ and destination
$10kD$. They have bounded log width for fixed $q$. The band is
still a fundamental domain up to endpoints and
\eqref{eq:angular} costs $O_q(nm^{1+\xi})$ since
$\int s_+\,d\mu=1$. In the high range at this stage there are no
low signals, and $z_j$ will be constructed later.

\smallhead{Width and errors}
There are $b_f=O(B^{380})$ bins. At a stage there are four factor
fans and at most $2b_f^2$ product fans. Including coefficients and
all stages gives $O(k^2b_f^2)=O(B^{762})$ scalar fan splits per lane.
Use error $B^{-900}$ for each. Under the provisional bound $h\le B^4$,
the $Q$ of Lemma~\ref{lem:fan} is $O(B^{6284})$, so every fan adds
$O_q(\log B)$ to log width. In gap splits use $a=500\log B$ in
Lemma~\ref{lem:exactsplit}, with the same width cost. At a split
choose the bound $h$ for its particular input vector, uniformly over
its coefficients and lanes. Each fresh fan
of $Y$ or $a$ starts with its original width bound. Hence each
degree-one factor entering a multiplication has log width $O_q(\log B)$.
Each product coefficient has at most two terms and the stage sum
has at most $2b_f^3$ terms. No stage
adds a number of terms depending on $n$, since each permutation
only reindexes the lanes. With $H_i$ a common upper bound through
stage $i$, the split estimates and these sums give
$H_1\le C_q\log B$ and $H_i\le H_{i-1}+C_q\log B$ as long as
the provisional bound holds, increasing $C_q$ if necessary. Running
the same argument up to a first violating operation rules one out,
since $C_q k\log B<B^4$ for large $B$. Thus the log width is
$O_q(i\log B)$ at degree $i$.
All the specified polytopes have polynomial size in $B$. In
particular \eqref{eq:lowz} gives
\[
                      h_{z_j}\le j\log q+O_q(m\log m).
\]
The two gap segments have simultaneous positive support only when
$s>0$ and $|r|<3gs$. The smaller support is then at most $3B^{10}$
on the unit circle. Formula \eqref{eq:spliterr} bounds a gap error by
$O_q(B^{4+10}g+B^{210-500})=O_q(B^{-186})$. There are $O(k^2)$
such splits. Including fan errors, the total per lane is
$O_q(B^{-120})$.

\smallhead{Two changes of order}
Write $T_j$ for the current tensor, $T_j^*$ for the tensor after
the prescribed low copies, and $B_j$ for their allowance.
In the low case these copies give $A_0$ exactly. We may supply them
before all splits, when $A_0$ is an independent diagonal. The cost
is then
\[
                B_j=n(\log q)\int (10ks-h_{K_{\rm in}})_+\,d\mu .
\]
Indeed $A_0+qY\equiv A_0\bmod q$ and each of the $n$
independent coordinates of $A_0$ contributes the width increase of a
$q$-term diagonal. The initial diagonals have identical values under
both functionals. Use the same choices of bounds and fresh alphabets
in both orders. The nominal split increments are then the same with
or without the copies, whence
\[
        \cJ(T_j^*)-\cH(T_j)= B_j+O_q(nB^{-120}).
\]
This holds also for the high seed, with $B_j=0$.

Next let $C_b$ denote the increment in $\cJ$ for copying
$b=\pi Y$ at $V=(-1,1)$ in $T_j^*$. Move this copy ahead of all
splits. The independent $A_0$ and its copies cancel if present.
Apply Theorem~\ref{th:mirror} at $T_0$ to finite generating sets
of $K_0,K_{\rm in},S$ containing $O$, with the first two nested.
Indeed, when $s>0$, $h_{K_0}=W_0(s+r)_+$ and $h_{K_{\rm in}}$
agrees with it for $r\ge -T_0s$. The top edge of $S$ covers the
horizontal projection of $K_0$ and $[-T_0,T_0]$. The omitted integral
over $r>T_0s$, $s>0$ is bounded by
$\tfrac12\int_{T_0}^\infty t^{-2}\dd t=1/(2T_0)$.
Choose $n$ large enough for
a further loss at most $B^{-120}$ per lane and return the copy to
its final position. This gives
\begin{equation}\label{eq:seedmirror}
 \frac{C_b}{n}\ge(\log q)\int_{\{s>0,\ r>s\}}(r-s)\,d\mu
                                  -O_q(B^{-120}).
\end{equation}
No rate in the mirror theorem is needed.

\subsection{Stability and the high seed}\label{sec:seed}
At every retained product let $d_{xy}=\min I_y-\max I_x\ge2g$.
The witness in \eqref{eq:retain} has its ratio in $[0,1]$,
since $2\le i\le B$ and $\chi=B^{-12}$. Write $a/b$ for its
ratio and $a'/b'$ for that of any other triple. Then
\[
 \left|\frac{a'}{b'}-\frac{a}{b}\right|
 \le\frac{|a'-a|+|a/b|\,|b-b'|}{b'}
 \le\frac{4w_f}{d_{xy}}=O(B^{-50}).
\] Thus
\eqref{eq:retain} holds with $2\chi$ for every triple, including
endpoints.

For $j\ge N/2$ take $M_0=B^{210}$. The final step has $i=k=q$.
By \eqref{eq:seedstep}, $o_j$ is a signed sum of at most
$2b_f^3=\mathrm{poly}(R_j)$ packets $w$, with only the first branch
permuted. The permutation is held on $S\supset\{\pm1000D\}$.
For every triple of slopes in each packet we have
\[
      a_x<a_w<a_y,\qquad
      \frac1{2q}\le\frac{a_y-a_w}{a_y-a_x}\le\frac2q .
\]
The intervals have positive lengths at most $w_f\le d_{xy}/q^2$.
All endpoints in absolute value and $1/d_{xy}$ are bounded by
$M_0$, with $1000q\le M_0\le\mathrm{poly}(R_j)$.
The log widths of $x,y,w,o_j$ are $O_q(\log R_j)$.
The supports of $x,y$ off their open sectors are at least
$W_0\|P\|\ge M_0^{10}\|P\|$. On $1/2\le s\le2$, the support of
$w$ off its open sector exceeds $100$. Throughout the closed sector
of $w$ in this strip, the other outputs in the split of $xy$ have
the same lower bound and sum to $xy-w$.

Finally all first factors come from just two fans, those of $Y$
and $a$. Counting each vector packet once regardless of reuse, we
obtain
\[
          \sum_x\int_{\{s>0,\ r/s\in I_x\}}s\,d\mu
             \ \le\ 2\int s_+\,d\mu=2 .
\]
This uses disjoint interiors within each fan. It permits reuse
of the low signals in Section~\ref{sec:high}. The next section
establishes the residue increment of $o_j$ and completes the low
case of Proposition~\ref{in:digit}.

\section{The residue of the filtered power}\label{sec:filtered}

We complete the low digits and establish the residue estimate for the
high seeds in Proposition~\ref{in:digit}. Following \OAI, Section 18,
we compare the filtered power $o=v_k$ with $b=\pi Y$.
First we put a compact support on the localized classes in a graded
quotient of the eñe ring. Multiplication adds supports up to inclusion,
and Frobenius preserves their location after normalization by degree.
The two slope ranges give subalgebras intersecting in zero in
positive degree. This recovers the power by projection.
For the increment we restrict the output probe from the start to
the profile $F$ of the actual read. Only the input probe needs to
account for a full cone of directions.

\subsection{Propagation in a horizontal band}
Fix the digit $j$ and abbreviate $o=o_j$ and, for low digits, $z=z_j$.
Write $h_x$ for the support function of the polytope holding $x$. We first record the effect of
\eqref{eq:retain} on a splitting of a momentum $P=(s,r)$.
For a retained output $w$ of the product $xy$ at stage $i$, suppose
$s\ge B^{-2}$ is finite and $r/s\in I_w$. Then
\begin{equation}\label{eq:fraction-bound}
 \left.
 \begin{aligned}
 P&=P_x+P_y,\\
 h_x(P_x),\,h_y(P_y)&\le B^4
 \end{aligned}
 \right\}
 \quad\Longrightarrow\quad
 \left|\frac{s(P_x)}s-\frac1i\right|\le 3\chi .
\end{equation}
Indeed, either a factor momentum is in the open sector of its bin
or its norm is at most $B^4/W_0$. Use its slope in the first case,
any slope in the bin in the second. Put $s_x=s(P_x)$, $s_y=s(P_y)$.
In either case $|r(P_x)-a_xs_x|\le(1+U)B^4/W_0$ and likewise for $y$,
so
\[
 \left|\frac{s_x}{s}-\frac{a_y-r/s}{a_y-a_x}\right|
 \le\frac{2(1+U)B^4}{W_0s(a_y-a_x)}
 \le \frac{(1+U)B^6}{W_0g}=o(\chi).
\]
Combine this with the $2\chi$ tolerance for arbitrary choices in
the three closed bins.

In the compact space $\cM$ of the tag test, $h_w(P)\le B^4$ and
$s\ge B^{-2}$ finite already force $P$ into the finite plane in
the closed sector of $w$. For a splitting as above take a net of
finite triples tending to it, with both supports at most $2B^4$.
Each summand's horizontal coordinate is bounded below by
$-2B^4/W_0$. Their sum stays bounded, so both coordinates stay
bounded. The regular bins have bounded slopes, and outside them
the norm is bounded. This proves finiteness of both summands and
justifies \eqref{eq:fraction-bound} for the closed addition relation.

Follow the circuit from its input, counting sums, permutations and
splits as single operations, and each product with its output split
and retention as one operation. Keep all intermediate nodes except
the unsplit products and the discarded outputs of these products.
The height $d$ is the longest number of operations to a node,
so $d=O(k)$. Given a closed interval $I\subset[B^{-2},q]$, a node
of degree $i$ and height $d$ is tested where $s/i$ belongs to $I$
trimmed by $dB^{-8}$ at each end. Call this the node's band.

\begin{lemma}\label{lem:filter-propagation}
For each of the following assertions separately, if the input
satisfies it for all $s\in I$, then every node satisfies it on its
own band. In part~1 the band includes every point of $\cM$ with
the specified horizontal coordinate. Parts~2 and~3 use the
ordinary plane.
\begin{enumerate}
\item For low digits, the value at $\lambda=q$ passes tag $i$
after reduction at the test prime $p$.
\item For low digits, every coefficient below degree $i$ is known
modulo $q^N$ on a homogeneous profile at least one on the band.
\item For either construction, the degree-$i$ coefficient modulo
$q$ has depth at least $ci\psi(s/i)$ after the prescribed probes,
where $0<c\le1$ and $\psi:I\to[0,q]$ is convex, piecewise affine
and $2$-Lipschitz.
\end{enumerate}
Part~1 uses only the copies in $T_j$. For the last two properties
the ambient tensor includes the low residue copies. For each
coordinate and coefficient concerned, a single derived profile
suffices throughout the indicated band.
\end{lemma}
\begin{proof}
Use induction on height. The tag argument invokes only the
axioms of Section~\ref{sec:test}. In the other two arguments,
take the maximum of each profile with its holding bound, using
Lemma~\ref{lem:baseline} and Proposition~\ref{marginal} for finite
reads, and the depth rules of Section~\ref{sec:probes} for probes.
The required profile levels are at most $\max(1,kq)<B^3$. Sums and
signs preserve each assertion by the union rule for spectra and by
minima of profiles. For a zero signal an arbitrarily large multiple
of $s_+$ suffices on the band.
At a fan or gap split at most one output has support below $B^4$,
by disjointness of the open sectors and the gap bound $B^{10}s$.
For the tag assertion this remains true at the compactified
points. Indeed it holds with threshold $2B^4$ on approximating
finite points when $s\ge B^{-2}/2$, so two limiting supports
below $B^4$ would give a contradiction. All but the possible
exception therefore pass tag $m$. The exception is recovered by
subtracting the others from the input. In the two profile
calculations an output $w$ has the single bound
\[
 \max\{h_w,\min(f,\min_{w'\ne w}h_{w'})\}
\]
when the input has bound $f$. This also explains why the assertion
is uniform if the exceptional output changes with the momentum.

For a permutation, multiply by its matrix entries and sum. In a
splitting $P=P_0+P_1$ with $h_S(P_0)\le B^4$, the controller contributes
$|s(P_0)|\le B^{-5996}$, so $P_1$ is in the preceding band. This
horizontal bound applies in $\cM$ as well, since $h_S$ dominates
$B^{6000}|s|$. Thus both horizontal coordinates in a contributing
splitting are finite, even if a vertical coordinate is infinite.
The operand's tags suffice without any positive contribution from
the controller. Each lower coefficient still supplies one unit of
the known profile. In part~3, if $i$ is the operand degree, then
\[
 ci\psi(s(P_1)/i)\ge ci\psi(s/i)-2c|s(P_0)|.
\]
The controller support covers this loss. If it is larger than $B^4$
it supplies both profile inequalities on its own and excludes the
controller from the last spectrum.

Finally consider one retained output $w$ of the split of $xy$.
It suffices to bound the unsplit product at $h_w(P)\le B^3$.
All the other outputs, including discarded ones, then have
support at least $B^4$. Subtraction as above will give the claim.
When both operand supports are at most $B^4$, \eqref{eq:fraction-bound}
and $s\le kq$ give
\[
 |s_x-s/i|\le3\chi s<B^{-8},\qquad
 |s_y/(i-1)-s/i|=\frac{|s_x-s/i|}{i-1}<B^{-8}.
\]
Thus both arguments lie in the preceding bands. Both are positive,
so tags $1$ and $i-1$ add without the exception at the origin.
Evaluation at $\lambda=q$ commutes with the product and every
integer sum, hence these are the tag bounds for the tested values.

For the known coefficients, the term of degree $e<i$ is a sum
over $a+b=e$, $a\le1$, $b\le i-1$. Either $a<1$ or $b<i-1$.
For each such pair at least one operand therefore has known profile
at least one at its respective argument. The other profile is
nonnegative. The eñe product rule gives their infimal convolution,
and the sum uses the minimum over the finitely many pairs.
For the leading coefficients the same convolution gives
\[
 c\psi(s_x)+c(i-1)\psi(s_y/(i-1))\ge ci\psi(s/i).
\]
If an operand support exceeds $B^4$, that splitting is absent from
the last spectra and satisfies both profile inequalities by the
holding bound. This covers all splittings, as needed before
taking the infimum. The maxima and minima in this induction
select a single profile for each requested signal, with no choice
of read depending on a particular momentum.
\end{proof}

For the low digit take $I=[1/k-B^{-4},1/k+B^{-4}]$.
For $l\in L^\circ$ and $s\in I$ we have
$|ksl-l|\le k l B^{-4}\le B^{-2}$.
The buffer $B^{-1}$ gives $ls\in\operatorname{int}(L/k)$, and
$10ks>3/4$. Thus $A_0+qY$ has tag one there. In the residue context
the new copy determines $A_0$ itself, with profile $10ks_+\ge1$.
The total trimming is $O(kB^{-8})=o(B^{-4})$. At $s=1$, the lemma
gives tag $m$ for the evaluated output and hence for $z$ in
\eqref{eq:lowz}, since $p\ne q$. Each coefficient $C_e$, $e<k$,
has a homogeneous known profile $f_e$ with $f_e(1,r)\ge1$ for
every real $r$. For $s>0$ this gives
$f_e(s,r)=sf_e(1,r/s)\ge s$. On $s\le0$ nonnegativity suffices.
Consequently the comparison of the correction is known on $s_+$,
since \eqref{eq:lowz} gives
\[
 \Xi_{\rho,N}(z-q^jo)
    =\prod_{e<k}\Xi_{\rho,N}(C_e)^{q^{j-k+e}} .
\]
Transport by \eqref{eq:contactread} gives the required identity
\[
 \frac{\Phi_N(z)}{V_{q^j}\Phi_{N-j}(o)}
   =\prod_{e<k}\Phi_N(C_e)^{q^{j-k+e}} .
\]
Both sides are known on $F\le s_+$. All the displayed powers are
ordinary, and the derivation persists in extensions.

\subsection{Localizing the leading coefficients}
For both types of digit reduce the leading signals modulo $q$.
Use the depths of Section~\ref{sec:probes} and put
\[
 c=B^{-60},\qquad \sigma=B^{-45},\qquad
 \eta=B^{-2},\qquad \varepsilon=B^{-40}.
\]
On a uniform partition of $[1,q]$ of mesh at most $B^{-50}$, let
$\psi$ interpolate $(1-3q\eta)t+\eta t^2$ linearly. It meets the
hypotheses of Lemma~\ref{lem:filter-propagation} and
$(1-3q\eta)t\le\psi(t)\le t$. Probe each lane of $Y$ at
$X_0(P)=c\psi(s)$ on $1\le s\le q$, tapering linearly to zero
over an additional length $c$ on either side. Denote this list by $X$.
As $O(kB^{-8})=o(\eta)$, part~3 of
Lemma~\ref{lem:filter-propagation} for $I=[1,q]$ gives every node
leading depth at least $ci\psi(s/i)$ on
\begin{equation}\label{eq:filter-band}
             1+\eta/2\le s/i\le q-\eta/2.
\end{equation}

The next bound says that a small increase of depth at the output
can be transferred back to the permuted input $b$.
\begin{lemma}\label{lem:filter-tangent}
After $X$, the signal $o-b$ has depth at least
\[
       c(1+\sigma)k\psi(s/k)
       \quad\text{for}\quad
       P\in\Omega,\qquad 1+2\eta\le s/k\le q-2\eta .
\]
\end{lemma}
\begin{proof}
We measure depth in units of $c$ until the end of the proof.
A copy with support $h$ still gives at least $h$ in these units.
Choose one mesh cell meeting $[1+2\eta,q-2\eta]$, a point $t_0$
in the intersection and the affine extension $\ell(t)=\alpha t+\beta$
of $\psi$ on the cell. We have $|\alpha|\le2$, $\beta=O_q(\eta)$ and
\begin{equation}\label{eq:affinegap}
 \psi(t)-\ell(t)>\varepsilon
 \quad(1\le t\le q,\ |t-t_0|\ge w_0=B^{-15}).
\end{equation}
Indeed the quadratic minus its secant is $\eta(t-a)(t-b')$
for cell endpoints $a,b'$, giving a lower bound
$\eta(w_0-B^{-50})^2$ there. Use the tilted affine functions
\[
 L_i(P)=\alpha s+i\beta-\kappa(2T_0s+r),\qquad
 \kappa=\sigma/T_0 .
\]
Their essential feature is $L_i(P)+L_j(Q)=L_{i+j}(P+Q)$.

\smallhead{The filtration and its supports}
We work in the polynomial algebra over $\F_q^I$ of
Section~\ref{sec:probes}, where $I$ here denotes the center label
set. Use a separate indeterminate for each actual invocation of
the symbolic split rule below. All the indicated splits are made in
one common extension of that algebra. In particular the same
occurrence of a node in different products can always use the
same representative. The number of nodes, lanes and mesh cells is
finite for the fixed construction.

Use the eñe summand $\Psi$ of \eqref{eq:qjet}. In degree $i\ge0$
and for $a\ge0$ let $\mathcal D_{i,a}$ consist of the $\Psi(x)$
for which $x$ has a derived depth $cf$ with $f\ge L_i+a$
everywhere. Call $f$ a witness. Although $L_i$ can be negative,
the witness is always nonnegative. Put
\[
 \mathcal D_i=\mathcal D_{i,0},\quad
 \mathcal N_i=\mathcal D_{i,\varepsilon},\quad
 \mathcal G_\varepsilon=\bigoplus_{i\ge0}\mathcal D_i/\mathcal N_i .
\]
The minimum rule gives additive subgroups. The convolution and
power rules with the affine identity give
\[
 \mathcal D_{i,a}\star\mathcal D_{j,b}\subseteq
 \mathcal D_{i+j,a+b},\qquad
 (\mathcal D_{i,a})^{\star q}\subseteq\mathcal D_{qi,qa}.
\]
The sum is external, so each degree keeps its own copy. We obtain
a graded algebra and a Frobenius map
$\mathcal G_\varepsilon\to\mathcal G_{q\varepsilon}$ multiplying
degrees by $q$. Composing with reduction to $\mathcal G_\varepsilon$
gives ordinary Frobenius in that algebra.
The controller entries belong to $\mathcal D_0$, since
\[
 h_S(P)-L_0(P)
 \ge (B^{6000}-3)|s|+(B^{6000}-\kappa)(-r)_+ .
\]
Their row sum provides the unit in degree zero.

For a witness $f\ge L_i$ write
$A(f)=\{P:f(P)<L_i(P)+\varepsilon\}$ for its exceptional set.
For a class $\zeta$ of degree $i$ define
\[
  \mathcal S_{i,\varepsilon}(\zeta)=\bigcap_f\overline{A(f)}
\]
using all such witnesses for a fixed representative. This is
independent of the representative. Indeed adding an element of
$\mathcal N_i$ permits a witness given by a minimum with one
which reaches the threshold everywhere. Its exceptional set is
unchanged. The reverse change gives the converse inclusion.

Restrict for the moment to classes admitting some $f$ with
$\overline{A(f)}$ compact. Given any open neighborhood of the
intersection, the part of this compact set outside the neighborhood
is covered by finitely many complements of $\overline{A(f')}$.
Taking the maximum with these finitely many witnesses gives a
compact closed exceptional set inside the neighborhood. In particular
$\mathcal S_{i,\varepsilon}(\zeta)$ is empty exactly for the zero class.
Suppressing subscripts for the first two rules gives
\begin{align*}
 \mathcal S(\zeta+\zeta')&\subseteq\mathcal S(\zeta)\cup\mathcal S(\zeta'),\\
 \mathcal S(\zeta\star\zeta')&\subseteq\mathcal S(\zeta)+\mathcal S(\zeta'),\\
 \mathcal S_{qi,q\varepsilon}(\zeta^{\star q})&\subseteq q\mathcal S_{i,\varepsilon}(\zeta).
\end{align*}
In the first inclusion the degrees agree. For chosen witnesses the
minimum gives the union, and convolution gives a subset of the
Minkowski sum of the exceptional sets. Indeed an infimum of sums
of nonnegative excesses below $\varepsilon$ supplies a decomposition
with both excesses below $\varepsilon$. Sums of compact sets are
compact, so one can pass to closures and shrink the neighborhoods
of the two supports. The power rule dilates both the exceptional set
and the threshold. In particular all these operations preserve the
compactness hypothesis.

Divide the support in degree $i>0$ by $i$. Products now take
degree-weighted barycenters and Frobenius sends each normalized
support into itself. Thus the classes admitting compact closed
exceptional sets and normalized supports in $s>0,\ r/s\ge2g$ form, in direct
sum over positive degrees, a possibly nonunital subalgebra over
$\F_q$. The same holds for $s>0,\ r/s\le-2g$. Their intersection
is zero by the empty-support criterion. We will apply this
directness to the intermediate down packets.

For calculations we retain individual witnesses. To prove two
representatives equal it suffices to attain the threshold for their
difference on the union of their exceptional sets. Elsewhere the
original profiles suffice, and one takes the maximum.

\smallhead{Representatives}
For a genuine leading signal $x$ of degree $i$ at any of the nodes,
choose a profile $f_x$ above $h_x$ everywhere and above $i\psi(s/i)$
on \eqref{eq:filter-band}. Write $x=x^\sharp+x^\flat$ using one
symbolic split with profiles
\begin{align*}
 f_x^\sharp&=f_x+B^{20}(|s/i-t_0|-B^{-3})_+,\\
 f_x^\flat&=f_x+B^{20}(B^{-3}-|s/i-t_0|)_+ .
\end{align*}
Their minimum is $f_x$. The second profile is at least $B^4$ when
$|s/i-t_0|\le B^{-3}/2$. Write $[x]$ for the class of $\Psi(x^\sharp)$
in degree $i$, leaving the assigned degree implicit. To justify this notation we check that
$f_x^\sharp\ge L_i$ everywhere, with exceptional set contained in
\begin{equation}\label{eq:tangent-exception}
 |s/i-t_0|<w_0,\qquad s\ge i,\qquad
 |r/s|<U,\qquad h_x(P)< L_i(P)+\varepsilon<B^2 .
\end{equation}
Outside $|s/i-t_0|\le 2B^{-3}$, use
$L_i+\varepsilon\le O_q(|s|+i)+\kappa(-T_0s-r)_+$.
The first term is covered by the added penalty since $i\le B$,
the second by $h_{K_{\rm com}}$. Inside the window we have
\eqref{eq:filter-band} and $s\ge i$. For $r/s<-2T_0$ the common
wall $W_0(-T_0s-r)_+$ suffices by itself. Otherwise
$L_i\le i\ell(s/i)\le i\psi(s/i)\le f_x^\sharp$.
At an exceptional point \eqref{eq:affinegap} forces
$|s/i-t_0|<w_0$, and also
$\kappa(2T_0s+r)<\varepsilon$. Thus
$-2T_0\le r/s<\varepsilon/\kappa=B^{125}<U$,
and $L_i+\varepsilon\le iq+\varepsilon<B^2$.
In particular \eqref{eq:tangent-exception} bounds the closure of
the exceptional set in a compact subset of $s>0$.

\smallhead{Linear identities and permutations}
In formulas for classes use $+$ for Witt addition and $\star$
for multiplication. Every $\F_q$-linear relation between nodes of
equal degree holds for their classes. On the union in
\eqref{eq:tangent-exception}, the sum of the sharp terms with these
coefficients is the negative sum of the flat terms. The latter have
depth at least $B^4$ there. This proves the assertion, including equality of the classes
when a signal has two choices of these local representatives.
A product requires a separate check below.

If $y=Cx$ is either permutation, then $[y]=C[x]$, acting by
the degree-zero entries $\Psi(C_{ab})$. Indeed the exceptional set
of $h_S$ has $|s|\le B^{-5000}$ and $L_0\le1$, because
$h_S<L_0+\varepsilon$ implies
$|s|\le \varepsilon/(B^{6000}-3)$ and
$(-r)_+\le \varepsilon/(B^{6000}-\kappa)$.
It follows by addition of exceptional sets that the two sides can
only be exceptional at
$|s/i-t_0|<2w_0$ and $L_i+\varepsilon<2B^2$. There the difference
of the underlying signals is $Cx^\flat-y^\flat$, of depth at least
$B^4$. In the convolution for the first term, a controller support
at most $B^4$ allows a change of $s$ by at most $B^{-5996}$ and
so leaves the operand in its flat window. A larger support suffices
on its own.

It follows that each factor before a fan is the sum in the quotient
of its accepted packets. The omitted ones have empty exceptional
sets. In fact \eqref{eq:tangent-exception} forces an open regular
bin, since $s\ge1$ and an off-sector support is at least $W_0s$,
while the three nonregular sectors miss the localized region. The
gap walls inherited by the fan force slopes $<-2g$ for $a$ and
$>2g$ for $v_{i-1}$ and $\pi^{-1}v_{i-1}$. For $Y$, smallness of
$W_0(s+r)_+$ implies $r/s<-1+B^2/W_0<-2g$. Since $w_f<g$, every
bin meeting these restrictions is accepted in the appropriate list.

\smallhead{The product identity}
For each accepted pair the filter satisfies
\begin{equation}\label{eq:filter-star}
         \sum_{w\ {\rm retained}}[w]=[x]\star[y].
\end{equation}
The exceptional sets on either side lie where
$|s/i-t_0|<w_0$, $L_i+\varepsilon<2B^2$, and the slope belongs
to a closed retained bin. For the left side use
\eqref{eq:tangent-exception}. On the right choose a splitting with
both factors exceptional and put $t_x=s_x$, $t_y=s_y/(i-1)$,
$\bar t=s/i$. Then $\bar t$ is the weighted mean of $t_x,t_y$ and
\[
  \left|\frac{s_x}{s}-\frac1i\right|
   =\frac{(i-1)|t_x-t_y|}{i^2\bar t}\le w_0/2<\chi .
\]
The output slope lies between the two bin slopes and satisfies
\eqref{eq:retain} in every closed regular bin containing it.

On this union of exceptional sets we return to the exact integer
identities reduced modulo $q$. The discrepancy is
\[
 \sum_{\rm retained}w^\sharp-x^\sharp y^\sharp
 =-\sum_{\rm retained}w^\flat-\sum_{\rm discarded}w
     +x^\flat y+x^\sharp y^\flat .
\]
The first sum has depth $B^4$ there. The second has the same bound
from the fan walls, including on boundary rays. In the two products every factor profile, including both
profiles of a symbolic split, dominates its bin support. If both supports
are at most $B^4$, \eqref{eq:fraction-bound} places each horizontal
coordinate per degree within $w_0+3\chi s<B^{-3}/2$ of $t_0$.
Thus in each product the flat term contributes at least $B^4$. The same total bound
holds when either support is larger. This proves \eqref{eq:filter-star}.

\smallhead{Recovery by Frobenius}
Summing \eqref{eq:filter-star} over pairs in \eqref{eq:seedstep}
gives
\[
 [R_i]=\pi\big([Y]\star(\pi^{-1}[v_{i-1}])\big)
           -[a]\star[v_{i-1}]=[u]\star[v_{i-1}].
\]
The genuine matrix entries are orthogonal idempotents in each row,
so the permutation respects coordinatewise products even on formal
signals. The right side belongs to the positive-slope subalgebra
by the up walls, and $[v_i]$ also belongs to it when $i<k$. For $i<k$, the down class $[R_i]-[v_i]$
therefore belongs to both slope subalgebras and vanishes.
Starting with $v_1=u$ gives $[o]=[u]^{\star k}$. In the original
polynomial algebra this last equality means that
$o^\sharp-(u^\sharp)^k$ has a profile dominating
$L_k+\varepsilon$ in the scaled units. The equality was proved
using the filtered product identity for each accepted pair and
does not require a bound on the full product off its retained bins.

Now $k$ is a power of $q$. In the unquotiented eñe summand we have
\[
 \Psi(u)=\Psi(u)^{\star k}
 =\Psi(u^\sharp)^{\star k}\,\Psi(u^\flat)^{\star k}.
\]
The first equality uses the genuine residue $u$. The second uses
additivity of Frobenius in the polynomial algebra. The formal signal
$u^\sharp$ need not be fixed. Passing back to the coefficient
at $Z$ with its minus sign gives
\[
 o-b=\big(o^\sharp-(u^\sharp)^k\big)+o^\flat-(u^\flat)^k-a .
\]
For $s/k$ in the chosen cell and $P\in\Omega$ the first term
has depth at least
\[
 L_k(P)+\varepsilon
   =k\psi(s/k)-\kappa(2T_0s+r)+\varepsilon
   \ \ge\ (1+\sigma)k\psi(s/k)
\]
because $4qk\sigma=o(\varepsilon)$. The flat terms have depth
at least $B^4$, using the power bound $k f_u^\flat(P/k)$ for
the second. The down wall of $a$ supplies $B^{10}s$.
Take separate symbolic variables for the finitely many cells and
combine the bounds by a maximum on the same genuine signal $o-b$.
Multiplication by $c$ restores the original units.
\end{proof}

\subsection{Taking the secant on the required aperture}
Put $\Gamma_+=\{s>0,\ r>s\}$, and write
\[
  D_0=\left(\int_{\Gamma_+} s\,d\mu\right)\int_1^q\psi(t)\,\frac{dt}{t^2}.
\]
An integral against $\mu$ over a cone always refers to its unit
directions. For the input probes, even if other probes are present,
the marginal cost per lane is bounded by
\begin{equation}\label{eq:tangent-cost}
  \int(X_0-h_{K_{\rm in}})_+\,d\Lambda
       \le cD_0+O_q(c^2).
\end{equation}
Indeed, on $s>0,\ r<-s$ use the whole profile $X_0$ and send
$(s,r)$ to $(s,-r)$. With $P=t\theta/s(\theta)$ the radial factor is
$s(\theta)\,dt/t^2$, and the two tapers cost $O_q(c^2)$.
Outside that cone, $h_{K_{\rm in}}\ge W_0(s+r)$ leaves only a
slope interval of length $O_q(c/W_0)$ on the support of $X_0$.
This proves the bound by Theorem~\ref{th:probe}.

Extend $\psi$ constantly outside its interval and take the single
output profile
\begin{equation}\label{eq:tangent-output}
 \Phi(P)=\min\left\{ F(P),\ k\psi(s/k),\
 \frac q\eta(s-k(1+\eta))_+,\
 \frac q\eta(k(q-\eta)-s)_+ \right\}.
\end{equation}
It is bounded, vanishes near $O$ and agrees with $k\psi(s/k)$
on $\Omega$ for $1+2\eta\le s/k\le q-2\eta$.
Let $\mathcal O_\lambda$ denote the list of probes of $o$ at
$\lambda\Phi$ in every lane, and set
$E(\lambda)=C(X,\mathcal O_\lambda)/n$.
By \eqref{eq:filter-band} the output probes at $c$ cost zero
after $X$, so
\begin{equation}\label{eq:filter-upper}
 E(c)\le cD_0+O_q(B^{-120}).
\end{equation}

For $\lambda=c(1+\sigma)$ we bound $E(\lambda)$ from below using
the cost of completing the copy of $b$ at $V=(-1,1)$.
The probe $X$ alone gives $b$ depth $X_0$. Indeed $X_0$ is
$O_q(1)$-Lipschitz in $s$, so $h_S\square X_0=X_0$.
Since $b^k=b$, the power rule now gives depth $ck\psi(s/k)$
for $1\le s/k\le q$ on every ray with $s>0$.
On $\Omega$ and $1+2\eta\le s/k\le q-2\eta$ we can increase
this by $c\sigma k\psi(s/k)$. This follows from
Lemma~\ref{lem:filter-tangent}, the output probes and
$b=o-(o-b)$. Taking the maximum with the holding bound for $b$ gives
one derived depth at least as large as all three bounds where they
are used.

Apply the shell estimate \eqref{eq:probe-shell} with
\[
       \rho(P)=k^{-1}\max\{s,\|P\|_\infty/T_0\}.
\]
For $s\le0$ a positive completion cost requires $r>(W_0-1)|s|$,
since the common holding gives at least $W_0(-s)_+$.
The angular measure here is $O(W_0^{-1})$. On each ray the
integral of $(r-s)_+$ over the shell is $O_q(1)$, by the radial
ratio $q$. For $s>0$ the cost with depth zero is exactly
$(\log q)\int_{\Gamma_+}(r-s)\,d\mu$, the main term of
\eqref{eq:seedmirror} from Theorem~\ref{th:mirror}.

On $1+2c\le r/s\le T_0$, the shell is $1\le t=s/k\le q$,
and $r-s\ge 2cs$ covers even the increased depth. The radial
factor is now $s(\theta)\,dt/(kt^2)$. Thus the saving from the
input alone is at least $cD_0-O_q(c^2+c/T_0)$, since the omitted
angles have measure $O(c+1/T_0)$. The additional saving on
$\Omega$ is at least
\[
 c\sigma\Delta\int_{1+2\eta}^{q-2\eta}\psi(t)\frac{dt}{t^2}
 \ \ge\ c\sigma(\Delta\log q-O_q(\eta)).
\]
Explicitly, put $M_+=(\log q)\int_{\Gamma_+}(r-s)\,\dd\mu$.
Since $b$ is $q$-ary, a copy of the residue and a copy of $b$
are the same basis label. The shell comparison therefore gives
\begin{align*}
 \frac{C_b}{n}
 &\le E(c(1+\sigma))+M_+-cD_0\\
 &\hspace{12mm}{}-c\sigma\big(\Delta\log q-O_q(\eta)\big)
    +O_q(c^2+c/T_0+W_0^{-1}).
\end{align*}
Combine this with \eqref{eq:seedmirror}. We obtain
\[
 E(c(1+\sigma))\ge cD_0+
      c\sigma(\Delta\log q-O_q(\eta))-O_q(B^{-120}).
\]
The term $cD_0$ in \eqref{eq:filter-upper} cancels exactly,
including the contributions outside $\Omega$. Since
$c\sigma=B^{-105}$ the secant slope is at least
$\Delta\log q-O_q(B^{-2})$.

Finally $\tau_j\ge c(1+\sigma)$ for large $B$.
Convexity and $E(c)\ge0$ give
\[
 E(\tau_j)\ge(\tau_j-c)(\Delta\log q-O_q(B^{-2})).
\]
Taking $X$ last and using \eqref{eq:tangent-cost} again shows
\[
 \frac1n C(\mathcal O_{\tau_j})
 \ \ge\ \tau_j\Delta\log q-O_q(\tau_j B^{-2}+c).
\]
Because $\Phi\le F$, inequality~\eqref{eq:probe-finite} has
zero integral error for these probes and the finite reads at
$\tau_jF$. The factor $c=B^{-60}$ is at most $R_j^{-60}$ and
$\tau_j B^{-2}\le R_j^{-5/2}$, so the loss is $O_q(1/R_j)$.
This establishes the residue estimate directly for each chosen
$F$, completing Proposition~\ref{in:digit} for low digits. For high
digits it proves the same estimate before the integer correction.

\section{The high digits}\label{sec:high}
At a high position the short filtered power has already obtained the
residue increment. It remains to supply $m$ tags and preserve that
increment. For this purpose we modify $q^jo_j$ by a small integer
correction. Its construction will use only the splits needed to
evaluate the correction itself. The calculation has three settings.
Over $\Z$ the circuit must give bounded integers and every split
must preserve the sum exactly. Modulo a test prime $p$ it will be
compared with a circuit of commuting endomorphisms. Modulo $q^N$
we will prove that its correction is known on $F$. Division by
$\gamma$ occurs only in the comparison at $p$.

The angular clock and the ordered factorization come from
\cite[Sections 19--20]{OAI}. We give the arguments here because we
use one divided-power coefficient across all windows. A single
variable counts revealed pads. The exponential law will make every
positive power of this variable disappear from the fast factors in
the residue calculation.

\subsection{Angular cells and bit signals}
Let $D_c$ count the consecutive dyadic intervals $[d,2d]$ covering
$[m^{-\xi},m^\xi]$, starting at $m^{-\xi}$ and stopping at the first
upper endpoint at least $m^\xi$. From now on $k$ denotes the slot
parameter for the bit identity. Put
\begin{equation}\label{slot}
 k=2mD_c=O(m\mathcal L),\qquad v_0=\frac1{100qk},\qquad
 u=mM_0,\qquad V=u^{40},\qquad Z_0=u^{60}.
\end{equation}
In particular $kr_0<N/2$ for $C_N$ large enough relative to $C_r$.

For a fixed packet let $a=\max I_x$ and put
$\ell(P)=(r-as)/d_{xy}$, with $d_{xy}=\min I_y-\max I_x$ as
in Section~\ref{sec:seed}.
A sector with slope interval $I$ here means $s>0$ and $r/s\in I$.
On the letter sector
$I_x$ one has $-s/q^2\le\ell(P)\le0$, and on the anchor sector $I_y$
one has $1\le\ell(P)/s\le1+q^{-2}$. On $I_w$ the corresponding
interval is $[1-2/q,1-1/(2q)]$, by taking the extreme slopes $\max I_x$
and $\min I_y$ in the ratio of Section~\ref{sec:seed}.
Use the bounded function of direction
\[
 t(P)=\operatorname{clip}_{[-10,10]}
 \left(\frac{s}{\max(\ell(P),\|P\|/(100M_0))}\right)
 \qquad(P\ne0).
\]
Here clipping means projection to the indicated interval. The
denominator on the unit circle is at least $1/(100M_0)$ and is
$2M_0^2$-Lipschitz, since $\|\ell\|\le 2M_0^2$. The quotient has
Lipschitz constant at most $100M_0+20000M_0^4\le M_0^7$.
Start with $2\lceil\pi u^{30}\rceil$ equal arcs and refine at the
two boundary rays of $I_w$. A cell $C$ is the closed cone over one
resulting arc. Its interior excludes the origin. Choose the sampled
time $t_C$ at any unit vector of $C$. Then
\[
 |t_C-t(P)|\le M_0^7u^{-30}\le u^{-20}
                \qquad(0\ne P\in C).
\]
Call a cell an end cell if its arc lies in the closed sector of $I_w$.
All angular subdivisions in this section have an antipodal pair of
cuts, and their sizes are polynomial in $m$.

A fan split is an exact integer decomposition into a piece for each
cell. Its holding polytope gives support at least $Z_0\|P\|$ off the
open cell, including the boundary. We use Lemma~\ref{lem:fan} for all these splits. For each
first-factor list entry $x$ perform one split per lane, reused even
in packets having different clock grids. Split at the boundaries of
$I_x$ and their antipodes. Retain the original holding of
$x$ when making this split. Subsequent split inputs can use the
holding $\{O\}$ alone. Let $x_+$ denote its piece in that sector,
held on $U$, and write $x_+=\sum_b c_b b$ using the binary digits of
its positive and negative parts. The letter $b$ denotes a bit,
so $\Phi_N(b)\star\Phi_N(b)=\Phi_N(b)$. Each bit is held on $U$ by
local decoding. Use a common width bound in the lanes so that the
alphabet, positions and holding polytope can be fixed in advance.

For each bit in each lane, each fast window $[v,2v)$ with
$v=2^h v_0\le32$, $h\in\Z_{\ge0}$, and each $[d,2d]$, take a fresh
independent pad $A_{v,d}\in\{0,\ldots,q-1\}$ on $U$. The low signal
and destination are
\begin{equation}\label{eq:pad}
 L_{v,d}=\gamma b+A_{v,d},\qquad
 \Phi_N(L_{v,d})=(\Phi_N(\gamma)\star\Phi_N(b))\Phi_N(A_{v,d}),
 \qquad V D .
\end{equation}
Use the same pad whenever this entry, bit, lane and pair of intervals
recur. At each test prime $p\ne q$ the multiplier $\gamma$ is a unit.
The copy at $V D$ is of $L_{v,d}\bmod q$, so it recovers the pad
exactly because $q\mid\gamma$ and $0\le A_{v,d}<q$. Assign the band with
endpoints $s_{v,d}=dv/8$ and $qs_{v,d}$. Then
\begin{equation}\label{band-in}
 l[v/4,8v]\subset (s_{v,d},qs_{v,d})\qquad(l\in[d,2d]).
\end{equation}

\subsection{An ordered factorization}\label{sec:ordered}
In the test algebra $\cA$, first split the circle of directions
into two closed semicircles along an antipodal pair of cuts. Within each, recursively
apply the linear cuts of Section~\ref{sec:test} along the remaining
boundary lines, splitting one arc into two at a time. Since each arc
being divided has length at most $\pi$, each cut has the prescribed
effect there. The leaf maps $\mathcal D_C$ obey
\[
 \sum_C\mathcal D_C=1,\qquad
 \spec_j(\mathcal D_C x)\subseteq \spec_j(x)\cap C,\quad 1\le j\le m .
\]
Here and below the sector at an infinite point is interpreted by
limiting direction, as justified below. Put $\mathcal D x=(\mathcal
D_C x)_C$ and $\Sigma v=\sum_C v_C$. These maps give
$\Sigma\mathcal D=1$. For a series $U$ in the first ghost summand
write $M_x$ for multiplication by $x$ on $\cA$ and set
\[
 T_U=\mathcal D\,M_{\g1 U}\,\Sigma\in
                 \operatorname{End}\big(\textstyle\bigoplus_C\cA\big).
\]
Then $T_{UV}=T_U+T_V$ and $T_{U\star V}=T_UT_V$.
In particular all these operators commute and $M=T_{\iota(b)}$
is idempotent. The identity $I$ on the direct sum need not be
$T_{\iota(1)}$. Restricting the operators to particular displacements
need not preserve commutativity.

\smallhead{Weights of the cell blocks}
On a direct sum indexed by the cells give the block from $C$ to $D$
displacement $t_D-t_C$. Adjoin commuting central variables
$\lambda_i$ satisfying $\lambda_i^2=0$, one for each slot.
A nonzero block at the monomial $\lambda_B=\prod_{i\in B}\lambda_i$
of positive degree has slope $(t_D-t_C)/|B|$. For a threshold $v$
the corresponding weight is
\[
        \omega_v(D,C,B)=t_D-t_C-v|B|.
\]
The fast blocks have nonnegative weight and the slow blocks have
strictly negative weight. Weights add on composable blocks with
disjoint slots, and a repeated slot gives zero. This defines a
multiplicative filtration by requiring each block to have at least
a given weight.

On the finite set of blocks and thresholds used below, these cuts
can all be realized by diagonal actions. Replace the sampled times
and thresholds by rationals preserving the signs of the weights,
including zero. Indeed the equalities cut out a rational linear
subspace and all remaining inequalities are open in it. One can
also keep the relations between successive dyadic thresholds.
After a common scaling let the resulting integers be $n_C,b_v$.
Conjugation by the diagonal $z^{n_C}$ and substitution
$\lambda_i\mapsto z^{-b_v}\lambda_i$ give the weight
$n_D-n_C-b_v|B|$. A series with constant term $I$ has only fast
positive blocks exactly when its transform is regular at $z=0$.
It has only slow positive blocks exactly when the transform tends
to $I$ at infinity. Both conditions are coefficientwise and work
over every field. We keep the original real times for estimates.

\smallhead{Factorization by slope}
For any finite partition
of the real line into intervals, every series $\mathfrak E$ of constant
term $I$ has a unique factorization
\[
 \mathfrak E=\prod_{I'\ {\rm decreasing}}F_{I'}
\]
with each factor of constant term $I$ and its positive-degree blocks
supported at slopes in $I'$. Indeed work in increasing total degree.
Subtract all contributions using only smaller positive degrees.
Assign each remaining block to the unique interval of its slope.
This determines the series since any still unknown coefficient
multiplies only constant terms.

Consecutive blocks in a nonzero product add their displacements and
degrees, giving a degree-weighted average of slopes. Thus series
supported in one interval form a group, using the finite geometric
series to invert. Refinement merely factors the affected intervals
by uniqueness. In particular the inverse $W_{I'}=F_{I'}^{-1}$ is
independent of how the complement of $I'$ is partitioned. This
factorization is integral. With finite free matrix blocks the
multiplication map from the ordered product of the interval groups
is an isomorphism of the underlying affine schemes over $\Z$,
since the inverse recursion uses only integral polynomials. For
arbitrary block modules the very same recursion uses only sums,
differences, compositions and block projections.

For letter operators $M_i$ put
$\mathfrak E=\prod_i(I+\lambda_i M_i)$ in a fixed order.
The coefficient of $\lambda_B$ in any of these factors or inverses
is a sum with integer coefficients of paths of composable blocks
using every slot of $B$ exactly once. This follows by the recursion
above, since surviving monomials have disjoint slot sets. Hence
each coefficient is multilinear for the fixed order, even without
commutation. When the letters commute, simultaneous permutation of
slots and their letters leaves the coefficient unchanged. Unused
variables may be set to zero.

\smallhead{Cancellation in a specified slot}
For commuting letters and a window $I'=[v,2v)$, fix a slot of a
coefficient of $W_{I'}$. We may choose a path expression excluding
blocks of this slot with displacement below $v$. Alternatively we
may choose one excluding displacement at least $2v$. To prove the
first assertion, commute the chosen slot to the far right. With
this order fixed split its letter into the blocks below $v$ and
the remaining blocks, and use multilinearity. After factoring
the other slots for the three ranges above, in and below $I'$,
the below-$v$ part of the chosen slot is absorbed into the last
factor by the group property. It does not change $W_{I'}$, so its
contribution to the coefficient containing that slot vanishes.
The remaining part gives the required paths. For the other assertion
move the slot to the far left before splitting. No commutation of
the separated blocks is used. Only one slot and one excluded side
can be prescribed in this argument.

Use at least $2k-1$ slots and cut at $v_0$ to write the product
with identical letters $M$ as
$F_{\rm fast}S_{\rm slow}$, with the fast interval $[v_0,\infty)$.
Let $W=F_{\rm fast}^{-1}$ and let $W_i,S_i$
denote coefficients on $i$ distinct slots. Then
$S_n=\sum_{i=0}^n\binom ni W_iM^{n-i}$. For an integer $k\ge2$ set
\[
 P_k(X)=\sum_{u=k}^{2k-1}\binom{2k-1}{u}X^u(1-X)^{2k-1-u}
         =\sum a_n X^n .
\]
It is zero modulo $X^k$ and one modulo $(1-X)^k$. Therefore $P_k(M)=M$
and its Hasse derivatives of orders $1,\ldots,k-1$ vanish at $M$.
Since $P_k(1+Y)=1-P_k(-Y)$, summation of the coefficient identity gives
\begin{equation}\label{eq:bit}
 M=\sum_{n=1}^{2k-1}a_n S_n+
   \sum_{i=k}^{2k-1}W_i\big(-a_i I+(1+(-1)^i)a_i M\big).
\end{equation}
Indeed the multiplier on the right of $W_i$ in
$\sum_n a_n S_n$ is the coefficient of $Y^i$ in $P_k(M+Y)$.
On the two complementary idempotents $I-M$ and $M$ it is respectively
$a_i$ and $-(-1)^i a_i$ for $i>0$. Move this term to the other side.
Since $(1+(-1)^i)a_i=0$ at the top odd degree,
each term uses at most $2k-1$ letters, including a possible rightmost
bit. In a slow term the displacement is strictly below
$2kv_0=1/(50q)$. For the other terms we refine into fast
windows and take the inverse factors in increasing order.

\subsection{One coefficient across all windows}
Group interchangeable slots by color, with count vector $\eta$.
Use divided powers in variables $\mathbf T$, truncated above total
degree $2k-1$, with multiplication
\[
 \mathbf T^{[\rho]}\mathbf T^{[\sigma]}=
 \binom{\rho+\sigma}{\rho}\mathbf T^{[\rho+\sigma]},
 \qquad \binom{\eta}{\rho}=\prod_c\binom{\eta_c}{\rho_c}.
\]
Indeed $\mathbf T^{[\eta]}$ represents the sum of all square-free slot
monomials of counts $\eta$ in a sufficiently large supply of slots.
Each surviving split of the slots between two factors occurs once.
Thus the coefficient is the value on any one labelled set of these
counts. For commuting letters $\mathbf B$ put
\[
 \mathcal E_\Delta(\mathbf B)=\sum_\eta\mathbf B^\eta\mathbf T^{[\eta]},
 \qquad \mathbf B^\eta=\prod_c B_c^{\eta_c},\qquad
 \mathcal E_\Delta(\mathbf B+\mathbf C)=\mathcal E_\Delta(\mathbf B)\mathcal E_\Delta(\mathbf C)
\]
for mutually commuting families. This last assertion is the binomial
theorem and involves no division. In the linear model letters act by
$B\mapsto T_{\iota(B)}$, extended coefficientwise to polynomials.
The constant term in the divided powers acts by $I$.

Use color $0$ for the bit and one color for each dyadic scale $d$.
In window $[v,2v)$ use the letters
\[
 B_{v,0}=b,\qquad B_{v,d}=L_{v,d}-Y A_{v,d}
\]
with a single ordinary indeterminate $Y$. Let $W_v(\mathbf B_v)$ be
the inverse window factor of $\mathcal E_\Delta(\mathbf B_v)$ and set
\begin{equation}\label{eq:ordered}
 \mathcal W(Y)=\prod_{v\ {\rm increasing}}W_v(\mathbf B_v),\qquad
 \alpha_i=(i-k,(2m)_d),\qquad
 [\mathbf T^{[\alpha_i]}]\mathcal W(1)=\gamma^k W_i .
\end{equation}
Indeed at $Y=1$ the $k$ colored slots other than color $0$ all carry
$\gamma b$ in every window. Multilinearity extracts $\gamma^k$, and
refinement gives the inverse fast factor for identical bits.
Higher windows are empty since all times are in $[-10,10]$.

Write $H_i=-a_i I+(1+(-1)^i)a_i M$ and put
$\Theta_{i,r}=[Y^r\mathbf T^{[\alpha_i]}]\mathcal W(Y)H_i$.
Equation \eqref{eq:bit} now reads
\begin{equation}\label{hi:expanded}
 M=\sum_{n=1}^{2k-1}a_n S_n+
   \gamma^{-k}\sum_{i=k}^{2k-1}\sum_{r=0}^k\Theta_{i,r}.
\end{equation}
A monomial of degree $r$ in $Y$ uses exactly $r$ pads. If $r<m$,
each scale still has at least $m$ low letters. We correct only $r\ge m$.

Start with a fan split of $y$, apply $H_i$ and then the windows from
largest to smallest. All products use coefficient convolution, with
the integer implementation below in Section~\ref{sec:actual}.
Implement $M$ by multiplying the cell sum by $b$ and splitting
again. In a convolution we may sum several products before splitting. Let
$R_{b,i,r}$ be the sum over end cells of the resulting coefficient
at $(\alpha_i,r)$. Replace $q^jw$ by
\begin{equation}\label{packet}
 q^j w-q^{j-kr_0}\sum_b c_b
           \sum_{i=k}^{2k-1}\sum_{r=m}^k R_{b,i,r}.
\end{equation}
Restore the original signs and lane permutations afterwards to obtain
$z_j$. This integer program is independent of $p$ and $l$.

\subsection{Verification of the multiplicity}
Fix the test of Section~\ref{sec:test}. In this subsection only,
write $\spec=\spec_m$ and interpret each scalar signal in $\cA$
by reduction modulo $p$ and the label map. Two elements agree
on a region if the last spectrum of their difference misses the
region. Agreement is stable under linear combinations. For products
we will always apply the spectral product rule.

Two facts about $\cM$ will be useful. In its closed addition relation,
upper bounds on the same linear coordinate of both summands give
their sum as an upper bound on the result. Under those bounds, if the result has finite
coordinate then both summands have finite coordinate, adding exactly.
The same is true for lower bounds. This follows by taking nets of
ordinary sums. Moreover an infinite point of $\cM$ has a unique
limiting direction. Indeed a net converging to it escapes every
bounded set. Distinct cluster directions would be strictly separated
by a homogeneous linear form, which would then have both $+\infty$
and $-\infty$ as cluster values. Closed half-plane conditions through
the origin therefore impose the corresponding conditions on this
direction. A support function positive in the limiting direction
takes value $+\infty$. Consequently, a holding with support at least
$Z\|P\|$ off an open sector confines the last spectrum to the union
of that open sector and the finite ball of radius $Z^{-1}$.

Set
\[
 E_w=\{P\in\R^2: 0.9\le s\le1.1,\quad r/s\in I_w\}.
\]
By the holdings in Section~\ref{sec:seed}, $w$ agrees there with $xy$.
Every discarded piece of $x-x_+$ has support at least
$M_0^{10}\|P\|$ everywhere, by the inherited holding on its open
sector and the new walls off it. Hence $\spec(x-x_+)$ lies in the
ball of radius $M_0^{-10}$. For $P\in E_w$ and $Q$ in that ball,
the horizontal coordinate of $P-Q$ is at least $0.9-M_0^{-10}$.
Its slope differs from that of $P$ by at most
\[
 \frac{(1+M_0)M_0^{-10}}{0.9-M_0^{-10}}
       <\frac{d_{xy}}{2q}.
\]
The right side is a lower bound for the gap between $I_w$ and $I_y$.
Thus $P-Q$ is outside both the anchor sector and the small ball,
which excludes it from $\spec(y)$. The product rule proves agreement
on $E_w$ of
\[
              w,\qquad xy,\qquad x_+y=\sum_b c_b\,by .
\]

\smallhead{Comparison of the integral and linear calculations}
A fan output $v$ and its linear counterpart satisfy
\[
 v_C-\mathcal D_C\Sigma v
     =\sum_{B\ne C}(\mathcal D_B v_C-\mathcal D_C v_B).
\]
Outside the ball of radius $Z_0^{-1}$ the open cell of $v_C$ misses
every other closed cell. Thus the spectrum of the difference lies in
that ball. A general gate splits $\sum_\nu u_\nu\Sigma v_\nu$,
where $u_\nu$ are signed products of letters including integer
coefficients. In the linear model it applies
$\sum_\nu\mathcal D M_{u_\nu}\Sigma\widetilde v_\nu$ to the corresponding
inputs, since $\Sigma\mathcal D=1$. The difference is the fan error
just estimated plus
$\sum_\nu\mathcal D M_{u_\nu}\Sigma(v_\nu-\widetilde v_\nu)$.
Each letter satisfies $\ell\le\|\ell\|/Z_0$ on its spectrum.
Induction by the product rule bounds the difference after $h$
letters by $\ell\le(h+1)\|\ell\|/Z_0$ on its last spectrum.
The initial split gives $h=0$. Each product adds its number of letters,
and cellwise linear combinations take the largest bound.
This is $o(1)$ for $h\le 2k$, whereas $\ell>0.7$ on $E_w$.
Thus on $E_w$ we have agreement of
\begin{equation}\label{hi:normalize}
 R_{b,i,r}\qquad\text{and}\qquad
       \sum_{C\ {\rm end}}(\Theta_{i,r}\,\mathcal D y)_C .
\end{equation}

\smallhead{Displacements on contributing paths}
Consider a path of $h\le2k$ letter blocks on $\mathcal D y$, allowing
further cuts of the letters. If $P\in E_w$ belongs to its final
spectrum, backward application of the product and cut rules gives
\[
 P_h=P,\qquad P_i=P_{i-1}+Q_i,\qquad P_i\in C_i ,
\]
where $P_0\in\spec(\mathcal D_{C_0} y)$ and $Q_i$ belongs to the
$i$th letter spectrum. The addition relation is initially that of
$\cM$. The anchor and letter sectors and their small balls give
lower bounds on $s(P_0)$ and $s(Q_i)$, hence also on every $s(P_i)$.
Working backwards from $P$ shows that all horizontal coordinates
are finite. The bounded slopes then force $P_0$ and all $Q_i$ to
be finite, so every addition takes place in the plane.

Only small-ball steps can decrease $s$ or increase $\ell$. Each
total error is bounded by $\epsilon_0=2k(1+\|\ell\|)/Z_0=o(1)$.
In particular $\ell(P_0)\ge\ell(P)-\epsilon_0$ rules out the
anchor ball, on which $|\ell|\le 2M_0^{-8}$. Now use
\[
 \begin{split}
 s(P_0)-\epsilon_0&\le s(P_i)\le s(P)+\epsilon_0,\\
 \ell(P)-\epsilon_0&\le \ell(P_i)\le\ell(P_0)+\epsilon_0.
 \end{split}
\]
The anchor and target slope bounds give
$0.8\le s(P_i),\ell(P_i)\le1.2$. Also
$\|P_i\|\le6M_0$ by $r=as+d_{xy}\ell$, $|a|\le M_0$ and
$d_{xy}\le2M_0$. The clock reads $s/\ell$ without clipping
or regularization. The initial time is at most one and the final
time at least $(1-1/(2q))^{-1}$. Allowing the two sampling errors,
\[
                     t_{C_h}-t_{C_0}\ge1/(3q).
\]
Every path in a fixed block has the same total displacement.
Consequently no slow block in \eqref{eq:bit} can reach $E_w$.

For a letter in its sector,
\[
 t(P_i)-t(P_{i-1})
 =\frac{s(Q_i)}{\ell(P_i)}
   -\frac{s(P_{i-1})\ell(Q_i)}{\ell(P_i)\ell(P_{i-1})}
 \in [s(Q_i)/2,\,2s(Q_i)] ,
\]
using $-s(Q_i)/q^2\le\ell(Q_i)\le0$. A small-ball step has absolute
time change $O((1+\|\ell\|)/Z_0)$. Both this error and the errors of
sampling are $o(v_0)$ uniformly.

\smallhead{Terms with fewer than $m$ pads}
Expand the coefficient of $\mathcal W(Y)$ in labelled slots.
Choose $[d,2d]$ containing the test parameter $l$. In each summand
at least $m$ slots of color $d$ use low signals. Select $m$ of them. For each, with its own window $[v,2v)$, use two affine
cuts on $L_{v,d}$ to obtain three pieces with spectral bounds
\[
           s\le v/4,\qquad v/4\le s\le8v,\qquad s\ge8v .
\]
Each piece retains the original angular restriction. The middle one
passes tag one everywhere by \eqref{band-in} and $Vv_0/4>3/4$.
Its last spectrum omits the origin.

Expand all selected slots by multilinearity. The cut signals still
give commuting operators since they act through multiplication in
$\cA$. In any term using a side piece choose one such slot and use
the one-slot cancellation of Section~\ref{sec:ordered} in its window.
For the lower side we may require displacement at least $v$ but the
speed estimate gives at most $v/2+o(v_0)$. For the upper side we may
require displacement less than $2v$ but the estimate gives at least
$4v-o(v_0)$. The small ball is impossible on that side. Neither
case reaches $E_w$. When all selected slots are middle pieces,
Lemma~\ref{lem:tagpath} gives tag $m$ on each path and hence for
their sum. The choice of one side slot is made afresh in each
expanded term. This is why the selected slots can lie in different
windows.

\smallhead{Restoring the packet}
Apply \eqref{hi:expanded} to $\mathcal D y$ and sum the end
components. On the interior of the target sector only end cells
contribute to $M\mathcal D y=\mathcal D(by)$. Thus in that part
of $E_w$, the exclusions just proved and \eqref{hi:normalize}
give agreement of $by$ and
$\gamma^{-k}\sum_{i=k}^{2k-1}\sum_{r=m}^k R_{b,i,r}$.
Multiply by $q^jc_b$, sum over the bits and use the agreement
of $w$ with $x_+y$. This proves tag $m$ for \eqref{packet} there.

Elsewhere in $0.9\le s\le1.1$, including the two boundary rays,
$w$ and all end-cell components separately pass tag $m$ by
confinement. This includes infinite points in the strip, whose
directions are vertical. Each permutation entry has spectrum in
$|s|\le(3/4)/1000$. Thus for a product with such an entry at
$s=1$ the adjusted packet would have to contribute within the strip
just excluded. Summation gives the required tag for $z_j$.

\subsection{The residue calculation on the computed vectors}\label{sec:actual}
Work now in $G_N$. To show that the correction is known on $F$, we
use the finite-read rules from Section~\ref{sec:finite}. The key is
to prove a cancellation on the vectors already present, without
forming auxiliary splits for every possible sequence of letters.
Write $H_0(P)=10\max(\ell(P),0)$. Then $H_0\square H_0=H_0$ by
subadditivity and the decomposition $P=P+0$.

Fix the entire list of central labels of the integer construction,
including all split variables. Retain the old labels under every
extension. In the additive group of $G_N$-valued signals on this
list, those certified known on $H_0$ by Section~\ref{sec:finite}
form a subgroup by the minimum and negation rules. Let $\mathcal Q$
be the quotient and $[x]$ the class of $x$. A fixed letter $L$ known on $H_0$ acts by multiplication,
since $[x]=0$ implies $[Lx]=0$ by $H_0\square H_0=H_0$. In the series representation this
action is $\Phi_N(L)\star\Phi_N(x)$. We only multiply by fixed
letters. At the first iterate the operator for $L$ on comparisons
is $\Xi_{1,N}(x)\mapsto \Xi_{1,N}(x)^L$ pointwise. It is
well-defined even for a negative lift of $L$, by the order of
the comparison group. Every integral letter in the correction is
known on $H_0$. Indeed
$\ell\le0$ on the sector of the bit, and off that sector the holding
polytope supplies a bound $Z_0\|P\|\ge H_0(P)$. The known subgroup
need not be an ideal of the entire signal ring. In particular a
letter can have zero class and still act nontrivially.

For each angular cell $C$ let $t_C$ be its sampled time. A component
$x_C$ is \emph{confined} if it is known on a profile dominating
$Z_0\|P\|$ outside the open cell, where $Z_0\|P\|\ge H_0(P)$ everywhere.
The fan outputs have this property. A linear combination within
one cell retains it by taking the minimum of the finitely many
available profiles. Thus every vector used by the circuit has confined
components. Put $\Sigma X=\sum_C x_C$.

\begin{lemma}[Local uniqueness]\label{direct}
If $\Sigma X$ is known on a profile dominating $H_0$ in the open cell
$C$, then $[x_C]=0$. In particular $[\Sigma X]=0$ implies componentwise
vanishing in $\mathcal Q$.
\end{lemma}
\begin{proof}
In $C$, subtracting the other components preserves a lower bound of $H_0$
on the available profile. Off $C$ the confinement profile of $x_C$
already dominates $H_0$. Taking the maximum proves the assertion.
\end{proof}

More generally a gate splits the sum $\sum_i L_i\Sigma X_i$,
where $L_i$ are signed products of letters with integer coefficients.
Its output $X'$ satisfies $[\Sigma X']=\sum_i L_i[\Sigma X_i]$.
By local uniqueness it sends componentwise zero inputs in the
quotient to componentwise zero outputs, even if the split uses fresh
labels. Cellwise linear combinations also have this property.

\smallhead{How far a revealed pad can move}
Let $A$ be one of the pad letters. The only displacement property
needed is the following local version of \OAI, Lemma 20.4.
For $x_C$ confined to $C$,
\begin{equation}\label{pad}
 \left|t_D-t_C\right|\ge v_0
 \ \Longrightarrow\
 Ax_C\ \text{is known on a profile dominating $H_0$ in the open cell $D$}.
\end{equation}
In particular the product need not have been split into cells.

To check \eqref{pad}, use \eqref{slot}. The copy of
$L_{v,d}=\gamma b+A$ modulo $q$ at horizontal distance $u^{40}$
determines the whole pad since $q\mid\gamma$ and $0\le A<q$.
Here the local basis label is decoded to its integer representative
before reduction modulo $q^N$. No additive lifting of arbitrary
residue shares is required. The holding polytope
supplies $Z_0\|P\|$ off the bit sector, while within the sector
$s\ge\|P\|/\sqrt{1+M_0^2}$. The maximum profile $f_A$ therefore dominates
$u^{35}\|P\|$. Write $f_C$ for the confinement profile.
If $f_C\square f_A$ fell below $H_0$ at $P$ in $D$, there would be a
splitting $P=P'+Q$ with
\[
 \|Q\|/\|P\|<10\|\ell\|u^{-35}\le20M_0^2u^{-35}.
\]
For $P=0$ the proposed strict deficit is impossible. Otherwise
$\|P'\|\ge\|P\|-\|Q\|\ge\|P\|/2$, so the bound off the open cell
would give $f_C(P')\ge Z_0\|P\|/2>H_0(P)$. Thus $P'$ is in $C$. The time function has Lipschitz
constant at most $M_0^7$ on the unit circle and the sampling error is
at most $u^{-20}$, by the clock estimate above. The unit directions differ in norm by at most
$2\|Q\|/\|P\|$. Thus
\[
 |t_D-t_C|\le 2u^{-20}+40M_0^9u^{-35}<v_0,
\]
for the cutoff \eqref{slot}. Moreover \eqref{pad} holds for any
nonempty product of pads. Its finite profile still dominates
$u^{35}\|P\|$ by the convolution rule and the triangle inequality.

\subsection{Cancellation by the exponential law}
In one window write $\mathbf B=\mathbf L-Y\mathbf A$, with entries
$L_0=b$, $A_0=0$ at color zero. For a threshold $a\ge v_0$ let
$F^{(a)}$ be the fast factor of $\mathcal E_\Delta(\mathbf B)$. In the
linear model $\mathcal E_\Delta(-\mathbf B)F^{(a)}$ is the inverse slow
factor. We implement this relation on totals.

Start with a vector polynomial $x(Y)$ on one cell $C$, and sum
separate calls over starting cells for a general input. Write
$\Pi_{a,h}$ for projection onto $D$ with $t_D-t_C\ge ah$.
Set $F_0=R_0=x$, and in increasing positive degree use
\begin{equation}\label{rec}
 \begin{aligned}
 \Sigma X_\eta&=\sum_{0<|\rho|,\ \rho\le\eta}
      \binom\eta\rho(-\mathbf B)^\rho\,\Sigma F_{\eta-\rho},\\
 F_\eta&=-\Pi_{a,|\eta|}X_\eta,\qquad
 R_\eta=(1-\Pi_{a,|\eta|})X_\eta .
 \end{aligned}
\end{equation}
Make just one fan split for each $Y$-coefficient of the first line
to define $X_\eta$. In the linear model the fan is $\mathcal D$,
so the first line computes the nonconstant left-factor contributions
in $\mathcal E_\Delta(-\mathbf B)F^{(a)}$. The second line cancels their
fast part, as required by uniqueness. In the actual circuit the
identity on totals holds exactly. With $\Sigma F=\sum_\eta
(\Sigma F_\eta)\mathbf T^{[\eta]}$ and likewise for $R$ this says
\[
             \Sigma R=\mathcal E_\Delta(Y\mathbf A)
                         \mathcal E_\Delta(-\mathbf L)\,\Sigma F .
\]
This is also an eñe identity in $G_N$. Apply $\Phi_N$ to individual
coefficients of the series in $\mathbf T,Y$. Then addition is ordinary
multiplication of the images and letter multiplication is $\star$.
In particular $\Sigma F_\eta$ is represented coefficientwise by the
product of the images of its components. These identities precede
projection and use no division in $G_N$.

\smallhead{Separating the two ranges on actual signals}
Call a class locally zero on $D$ if a representative is known on
a profile dominating $H_0$ in the open cell $D$. This is independent
of the representative by the minimum rule. Fix the starting cell
$C$ and threshold $a$ of a call. At degree $h>0$ define
$\mathcal Q_h^+$ to be the sum of the subgroups of confined classes
in cells with $t_D-t_C\ge ah$. Let $\mathcal Q_h^-$ consist of
classes locally zero on each of these cells. By Lemma~\ref{direct},
\[
                \mathcal Q_h^+\cap\mathcal Q_h^-=0 .
\]
The weight cut therefore gives uniqueness even if there is no
projection of arbitrary classes onto the two ranges.

Indeed let $\mathfrak E$ be a divided-power series of additive
operators on $\mathcal Q[Y]$ with constant term the identity.
There is at most one vector series $f$ with prescribed constant
term such that in every positive degree $h=|\eta|$,
\begin{equation}\label{eq:actualranges}
 f_\eta\in\mathcal Q_h^+[Y],\qquad
 (\mathfrak E f)_\eta\in\mathcal Q_h^-[Y].
\end{equation}
In the first degree of disagreement multiplication by $\mathfrak E$
leaves each coefficient of the difference unchanged. It would then
belong to both subgroups. For
$\mathfrak E(Y)=\mathcal E_\Delta(Y\mathbf A)
                 \mathcal E_\Delta(-\mathbf L)$
the recursion \eqref{rec} provides a solution $f(Y)=[\Sigma F(Y)]$
with residual $[\Sigma R(Y)]$. Each residual in positive degree
is a sum of confined slow components, hence locally zero on the
fast cells.

\begin{theorem}[Cancellation without auxiliary splits]\label{cancel}
Suppose every positive $Y$-coefficient of the input has zero class
componentwise in $\mathcal Q$. Then this holds for every $F_\eta$
and for the output of each inverse window.
\end{theorem}
\begin{proof}
Regard $f(0)$ as a constant polynomial in $Y$. Its constant term in
the divided powers agrees with that of $f(Y)$ by the input hypothesis.
Its positive-degree coefficients already lie in the required fast
subgroups. The exponential law gives
\[
        \mathfrak E(Y) f(0)=\mathcal E_\Delta(Y\mathbf A)
                                      [\Sigma R(0)] .
\]
The constant term in $Y$ satisfies the residual condition. At $r>0$
we have
\begin{equation}\label{pascal}
 [Y^r](\mathfrak E(Y) f(0))_\eta=
 \sum_{\substack{\rho\le\eta\\|\rho|=r}}
       \binom\eta\rho\mathbf A^\rho
                         [\Sigma R_{\eta-\rho}(0)] .
\end{equation}
Fix a fast cell $D$ at degree $h=|\eta|$. Every contributing cell
$B$ of $R_{\eta-\rho}(0)$ satisfies $t_B-t_C\le a(h-r)$, since it is
slow or is the original input at $C$. Thus $t_D-t_B\ge ar\ge v_0$.
By \eqref{pad} each product in \eqref{pascal} is locally zero on $D$.
It follows that $f(0)$ also solves \eqref{eq:actualranges}. Uniqueness
gives $f(Y)=f(0)$, and Lemma~\ref{direct} gives the same equality
componentwise for the computed vectors.

For an inverse window $W_v$, refinement gives
$F^{(v)}W_v=F^{(2v)}$ in the linear model. Keep the input $x$ on
a single cell $C$ and set $W_0(x)=x$. Projecting this identity
below slope $2v$ in positive degree gives
\[
 W_\eta(x)=-(1-\Pi_{2v,|\eta|})
   \sum_{\substack{0<|\rho|\\\rho\le\eta}}\binom\eta\rho
        F^{(v)}_\rho\big(W_{\eta-\rho}(x)\big).
\]
Indeed the projection fixes the entire window coefficient and
kills the right side of the factorization identity. Only calls at
threshold $v$ are required. Implement the formula on the actual
vectors, summing calls over starting cells before the outer
projection relative to $C$. The assertion follows by induction
since cell projections preserve componentwise vanishing.
Combine the results for distinct input cells by addition and for
series inputs by divided-power convolution. This proves the
assertion through all windows.
\end{proof}

The input after $H_i$ is independent of $Y$. Hence every corrected
component is known on $H_0$. On an open end cell
$H_0\ge10(1-2/q)s\ge s_+$, and confinement gives the latter bound
elsewhere. The maximum rule makes $R_{b,i,r}$ known on $s_+$ for
$r\ge m$. The integer $q^{j-kr_0}$ acts directly in $G_N$. Each
permutation entry is known on a profile dominating $1000|s|$ and
$s_+\square s_+=s_+$. Thus $z_j-q^jo_j$ is known on $s_+$ and
hence on $F$ in every permitted extension.

\subsection{Counting the splits and choosing the precision}\label{sec:bounds}
There are $O(\mathcal L)$ windows and $D_c+1=O(\mathcal L)$
colors. For a given $\alpha_i$, including the marker $Y$, there
are at most
\[
      D=(k+1)(2k+1)^{D_c+1}=\exp(O(\mathcal L^2))
\]
coefficient positions. Only $Y$-degrees up to the number of scaled
slots are computed. With $J$ cells, \eqref{rec} has size polynomial
in $JD$ for each call. There are at most $D^2$ pairs of subcounts per
starting cell. Expand a product of the binomials $L_d-YA_d$ by
counts per color, with at most $D$ terms of at most $2k$ factors
for any such pair. The inverse recursion calls this table at most
$2D^2$ times on stored outputs. Convolution over a window adds
at most $D^2$ such calls. Reuse the resulting coefficient table at
the next window. Thus the whole circuit, including polynomially many
packets and bits, uses at most $\exp(C_{\rm s}\mathcal L^2)$
scalar fan splits per lane for fixed $C_{\rm s}$.

A jump of degree $h>0$ costs $O(h)$ edges and logarithmic coefficient
$O(h\log(2k))$ by the binomial bounds. The jumps sum to the output
degree in \eqref{rec}. In the inverse recursion each jump calls
\eqref{rec} at just that degree. Across windows the degrees again
add, with at most $O(\mathcal L)$ identity steps. The external
coefficients satisfy $\sum|a_i|\le3^{2k-1}$ by the formula for $P_k$.
Thus path length is $O(k)$ and the total logarithmic edge weight
per path is $O(k\log(2k))$.

We justify the parameters of \eqref{precision}. Choose $C_r$ large
and then $C_N$ large enough that $kr_0<N/2$ for all large $m$.
For the initial localization of $x$, take inverse-polynomial
tolerances with combined error at most $nm^{-200}$, as in \OAI,
Section 20.2. Since $N\le m^2$ eventually, $M_0$, every seed list length and
$Z_0$ are polynomially bounded in $m$. The initial split of each
entry therefore raises its log width by just $O_q(\log m)$.
Including the seed bound, this gives $O_q(\log m)$ binary positions
per entry and log width $O_q(\log m)$ for their coefficients $c_b$.

Give each main split error $\varepsilon=\exp(-(C_{\rm s}+1)\mathcal L^2)$.
The total is $O(m^{-200})$ per lane for large $m$. For a fan with $b'$
cells, support bound $Z_0$ and input log width $h\le m^4$ the
width increment of Lemma~\ref{lem:fan} is
\[
 O_q\left(\log\frac{(2+h)b' Z_0}{\varepsilon}\right)
                 =O_q(\mathcal L^2),
\]
since $b'$ and $Z_0$ have fixed polynomial bounds. At a linear
combination the log of the number of inputs costs $O(\mathcal L^2)$ in
addition to the edge weight. Thus each path has overhead $O(k\mathcal L^2)$
plus a fixed power of $\mathcal L$ from the seed. The provisional bound
$h\le m^4$ closes by induction since even $O(kr_0+k\mathcal L^2)+\mathrm{polylog}(m)$
is $o(m^4)$.
For the coefficient indexed by $(\eta,r)$ assign the weight
$\omega=\sum_{c\ne0}\eta_c-r$, the number of low letters
among the scaled slots. Only nonnegative weights are needed. Products add
weights and every summand at an index has the same assigned
weight. Use a separate bound for each index, common to the lanes.
Even a split of a zero signal retains that weight in the bound.
Thus inductively the log width minus $\omega r_0\log q$ is at most
the path overhead just estimated. Indeed only $L_{v,d}$ costs
$r_0\log q+O_q(1)$ per letter, while a bit or pad costs $O_q(1)$.
At $(\alpha_i,r)$ with $r\ge m$ the weight is $k-r\le k-m$.
Hence each $R_{b,i,r}$ has log width at most
$(k-m)r_0\log q+O_q(k\mathcal L^2)+\mathrm{polylog}(m)$.
Multiplying by $q^{j-kr_0}$ and summing therefore bounds the absolute
correction in each lane by
\[
 q^j\exp\big(-mr_0\log q+O(k\mathcal L^2)+\mathrm{polylog}(m)\big)=o(q^j).
\]
For this estimate there is no factor $n$ in a single lane. At
each label the restoring permutation picks one lane, and the number
of terms summed there has logarithm $O(\mathcal L^2)$. The constants
in the overhead can be fixed before $C_r,C_N$.
Indeed $N\le m^2$ eventually, so the polynomial bounds on cells,
packets and seed parameters can all be taken from this larger range.
In particular $k\le C_k m\mathcal L$ with $C_k$ independent of
$C_r,C_N$. If the path overhead above is bounded by
$C_* k\mathcal L^2+\mathrm{polylog}(m)$, take
$C_r\log q>C_* C_k+1$ and then $C_N>4 C_k(C_r+1)$. This justifies
both the negative exponent and the nonnegative shift in \eqref{packet}.
The seed has log width $O_q(\log R_j)$ by
Section~\ref{sec:seed}, and adding the correction $o(q^j)$ to
$q^jo_j$ preserves the asserted high-digit bound. The log width
of each low signal in this part is $O_q(\mathcal L^3)$, since
the initial bit localization adds only $O_q(\log m)$ to the input
log width and the pad is bounded.
For the angular charge, the two geometric sums give
\[
 \sum_{v,d}s_{v,d}^{-1}
       =8\sum_v v^{-1}\sum_d d^{-1}=O_q(km^\xi).
\]
The walls have $Z_0>2V$, so only the sector of a first-factor entry
contributes to its low signals in \eqref{eq:angular}. Those signals
are reused across packets. Multiplying by the number of bits
per entry, by the width bound and by the sum of the sector integrals
from Section~\ref{sec:seed} gives at most
$O_q(km^\xi(1+r_0)\log m)\le m^{1+10\xi}$ per lane.
The number of low signals, their holding radii and vertex counts,
and their band and destination parameters and reciprocals satisfy
the size bounds of Section~\ref{sec:test}. These counts involve
the initial bit splits only. All other splits are internal operations.

\smallhead{Preservation of both increments}
The total split error is $O(nm^{-200})=O(n/R_j)$. Indeed
$R_j\le m^8$ eventually, by \eqref{precision}. Each split contributes the same
nominal increment to $\cH$ and $\cJ$ up to its stated error, uniformly
in any context retaining its input. An independent pad on $U$ is
recovered exactly at $VD$ by the new residue copy. The resulting
difference of increments is
\[
       (\log q)\big(W(U\cup\{VD\})-W(U)\big)
       =(\log q)\int (Vs-h_U)_+\,d\mu .
\]
Summing supplies exactly $B_j$. Together with the initial seed
inequality this proves $\cJ(T_j^*)\ge\cH(T_j)+B_j-O(n/R_j)$.
For the residue increment of $o_j$ compare two orders, with and
without its read at $\tau_j F$ before the extension. The pad
increments agree exactly, the read baseline is unchanged, and the
split increments differ in total by $O(n/R_j)$. Hence the seed's
lower bound persists. This proves Proposition~\ref{in:digit} in
the high case. \hfill$\square$

\section{Assembly by successive contact conditions}\label{sec:assemble}
We use the three-share geometry of \cite[Section 14]{OAI}.
At a test prime the construction needs an exact integer equality,
so we place an integer carry at $D$. At the digit prime we will
factor the same sharing constraint through the tower of comparison
labels of Section~\ref{sec:digitcontact}. Its successive symbols
are functions of earlier labels and need no added copies in $T$.

\subsection{The triangle and the exact carry}
Choose $L_0=m^{10}$ and set
\[
 a=L_0(2,-1),\qquad b=L_0(-3,1),\qquad K_y=\conv\{O,a,b\}.
\]
Hold the three shares on the segments from $O$ to $D,2D-a,2D-b$,
respectively. Their profile is
\begin{equation}\label{eq:F}
 F(P)=\min\{s_+,(2s-a\cdot P)_+,(2s-b\cdot P)_+\}.
\end{equation}
For $s>0$, $h_{K_y}/s=L_0\max(0,2-r/s,r/s-3)$ and
$F/s=\min(1,(2-h_{K_y}/s)_+)$. Thus $h_{K_y}=0$ and $F=s$ on
$\Omega$, while the two outside intervals of possible positivity have
slope length $2/L_0$ each. In the coordinate $t=r/s$ the density
of $s\dd\mu$ is $\dd t/(2(1+t^2)^{3/2})$. On either side of $[2,3]$
the ratio $F/s$ stays at one for length $1/L_0$ and decreases
linearly to zero over the next $1/L_0$. Consequently
\[
 I_F-\Delta=
 \frac{3}{4L_0}\left(5^{-3/2}+10^{-3/2}\right)+O(L_0^{-2}).
\]
We will use $N(I_F-\Delta)=o(1)$.

Take $A=\lfloor\mathfrak b^{1/4}\rfloor$. This choice gives
$A\to\infty$ and $A=o(b_{\rm init})$ by \eqref{eq:surplus}.
Use every digit from $m$ through $N-1$
and take independent tensors from Proposition~\ref{in:digit} at this
profile for $m\le j<N$. Take a common multiple of the lane counts so that all have
$n$ lanes. Use this common multiple by taking independent tensor powers
of each constituent. Both values and the lower bounds for the
joint residue increments add, since the read of independently
concatenated vectors with separate tuples of shares is itself
a tensor product. For the tag test, pull functions back by the
projection of full central labels onto any constituent and compose
with the test's unital algebra map. This retains the required
holdings and low constraints, including after adjoining all
subsequent labels.
In each lane place independent integer labels $0\le Y_0<q^m$ and
$0\le Y_1<q^A$ on $K_y$. Set
\begin{equation}\label{eq:w}
 y=Y_0+q^mY_1,\qquad
 w=y-\sum_{m\le j<N} z_j .
\end{equation}
Read $w\bmod q^N$ in each lane by the three shares, summing over
all realizations. Lift their residues to centered
integers $|U_i|\le(q^N-1)/2$ and place at $D$ the exact carry
\begin{equation}\label{eq:C}
 C_{\rm int}=(w-U_1-U_2-U_3)/q^N\in\Z .
\end{equation}
The entire share tuple remains part of the central label.
Thus the copy of the exact carry is deterministic. This completes
$T$. Its extension $T^+$ adds the low residues and exact output
$y$ as in Section~\ref{sec:test}.

\smallhead{The cost of the exact carry}
For the low digits we have
\[
 q^{-N}\bigg(|y|+\sum_{m\le j<N/2}|z_j|\bigg)
 \le q^{m+A-N}+N\exp\big(-N(\log q)/2+O_q(m\log m)\big)=o(1)
\]
since $N/m\asymp(\log m)^4$. For a high digit put $r=N-j\ge1$.
Since $R_j=R_*r^4$, Proposition~\ref{in:digit} gives
\[
 q^{-N}\sum_{N/2\le j<N}|z_j|
 \ll_q\sum_{r\ge1} q^{-r}r^{a_q}=O_q(1)
\]
for a fixed $a_q$. The three centered representatives add at most
$3/2$ to this bound. Thus $C_{\rm int}$ has a fixed finite
alphabet $\mathcal C$ depending on $q$ alone. Since the central label determines the
carry, Lemma~\ref{lem:reveal} bounds the cost of copying it to $D$
by $W(\{O,D\})\log|\mathcal C|=O_q(1)$ per lane.

\smallhead{Admissibility}
The log width of $y$ is at most $(m+A)\log q=m\log q+o(b_{\rm init})$.
The low lists are concatenated over fewer than $N$ positions,
preserving their size requirements since $N$ is polynomial in $m$.
The angular expenditure is at most
$nNm^{1+10\xi}=O(nm^{2+10\xi}(\log m)^4)\le nm^{2+50\xi}$ for large $m$.
For $s=1$ the holdings of $y$ suffice when $h_{K_y}>3/4$, including
infinite vertical coordinates. Otherwise $P\in\Omega_+$ and all the
share endpoints and $D$ pair to at least one with $P$. The equality
$w=U_1+U_2+U_3+q^N C_{\rm int}$ holds in $\Z$. Reducing it modulo the
test prime $p$ proves the tag claim for $w$. The individual tag claims
for $z_j$ give \eqref{eq:target} by the sum rule. This is where the
exact carry is needed, since the test prime differs from $q$.

\subsection{The contact tower of a shared value}
For the lower estimate on $\cJ$ forget the exact carry at $D$,
retain all low residue copies, and keep only
$Y_1=\lfloor y/q^m\rfloor$ from the final copy of $y$ at $D/100$.
These local maps preserve the central labels and can only decrease
$\cJ$. Before any shares are introduced, the resulting context is
a product of the $T_j^*$ and the two independent diagonals, one of
which now also supplies $Y_1$ at $D/100$. We can put these copies
first because they do not depend on the share tuple. Retaining
the carry at $D$ would invalidate this independence argument.
Now replace the shared value by
\[
 w'=y-\sum_{m\le j<N}q^jo_j\pmod{q^N}.
\]
Its normalized read has exactly the same increment in this
context. To see this in the comparison coordinates, fix $\rho\ge1$.
Under \eqref{eq:contactread} the quotient
\[
 \frac{\Xi_{\rho,N}(w)}{\Xi_{\rho,N}(w')}
  =\prod_{m\le j<N}\Xi_{\rho,N}(z_j-q^jo_j)^{-1}
\]
corresponds to $\prod_{m\le j<N}\Phi_N(z_j-q^jo_j)^{-1}$ and is
known on $F$ by Proposition~\ref{in:digit}. After either read
the shares themselves make the corresponding value known on $F$.
The free operations then give the other value there. Comparing
the joint increment in both orders proves equality. This compares
normalized costs without requiring a local bijection between the
share tuples for $w$ and $w'$.

Relabel each share of $w'$ by its nonnegative representative, a local
bijection. Write that representative as
\[
 U_i^{(0)}+\sum_{j=m}^{N-1}q^j a_{i,j},\qquad
 0\le U_i^{(0)}<q^m,\quad 0\le a_{i,j}<q .
\]
First read $Y_0$ modulo $q^m$ using the $U_i^{(0)}$. For $m\le j\le N$
put $U_i^{(<j)}=U_i^{(0)}+\sum_{m\le h<j}q^h a_{i,h}$. At this
stage the graph label of the discrepancy and its comparison are
\begin{equation}\label{eq:prefixcomparison}
 \mathcal P^{(j)}
  =\frac{\mathsf P(y)}
         {\prod_i \mathsf P(U_i^{(<j)})\,
          \prod_{m\le h<j}\mathsf P(o_h)^{q^h}},
 \qquad
 \mathcal U^{(j)}=D_{q^\rho}(\mathcal P^{(j)}).
\end{equation}
These products and powers are ordinary. In particular the integral
lift of a shift is a power. Its reduction gives the substitution
$V_{q^h}$ in the special-fibre quotient
\begin{equation}\label{eq:carryseries}
 \mathcal D_j=
 \frac{\Phi_N(y)}
 {\prod_i\Phi_N(U_i^{(<j)})\,
  \prod_{m\le h<j} V_{q^h}\Phi_{N-h}(o_h)} .
\end{equation}
The constraint at level $j$ is
\begin{equation}\label{eq:prefixlevel}
        \mathcal U^{(j)}\equiv1\pmod{q^{j+1}}
      \quad\Longleftrightarrow\quad
        \mathcal D_j\equiv1\pmod{Z^{q^j}},
\end{equation}
by \eqref{eq:contactread}. At $j=m$ this is precisely the initial
read since $y-Y_0=q^mY_1$. Given the constraint at $j<N$, passage
to the next comparison divides $\mathcal U^{(j)}$ by
\[
            \Xi_\rho(o_j)^{q^j}\prod_i \Xi_\rho(a_{i,j})^{q^j}.
\]
The numerator and denominator both reduce to $1$ at level $j$.
They agree at level $j+1$ precisely when their symbols in the
order-$q$ kernel agree. Formula~\eqref{eq:contactsymbol} makes this
one residue read
\begin{equation}\label{eq:carryformula}
 \boxed{\quad
 C_j=\partial_{j,\rho}\mathcal U^{(j)}
    =-[Z^{q^j}]\mathcal D_j,\qquad
 \sum_i\bar a_{i,j}=C_j-\bar o_j\quad\text{in }\F_q .
 \quad}
\end{equation}
This works for negative exponents and makes the carry independent
of the iterate $\rho$. At $j=N$ the comparison constraint says
exactly that the shares sum to $w'$ in $G_N$. Conversely the
constraint at $N$ implies every earlier one, since the later factors
are trivial after reduction to that level.

Over each prefix the possible lifts form a torsor under the kernel
of summation on $\F_q^3$. Two digits are free and the third is
forced. Thus the successive reads enumerate the original tuples
once each, with a local change of basis at the center and at each share.
In the prefix before step $j$ the carry $C_j$ uses only $Y_0,Y_1$,
earlier digit tensors and earlier shares. Hence $T_j^*$ is still
an independent factor. No independence between lanes is required.

\begin{lemma}[Cost of a perturbed digit]\label{lem:carry}
Let $o,u\in\F_q^n$ be signal vectors in two independent centered
contexts. If the normalized read of $o$ on $\tau F$ costs at least
$n(\tau\Delta\log q-\varepsilon)$ in its own context, the normalized
read of $u-o$ on $F$ in their product
costs at least
\[
 n\big(\Delta\log q-\varepsilon/\tau-\tau I_F\log q\big)
 \qquad(0<\tau\le1).
\]
\end{lemma}
\begin{proof}
Let $G(t)$ be the normalized joint cost of reading $u$ on $\tau F$
and $u-o$ on $tF$. At $t=\tau$ the second read is equivalent in
cost to reading $o$, since either makes the other free. Independence
gives $G(\tau)-G(0)\ge n(\tau\Delta\log q-\varepsilon)$. By convexity
and $G(0)\ge0$,
\[
 G(1)\ge G(0)+\frac{G(\tau)-G(0)}{\tau}
       \ge n(\Delta\log q-\varepsilon/\tau).
\]
Appending the $u$ read last costs at most $n\tau I_F\log q$ by
Lemma~\ref{lem:baseline}. Subtraction proves the claim.
\end{proof}

\subsection{Cancellation of the full sharing term}
Let $P_0=n(m+A)(\log q) W(K_y)$ be the shared-diagonal value of $Y_0,Y_1$,
and $\mathcal B$ the total baseline of the three-share reads.
With $H_i$ the supports of the three segments, Lemma~\ref{lem:baseline}
gives for both functionals
\[
 \mathcal B=nN(\log q)\int(H_1+H_2+H_3-F)\,d\mu .
\]
By comparison with the zero profile the normalized $\cH$ cost
of the $G_N$ read of $w$ is at most $nN I_F\log q$. Adding back
the baseline and the cost of the exact carry gives
\begin{equation}\label{eq:Htotal}
 \cH(T)\le\sum_j\cH(T_j)+P_0+\mathcal B+
             nN I_F\log q+O_q(n).
\end{equation}
On the residue side we may supply $Y_1$ at $D/100$ before sharing. The
increase for this independent diagonal is
\[
 nA(\log q)\int(s/100-h_{K_y})_+\,d\mu
        \ \ge\ nA\Delta(\log q)/100 .
\]
The initial shares sum to $Y_0\bmod q^m$. Their normalized cost is
$nm(\log q)\int(F-h_{K_y})_+\,d\mu\ge nm\Delta\log q$.
Here $Y_0$ is an independent diagonal even with the extra $Y_1$
copies, so the fresh-label formula of Lemma~\ref{lem:baseline} applies.
Now at each $m\le j<N$ apply Lemma~\ref{lem:carry} with $u=C_j$,
$o=o_j\bmod q$, $\tau=\tau_j$, and error $O_q(R_j^{-1})$
from Proposition~\ref{in:digit}. The required independence holds
in the prefix just proved. The initial group contributes $m\log q$
to the logarithm in the baseline formula, and the $N-m$ further
groups contribute $\log q$ each. Their baselines therefore sum
to $\mathcal B$ exactly. Since $I_F$ is bounded, using the initial
comparisons of Proposition~\ref{in:digit} and $B_{\rm low}=\sum_j B_j$
gives, with all sums over $m\le j<N$,
\begin{align}
 \cJ(T^+)\ \ge\ &
   \sum_j\cH(T_j)+B_{\rm low}+P_0+\mathcal B+nN\Delta\log q
       + nA\Delta(\log q)/100 \notag\\
 &-O_q\left(n\sum_j
       (R_j^{-1}+(R_j\tau_j)^{-1}+\tau_j)\right).
 \label{eq:Jtotal}
\end{align}
Subtracting \eqref{eq:Htotal} and $B_{\rm low}$ cancels the shared
diagonals and the baseline. Using $\tau_j=R_j^{-1/2}$ gives
\begin{equation}\label{eq:assembled}
 e(T)\ge\frac{A\Delta\log q}{100}
   -N(I_F-\Delta)\log q
   -O_q\left(1+\sum_j\tau_j\right).
\end{equation}
The number of lanes is unrestricted, so we have used
Proposition~\ref{in:digit} separately at each active position. The errors satisfy
\[
 \sum_j\tau_j\le 2R_*^{-1/2},
 \qquad N(I_F-\Delta)=o(1).
\]
All the errors in \eqref{eq:assembled} are therefore bounded as
$m\to\infty$. The chosen block length gives
\begin{equation}\label{eq:lower}
 e(T)\ge \frac{\Delta\log q}{100}\lfloor\mathfrak b^{1/4}\rfloor
          -O_q(1)\longrightarrow+\infty .
\end{equation}

\section{The common excess and the critical line}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{th:balance}]
Fix $\delta$, then a prime $q$ sufficiently large for
Proposition~\ref{in:digit}. If the estimate fails for a fixed choice
of regularity constants, there is a sequence of regular bands for
which \eqref{eq:surplus} holds. Take $\cH$ from
Theorem~\ref{in:adelic} and choose a single admissible local
functional at $q$, for example with parameter one. Fix its
reduction $\cJ$ by Lemma~\ref{lem:reduction}. Neither changes as
$X$ grows.

At each $X$ of this sequence take the precision \eqref{precision},
the profile \eqref{eq:F} and the tensor of Section~\ref{sec:assemble}.
The width $(m+A)\log q$ satisfies \eqref{eq:heights} because
$A=o(b_{\rm init})$. The angular sum is at most $nNm^{1+10\xi}$,
which gives \eqref{eq:angular}. The equality in \eqref{eq:C} holds
over the integers and supplies \eqref{eq:target} at every test prime.
This is the point at which the exact carry is required. Thus the same
family is admissible for the upper bound, irrespective of how large
the common lane number $n=n(X)$ is.

The scales in Section~\ref{sec:upper} were chosen at fixed $X$.
For each such choice there are only finitely many prime comparisons.
Taking the auxiliary limits there first, using $m^{2+61\xi}=o(X)$,
and then letting $X$ tend to infinity along the sequence gives
$\limsup e(T)\le0$ by \eqref{eq:upper}. On the other hand
$\Delta=\tfrac12(3/\sqrt{10}-2/\sqrt5)>0$ by direct integration.
By \eqref{eq:lower} on this same sequence,
\[
   e(T)\ \ge\ \frac{\Delta\log q}{100}A-O_q(1)
                  \ \longrightarrow\ +\infty .
\]
This contradiction proves the uniform upper bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Suppose a zero lies in the open strip off the critical line. By
Section~\ref{an:continuation} there is one to its right.
Take $\delta$ from Lemma~\ref{lem:prime} and then fix a sufficiently
large prime $q$ for Theorem~\ref{th:balance}. The lemma supplies
regular bands with constants independent of $X$. By
\eqref{eq:primeweight} the degrees counted in \eqref{eq:balance}
are exactly the weights occurring in \eqref{eq:positive}. Hence
for a constant $C$ independent of $X$,
\[
 m^\xi\ \le\
 m\left(\inf_{u\in H}S(X,u;L^\circ)-\log q\right)_+
 \ \le\ C.
\]
Since $\xi=\delta/1000>0$ and $m\to\infty$, this is impossible.
\end{proof}

\clearpage
\appendix
\addtocontents{toc}{\protect\tocgroup{Appendices on arithmetic tensors}}
\section{Existence of a modular Euclidean plane}\label{app:modular}
This appendix proves the $d=2$ assertion of
\cite[Theorem 5.8]{ATG}. The starting line comes from an ordinary
matrix rank. If a plane were absent, every modular distance array
would be realized in a tree. We use this obstruction to reduce a
network while retaining all but a small-rank term and two errors
of controlled size. Applying that reduction to a fixed program
with its program bits left open will contradict a determinant bound.

The proof of Theorem~\ref{mp:flat} occupies the rest of the appendix.
Theorem~\ref{mp:accelerate} states the reduction. Its proof uses
Lemma~\ref{mp:compressor} for the internal wires,
Lemma~\ref{mp:speed} to verify short computations,
Lemma~\ref{mp:routing} to replace long permutations and
Lemma~\ref{mp:descent} to iterate the savings.
Section~\ref{mp:controller} makes the final substitution. The
auxiliary letters $h,T,E,p,q$ in this appendix are independent
of the analytic and digit parameters of the main text.

\subsection{The modular tensor order}\label{mp:pre}
Until the construction of the modular plane is complete, all
logarithms, including logarithmic prices, are binary. Thus a binary
wire costs its length. We use the comparison of \cite[Definition 5.1 and Lemmas 5.2--5.4]{ATG}, with a
direct spectral argument and a midpoint test adapted to this order.

\smallhead{Two errors}
Choose bases and integral representatives of tensors over $\Q$
on the same finite set of at least two parties. Scalar rescaling by
a nonzero rational is allowed in choosing representatives. A dyadic
number has height at most $h$ if both its absolute value and its
reduced denominator are at most $2^h$.
Write $X\le_MY$ if, for every $\epsilon>0$ and positive
integer $c$, at all sufficiently large $n$ we can write
\begin{equation}\label{mp:def}
 \begin{gathered}
 X^{\otimes n}=Z_n+G_n+L_n,\qquad
 (G_n)_i\in 2^{cn}\Z,\qquad |(L_n)_i|\le 2^{-cn},\\
 Z_n=\left(\bigotimes_v A_{v,n}\right)
                 \left(\bigoplus_{j=1}^{r_n}Y^{\otimes n}\right),
 \qquad r_n\le 2^{\epsilon n}.
 \end{gathered}
\end{equation}
All $A_{v,n}$ are dyadic of entry heights $O_{X,Y,c,\epsilon}(n)$.
The subscripts $i$ range over entries. Either error can be nonzero
at any entry. A \emph{modular spectral point} is a spectral point
over $\Q$ monotone also for \eqref{mp:def}.

\begin{lemma}[Modular comparison]\label{mp:order}
This is a semiring preorder extending rational restriction.
Grouping parties and adjoining trivial parties preserve it.
Its spectral points form a compact set containing all nontrivial
flattening ranks, and
\[
 X\le_MY\quad\Longleftrightarrow\quad
      F(X)\le F(Y)\quad\text{for every modular spectral point }F .
\]
\end{lemma}

\begin{proof}
A useful bound is that any one output entry in \eqref{mp:def}
uses at most $2^{C n}$ input entries, with absolute amplification
at most $2^{C n}$ and common denominator dividing $2^{C n}$,
for some constant $C$. Indeed the number of parties is fixed
and all dimensions are at most exponential. Products contain
a bounded number of dyadic map entries, and all denominators
are powers of two. This also shows that an exact rational
restriction suffices. Take its tensor powers and round the entries
of each local map to $C'n$ fractional bits. Before rounding all
entries have magnitude at most $2^{O(n)}$. Expanding the change
of each product bounds the total discrepancy by $2^{O(n)-C'n}$,
so $C'$ can be chosen to meet the low error bound with $G_n=0$.

For transitivity, first fix a test of $X\le_MY$ at rates
$\epsilon/2,c+1$ and let $C$ be its preceding bound. Into every
supply copy substitute a test of $Y\le_MU$ at rates
$\epsilon/2,c+C+2$, rounding the rate up if necessary. The first
maps multiply the second low error by at most $2^{Cn}$ and lose
at most $Cn$ powers of two in its high error. The composed maps
remain dyadic of height $O(n)$ by the same denominator and size
bounds. The numbers of direct copies multiply. This proves
transitivity and independence of the representatives, including
the use of fixed dyadic representatives instead of integral ones.
Tensoring with a fixed integral tensor preserves the comparison
by increasing the initial accuracy to absorb its exponential
entry bound. Upon grouping parties, use the product maps on
the matched copy blocks. A new trivial party folds the copy
labels by the all-ones covector.

\smallhead{Flattenings}
Suppose across some cut the ranks of $X,Y$ are $r>s$. Fix
$2^\epsilon s<r$ and an invertible integral $r$-row square
submatrix $A$ of the first flattening. Restrict the comparison
to the corresponding tensor-power submatrix of size $D=r^n$.
After moving the high error to the left we get an integer matrix
\[
          M=A^{\otimes n}+2^{cn}N=Z+L
\]
where $N$ is integral, $\operatorname{rank}Z\le (2^\epsilon s)^n$
and $|L_{ij}|\le 2^{-cn}$. Take $c>1+\log r$ also larger
than the exponent of two in $\det A$. Since the denominators of
$(A^{-1})^{\otimes n}$ divide $|\det A|^n$, its product with $M$
reduces to the identity modulo two in the ring of rationals
with odd denominator. Hence $|\det M|\ge1$.

Expand the columns of $Z+L$ by multilinearity. Any surviving
term uses at most $o(D)$ columns of $Z$. Their norms are at
most $2^{O(n)}$ by the height bound for this fixed $c$, whereas
each column of $L$ has norm at most $\sqrt D\,2^{-cn}\le 2^{-n}$.
The product-of-column-norms bound, obtained by orthogonalizing
the columns, now gives
\[
       |\det M|\le 2^D\,2^{O(n)o(D)}2^{-n(D-o(D))}=o(1).
\]
This contradiction proves monotonicity of the ranks, including
the exclusion of zero supply for a nonzero target. Grouping to a
single party thus also preserves the comparison with the usual
one-party order.

\smallhead{Full direct sums}
Take nonzero $Y$ integral with relatively prime entries. A fixed
number $R$ of copies of $Y$ gives $X$ by integral local maps.
Indeed coordinate projections select individual entries and a
Bézout combination gives the unit. Use one such construction per
coordinate of $X$, multiplying by that entry and mapping to the
desired basis vector. In $(Y\oplus U)^n$ the word blocks are
locally distinguishable. Within a word with $j$ occurrences of
$Y$, if $j\le\theta n$ use the exact integral construction on
$R^j$ copies. Choose $\theta>0$ so that $\theta\log R<\epsilon$.
For $j>\theta n$ use the test at power $j$ with copy rate
$\epsilon$ and a fixed accuracy large enough to give the prescribed
rate $c$ at power $n$, even after multiplying by the entries of
$U^{n-j}$. The maps are block diagonal across the words, so the
same copies serve all words and the errors are on disjoint blocks.
This proves $X\oplus U\le_MY\oplus U$. The zero case follows
from the flattening argument. All claims about the preorder now
hold. Its spectrum is cut out of the compact ordinary spectrum by
closed inequalities.

\smallhead{Absorbing copy factors}
The proofs of Lemmas~\ref{sp:cone} and~\ref{sp:strict} apply with
the new preorder. Their only order properties are compatibility
with both operations, the bounds by the unit and a diagonal,
and a monotone flattening rank. Suppose now the spectral
inequalities hold and $X,Y$ are nonzero. For any positive integer
$b$, the full double $2Y^b$ strictly dominates $X^b$ spectrally.
Thus for a constant $C_b$ and every $j\ge1$ we have
\[
             X^{bj}\le_M C_b 2^j Y^{bj}.
\]
Given $\epsilon,c$, choose $b$ large and then $j$ large so that
$\log(C_b 2^j)<\epsilon bj/3$. Fix $s_0=bj$ and write
$n=s_0 v+r$, $0\le r<s_0$. Apply this modular comparison at
power $v$, with copy rate $\epsilon s_0/3$ and accuracy rate
$(c+1)s_0$. Tensor with the exact integral construction of $X^r$
from at most $R^r$ copies of $Y^r$. The total multiplicity
is at most $2^{2\epsilon s_0 v/3}R^r\le 2^{\epsilon n}$ for
large $n$. The residual factors are fixed in size and integral,
so both errors have the required rates and all map heights are
$O(n)$. This gives \eqref{mp:def}. Zero tensors are covered by
the rank argument or the zero restriction.
\end{proof}

We will also use an even integer radix $D$. Suppose the same
test works with the scales $D^{cn},D^{-cn}$ and entries in
$\Z[1/D]$ whose magnitudes are at most $D^{O(n)}$ and whose
denominators divide $D^{O(n)}$. Then $X\le_MY$.
Indeed take rate $c+1$ and round the resulting maps to binary
fractional places as above, retaining the original high error.
That error is divisible by $2^{cn}$ and the new rounding error
is at most $2^{-(c+1)n}$ for sufficiently many $O(n)$ places.

\subsection{Inserting a modular midpoint}
A \emph{modular spectral space} has compatible logarithmic values
as in Section~\ref{sp:widths} over $\Q$, with every normalized point
modular. In binary units the normalization on $B$ has width
$H(\Delta_B(2))$. Lemmas~\ref{sp:scale} and~\ref{sp:limit} apply
with this additional condition. In fact adjoining trivial parties
preserves the comparison, so restriction to a subset retains
modular monotonicity. Merging coincident sites is compatible with
it by grouping and \eqref{sp:travel}. All modular inequalities
survive limits at positive limiting width, and at zero width
nonzero tensors have zero log value.

\begin{lemma}\label{mp:geodesic}
Every finite modular spectral space has a complete geodesic
modular extension preserving all old values. In particular there
is a modular spectral line.
\end{lemma}
\begin{proof}
Apply the midpoint criterion \eqref{eq:midcond} with $\mathcal K$
the modular points on the enlarged set. The criterion is unchanged
in binary units. Lemma~\ref{mp:order} gives $L^2\le_M U^2Z^{2k}$
under its premise. We claim
\[
                    L^2\le_M U^2P^k \quad\text{on }B .
\]
In each copy of a test at power $n$ the map at $p$ is a covector.
Use \eqref{eq:midreplace} with $r=kn$ and tensor the resulting maps
with the identities on $U^{2n}$ before applying the old maps.
The composed maps remain dyadic of height $O(n)$, since each entry
sums at most exponentially many products of boundedly many entries
of height $O(n)$, with a common power-of-two denominator of height
$O(n)$. This reproduces the same approximant with identical errors
and copy count. Applying $H$ proves \eqref{eq:midcond}.

The finite-stage construction and completion in Lemma~\ref{gm:extension}
now apply verbatim, preserving modularity.
Starting with
the two-point flattening rank gives a unit segment. Dilate about
its midpoint by factors tending to infinity and take a pointed
ultralimit. The limiting segment coordinates exhaust a real line,
whose restricted prices are modular as required.
\end{proof}

\subsection{The planar case and the rank obstruction}\label{mp:goal}
\begin{theorem}[Modular plane]\label{mp:flat}
There is a modular spectral space isometric to the Euclidean plane.
\end{theorem}
One can use \cite[Theorem 5.8, p.~16]{ATG} here with dimension
two. We spell out the normalization for this alternative deduction.
On integral representatives Definition~5.1 there gives \eqref{mp:def}.
Lemma~5.2 there permits changing dyadic representatives. By
\cite[\S3.2 and Theorem 4.2]{ATG} the compatible values on a
nonsingleton set $S$ have the form $\delta(S)\log_2\phi_S$ for a
modular spectral point $\phi_S$. The Gaussian formula for $\delta(S)$
gives $W(S)$, since in dimension two the expected radius of a standard
Gaussian is $\sqrt{\pi/2}$ and its angle is uniform. Thus binary
wires have their prescribed lengths. At a single point the log
value of every nonzero tensor is zero.

We give the internal proof as well. We argue by contradiction
until the end of this appendix, following the finite
compression argument of \cite[Part III]{ATG} with one rail direction.
Then every finite modular distance array is realized in a real
tree. Indeed, apply Lemmas~\ref{mp:geodesic} and~\ref{gm:curvature}.
If a triangle is not a tripod, removing common initial subsegments
of its sides gives a triangle with sides meeting only at the
corners. At an interior point $p$ of one side $xy$, take a pointed
limit along dilations tending to infinity. By Lemma~\ref{gm:curvature}
the rays towards $x$ and the third vertex $z$ span a Euclidean
sector, and likewise for $y,z$. If either sector has interior,
further dilation about an interior point gives a modular plane.
If both are collinear then, as the rays to $x,y$ are opposite,
one of them, say the ray to $x$, is opposite the ray to $z$.
By convexity $d([p,x]_t,[p,z]_t)/t$ is nondecreasing. Its limit
as $t\downarrow0$ already equals $d(p,x)+d(p,z)$. Thus $xz$
contains $p$ by uniqueness, a contradiction. Hence every triangle
is a tripod, which is the defining property of a real tree here.

This information will compress a calculation reproducing an
identity matrix. We first record the obstruction.
\begin{lemma}\label{mp:rank}
For $E\to\infty$ write $r=2^E$. If
\[
 I_r=Z+G+L,\qquad Z\in2^{-B}\Z,\quad G\in 2^{4E}\Z,\quad
 |L|\le 2^{-4E}
\]
entrywise, with $B\le E^{1+o(1)}$, then
$\log\operatorname{rank}Z\ge E-o(E)$.
\end{lemma}
\begin{proof}
The operator norm of $L$ is at most $2^{-3E}$. Thus $I-L$ has
nonzero determinant of absolute value at most $(1+2^{-3E})^r$.
In the determinant expansion of $Z+G$ at most
$R=\operatorname{rank} Z$ rows in a nonvanishing term come from
$Z$, so the determinant is a multiple of $2^{4E(r-R)-BR}$.
The two bounds give $R\ge r(4E-o(1))/(4E+B)$, as required.
\end{proof}
\subsection{The parameters of the compression argument}
A trivalent program is a contraction of tensors of arity at most
three with binary indices and entries $0,1,-1$. Its open indices
are called pins. For fixed pins the value is the signed count of
internal bit assignments with nonzero weight. A deterministic
Boolean circuit has such a realization, using a local truth table
for each gate and trees of copies. Every valid computation has
one internal assignment. Guess bits are summed freely, rejection
has weight zero and an emitted negative sign has weight $-1$.
Fix unused bits to zero. A dyadic sum of such contractions uses
a descriptor to select settings and an integer exponent $j$
multiplying a term by $2^j$.

Take $h$ tending to infinity through powers of two. Put
\[
 V=2^h,\quad T=2^{(\log h)^4},\quad H=h^K,\quad P=V/h^A,
 \qquad e=TP,\qquad p=P/64,\qquad E=Tp .
\]
Here $K,A$ are fixed positive integers. An elementary factor has
size at most $V$ and $P$ pins. Mark $p$ disjoint pairs of its pins
as rails. Each pair will eventually carry an identity between a
row and a column. Use $T$ independent copies, with joint tensor $R$.
Thus $e=64E=2^{h+o(h)}$. In a replicated program a base vertex
stands for $H$ identical instructions on lanes indexed by binary
strings of length $\log H$. A base edge pairs the lanes at its two
ends by a fixed exclusive-or displacement. The table may depend on
the lane if computable in $h^{O(1)}$ time from the lane and an
$O(h)$-bit base record. We call such polynomial costs \emph{basic}
when the exponent is independent of $K,A$ and of the fixed
precision constants. Thresholds for $h$ and multiplicative constants
may depend on them. Program size counts all lanes and incidences.
We use the same terminology for a varying power-of-two lane count.

\begin{theorem}[Acceleration if the plane is absent]\label{mp:accelerate}
For $\epsilon>0$, all sufficiently large fixed $K$, each fixed
$A\ge1$ and all large $h$, $R$ admits a replacement $\widehat R$
on its pins with the following properties.
\begin{enumerate}
\item For every fixing of the nonrail pins,
$R-\widehat R=C+G+L$, where $C$ is a dyadic matrix with
denominators at most $2^{eh^{O(1)}}$ and
$2\log\operatorname{rank}C\le(2-d_*)E$ for a fixed $d_*>0$.
The zero matrix is allowed. Entrywise
$G\in2^{1000E}\Z$ and $|L|\le2^{-1000E}$.
\item $\widehat R$ is a dyadic sum over valid descriptors $\theta$
with $|j(\theta)|\le V^3$. One fixed trivalent program of size
at most $eh^\epsilon$ runs at the settings for $\theta$, using $H$
replicas with identical tables and grouping corresponding pins
in bundles across each $H$ factors. Descriptors, settings with
padding, and Boolean circuits for validity, exponent and settings
have size $V^{o(1)}$. The circuits and the program may depend on
the elementary factor.
\end{enumerate}
\end{theorem}
Here $2\log\operatorname{rank}$ is exactly the log value on the
two points $-1,1$. We first establish the finite substitutions
used to prove this theorem.

\smallhead{Checking a computation}
A bounded signed computation on a random-access machine uses fixed
length words for instructions, addresses, guesses, clocks and
arithmetic. Each step reads or writes a bounded number of words
and may guess a word or change the sign. Include program fetches.
To verify $N$ accesses guess the trace, enforce each transition
and give each access a record with address, timestamp and before
and after words. Reads preserve the word. Sort lexicographically
by address and then time, verify initial contents on the first
record at each address and require successive words to match.
Inactive steps have unique padding. These checks yield one valid
trace per accepting computation. For $w$-bit words supporting the
timestamps the bit cost is $N\operatorname{poly}(w)$, plus input
and output checks, by bitonic sorting as explained below.
The next two lemmas give the substitutions of
\cite[Lemma 5.10 and Corollary 5.11]{ATG} with separate bounds
on the two errors.
\begin{lemma}[Wire substitutions]\label{mp:templates}
Let $X,Y_1,\ldots,Y_t$ be fixed products of binary wires on the
same parties with $F(X)\le\max_i F(Y_i)$ at every modular point.
There is an integer $M$ depending only on these products such that
for $0<\delta\le1$ and positive integers $c_L,c_H$ the following
holds at every sufficiently large integer $m$.
Write $X^m=Z+G+L$ with the following terms.
\begin{itemize}
\item $Z$ is a sum of at most $2^{\delta m}$ local images of
products of at most $m$ alternatives $Y_i$. The maps have entries
$0,\pm1$, and each image carries a scalar $2^l$ with
$-(c_L+M)m\le l<c_Hm$.
\item Entrywise $G\in2^{c_Hm}\Z$ and $|L|\le2^{-c_Lm}$.
Each is a sum of at most $2^{Mm}$ pure tensors with entries
$0,\pm1$ in the factors, times scalar powers of two. For $G$
the exponents lie in $[c_Hm,(c_H+M)m]$, for $L$ in
$[-(c_L+M)m,-c_Lm]$.
\end{itemize}
\end{lemma}
\begin{proof}
By Lemma~\ref{mp:order}, $X^b\le_M\bigoplus_i Y_i^b$ for any $b$.
Take $b$ large with $\log(2t)/b<\delta$. Use this comparison at
power $\lfloor m/b\rfloor$ with copy rate one and both accuracies
at least $(1+\max(c_L,c_H))m$ bits after allowing for the fixed
remainder. Expand the remainder in coordinates. Expanding each
local map by signed binary places gives only polynomially many
additional choices per word, since the maps have linear height
and their number is fixed. Before the scalar each resulting entry
is bounded by $2^{M_0m}$, counting all assignments to supply wires.
Choose $M>\max(M_0+3,\log D_X+2)$, where $D_X$ counts all entries of
$X$. Move exponents $\ge c_Hm$ into $G$ and those $<-(c_L+M)m$
into $L$. The latter add at most $2^{(\delta+M_0-c_L-M)m}$ per
entry. The remaining $Z$ has denominator at most $2^{(c_L+M)m}$,
hence so does $L$. Also $|G|\le2^{(c_H+M)m}$. Reexpand each error
entry in binary, using at most $D_X^m(Mm+1)$ coordinate terms.
\end{proof}

\begin{lemma}[Precision for a simultaneous substitution]\label{mp:digits}
In a dyadic sum of integral contractions choose occurrences of
$X_i^{m_i}$ as above from a fixed finite list. Suppose
$\sum_i m_i\le bU$ per term and that on cutting all chosen wires
the sum of absolute path weights per entry, over settings and cut
indices but without the powers $2^j$, is at most $2^{bU}$.
Let $U\ge1$, $1\le z\le bU$ integral. Discard outer exponents outside
$[-z-(b+2)U,z)$. In the substitutions allow at most $\delta U$
total width in high corrections and separately in low corrections.
Here widths are $m_i$ or $q_i m_i$ for fixed positive weights
on the list. With sufficiently high fixed accuracies the error
is a multiple of $2^z$ plus an error of magnitude at most $2^{-z}$
per entry. Surviving exponents are $O(U)$ in magnitude.
\end{lemma}
\begin{proof}
Outer truncation costs a multiple of $2^z$ and at most $2^{-z-1}$
absolutely. First group by the set of low corrections, leaving the
other factors as $Z_i+G_i=X_i^{m_i}-L_i$, of magnitude at most two.
For $q_*=\max_i q_i$ the discarded entries before contraction are
at most $2^{2bU-c_L\delta U/q_*}$ including the number of sets.
After the outside paths and scalars this is at most $2^{-z-1}$
when $c_L\delta/q_*\ge5b+1$. Expand the rest. Excess high corrections
supply at least $c_H\delta U/q_*$ divisible bits. The other factors
lose at most $(c_L+M)bU$ to denominators. Taking
$c_H\delta/q_*\ge(c_L+M)b+3b+2$ leaves at least $z$ bits even
at the lowest retained outer exponent. The last assertion follows
by summing the individual exponent bounds.
\end{proof}

\subsection{Compression of the internal wires}\label{mp:compression}
Here and in the remaining construction the term \emph{setting}
includes all discrete choices for a summand. We separate choices
whose descriptions can be processed globally from longer lists
which must be checked by the computation itself.

Group disjoint components into $V^{o(1)}$ graph blocks. Block $i$
has $s_i\ge V^{.9}$ base vertices of valence at most four, $H$ lanes,
$S_i=Hs_i$, $F_i\le4S_i$ open bits and tensor $N_i$. We may pad
by isolated scalar vertices. Put
\[
 S=\sum S_i\le V^{1.2},\qquad \beta=.05,\qquad
 U_0=2^{\lfloor\beta\log h\rfloor},\qquad Q=H/U_0 .
\]
An open base leg consists of $U_0$ intervals of $Q$ consecutive
lane bits. A task is a signed computation on $O(\log h)$-bit words,
reading its header, open intervals and messages. A message is a bit
string shared with another task, summed in the contraction. Its
two ends are called ports. A common dictionary of $V^{o(1)}$ bits
allows ternary lookups on keys up to $h^{.8}$ bits, at one step
per key bit.

\begin{lemma}[Compression]\label{mp:compressor}
There are $0<a<.001$ and $C_S\in\Z_{>0}$ such that, for sufficiently
large fixed $K$, the following holds. Set
\[
 X_0=C_SS,\quad X_*=2^{-N}X_0,\quad
 1\le N\le a\log h,\qquad h\le z\le c_zX_*,
\]
with integers $N,z$ and fixed $c_z$. Allow $V^{o(1)}$ exterior bits
$\eta$, integer exponents $|j(\eta)|\le V^4$ and linear maps
$\mathcal L_\eta$ summing at most $2^{o(X_*)}$ signed entries per
output. One can replace
\[
 \sum_\eta 2^{j(\eta)}\mathcal L_\eta(\bigotimes_i N_i)
 \quad\text{by}\quad
 \sum_{\eta,\xi,(\tau_i)} 2^{j'}\mathcal L_\eta(\bigotimes_i N'_i)
\]
where $N'_i$ is a task network with the original open arguments.
The sum uses settings passing the public checks below.
\begin{enumerate}
\item Errors per entry belong to $2^z\Z+[-2^{-z},2^{-z}]$.
The new exponents obey $|j'|\le Sh$ and there are at most
$2^{X_*+o(X_*)}$ surviving signed paths per entry over all settings.
\item Message lengths $W_i$, counting each shared bit once, satisfy
$\sum W_i\le X_*+Sh^{-.01}$ and $W_i\le S_i h^{O(1)}$.
Intervals at the same vertex with the same interval number go to
one task intact. Work bounds are $Hh^{O(1)}$ per task and
$S_i h^{O(1)}$ per block, improved for common tables on each base's
replicas to
\[
              (F_i+W_i+S_i h^{-.04})(\log h)^{O(1)}
\]
per block. Polynomial overheads, header lengths and numbers of
ports per task are basic.
\item Given $j(\eta)$, the global report $\xi$ determines $j'$, all
$W_i$ and their global checks in $V^{o(1)}$ bits and work. Block $i$
uses $s_i h^{O(1)}$ bits and work with basic overhead for fixed data,
local reports $\tau_i$, their checks and plans specifying headers,
connections, message lengths, interval assignments, orders and
work limits. Resource bounds hold on passing the applicable public
checks even when tasks reject. Procedures are uniform with
$V^{o(1)}$ common advice depending on parameters and sizes.
\end{enumerate}
\end{lemma}

\begin{proof}
We first prove the width bound, followed by accuracy and then the
implementation. Constants called structural may depend on fixed
graphs, degrees and chosen strict margins but are independent of
accuracy, the fixed template size $m$ and the growing parameters.

\smallhead{From distances to widths}
For demand edges with rational masses $p_e>0$ put
$\|b\|_p^2=\sum b_e^2/p_e$. Use masses $q_e$ for a connected
supply graph on the same vertices. Suppose on every modular
distance array
\[
                  \sum p_ed_e^2\le J\sum q_ed_e^2.
\]
For fixed $J'>J$ a substitution of integral demand widths $b$
gives supply widths $w$ in each retained term satisfying
\begin{equation}\label{mp:energy}
       \|w\|_q^2\le J'\|b\|_p^2+O(m^2+f^2),\qquad
       0\le f\le m+\|b\|_p ,
\end{equation}
where $f$ is the total corrected template width.
Indeed choose $\sqrt J<\lambda<\lambda'<\sqrt{J'}$. Round
nonnegative $p$-unit vectors up on a fixed rational grid so that
the rounded $v$ still satisfy
$\sqrt J\|v\|_p\le\lambda-2\epsilon$ for a fixed $\epsilon>0$.
With $t=(\sum q_ed_e^2)^{1/2}$ the demand value $v\cdot d$ is at
most $(\lambda-2\epsilon)t$. A finite rational $\epsilon$-net of
the positive $q$-ball of radius $\lambda$ contains a supply $u$
with $u\cdot d\ge(\lambda-\epsilon)t$, by the dual norm formula.
Clear all denominators by $\mathfrak d$. For $m$ a large fixed
multiple of $\mathfrak d$, Lemma~\ref{mp:templates} at power
$m/\mathfrak d$ gives the demand $mv$ with ordinary supply norm at
most $\lambda m$ per term. The ordinary terms and two correction
flags can be indexed in $s$ bits with
$\lambda+(s/m)\|\mathbf1\|_q\le\lambda'$, by choosing the
copy rate small. A corrected choice uses no supply except its
selector and $O(m)$ further bits for its coordinate term.

Use $\lceil\|b\|_p/m\rceil$ copies of the rounded direction, fixing
surplus demand bits to zero at both ends. For $b=0$ use nothing.
For each occurrence report the histogram of choices, distinguishing
all coordinate terms. This fixes exponents, widths, and $f$ counting
$m$ for each correction. Carry the entire ordered selector record
on every supply edge followed by that edge's data. Require equality
of all incident records, validity and the specified histogram locally.
Connectivity gives precisely one witness per order, and the histogram
fixes how many extra bits to read. The scalar is taken once outside.
Thus $\|w\|_q\le\lambda'(\|b\|_p+m)+O(f)$, proving
\eqref{mp:energy} by the strict margin. For widths polynomial in $h$
each histogram has $O(\log h)$ bits as there are fixed finitely many
types. Computing widths and tests, including rational squared
comparisons for grid choices, uses $(\log h)^{O(1)}$ bit operations.
\smallhead{A step decreasing energy}
Use a directed loopless base multigraph with $d$ numbered slots
in each direction per base, $d$ a power of two. A position is a
base and a current lane. At $n$ positions use mass $p_0=1/(nd)$
per actual arc of width $b_e$. Over the entire disjoint union put
\[
 Y^2=nd\sum b_e^2,\qquad
 \ell(x)=m+\sum_{e\ni x} b_e .
\]
Exclude open bits and bits already set aside. Write $M_1$ for
the largest base mean of $\ell$ over lanes, and $M_2$ for the
root mean square over positions.

Use the six vertices $A,B,C,D,M,N$ of \cite[Lemma 12.2]{Geom},
with demands $AB,CD$ of relative masses $1/3,1$ and supply groups
\[
 (AC,AM,CM,DN),\quad (BC,BN,CN,DM)
 \qquad\text{each of masses }\quad
 \tfrac{16}{31}(\tfrac12,\tfrac14,\tfrac56,1).
\]
Here $J=31/16$ works. Write $UV$ for a distance. If $U,V$ divide
$CM,CN$ one third of the way from $C$, the squared geodesic
inequality gives
$\frac12 AC^2+\frac14 AM^2\ge\frac34 AU^2+\frac16 CM^2$,
and similarly for $B,V,N$. Thus $J$ times the supply sum of
weighted squares is at least
\[
 \tfrac34(AU^2+BV^2)+CM^2+CN^2+DM^2+DN^2
 \ \ge\ \tfrac34(AU^2+BV^2)+CD^2+MN^2,
\]
by taking the midpoint of $MN$. Now $AB\le AU+BV+MN/3$ and
$4/3+4/3+1/9<3$, proving the claim by Cauchy--Schwarz.

Here are the placements, including the slot counts needed to repeat
the step \cite[Lemma 13.2]{Geom}. Greedily color the base graph
with $2d+1$ colors. Use lane coordinates $(U,i,j,g)$ with one bit
in $U$ per color, $i$ an outgoing slot, $j$ a binary tag of fixed
order $J_0$ and $g$ the remaining lane. Put
$K_d=2^{2d+1}d$ and $Q_d=3K_d/4$. Call the position thick if its
own color bit is one. On each base arc with source $j,g$ fixed,
the endpoint colors use independent bits despite displacement,
so each pair of types occurs $K_d/4$ times and the tests are
independent of the slot coordinate. Merge thick positions at each
$(x,j,g)$, with new base $(x,j)$, to give $n'=n/K_d$ positions.
The thick--thick fields form the bundle $AB$ on that arc.
For every other field choose a thin end as $C$, taking the source
for a thin--thin field, and use the other end as $D$.

Assign each thin position $(x,U,i,j,g)$ to the bundle starting
at $(x,j+\phi_x,g)$ on outgoing arc $i$. Its entire table follows
this assignment, including when it plays $D$ elsewhere. Per bundle
there are $Q_d$ fields $CD$, since the $d$ outgoing slots contribute
$d K_d/(2d)$ and the incoming thick sources contribute $d K_d/(4d)$.
To separate roles, let $L_x$ consist of zero and the outgoing tag
displacements. For either orientation of an incidence $xy$ of tag
displacement $\tau$ impose
\[
 \phi_x\notin\tau+L_x,\qquad
 \phi_x+\phi_y\notin\tau+L_x+L_y.
\]
Greedy assignment works with any power of two
$J_0>2d[(d+1)+(d+1)^2]$. It prevents the tag of the image $D^*$
of $D$, whether thick or thin, from coinciding with the tags of
$A$ or $B$.

Concatenate each bundle and divide its bits evenly into $Q_d$
pieces paired with the $CD$ fields. Relative masses are multiplied
by $p_0$. Since $Q_d/3=K_d/4$, Cauchy--Schwarz bounds the demand
energy by $Y^2+O(n^2)$ including rounding. Indeed dividing $b$
evenly into $s$ integer parts gives sum of squares at most
$b^2/s+s/4$. Apply \eqref{mp:energy} with $31/16<J'_{\rm s}<2$.
In placement one put each thin position at its assigned $A$,
and put $M$ at $A$, $N$ at $D^*$. This makes the first supply
group local. Placement two puts the thin position at $B$, $N$
at $B$ and $M$ at $D^*$, making the other group local. Choose
the smaller retained total energy over the whole disjoint union,
with deterministic tie breaking. This costs at most half the
supply energy because the histograms fix both alternatives
before the placements.

Every new position occurs $dQ_d$ times in each role $A,B,D^*$.
For the first two count starting and ending bundles. For $D^*$
the mixed fields contribute $dK_d/2$ thick ends. The thin--thin
destinations contribute $dK_d/4$ uniformly over tags and slots.
In placement one their tags are permuted, and in placement two
each of $d$ incoming bundles brings $K_d/4$ such destinations
with uniquely determined preimage tags and lanes.

Here is the count in coordinates. Use addition of binary vectors
for tag and lane displacements. Fix a source base $x$, a slot $i$,
and the tag and remaining lane of its assigned bundle. The old
tag and remaining lane of each assigned thin position are forced.
There are $K_d/(2d)$ choices of its color vector $U$. Each has
$d$ outgoing fields with this thin end as $C$. For each of the
$d$ incoming incidences, precisely $K_d/(4d)$ choices have the
opposite end thick and $K_d/(4d)$ have it thin. This follows by
fixing two different color bits of $U$, since a displacement only
flips prescribed bits. Thus $3K_d/4$ fields use these positions
as $C$, and $K_d/4$ use them as a thin $D$. Sending the latter
to the start or end of the assigned bundle gives $dK_d/4$ at
each destination, since the incoming and outgoing tag and lane
translations are bijections. For a $CD$ incidence of displacement
$\tau$ out of a thin $C$ at tag $j$, the possible destination
tags for $C$ belong to $j+\phi_x+L_x$. A thick $D$ stays at
$j+\tau$, and a thin $D$ goes to $j+\tau+\phi_y+L_y$.
The two exclusions above separate these sets. Thus every split
supply arc joins distinct bases, also before the empty slots are
added.

Choose a sufficiently large fixed power of two $d'$ and use mass
$p'=1/(n'd')$. For each surviving type $e$ split its field into
$\lfloor p_0q_e/p'\rfloor$ nearly equal arcs of mass $p'$,
oriented in fixed role order. The counts in each direction agree
and are at most $dQ_d(4/3)p_0/p'=d'$ by the role counts. Fill
the common deficit by empty arcs to the cyclically next tag.
Keep a mass fraction $1-\delta_0$ on every type by taking $d'$
large, with $\rho=J'_{\rm s}/(2(1-\delta_0))<1$. Rounding adds
$O(n^2)$ as before. Hence
\begin{equation}\label{mp:shrink}
     (Y')^2\le\rho Y^2+O\left(n^2m^2+n\sum f^2\right).
\end{equation}
The new slots are independent of widths. Sort their identifiers
by the $CD$ field, surviving type and parallel index with lanes
relative to the position being numbered. All assignments then
commute with translations in $g$. They require only fixed length
lists after the greedy scans and can be made without enumerating
the remaining lanes.
\smallhead{Returning to a bounded degree}
For trees the following elementary graph construction suffices.
At every sufficiently large power-of-two order $D_0$ there is a
connected loopless symmetric directed multigraph of fixed degree
$d_H=64$ such that for any assignment of its vertices to a tree
\begin{equation}\label{mp:ports}
 \frac1{D_0^2}\sum_{u,v}d(u,v)^2
 \le\frac{\gamma_H}{D_0d_H}\sum_{(u,v)\ {\rm arc}}d(u,v)^2
\end{equation}
with an absolute $\gamma_H$. Take $32$ independent permutations
and their inverses. For a fixed $s$-set with $s\le D_0/2$, the
probability of fewer than $2s$ outgoing arcs among the original
permutations is at most
$\binom{32s}{2s}(s/D_0)^{30s}$, by exposing prescribed images
without replacement. Multiplying by $\binom{D_0}{s}$ gives at
most $[3(48)^2(s/D_0)^{29}]^s$, summable with total tending to
zero. By inclusion-exclusion the probability all permutations
are derangements is at least $(1/3)^{32}$. Thus one can have
both the expansion and no loops.

For a nonnegative function $g$ supported on at most half the
vertices, integrating boundary sizes over levels of $g^2$ gives
$\sum_{\rm arc}|g(u)^2-g(v)^2|\ge 2\sum_u g(u)^2$.
Cauchy--Schwarz and regularity give
$\sum g^2\le d_H\sum_{\rm arc}(g(u)-g(v))^2$.
In the finite tree spanned by the images, choose a point $o$
minimizing the sum of distances. Each component off $o$ contains
at most half the images, by the one-sided derivative along its
first edge. Apply the estimate to distance from $o$ on each
component extended by zero. The squared differences sum on an
arc to at most $d(u,v)^2$. Bounding pairwise squared distances
by twice the sum of squared distances to $o$ proves
\eqref{mp:ports}, for instance with $\gamma_H=4d_H^2$.

Fix a power of two $d_0\ge\max(4,d_H+1)$. At current degree $D_0$
convert $\log D_0$ high lane bits to port numbers, retaining $n$
positions. On an old base arc at each remaining lane concatenate
its $D_0$ fields in source order on one arc between ports given
by the two slot numbers. At mass $p'=D_0p_0/d_0$ this costs at
most $d_0Y^2$ by Cauchy--Schwarz. At either end, connect the
old arguments at port $u$ to their segments at slot port $v$.
Ties with $u=v$ are local. The others give two copies of all ordered
pairs at each port group, with total energy at most $2Y^2$ at
mass $p_0$. Supply these by \eqref{mp:ports} at mass $p'$,
using \eqref{mp:energy} with $J=2\gamma_Hd_0/d_H$ and fixed
$J'_{\rm f}>J$. One concatenation slot and $d_H$ graph slots
fit in $d_0$ in both directions. Pad by empty arcs to the next
port. This gives \eqref{mp:shrink} with factor $d_0+2J'_{\rm f}$
instead of $\rho$.

First fix enough shrinking steps that $\rho$ raised to their count
times this last factor is at most $1/4$. Then choose their degrees
successively, ending at an available $D_0$. These steps followed
by degree restoration constitute a compression block. Repeat it
$r$ times for a fixed integer $r$. For a structural $A_r$, with
primes denoting the result,
\begin{align}
 Y'&\le 2^{-r}Y+A_r(nm+\sqrt{n\sum f^2}),\label{mp:dose}\\
 M'_j&\le A_r M_j\ (j=1,2),\qquad \ell'_{\max}\le A_r\ell_{\max},
 \nonumber\\
 \sum(f-A_r U)_+^2&\le A_r\sum_x(\ell(x)-U)_+^2\qquad(U\ge m).
 \nonumber
\end{align}
The first estimate follows by composition, with position counts
decreasing. For the others, each new load, field length and
correction count is bounded by a fixed multiple of $m$ plus the
sum of loads on a bounded list of old positions. Each old position
occurs a bounded number of times by the slot assignments, also
after any fixed number of compositions. Use Cauchy--Schwarz,
replacing old loads by $U+(\ell-U)_+$ for the last bound.
For the mean on one base, the contributors range over translated
slices with only boundedly many bits fixed, of mean at most a
fixed multiple of the original base mean by nonnegativity.
\smallhead{Repacking}
A round begins at degree $d_0$ with a reference $X$ and
\begin{equation}\label{mp:mix}
       \sum\ell\le X,\qquad M_1,M_2\le Dx,\qquad x=X/n\ge m .
\end{equation}
Here $D\ge1$ is fixed later. Repack first, then perform $r$
compression blocks. Repacking is necessary since the error bound
controls $\sum f$ whereas \eqref{mp:dose} needs $\sum f^2$.
Only the high part of a lane address can be consumed. Its cardinality
$H_{\rm hi}$ is at least a fixed power of two $R\ge\max(2,D^2)$
throughout, as checked below. For fixed high part the low indices
are called one coset.

At base $v$ let $\mu_v,a_v$ be lane averages of $\ell,\ell^2$.
Using undirected base graph distances, put
\[
 \nu_v=\max\{x,\max_u (4d_0)^{-\operatorname{dist}(u,v)}\mu_u\},
 \qquad t_v=2^{\lfloor\log(Rx/\nu_v)\rfloor}.
\]
Thus $1\le t_v\le R$, adjacent sizes differ by a factor at most
$8d_0$, and $t_v\mu_v\le Rx$. Only bounded distances matter by
$\mu_v\le Dx$. The bound $(2d_0)^j$ for the number of vertices
at distance $j$ gives $\sum_v\nu_v\le3x\,\#\{v\}$.
In new coordinates group together the $t_v$ lanes varying in the
first $\log t_v$ high bits only. Incorporate the remaining bits
of the first $\log R$ high bits into the new base address.
There are between $n/R$ and $6n/R$ groups.

Use a common change from new to old high and low coordinates
\[
               (g,l)\longmapsto (Ag+B,l+Mg)
\]
where $A\ne0,B$ are in the field of order $H_{\rm hi}$. For
existence, the roots of $z^{H_{\rm hi}}-z$ in a splitting field
in characteristic two are distinct by the derivative and form
a field by the power-of-two identity. Take $M$
from a fixed list of $O_R(\log H)$ binary linear maps satisfying
\[
 |\operatorname{avg}_M\chi(Mg')|\le1/R
\]
for each nonzero $g'$ and nontrivial low character $\chi$. Such
a list exists by choosing independent uniform maps. For each of
at most $H$ tests the signs are independent and unbiased, so the
failure probability for list length $L$ is at most
$2\exp(-L/(2R^2))$ by the exponential moment bound.

Call a base exceptional if the mean load on any slice specified
by the first $\log R$ new high bits exceeds $\mu_v+x$. For each
group $G$ at $v$ let $S_G$ be its total load. Uniform independent
choices of $A,B$ and the shear list index satisfy
\begin{align*}
 \mathbb E\frac{\#\{\text{exceptional bases}\}}{\#\{v\}}
   &\le D^2R^2/H_{\rm hi},\\
 \mathbb E \sum_{v,G}(S_G-t_v\mu_v)^2&\le 2nM_2^2 .
\end{align*}
Indeed distinct high indices sample old high indices uniformly
without replacement in pairs. A slice mean has variance at most
$a_vR/H_{\rm hi}$ by averaging first over low coordinates.
Chebyshev over the $R$ slices gives the first bound.
For the second, center at $\mu_v$. If $F_1,F_2$ are two resulting
rows on the low coordinates, character orthogonality gives
\[
 \operatorname{avg}_{l,M}F_1(l+Mg_1)F_2(l+Mg_2)
 =\sum_\chi \widehat F_1(\chi)\widehat F_2(\chi)
       \operatorname{avg}_M\chi(M(g_1+g_2)).
\]
For $g_1\ne g_2$ the constant term has nonpositive expectation
over $A,B$ since the centered row means sum to zero. The other
terms have expected absolute contribution at most $a_v/R$ by
Parseval and Cauchy--Schwarz. The mean square for a group,
averaged also over the low coordinate, is therefore bounded by
$(t_v+t_v(t_v-1)/R)a_v\le2t_va_v$. Choose the first transform
meeting both bounds with factor four slack, possible by Markov.

Cut every active field incident to an exceptional base. Keep it
as a shared argument summed later, with padding forced to zero.
Move each group intact. In the new coordinates an old arc still
uses a translation since coordinate change is affine. A group
meets boundedly many groups across a base edge by comparability
of $t_v$. Bundle their intersections in source order using the
translated order at the other end. Use outgoing and incoming
trunks at each group with bounded trees of trivalent tables for
splitting and combining. Add empty reverse arcs and complete to
degree $d_0$ with empty arcs. For each deficit one may use a
directed triangle through two fresh bases and fill their remaining
slots by two-cycles between them. The auxiliary tables for empty
arcs have value one.

For adjacent bases $u,v$ the translated subspaces of sizes $t_u$
and $t_v$ vary in initial runs of the same coordinates. Translating
one group from $v$ gives precisely $\max(1,t_v/t_u)\le 8d_0$
nonempty intersections at $u$ on an uncut arc. The intersections
are independent of the remaining lane index. In particular the
trunk trees use $O_{d_0}(1)$ vertices per group, independently of
$R,D$. Each branching vertex receives and sends the same total
width, bounded by the incidence width of that group. Hence its
load including the fixed $m$ is at most $2S_G$. These facts keep
the constant $C_0$ independent of the later choice of $R$.

For the resulting quantities with bars there is a constant $C_0$
depending only on $d_0$ such that
\begin{align*}
 n/R\le\bar n&\le C_0n/R,\qquad
 \bar M_1,\bar M_2\le C_0 X/\bar n,\qquad
 \bar Y\le C_0 X,\\
 \bar\ell_{\max}&\le2R\ell_{\max},\quad
 \sum(\bar\ell-C_0Rx)_+^2\le C_0 nD^2 x^2 .
\end{align*}
Indeed each group produces a bounded number of positions with
load at most $2S_G$. On nonexceptional bases the chosen slices
bound the new base mean of $S_G$ by $t_v(\mu_v+x)\le2Rx$, while
exceptional bases have no active fields left. The centered square
bound gives the displayed tail since $t_v\mu_v\le Rx$. It implies
$\bar M_2=O(Rx)$ by $R\ge D^2$. Finally
$\bar Y\le\sqrt{d_0}\bar n\bar M_2$.
\smallhead{Iteration and precision}
At each substitution allow high and low corrected widths at most
$\delta X$ each, counting a template of multiplicity
$m/\mathfrak d$ with weight $\mathfrak d$. Put $F=\sum f$ over the
round, so $F=O_r(\delta X)$. Apply \eqref{mp:dose} after repacking
with threshold $C_0 Rx$. Since $f^2\le2uf+(f-u)_+^2$ for
$u=A_rC_0Rx$, this gives
\[
 \bar n\sum f^2\le B_r(XF+D^2X^2/R),\qquad
 \sum\ell'\le 2^{1-r}C_0X+
    O_r(X/R+\sqrt{XF}+DX/\sqrt R).
\]
The second bound uses $\sum\ell'\le mn'+2Y'$ and $nm\le X$.
All implied constants are independent of $D,R,\delta$. Choose
$r$ so the first term is at most $X/4$, then $D\ge2A_rC_0$,
then $R$ sufficiently large and finally $\delta$ small.
The load sum halves, $\bar n\le n$, and
$M'_j\le A_r C_0X/\bar n\le D(X/2)/n'$. This propagates
\eqref{mp:mix} with $X$ halved.

Initially bundle the bottom $\log w$ lane bits for
$w=2^{\lfloor.25\log h\rfloor}$ and use the leading $\log U_0$
bits as high bits. Within a bundle the old translations are
permutations of arguments. Subdivide loops by identities and
pad to degree $d_0$ as above. Initial loads are $O(w)$ for
large $h$ compared with fixed $m$, so a fixed $C_S$ works.
Each round consumes only boundedly many high bits. The number
of bases, maximal load and lengths of lists of contributing
old positions and fields increase by bounded factors. Choose
$\gamma=.002$ and then $a<.001$ small enough that through
$a\log h$ rounds each of these factors in total is smaller
than $h^\gamma$ with a power to spare, including the loss of
high indices. Consequently
\[
 H_{\rm hi}\ge h^{\beta-\gamma},\qquad
 \#\{\text{bases in block }i\}\le s_i h^\gamma,\qquad
 \ell_{\max}\le h^{.25+\gamma}.
\]
Thus all requested high bits exist. There are $O(S/w)$ positions.
Local contraction expressions trace back through at most $h^\gamma$
nodes each, counting unevaluated operations. Pad each cut field
to $\lceil h^{.25+\gamma}\rceil$ bits. The fraction of exceptional
bases is $O(1/H_{\rm hi})$ in each round, so total cut width is
\[
    O\left(N(S/w)h^{-\beta+\gamma}h^{.25+\gamma}\right)
                 \le Sh^{-.03}.
\]

Repacking keeps ternary tables. At each substitution fix the
histograms and placement, and absorb the local fields by summing
their bits. Only boundedly many fields of length
$O(h^{.25+\gamma})$ enter each resulting integer table $B$.
Use its exact expansion
\[
 B=\sum_{d\ge0}2^d B_d,\qquad
 B_d(v)=\operatorname{sgn}(B(v))\operatorname{bit}_d(|B(v)|).
\]
There are at most $\lceil h^{.3}\rceil$ levels. Choose one level
for the whole table in a summand, adding its exponent once.
This restores ternary tables.

Apply Lemma~\ref{mp:digits} at each substitution to the full
current expression with $U=X$ and accuracy exponent $2z$.
All internal widths, opened demand widths and template
multiplicities total $O(X)$ by the load bound, $mn\le X$ and
bounded incidence within the fixed round. Cut fields contribute
$o(X_*)$ bits and the signed sums outside cost $o(X_*)$ bits.
Earlier histories consist of $V^{o(1)}$ exterior bits and
$O(S/w)$ histograms or levels with $O(\log h)$ bits per substep,
through $O(\log h)$ substeps. Their total is $o(X_*)$. These choices
determine all placements and cuts, so the absolute path count in
the cut expression is at most $2^{bX}$ for a fixed sufficiently
large $b\ge2c_z$. Its choice is independent of accuracy and $m$,
since the history costs are lower order for any fixed templates.
Now choose the two accuracies and then a common large enough $m$.
By estimating the total expression after each replacement, errors
add without amplification. They are multiples of $2^z$ and in
absolute value at most $O(\log h)2^{-2z}\le2^{-z}$.
Each new exponent is $O(S)$ before choosing levels, so even adding
$O((S/w)h^{.3})$ for levels gives $|j'|\le Sh$.
Final active widths sum to at most $X_*$. Including the histories,
cut fields and exterior sums gives at most $2^{X_*+o(X_*)}$ paths.
\smallhead{Reports and tasks}
Connections and message sizes must be chosen before reading any
lane data. We describe the witnesses which achieve this without
multiplying the number of paths. Public reports give load sums
and squared sums per base, and for every candidate affine change
give slice sums and squared centered group totals. There are
$O(h^{2\beta}\operatorname{polylog}h)$ candidates. Also report
population counts, both placement energies, both corrected widths,
histogram and level exponents, and total widths per arc bundle.
Global reports $\xi$ collect block totals or maxima, including
$W_i$. With $j(\eta)$ they determine all global decisions, the
exponent $j'$ and global checks. Use rational tolerances, fixed
tie rules and clear denominators. Totals fit in $O(h)$ bits.
This costs $V^{o(1)}$ bits and work since there are $V^{o(1)}$
blocks with basic numbers of global reports.

Local reports $\tau_i$ contain base statistics which must sum
or combine correctly into $\xi$. Issue plans by the unweighted
slot procedures and the deterministic choices based on these
reports. There are at most $s_i h^\gamma$ bases per phase, with
only basic lists of high indices, ancestors and transforms. Every
low coset moves by a known translation to one coset, also under
the shear. Several cosets may arrive together in fixed order.
The scans with bounded lists use $s_i h^{O(1)}$ work with basic
power, including all headers, connections and prescribed lengths.
Even sorting the base records by comparison at each phase costs
this much since their addresses have $O(h)$ bits.

The tasks check the reports against the actual data. Represent
each table by a tree whose leaves are the $w$-bundles, with local
displacements. A node records the operation, ordered inputs,
field slices, role, widths, ties, internal sums, histogram and digit
level as applicable. A cut records its exposed argument and forced
zero padding. Local identifiers suffice, so each of $O(h^\gamma)$
nodes needs only $(\log h)^{O(1)}$ lane-dependent bits.
Use tasks for cosets, grouped at a base when needed. For each
substitution read old widths, form demands, guess each histogram
once and check its counts. Scan bundles or port sets, using the
same subdivision origins at both ends. Send the widths and roles
to the new positions, gather and combine the trees and guess
each digit level once. Check every announced statistic where
computed. Use canonical padded records, verifying all copies
at the sender. These operations need bounded phases per substep.
Allow $O(h^{2\gamma}\operatorname{polylog}h)$ bits per record
and $O(h^{4\gamma}\operatorname{polylog}h)$ work per position,
enough even for quadratic joins. The tests of mixing add
$O(h^{2\beta}\operatorname{polylog}h)$ work per lane by indexed
scans of all transforms. For $L$ lanes at a base, verify
\[
 L\sum_G(S_G-t_v\mu_v)^2
    =L\sum_G S_G^2-t_v(\sum_x\ell(x))^2.
\]
These integers fit in $O(\log h)$ bits as $L\le H=h^K$.
Public checks handle the global comparisons, including $X/n$.

To specify the verification order, use a computation at each base
for all its lanes in a phase. For each fixed transform the phase
computes its statistics by looking up the transformed lane indices
in that array. The globally chosen transform and placement are
already in the headers. The public procedure checks these decisions
from the announced reports, while the tasks verify the reports
for \emph{all} candidates. In a substitution choose one owner per
occurrence, the source of the bundle or the least port of the port
set. Route the old widths to that owner, guess the histogram there,
and send the resulting slices and local data to the prescribed
destinations. An old table travels as a whole to one position.
Each new position chooses its digit level once. A transmitted
record is one fixed padded array per contributing pair of cosets,
in the source order translated at the receiving end. An equality
check at the sender determines every record bit including padding.
Every phase depends only on checked decisions and earlier records,
so induction from the initial arrays forces the reports and messages
once the histograms and levels are given. The field values still
to be contracted are separate variables in the final evaluation.

At each phase the number of these arrays per base is bounded by the
number of high indices times the bounded number of directions in
the slot lists. Even allowing all ancestors gives only a basic
number of arrays. Their lengths involve the number of low indices,
but the plans use just a length and a displacement for each array.
In particular the public computation never enumerates the low
indices. Work at a base to scan all candidates is its lane count
times $O(h^{2\beta}\operatorname{polylog} h)$. The scan uses no
inter-base messages for individual candidates. For varying tables,
any basic computation on long words can be simulated on short words
with basic overhead by keeping a list of the touched memory cells
and scanning that list at each access. For identical tables the
single copy per leaf in the dictionary key avoids this cost.

A final task at each base receives one string per active base
arc in source lane order. Both ends check its total length and
use the translated widths for parsing. For a cut arc, transmit
a string per old high index carrying its entire padded low
coset. The two final tasks are known from the coset translations.
The basic ancestor counts bound their numbers of ports. Each
initial open interval is a full low coset of $w$-bundles, so
the interval requirement holds. Query the dictionary at each
position on its tree, layout, leaf tables and active, cut and
open bits. Varying tables can be generated individually, while
a uniform base table is recorded once per leaf with a repeat flag.
This saves an otherwise unnecessary $w$ steps per leaf. The key
has $O(h^\gamma)$ leaves and field occurrences using
$O(h^{.25+\gamma})$ bits each, hence fits in $h^{.8}$ bits.
In counting these bits number each tree locally in traversal order.
The headers carry base addresses and coordinate changes. Once a field
is read, a local number and a slice specify its place in the key.
Include the ordered tree, local operations, leaf tables and argument
bits. Even allowing local references the length is
$O(h^{1/4+2\gamma}(\log h)^{O(1)})=o(h^{.8})$.
There are fewer than $2^{1+\lfloor h^{.8}\rfloor}$ possible keys.
Two answer bits per key suffice. The $2^{O(h^{.8})}=V^{o(1)}$
dictionary bits can be specified independently of exterior inputs
by evaluating the finite contractions and taking signed digits.
Malformed keys return zero. Reject a zero answer and otherwise
use the returned sign. In the uniform case, precomputed endpoints
let the task stream bits in polylogarithmic time per bit, with
$O(h^{4\gamma}\operatorname{polylog}h)$ extra work per position.

Every surviving path has unique auxiliary data. Indeed, given
histograms and levels, all decisions and reports are forced
in computation order. The checks verify exactly these choices
and every required duplicate and padding bit. Internal selector
sums are already evaluated in the tables. The path bound is
therefore unchanged. The additional record work and traffic,
apart from generating varying leaf tables, cost at most
\[
 s_i h^{O(1)}+
 O\left(s_i h^\gamma(H/w)
        (h^{2\beta}+h^{4\gamma})\operatorname{polylog} h\right)
 \le S_i h^{-.07},
\]
using large $K$ and $\gamma-.25+\max(2\beta,4\gamma)=-.148$.
Summing the active and padded cut widths and this overhead gives
$\sum W_i\le X_*+Sh^{-.01}$. In the uniform case the input cost
including both message ends yields the stated improved work bound.
Varying tables use basic extra work per position. Task work is at
most $Hh^{O(1)}$ and block work $S_i h^{O(1)}$.

Finally set caps from the declared lengths, position counts and
table rules with slack in the above bounds. A local public check
rejects overlong lists before allocation, verifies total message
length $W_i$, counting each shared bit once, and checks all plan
and work bounds, including the sum of caps. Global checks enforce
the $W_i$, their sum and the exponent bound. Every task rejects
if it exceeds its cap. Thus even false reports reaching execution
respect all resource bounds. Templates, binary field data, shear
lists and the dictionary constitute common advice of $V^{o(1)}$
bits. This completes the proof.
\end{proof}

\subsection{From short computations to exact tagged permutations}\label{mp:speedsec}

We give the verification step in the network descent of \cite{ATG},
using the sorting construction of \cite{Geom}. We include the two
combinatorial facts needed here and in the routing step. All
logarithms in the size bounds are binary.

\begin{lemma}[Sparse compaction]\label{mp:compact}
Fix $C\ge1$. For $n\le Cm$ there is a bounded-degree bipartite graph
on $n$ inputs and $m$ outputs in which any set of at most $m/2$ active
inputs can be matched to distinct outputs in $O_C(m)$ deterministic
word operations. The two degree bounds depend only on $C$. Adjacency
lists may be supplied as advice.
\end{lemma}
\begin{proof}
Pad the inputs to $q=\lceil C\rceil$ groups of $m$ and choose $d$
independent random permutations onto the outputs for each group.
For a fixed set of $s\le m/2$ inputs, the chance that every edge
lands in a prescribed set of $r=\lfloor 3s/2\rfloor$ outputs is at
most $(r/m)^{ds}$ by sampling without replacement. For $s\ge1$ a
union bound at that size is at most
\[
 \binom{qm}{s}\binom mr(r/m)^{ds}
 \le \left[\exp(5/2)\,q(m/s)^{5/2}(3s/(2m))^d\right]^s .
\]
For $d$ sufficiently large the bracket is at most $1/3$ uniformly,
so the sum is below one. Fix a graph with $|N(S)|\ge3|S|/2$ for
all such sets.

Start with zero prices and no assignments. Give an unmatched active
input its cheapest neighbor, breaking ties by index. Raise that
output's price by one and displace the previous owner if present.
The outputs of price at least $j+1$ have distinct current owners,
each of whose neighbors has price at least $j$, by the last choice
of that owner and monotonicity of prices. Thus their number is at
most $2/3$ the number of outputs of price at least $j$. At any time
the sum of prices is bounded by the geometric series starting at
$m$. This sum counts iterations, so a queue implements the procedure
in the claimed time.
\end{proof}

\begin{lemma}[Sorting longer lists]\label{mp:sort}
Let $N\ge16$ be a power of two. A stable sorter of length $N$,
fixed permutations and padding suffice to sort any $L\ge N$ records
stably. The total number of positions processed by sorters and
permutations is
\[
             O\big(L(1+\log L/\log N)^{O(1)}\big).
\]
When $L\le N^c$ this uses $O_c(1)$ layers and $O_c(1+L/N)$ calls.
\end{lemma}
\begin{proof}
Carry original positions for tie breaking and pad to a power of two
with distinct sentinels. At a length $l>N$ take the largest power of
two $C\le\min(l/N,(l/4)^{1/3})$ and put $R=l/C$. Then $C\ge2$,
$C\mid R$, $R\ge N$, and $R\ge4C^2$. Sort $C$ columns of length $R$.
Send the entries of each column cyclically to $C$ new columns in
order of row index, and sort these new columns. At any key threshold
the counts below it in the new columns differ by at most $C$, since
each old column contributes counts differing by at most one.
Read by rows. For the binary sequence given by the threshold all
disorder lies in at most $C+1$ consecutive rows, of total length
at most $R/2$. Sort consecutive blocks of length $R$ and then blocks
shifted by $R/2$, padding the ends with ordered sentinels. The first
pass either sorts the threshold sequence or leaves disorder within
the original interval straddling a boundary. The second pass covers
that interval. Comparisons commute with thresholds, proving the
claim simultaneously for all keys.

Recurse on the four passes of length-$R$ sorts. Each level multiplies
volume by at most an absolute constant, including the permutations.
Either $R=N$ or $R<2\cdot4^{1/3}l^{2/3}$. Thus the recursion depth is
$O(1+\log(\log L/\log N))$ (below a fixed absolute length use
$R\le l/2$). This gives the volume bound and bounded parallel depth
when $c$ is fixed.
\end{proof}

\smallhead{Calls and stages}
Write $\operatorname{Tag}(g,w)$ for the zero-one tensor on $2^g$
input and output words of $w$ bits, with a $g$-bit address at each
output. Its support requires the addresses to be a permutation and
each output to equal its addressed input. A switchable call adds
a flag. When disabled it requires identity addresses and zero data
on both sides. A call has height $g$ and volume $2^gw$.

A stage on the original $T$ elementary factors is a sum indexed by
valid binary descriptors $\theta$, weighted by $2^{j(\theta)}$ with
$|j(\theta)|\le V^3$. For each descriptor there are $T/b$ independent
copies of a fixed configurable block with $b$ slots of $P$ pins each,
$b$ a power of two. The descriptor permutes the factors among the
slots and prescribes the settings. Descriptor length, aggregate
settings length and Boolean circuit size for computing validity,
exponent, permutation and settings are $V^{o(1)}$. All rails stay
open. Size counts the hardware in all copies, including pin and
call incidences. A trivalent stage uses only the elementary integer
tables. A tagged stage also allows the indicated permutation calls.
Set
\[
 g_0=h-(A+10)\log h,\qquad n_0=2^{g_0}=P/h^{10},\qquad
 w(g)=\lceil g^{1+\kappa}\rceil .
\]

\begin{lemma}[One compression step]\label{mp:speed}
Suppose there is a modular spectral line but no modular spectral
plane. Take $a$ from Lemma~\ref{mp:compressor}, $0<\kappa<1$ and
$K$ sufficiently large independently of $A$. Let a trivalent stage
have size at most $Y$, where $e\le Y\le V^{1.1}$ and
$\log b=O((\log h)^2)$. Put $D=Yh^{-a}+e$. There is a tagged stage
of size $O(Dh^\kappa(\log h)^{O(1)})$ using only nonswitchable
$\operatorname{Tag}(g_0,w(g_0))$ calls. The number of slots per block
increases by a factor $h^{O(1)}$ at most. In every entry the change
belongs to $2^{2048E}\Z+[-2^{-2048E},2^{-2048E}]$.
\end{lemma}

\begin{proof}
\smallhead{An exact verifier}
Use Boolean word operations, shifts, addition, subtraction,
comparisons, jumps and indirect memory addressing. A word guess
can supply all bits of a word in one step. The short task
dictionary will be implemented separately by table lookups.
A signed random-access computation on $O(h)$-bit words, of length
$L\le V^3$ including program, inputs and advice, can be verified
using $\operatorname{Tag}(g_0,g_0)$ and trivalent tables in size
\begin{equation}\label{mp:ram}
              O\big((L+n_0)h(\log h)^{O(1)}\big).
\end{equation}
Guess a chronological trace including each nondeterministic word.
Check processor transitions, prescribed padding after halting and
sign parity. Local operations cost $O(h(\log h)^{O(1)})$ bit gates,
using successive shifts by powers of two controlled by the offset
bits. Each Boolean gate with two inputs is a trivalent relation,
and a tree of equality gates copies bits. Record every memory access,
including fetches and initialization, with its address, serial number
and values before and after the access. Sort by address and serial
number and check continuity of values, starting at zero at each
address, with reads leaving the value unchanged.

Lemma~\ref{mp:sort} uses $O(1+L/n_0)$ short sorts, padding if
necessary, since $g_0\sim h$. For each sort guess the permutation
addresses once and share them among the boundedly many $g_0$-bit
fields. Check output order with original positions and unique
padding indices, breaking any residual tie by source position
in this call. This costs $O(n_0 h)$ per call and forces a unique
permutation. Thus every accepting computation has precisely one
accepting verification, weighted by its own sign.

\smallhead{Packing the small computations}
For a task of Lemma~\ref{mp:compressor} with cap $L'\le h^{O(1)}$
including its input bits, the large-word program itself needs only
\begin{equation}\label{mp:packet}
             O\big((1+L'/h)(\log h)^{O(1)}\big)
\end{equation}
steps given consecutively packed inputs and shared tables of at most
$V^{1/2}$ bits. Indeed, expand a task into $O(L')$ records of
$O(\log h)$ bits with one access at most per record, including
registers, time, instruction, guesses and signs. Initialize input
bits in order. A dictionary query reads the assembled key in
successive steps between a length marker and an answer record.
The memory test checks that these are the assembled bits.

Take a power of two $t=\Theta(h/\log h)$ small enough that a packet
of $t$ records uses at most $h/100$ bits. Guess whole packets with
fixed padding. Tables on neighboring packets and the associated
packed input bits test initialization and transitions and give
the packet sign. Each query beginning in the first packet ends by
the end of the second, since its key has at most $h^{.8}$ bits.
Indeed the query uses one record per key bit and
$(h^{.8}+O(1))/t\to0$. Use an empty successor after the last packet.
The two-packet table checks every query beginning in its first
packet, so each answer is checked exactly once. Two packets occupy
at most $h/50$ bits, leaving room for input bits and local indices
within $h/4$ bits. The tables, including the prescribed dictionary,
polynomially many types and $O(h)$ bits per output, can be stored in
$h^{O(1)}2^{h/4}<V^{1/2}$ bits for large $h$.

For the memory test, pad to a power of two at least $t$. Sort by
address and time with a bitonic network, then test adjacent records.
For completeness, recursively sort two halves in opposite orders
and merge by comparing opposite positions, smaller first, then
merging each half recursively. At any binary threshold the ones
before the merge form a circular interval. After the opposite
comparisons each half still has this property, and the first is
all zero or the second all one, according as the number of ones
is at most or at least half the length. Induction proves correctness
and depth $O((\log h)^2)$. At a layer the partner index differs by
one fixed bit. Low bits act within packets and higher bits pair
whole packets. The comparison directions are specified by the
layer and position. Thus tables keyed by fewer than $h/4$ bits,
including indices and auxiliary data, with $O(h)$-bit answers
suffice for all tests and each layer. Even with polynomially many
types of table this fits $V^{1/2}$ bits. There are $O(1+L'/t)$
packets. This proves \eqref{mp:packet}, with all work after the
trace guesses deterministic.

\smallhead{Applying the compressor}
Group $H=h^K$ old blocks as the lanes of each of $I_s=T/(bH)$
graph blocks. This divides exactly for large $h$, since
$\log T=(\log h)^4$. Every lane displacement is zero and each base
table is common to the lanes. Different settings are supplied as
open pins. Put
\[
 s=\left\lceil Y/(I_sH)\right\rceil,\qquad S_i=Hs,\qquad S=I_sHs .
\]
The bound $s$ on base vertices satisfies $s\ge bP\ge V^{.9}$,
$S=Y+O(T)\le V^{1.2}$, and the open leg counts satisfy
$\sum_i F_i\le e+V^{o(1)}$. The old descriptor is the exterior
setting of Lemma~\ref{mp:compressor}. Its map just fixes settings
and permutes slots, selecting a single entry. With $X_0=C_SS$ take
\[
 N=\max\{1,\min(\lfloor a\log h\rfloor,\lfloor\log(X_0/e)\rfloor)\},
 \qquad X_*=2^{-N}X_0,\qquad z=2048E .
\]
The two cutoffs give $X_*=\Theta(\max(Yh^{-a},e))=\Theta(D)$,
also when the lower bound on $N$ intervenes. Hence $h\le z\le c_zX_*$
for fixed sufficiently large $c_z$. Applying the lemma to the
entire sum gives the required precision.

Append its global string $\xi$ to the descriptor. This determines
$|j'|\le Sh\le V^3$ and the lengths $W_i\le S_i h^{O(1)}$ with
$\sum_i W_i=O(D)$ since $a<.001$. Sum local reports $\tau_i$ by
guessing and checking them within graph block $i$. Generate the
task plans, guess each internal message just once, send it to both
ends, distribute the inputs and headers, verify the tasks by
\eqref{mp:packet} and multiply their signs. Unused slots have fixed
padding. Keeping the bits of a base pin in lane order, the intact
intervals take $O((F_i+W_i)/h)$ word operations plus constant work
per endpoint, even for an unaligned interval by shifts and masks.
The basic polynomial bounds on the public computation, endpoints
and number of task starts give overhead $s h^{O(1)}$ with the
exponent independent of $K$. Initializing the shared tables and
advice takes $O(V^{.6})$ further work. Both fit $S_i h^{-1-.04}$
for large fixed $K$, since $S_i=h^K s$ and $s\ge V^{.9}$.
The uniform-table work estimate therefore permits caps
\[
 L_i=O\left(\frac{F_i+W_i+S_i h^{-.04}}h(\log h)^{O(1)}\right).
\]
Reject invalid or overlong executions. Up to this point all
operations following compression are exact.

\smallhead{Equal hardware for unequal loads}
Use rounded upper bounds for $L_i$ determined by the global
descriptor. They sum to at most
$L_{\rm tot}=(D/h)(\log h)^{O(1)}$. Each is bounded by
$h^{O(1)}L_{\rm tot}/I_s$ because $S_i=S/I_s$ and $D\ge Yh^{-a}$.
Take a common power of two $d_b=h^{O(1)}$ dominating this ratio,
which divides $I_s$ for large $h$. Order the graph blocks by
decreasing cap, with fixed ties, and distribute them cyclically to
$I_s/d_b$ new blocks. In a block, each cap after the first is at
most the average of the preceding full row of the cyclic distribution.
The sum in each block is therefore at most
\[
              \max_i L_i+d_b L_{\rm tot}/I_s
                  \le 2d_b L_{\rm tot}/I_s .
\]
Ordering $V^{o(1)}$ records, computing the new settings and
permuting factor labels all cost $V^{o(1)}$ Boolean gates.
Run the listed graph blocks in sequence, with disjoint address
ranges and the common cap, on the same hardware. The input layout
is fixed and the addresses still fit $O(h)$ bits. Each new block
has $bHd_b$ slots. By \eqref{mp:ram} the total size is at most
\[
 O\big((L_{\rm tot}+Tn_0)h(\log h)^{O(1)}\big)
            =O\big(D(\log h)^{O(1)}\big)
\]
because $Tn_0=e/h^{10}$. Finally enlarge the data fields from
$g_0$ to $w(g_0)$ by pinning unused bits to zero at both ends.
This costs the stated additional factor $O(h^\kappa)$.
\end{proof}

\subsection{Routing on three layers}\label{mp:routesec}

We give the routing step of \cite{ATG} for one axis. The layout and
potential are adapted from \cite[Sections~9--10]{Geom}. In this
dimension the geometric argument needs only the identity for squared
distances between two parallel lines, which we derive below.
Logarithms in the size estimates are binary. A constant called
\emph{structural} may depend on the layout parameters but is uniform
in the requested precision and in the sizes of the calls.

\begin{lemma}[Reduction of tagged permutations]\label{mp:routing}
Suppose there is a modular spectral line but no modular spectral
plane. Fix $0<\kappa<1$, put $w(j)=\lceil j^{1+\kappa}\rceil$ and
abbreviate $w=w(g)$, $n=2^g$, $R=nw$. For arbitrarily small
$t=2^{-W}$ there are fixed integers $M\ge1,b_0\ge0$ and a fixed
$d_1\in(0,1/10)$ with the following property. Take
\[
 V=2^h,\quad T=2^{(\log h)^4},\quad
 (\log h)^2\le g\le h,\quad
 g'=\lfloor tg\rfloor-b_0,\qquad
 (t/2)g^{1-d_1}\le l\le (2/t)g^{1-d_1}.
\]
The two new heights are $g'$ and any integer $l$ in this interval.
For $r\le T$ cells of $m\ge1$ parent calls each, let
$V^{0.9}\le U=rmR\le V^2$. There is a fixed reserve $I_c$ for each
parent, consisting of $N_c=O(R)$ binary identities between the two
outer terminals. Here the subscript denotes the reserve, independent
of the positive integer precision $c$. For each fixed $c$ and all
sufficiently large $h$ there is an identity of tensors
\begin{equation}\label{mp:routeidentity}
 \big(\operatorname{Tag}(g,w)\otimes I_c\big)^{\otimes rm}
 =G+L+\sum_{\zeta}2^{a(\zeta)}\bigotimes_{i=1}^r D_i(\zeta).
\end{equation}
Entrywise, $G\in 2^{cU}\Z$, $|L|\le 2^{-cU}$ and the $D_i$ are
integral. There are $O(h)$ descriptor bits per cell. Validity, the
integer exponent $a(\zeta)=O_c(U)$, the class of a descriptor and
its settings and counts can be computed in Boolean size $V^{o(1)}$.
There are two classes.
\begin{enumerate}
\item In the discarded class, put all ordinary pins at $0$ and the
reserve ends at $-1,1$. For any ordinary line functionals $H_i$,
\[
                 \sum_i H_i(D_i)\le 2rmN_c-U/(2M).
\]
The same bound holds separately for the sum over cells of the two
binary logarithmic flattening ranks isolating the left and right
terminals.
\item In the retained class the same configurable circuit in each
cell realizes its tensor in size $O_c(mR(\log h)^{O(1)})$ including
incidences. Besides trivalent tables, it uses switchable calls at
$g'$ of physical volume $O(mR)$ per cell and enabled volume at most
$100U$ in total. The prescribed enabled count in each cell is checked
even with all call incidences open. It also uses nonswitchable calls
at $l$ of physical volume $o(mR)$ per cell. Upon removal of all
calls, counting even the open ports and free incidences, there are
at most $2^{BmR}$ nonzero assignments per cell. The constants in the
reserve and physical first-child bounds and $B$ are structural.
\end{enumerate}
\end{lemma}

\begin{proof}
We first fix all structural choices for a single permutation, including
the maximum number of rounds. We then perform the tensor substitutions
on the entire product, grouping by counts to separate the cells.
Finally we realize the short calls and verify the computations
determining their tags.

\smallhead{A layout with linear control cost}
Fix a rational $1<p_0<1+\kappa/2$ and let $W$ run through sufficiently
large integers with $Wp_0$ integral. Write $d=1/t$.
We need $N=12(d-1)+1$ stages. At each stage there are fixed pairs
of equally long input and output lists, called groups, of length
$2^{tg+O_W(1)}$. There are at most $C_W n$ positions on either
side of a stage. Within the groups there are $n$ matched pairs
called tiles, one for each word, using distinct positions on each
side. Grouping and the connections from stage to stage are fixed.
The tiles are computed from the permutation by $O_W(n)$ operations
on $O(g)$-bit words with $O_W(n)$ such words of advice.

Here are construction details. Put $D_*=2^{\lfloor g/(6d)\rfloor}$
and write $D=D_*$ in this paragraph. Start with one matching on
lists of length $n$. In any current matching of list length $m_1$,
use consecutive blocks of $D^6$ positions, padding the last. Color
the edges greedily in fixed order with $D$ colors, forbidding each
color in a block once it has been used $4D^5$ times there. Each
endpoint forbids at most $D/4$ colors. In each block allot $4D^5$
positions to each color, assigning them in order at both ends.
An entering and a leaving stage now take place in groups of size
$4D^6$, with unused positions padded. Between them there are $D$
matchings of length $4D^5\lceil m_1/D^6\rceil$, by the fixed
relabeling according to color and block. Repeat $6(d-1)$ times
and use a central stage on the final lists. Indeed, after $j$ rounds
each list has length $\Theta_W(D^{6d-j})$ and the total length grows
by a factor at most eight per round. Reversing the order of the
leaving stages finishes the construction.

For the time bound choose $D^4$ test strings of $\lceil Cg\rceil$
colors each. They can be fixed so that for any set of at most
$D/4$ colors fewer than $D$ strings have half or more of their
entries in the set. Independent uniform entries give failure
probability at most
$2^D\binom{D^4}{D}\exp(-c_1 CgD)<1$
for large fixed $C$, by the exponential binomial tail bound.
At each block maintain a mask of the forbidden entries for each
string. Initializing and updating with lists of occurrences costs
$O(D^4g)$ per block over the whole matching, since each color
becomes forbidden only once. Index the test string by the two
within-block positions modulo $D^2$. The union of the two masks
reveals a free color in constant time if there is one, using a
first-free-bit table on chunks of $\lfloor g/2\rfloor$ bits.
Otherwise inspect all $D$ colors and charge this search to a
block with at least half the string forbidden. Its final forbidden
set allows fewer than $D$ such strings and each can be tried there
only $D^4$ times, by the residue of that endpoint. The charged
work is $O(D^6)$ per block, proving the bound.

\smallhead{Links, tests and costs}
Make a column of three points, labeled $-,0,+$, for every position.
Join each outside point to its center by a link of length $M$.
Use links at each level between corresponding positions of every
tile (length one), and for fixed identifications including the
external ones (length zero). Inside each group include fixed
zero-length joins from the output list to the input list, at
each of the three levels. For any fixed $\delta>0$ these can have
bounded degree and meet every pair of subsets of relative size
at least $\delta$. Indeed $D_0$ independent random bijections of
lists of length $b$ miss a specified pair with probability at most
$\exp(-D_0\delta^2 b)$. Sum over at most $4^b$ pairs and fix the
advice. We shall also buy matchings between input and output
centers of individual groups, called probes, of length one.

The demand list contains a data pair per word, the two external
centers connected by the word's path of length $N$. For each tile
$b\to c$ include two signed pairs from the center of $b$ to the
outside points of $c$, of path length $M+1$. Denote these prescribed
lengths by $a_i$. The reserve pairs are the opposite ends of each
column. Core means all links before the probes. Charge each
transmitted bit its link length divided by $R$, and for each
tile link or probe add $t^{p_0}/n$ once, even if it is unused.
This will cover rounding to a whole short word. Initial padding is
$3Nt^{p_0}\le1$ for large $W$. Every column and fixed connection
is chosen before seeing tags. For links depending on tags reserve
input and output slots by group, level and round, one per position
on each side. The number of rounds will be a constant.

Put $T_0=t^2$, $H_0=\lceil 32/T_0\rceil$, and take
$4H_0\delta C_W<T_0^2/8$. Use balls about all points in the
undirected core with a fixed hop radius, say $4(N+H_0+2)$.
A data path or a chain of $H_0$ tiles connected by successive
joins, including all their columns, lies in the ball at its
initial center. Each point or pair is in boundedly many balls.
For a common vector $0\le x_i\le a_i$ test each ball separately.
Seek a modular spectral metric on it, allowing zero scale, giving
each demand pair its proposed distance $x_i$, every reserve pair
distance $2M$, and all core and tested probe links distances at
most their lengths. Only pairs with both endpoints in the ball
enter. The discrepancy is the smallest maximum violation, using
absolute differences for equalities. A minimum exists. The zero
metric bounds the required error, and the sum of the distances
on a core spanning tree bounds the scale, since a shared bit can
be made along that tree. Compactness at bounded scale suffices.

Write $\langle x,y\rangle=n^{-1}\sum_i x_i y_i$. The sum of the
discrepancies divided by $n$ is Lipschitz for the corresponding
norm, uniformly in $g$, since one test is $1$-Lipschitz in the
supremum norm and the overlaps are bounded. Tests to fixed
tolerances with slack use finite tables on nets, with only
finitely many ball patterns. The tables need no algorithm for
deciding modular monotonicity. Call arrays consistent if the mean
discrepancy tends to zero, specifying which probes, if any, are
tested.

\smallhead{One-dimensional geometry on a ball}
Let $\eta=T_0/100$. For all sufficiently large $M$, followed by a
sufficiently small discrepancy tolerance, the centers on any one
path or chain have real coordinates $z_b$ obeying the following
estimates. Identify centers connected by fixed identifications
or joins. A data pair's proposed distance differs by at most
$\eta$ from the absolute coordinate difference. A tested probe
across a chain bounds the absolute difference by $1+\eta$.
For its tile pairs, with $\alpha=+1,-1$, one has
\[
  \left|(x_{b,c,\alpha}-M)_+-
              \big(\alpha(z_c-z_b)\big)_+\right|\le\eta .
\]
These coordinates are only needed separately on the indicated
path or chain.

Indeed first take zero discrepancy at each $M$. If the assertion
with tolerance $\eta/2$ fails along $M\to\infty$, pass to a fixed
pattern by finiteness. Extend each realizing space to a complete
geodesic modular spectral space with the $\operatorname{CAT}(0)$
inequality. Each column is a segment parametrized on $[-M,M]$
with parameter zero at its center, by equality in the triangle
inequality. Equal-parameter points on two columns stay a bounded
distance apart by convexity of distance and the links on both
outside levels. All bounds here are independent of $M$.
Pass to a subsequence of all the distances at rational parameters
and extend by continuity. The resulting lines $A,B$ have parallel
orientations. The function $u\mapsto d(A_u,B_{u+v})$ is convex
and bounded on $\R$, hence constant, say $h(v)$.

For clarity the midpoint inequality on the line $B$ gives
\[
 h(v-r)^2+h(v+r)^2\ge 2h(v)^2+2r^2 .
\]
The reverse inequality follows by bounding the sum of the squared
diagonals of the quadrilateral $A_0,A_r,B_{v+r},B_v$ by the sum of
its squared sides. The latter bound follows by applying the midpoint
inequality twice at the midpoint of one diagonal and bounding the
other diagonal via this midpoint and $(a+b)^2\le2a^2+2b^2$.
Thus $h(v)^2-v^2$ is continuous and midpoint affine, so
$h(v)^2=(v-v_*)^2+c_*^2$ with $c_*\ge0$. If $c_*>0$ then
$A_0,A_{c_*},B_{v_*+c_*},B_{v_*}$ give square corners.
Approximating their parameters and rescaling would give tree
metrics tending to the four corners of a Euclidean unit square.
In a tree the largest of the three sums of distances on disjoint
pairs occurs at least twice. Indeed the four terminal branches
contribute equally to all three sums, and any central segment
contributes twice to two sums and zero to the third. For a square
the sum of the diagonals is strictly largest. This contradiction
proves that the lines coincide after
a shift. Comparing every column to one reference line gives the
coordinates $z_b$ of all centers, with the same orientation.
To check the signed distances, the center of $b$ approaches the
point of parameter $z_b-z_c$ on the column of $c$ in the original
spaces. The distance from this latter point to the end $\alpha M$
is $M+\alpha(z_c-z_b)$ for large $M$. This also controls the
original distances to the receding ends. All the claimed estimates
follow in the limit, a contradiction. Finally, at fixed $M$,
compactness on each finite pattern extends the estimates to
small positive discrepancy, using the remaining $\eta/2$ of slack.

\smallhead{Detecting expensive assignments}
Let $v_i=(x_i-M)_+$ for signed pairs and put
\[
 f(x)=c_0\|x\|^2+\frac{1}{W^4 nN}
              \sum_{i\ {\rm signed}}(v_i/T_0)^2 ,
 \qquad j(s)=W^{-2}\min(s^{-1},t^{-8}).
\]
Choose rational $c_0>0$ so that $c_0\|a\|^2\le W^{-4}$.
At a fixed rational $0<s\le1$ test for excess $f(x)-j(s)$.
At $s=1$ also test the mean proposed data distance minus one,
taking the larger excess. Write
$\mathcal D(y,x)= f(y)-f(x)-\langle\nabla f(x),y-x\rangle$,
with the gradient taken for the normalized inner product.
For a core-consistent sequence on the $g^{-2}$ mesh with excess
bounded away from zero on the positive side, we can install
probes with total padding $P$ forcing, on every sequence $x'$
consistent with the core and those probes,
\begin{equation}\label{mp:forced}
       \liminf_{g\to\infty}
           \left(\frac{s}{2}\mathcal D(x',x)-P\right)>0 .
\end{equation}

To prove this claim, first note that eventually
$s\sum_i(v_i/T_0)^2\ge nN$, the sum here over signed pairs only.
For $s<t^8$, even the maximum $v_i\le1$ gives $f(x)<j(s)$.
For $s\ge t^8$ failure of the inequality gives
$sf(x)\le 2W^{-4}<sj(s)$. In the latter case at $s=1$
consider the paths whose starting balls meet the geometric
tolerance, omitting $o(n)$ others each of length at most $N$.
The norm of the positive and negative parts of a real number
equals its absolute value. Thus Cauchy--Schwarz on the $nN$
tiles bounds the mean data distance by
$\eta+N(T_0+\sqrt2\eta)+o(1)<1$, excluding the other excess.

Mark each eligible tile by one of its signs satisfying
$s(v_i/T_0)^2\ge1/4$, with fixed tie breaking. The unmarked
tiles contribute at most $nN/2$ and each marked tile at most
$2/T_0^2$, so at least $T_0^2 nN/4$ tiles are marked.
Greedily take disjoint chains of $H_0$ tiles of one mark in a group,
following the joins. This is linear time in $n$ since degree and
chain length are fixed. In a group of length $b$ put
$u=\lceil\delta b\rceil$. If $2H_0u$ unused tiles of one mark
remained, split them into $H_0$ sets of $2u$. At least $u$ tiles
of each next set can be reached from $u$ reachable tiles of its
predecessor by the join property. This contradicts maximality.
The number left over all groups is at most
$4H_0\delta C_W nN+o(n)$ since the minimum list length diverges.
We obtain $\Omega(n)$ chains.

Buy the probe between the initial and final centers of each chain.
This forms a matching in each group. All but $o(n)$ of these chains
in a consistent $x'$ obey the coordinate estimates. On each such
chain at least one marked component has fallen by a factor of two
or more. Otherwise displacement along the common sign telescopes
to at least $H_0(T_0/4-\eta)>1+\eta$. The divergence of
$(u-M)_+^2$ is at least the squared change of $(u-M)_+$,
by separating the two sides of $M$. That component therefore
contributes to $(s/2)\mathcal D$ at least
\[
 \frac{s v_i^2}{8W^4 nNT_0^2}
       \ \ge\ \frac{1}{32W^4 nN}\ >\ \frac{2t^{p_0}}{n}
\]
for large $W$, because $N=O(t^{-1})$ and $p_0>1$.
These contributions are disjoint. They cover also the negligible
fraction of bad chains, proving \eqref{mp:forced}.

\smallhead{A substitution for a failing ball}
We next convert local metric inconsistency into wire savings
using Lemma~\ref{mp:templates}. In a failing ball select one
bit on each positive-distance demand pair in the ball and one
on each reserve pair there. Write $L_*$ for the sum of their
proposed distances, including $2M$ for a reserve bit.
It is positive since otherwise the zero metric would suffice.
Potential supply edges are all internal demand and reserve pairs,
and all tested links inside the ball, with caps equal to the
proposed distances or the stated lengths. They include pairs of
cap zero. Increase all caps slightly to positive rational lengths
$l_e$. They can be chosen together with a rational $0<L_-<L_*$
so that at each normalized modular spectral point with wire
distances $d_e$,
\[
     \sum_{e\ {\rm selected}}d_e
                  <L_- \max_{e\ {\rm supply}}d_e/l_e .
\]
For if this fails along approximations from above with
$L_-\uparrow L_*$, normalize the violating metrics by setting the
maximum ratio to one. The maximum is positive by the spanning
tree bound. This same bound gives compactness of the rescaled
points, so the limit respects all caps. The selected distances
sum to at least $L_*$, forcing equality at each selected cap,
while zero demand caps force zero. This contradicts failure.
A singleton has only local wires and needs no such substitution.

Multiply the demand by a sufficiently large integer $q_0$.
Alternative $e$ consists only of $\lfloor q_0 L_-/l_e\rfloor$
bits on $e$. Compactness at unit normalization absorbs the rounding
in the preceding strict inequality. Every alternative costs
strictly less than the demand, with the following accounting.
A supply on a demand pair is returned to the list of outstanding
bits. A supply on a reserve pair goes via the column center.
Other supplies use the specified links. Above any fixed discrepancy
threshold only a finite menu of substitutions is needed. The
positive selected demands stay positive and the strict saving
persists in a neighborhood. Take a finite such cover of the compact
sets in all ball formats, with smaller neighborhoods for slack.
This gives a common positive lower bound on selected distances
and a uniform positive saving per bit.

Use the template on powers giving a large fixed block width $b$,
a multiple of $q_0$. An ordinary term needs at most $\rho b+1$
bits of code for arbitrarily small fixed $\rho$, including rounding.
It uses only the supplied bits, local signed tables and a scalar
power of two. A high or low correction has no supply bits and can
be coded with $O(b)$ bits with structural constant. When applying
the block substitution repeatedly, specify the histogram of
term choices and sum inside the network over all ordered strings
with that histogram. Communicate the string along the bounded
core tree. Supply widths and the scalar exponent depend on the
histogram alone. Fix $\rho$ small and take $b$ large enough that
the ordinary codes and indicators of corrections consume less
than half the uniform saving. Track the extra correction-code
bit lengths separately at a structural cost per bit of corrected
width. This procedure applies to each histogram, including those
with corrections. The signed tables and all code orders are
checked as part of the contraction.

\smallhead{Controlling all the local substitutions}
Let $wz_i$ be the current integral number of outstanding bits on
demand $i$. With $S_0$ the installed normalized cost so far, use
the potential
\[
 S_0+F_s(z),\qquad
 F_s(z)=\max_{0\le x\le a}\{\langle z,x\rangle-s f(x)\}.
\]
Include padding in $S_0$ but omit extra correction codes. Subtract
$2M/R$ per fresh reserve bit used in a substitution. At the end
each unused bit of the prescribed reserve is routed through its
center and credited by the same amount, a net change of zero. A
substitution's first-order accounting is now literal. Selected
demands remove their proposed length, selected reserve bits give
their credit, and supply wires either incur installed cost or
increase outstanding demand at proposed length.

Let $x=x_s(z)$ be the maximizer. The strong convexity parameter
of $f$ for our norm is $\mu_0=2c_0$. Its gradient with respect to
this inner product vanishes in coordinate $i$ at $x_i=0$, so
\[
 z_i\ \ge\ s\nabla_i f(x)\ \ge\ s\mu_0 x_i.
\]
Use an integer cap above all gradient coordinates for $z_i$.
Route any excess immediately along the prescribed core path. Its
cost exactly offsets the decrease in $F_s$, since above the cap
the maximizing coordinate equals $a_i$. For bounded demands and
$s$ in any fixed compact positive interval, $F_s$ has linear
variation $\langle x,\Delta z\rangle-f(x)\Delta s$ with a uniform
quadratic error. In fact testing each maximizer in the variational
inequality for the other gives
\[
 \mu_0\min(s,s')\|x_s(z)-x_{s'}(z')\|
       \le \|z-z'\|+C|s-s'|.
\]
Evaluate each objective at both maximizers and use this bound.
Here the norm of the gradient is uniformly bounded because there
are only $O(n)$ entries. The one-variable quadratic maximizations
can be tabulated for clipped multiples of $1/w$ with outputs
rounded to $g^{-2}$, using polynomially many entries in $g$.

If the mean discrepancy exceeds a fixed tolerance then
$\Omega(n)$ balls fail a smaller fixed tolerance by the uniform
upper bound on each discrepancy. Bounded overlap lets us greedily
take $\Omega(n)$ vertex-disjoint such balls. On each apply the
specified substitution $\lfloor\alpha w/b\rfloor$ times with
$\alpha>0$ small and fixed. There are enough demand bits by the
positive lower bounds on selected distances, the bound on $z_i$
from below and the positive lower bound on $s$. For every
histogram the linear change is at most $-c_2\alpha$, uniformly
for large $g$, since we changed a positive proportion of the
locations. Each normalized demand changes by at most $C\alpha$.
Choose $\alpha$ small enough to absorb the quadratic error.
We get a fixed decrease $\gamma>0$ per round. Rounding the maximizing
coordinates in the finite tests causes $o(1)$ error, absorbed
by slack. All threshold decisions may use separated inner and
outer tolerances. More explicitly, test at half a target positive
tolerance to absolute error less than a quarter of that tolerance.
Success certifies the target bound and failure certifies violation of
a quarter of it. One uses the corresponding smaller threshold in
the finite substitution menu.

\smallhead{Paying for a probe round}
Fix a finite mesh of parameters $s$ bounded away from zero.
When the core discrepancy is small and the excess of the rounded
maximizer exceeds $1/4$, install the probes selected on that
rounded vector. There are fixed positive tolerances before and
after this choice and a constant $\xi_0>0$ such that every
subsequent array $y$ passing the new tests within tolerance obeys
\[
               (s/2)\mathcal D(y,x)\ge P+\xi_0 .
\]
Otherwise tolerances tending to zero and margins tending to zero
give a sequence contradicting \eqref{mp:forced}. The probe list
comes from the rounded vector, but replacing the second argument
of the divergence by the unrounded $x$ costs $o(1)$, by the
gradient bound. Only the core and the current probe list need
be tested. Earlier probes remain paid for.

Keep half the present demand bits in reserve and begin at
$(z/2,s/2)$, where the value of $F$ is halved. In a finely
subdivided interval restore the held bits at rate $z/s$ while
increasing the parameter at rate one. Use the original $z$
for this rate. Before each increment run the failing-ball
substitutions until the current maximizer $y$ passes the tests.
By box optimality at $x$ the directional derivative is bounded by
\[
 \langle z/s,y\rangle-f(y)
 \ \le\ F_s(z)/s-\mathcal D(y,x)
 \ \le\ F_s(z)/s-2(P+\xi_0)/s .
\]
Over the half interval this adds at most
$F_s(z)/2-P-\xi_0$ before remainders. The sum of quadratic
errors is bounded by a constant times the mesh size. Take the
mesh sufficiently small, still fixed, and round each cumulative
restoration to bits, restoring all original totals exactly. The
rounding cost is $o(1)$ because each normalized coordinate changes
by at most $1/w$ at each mesh point. This pays for the probes
and saves at least $\xi_0/2$.

Let $B_{\rm cap}$ bound $\langle z,a\rangle$ on the clipped box.
If the local tests keep failing, stop after a fixed number $L_0$
of reductions such that
$L_0\gamma>P+B_{\rm cap}+2\xi_0$ for every possible padding cost.
Restore all remaining bits directly to the demand list and
complete the parameter increase. All restorations together cost
at most $B_{\rm cap}$ and increasing the parameter alone costs
nothing. Thus this stopping rule gives the same saving. All
intermediate uses of local reductions may use the parameter
range down to half the minimum outer mesh value.

\smallhead{A bounded number of rounds}
Start at $s=1$ with $z=0$ and the initial padding cost at most one.
First insert one word on every data pair, in equal small fractions,
then decrease $s$ to a fixed rational $s_0>0$ with $s_0 f(a)<1$.
Choose both meshes fine before choosing tolerances for the probe
rounds. Before each increment reduce the excess to at most $1/2$
by the preceding two operations, testing the core and using probes
when needed. There is slack for rounding, for example by acting on
rounded excess above $3/8$. The derivative during insertion is the
mean data distance, bounded by $3/2$ at the mesh points. During
the decrease of $s$ the derivative per unit decrease is at most
$j(s)+1/2$. Since
\[
       \int_0^1 j(s)\dd s=W^{-2}(1+8W\ln 2)\le1 ,
\]
each phase adds at most two, with remainders and bit rounding.
Route the outstanding bits on their core paths at cost
$\langle z,a\rangle\le F_{s_0}(z)+s_0 f(a)<F_{s_0}(z)+1$.

This procedure has a structural cutoff even if $S_0$ becomes
negative. All data insertions, parameter decreases and direct
completion together cost at most $N+f(a)+B_{\rm cap}$ plus
rounding, without any excess condition. Cap the number of
outer reductions and probe rounds when their uniform decreases
exceed this amount plus the initial padding and two units of
slack. At the cap complete the unfinished work directly. Thus in
either case $S_0\le10$. Each round uses $O(w)$ bits per column
and $O(n)$ links of bounded incidence. Pad by empty rounds to
a fixed number $D_1$ of substitution steps. Use a fixed reserve
per column covering the worst case, with $N_c=O(R)$ in all.
The unnormalized weighted length including all padding is bounded
for a single parent by
\begin{equation}\label{mp:routecost}
               2MN_c+10R+\text{length of extra correction codes}.
\end{equation}
The cutoffs, bit bounds and number of columns are independent of
the precision. Taking template powers larger later does not affect
them, since for each fixed power the floor losses disappear as
$g\to\infty$.

\smallhead{From local identities to the sum over cells}
Expand over external permutation addresses, pinning their values.
For one fixed history of addresses and histograms all subsequent
demand counts, scalar exponents and routing lengths are determined.
At each substitution the list of term types has fixed size for fixed
accuracy. The histogram uses $O_c(\log g)$ bits per substitution
site, since its counts are $O(w)$. The network sums over strings
realizing it exactly once per ordered string, with a sign from the
local tables. There is no multinomial scalar to insert.

Here are bounds for implementing and checking this description.
All links have width $O(w)$ with structural constants. The
advised control computation on a parent needs
$O_c(n(\log g)^{O(1)})$ steps on $O(g)$-bit words. It checks the
permutation by marking an array, performs the layout and scans
bounded neighborhoods for the finite menus and chains. Each
bundle of prescribed length is assigned a consecutive interval of
bits. Bounded incidence and a fixed number of rounds let each end
store the offsets with bounded lists of counters. Only the local
order within a bundle depends on the term string. In particular
the control never scans the individual payload bits. All length
totals can be counted in fixed rational units. Table operations
with fixed parameters and masks on $O(g)$ bits use boundedly
many word operations, and elementary arithmetic on the short
counters costs at most $(\log g)^{O(1)}$ per site.

Once the settings are given, an individual site takes
$O_c(w(\log g)^{O(1)})$ trivalent gates. Guess the codes and
contracted bit lists in buffers of structural length $O(w)$.
Verify the counts, decode the signed tables and implement
the offsets by prefix sums and fixed compare-exchange circuits
on $O(w)$ records with $O(\log g)$ address bits. For instance,
sorting by address can use recursive bitonic merging with
$O(w\log^2(2w))$ comparators. Check unused fields are zero and
reject invalid indices. After the guessed buffers the operations
are deterministic, including the sign. Large finite tables depend
on precision, but decoding them creates no additional choices.
For clarity, bitonic merging pads to a power of two, compares the
two halves coordinatewise and merges each half recursively. For
thresholded keys in cyclic bitonic order, the ones form a cyclic
interval. The first half after comparison has a one only if the
second half is full of ones, and both are again cyclic intervals.
This proves merging for every threshold and hence for ordered
keys. Combining two recursively sorted lists in opposite orders
gives the claimed comparator bound.

At each of the $D_1$ steps use Lemma~\ref{mp:digits} on all $rm$
parents jointly, retaining the previous addresses and histograms
as settings and their scalar as a power of two. The total width
replaced is $O(U)$. After opening both ends of all demands about
to be replaced, the absolute integer path sum at any fixed entry
is at most $2^{C U}$ with a structural $C$. Indeed address and
histogram choices use
$O_c(rmn(g+\log g))=o(U)$ bits, and all outstanding, routed,
reserve, free and buffer bits together occupy $O(U)$ bits by
the preceding bounds. Each path before its scalar has absolute
value at most one.

Use level $(c+1)U$ in Lemma~\ref{mp:digits}, enlarging its path
bound parameter to at least $c+1$ if necessary. Measure corrected
width by the number of bits on one demanded edge of a substitution
block, so a power of multiplicity $b/q_0$ has weight $b$.
Limit high and low corrected widths separately to $\delta_1 U$
per step. Choose structural $\delta_1>0$ so small that all extra
code lengths in \eqref{mp:routecost} summed over steps and parents
then cost at most $U$. The menus were fixed before this choice.
Now fix the required template accuracies and block widths. The
lemma applies to entire histograms, as the exponent and both
corrected widths are fixed by their counts. Telescoping the
discarded numerical parts over the steps yields an integer term
divisible by $2^{cU}$ and an entrywise error at most
$D_1 2^{-(c+1)U}\le 2^{-cU}$. Surviving exponents are $O_c(U)$.

Record separately for each cell its signed exponent increments,
both corrected widths at each step, the total weighted length,
the part crossing between layers, the part on tile and probe links
with padding, and the number of enabled first children described
below. The list is of constant length and the totals fit $O(h)$
bits per cell since $U\le V^2$. The descriptor $\zeta$ is the list
of records. It enforces global bounds and scalar truncations by
adding the records, in Boolean size $V^{o(1)}$ since $r\le T$.
Reject any record outside the size bounds and pin unused bits to
zero. Prescribe the records to the individual cells, and within
each cell sum over matching address and histogram histories.
If there are no such histories the cell gives zero. No joint
condition remains, which proves the factorization in
\eqref{mp:routeidentity} with integral $D_i$ and a separate power
of two.

Let $C_{\rm cross}$ be the recorded total weighted length between
layers and $K_*=2MrmN_c$. Put all descriptors with
$C_{\rm cross}<K_*-U$ in the discarded class. In a cell, for
fixed addresses and histograms, identify each layer with its
one point at $-1,0,1$. All same-layer operations are local.
A crossing bit contributes at most its length divided by $M$,
including all transmitted codes. This also follows directly for
the two flattening ranks by cutting the wires at the two gaps
between layers. A wire crossing both gaps is counted twice.
The number of histories per cell has logarithm
$O_c(mn(g+\log g))=o(mR)$. Folding their sum on the three fixed
points therefore adds $o(mR)$ to the logarithmic value.
Summing gives at most $2rmN_c-U/(2M)$ for large $h$.
For every retained record the full cost is at most $K_*+11U$
by \eqref{mp:routecost}. Consequently at most $12U$ remains for
tile and probe links including their padding. The discarded
class remains in the tensor identity, separately from $G,L$.

\smallhead{First children}
Concatenate all traffic on a tile or probe in an agreed order
and divide it into words of $w'=w(g')$ bits. For large $g$,
\[
                 \tfrac12t^{1+\kappa}\le w'/w\le t^{p_0}.
\]
Thus at most a bounded number of slots per original position
is needed. Padding the last word by zeros stays within the
installed charge, so there are at most $12U$ transported bits
including padding. Treat a contracted wire as a word equality
with either end designated the source. Fixed links of bounded
incidence require only ordinary connections and local switches.

Duplicate the slot lists on input and output sides as needed,
using fixed allocations. Group whole lists by next-fit packing
into predetermined bins of capacity $C 2^{tg}$ per side, with
$C$ chosen so that each list occupies at most half a bin. Use
the larger side length if padding is necessary. There are
$O(1+n/2^{tg})$ bins per parent, with constants independent of
$b_0$. Divide the actual transports in each bin into batches of
$2^{g'-1}$, except possibly the last. Reserve a physical child
for every possible batch. Enable exactly the nonempty ones.
The full batches cost at most $24U$ in enabled volume. The
incomplete batches add at most
\[
           O\big(rm(1+n/2^{tg})\,2^{\lfloor tg\rfloor-b_0} w'\big).
\]
Choose $b_0$ sufficiently large to bound this by $U$. This
choice is structural, and total physical volume is $O(mR)$
per cell. We can enforce the weaker enabled cap $100U$ in
the descriptor test.

For each batch independently, Lemma~\ref{mp:compact} puts the
active slots of the two sides into separate lists of $2^{g'}$
positions by fixed bounded-degree switches. Indeed the bin
has at most a constant times $2^{g'}$ candidates and at most
half the child capacity is active in the batch. The number
of potential batches per bin is bounded structurally. Send
the matching determined by the transports to the child tags,
matching unused slots in order with zero words. Use the specified
inactive assignment on disabled children. The control is
deterministic with the fixed tie rules, so all these operations
have unique extensions for the prescribed wire data. Check
the number of enabled calls against the cell's record with
ordinary gates attached to the flags. This check is still present
when the calls are cut out. The control steps, the local gate
count and the structural buffer size stay within the bounds above.

\smallhead{Checking the control with calls at height $l$}
Guess the chronological execution of the deterministic random
access computation and check each transition. Sort its memory
records by address and time and scan to check consistency with
initial memory and the previous access. Supply a canonical
padding convention and skip dummy records during the scan.
For exact sorting this forces the entire trace. There are
$O_c(n(\log g)^{O(1)})$ records of $O(g)$ bits per parent.
Outside sorting, all checks use $O_c(ng(\log g)^{O(1)})=o(R)$
gates, since the elementary word operations here are comparisons,
addition, Boolean operations, indexing, fixed shifts or shifts
implemented by $O(\log g)$ layers of switches. An additional
$O(h)$ gates per parent or first child for totals is harmless
because $g\ge(\log h)^2$.

Put $N_l=2^l$. A stable sort of $N_l$ words uses one tagged
call, guessing the sorted list, testing the indicated
permutation and checking the order of the pairs consisting of
key and original position. All witnesses are then unique.
Write $C_0$ for the exponent in Lemma~\ref{mp:sort} lifting this
sort to longer lists. Choose $d_1>0$ so small that
\[
            1+d_1(C_0+2)<(1+\kappa)(1-d_1).
\]
A power-of-two pack size $b'\asymp g^{d_1(C_0+2)}$ then fits
$b'$ records, including keys and positions, in $w(l)$ bits.

Pad to at least $n$ records and sort by stable radix passes in
order of increasing significance with $\lfloor l/3\rfloor$ bits
per digit. Divide each current list into blocks of $2^{l-1}$
records. Sort each block stably by the current digit with
dummies last. Within the block pad the run of each digit to a
multiple of $b'$. Give blocks the same enlarged length, a
multiple of $b'$ below $2^l$, costing $O(b'2^{l/3})$ extra
slots per block. A scan computes the new addresses, including
the ones of preexisting dummies. To avoid a costly variable
permutation use one reversed tagged call. On its output side
put the old records with their new addresses. Complete the
output side with fixed dummies whose tags must be strictly
increasing. Bijectivity then forces the ordered complement of
the prescribed addresses. This determines all bits including
the new gaps uniquely. Positions beyond the common enlarged
length contain only new dummies.

Each resulting pack contains at most one real digit value.
Sort packs stably by this value with empty packs last, carrying
their current positions to break ties. Real records of a given
digit stay in order by stability first within each block and
then across blocks. This proves correctness even with interspersed
dummy slots after a pass. For a current length $L_1$, the growth
factor is $1+O(b'2^{-2l/3})$ with $O(2^l)$ additional end padding.
Hence the length remains $O_c(n(\log g)^{O(1)})$ through $O(g/l)$
passes. The lifted pack sort, local sorts and insertions use in all
\[
 O\left(L_1+\frac{L_1}{b'}
                  (1+\log(L_1)/l)^{C_0}\right)=O(L_1)
\]
bottom slots per pass by Lemma~\ref{mp:sort}. The list of packs
has length greater than $N_l$ for large $g$. The total physical
volume per parent at the delayed height is therefore
\[
 O_c\big(n(\log g)^{O(1)}w(l)g/l\big)
       =O_c\big(R g^{-d_1\kappa}(\log g)^{O(1)}\big)=o(R).
\]
The checks, scans and fixed rearrangements are linear in this
bit volume. All bounds hold uniformly in the stated range of $l$.

Finally remove the exact calls. Count every bit of the control
trace and delayed sorting circuits, whether or not its intended
semantics survives the removal. These contribute $o(mR)$ bits.
All call incidences and exterior pins and the guessed local
buffers require only $O(mR)$ further bits, with structural
constant. The larger decoding circuits are deterministic once
these bits are fixed. Every invalid address is rejected and all
unused slots have specified values. The assignment bound in the
lemma follows, including the flag checks on free incidences.
\end{proof}

\subsection{Iterating the shorter calls on a line}\label{mp:assembly}

We now combine Lemmas~\ref{mp:speed} and~\ref{mp:routing}. The
following argument specializes the network descent of \cite{ATG}
to one dimension. A single cut of a matrix suffices to account for
every auxiliary identity, even after several rounds of substitution.
All ranks in the argument are over the characteristic-zero field
of the dyadic tensors. As before all logarithms in this construction
are binary.

\begin{lemma}[One descent]\label{mp:descent}
Use the hypotheses of Theorem~\ref{mp:accelerate} and the parameters
of Lemma~\ref{mp:speed}, with $0<\kappa<\min(1,a/10)$.
Suppose the input is a trivalent stage of size at most $Y$, where
$e\le Y\le TV$, with $b$ elementary factors per block and
$\log b=O((\log h)^2)$. Put $D=Yh^{-a}+e$. There is another
trivalent stage of size at most $Dh^{4\kappa}$ in which the number
of factors per block increases by a power of two at most
$2^{O((\log h)^2)}$. After any choice of nonrail pins the difference
of the stages is a sum of the following tensors.
\begin{enumerate}
\item At most $2^{V^{o(1)}}$ matrices, each of rank at most
$2^{(1-\delta)E}$ for some fixed $\delta>0$. Their entries have
a common dyadic denominator dividing $2^{eh^{O(1)}}$.
\item An integer tensor divisible by $2^{1800E}$ and a tensor with
entries bounded in absolute value by $2^{-1800E}$.
\end{enumerate}
All constants are uniform in the stage and the assignment of the
nonrail pins.
\end{lemma}

\begin{proof}
Lemma~\ref{mp:speed} first produces a tagged stage of size
$O(Dh^\kappa(\log h)^{O(1)})$ using calls at height
$g_0=h-(A+10)\log h$. Its hypotheses apply since
$TV=V^{1+o(1)}$. The error at this step already meets the
stronger bounds with $2048E$ in place of $1800E$.

\smallhead{Scheduling the shorter calls}
Choose $t$ in Lemma~\ref{mp:routing} so that
$13/\log(1/t)<\kappa$. With $b_0,d_1,M$ from that lemma write $d=d_1$ and form
\[
 g_{i+1}=\lfloor t g_i\rfloor-b_0,\qquad
 J=\min\{i:g_i<(\log h)^2\},\qquad R_i=2^{g_i}w(g_i).
\]
Use the budgets
\[
       B_i=2^{13i}\lceil D h^{2\kappa}\rceil .
\]
Then $J\le1+\log h/\log(1/t)$ and $e\le B_i=O(Dh^{3\kappa})$
for $i\le J$. Also $TR_i=o(e)$, since $2^{g_0}=P/h^{10}$
and $w(g_0)\le 2h^{1+\kappa}$. Process the heights $g_i$ in
order for $0\le i<J$. At height $g_i$, postpone the verification
calls to the first later $g_j$, $j\le J$, with $g_j\le g_i^{1-d}$.
If no such height occurs use $\lfloor g_i^{1-d}\rfloor$, which
is then below the cutoff. The choice lies in the permitted interval
because $g_{j}/g_{j-1}\ge t/2$ uniformly for large $h$.
Calls below the cutoff will be executed exactly.

\smallhead{Balancing simultaneous calls}
At step $i$ we maintain two bounds for all calls now due, including
the ones postponed from earlier steps. Their physical volume is
at most $C B_i$, with equal physical capacity in every block.
The enabled volume is at most $B_i/16$, with its distribution
among blocks determined by the descriptor and enforced even with
call incidences cut open. An unconditional call always counts as
enabled. Here $C\ge1$ is a fixed constant chosen from the structural
bounds of Lemma~\ref{mp:routing}, independently of its precision.
Both assertions hold at the first step by the bound on the size
of the tagged stage.

Let $d_b\ge16C$ be a fixed power of two. Collect $d_b$ blocks in
each of $r$ cells by sorting the blocks by decreasing enabled load,
breaking ties by their indices and distributing them cyclically.
The largest and smallest cell loads differ by at most one block
capacity. Indeed, the differences of the first and last loads in
each consecutive group of $r$ blocks sum to at most the initial
maximum by telescoping. Thus each cell has enabled volume at most
\[
              \frac{B_i}{16r}+\frac{CB_i}{rd_b}
                    \le\frac{B_i}{8r}.
\]
Provide $m=\lceil B_i/(rR_i)\rceil$ new parent slots per cell.
Their total volume $U_i=rmR_i$ satisfies
\[
       B_i\le U_i\le B_i+TR_i\le2B_i,\qquad
       V^{0.9}\le U_i\le V^2 .
\]
There are at most $Cm$ candidate calls and at most $m/8$ enabled
ones per cell. Use Lemma~\ref{mp:compact}
to match enabled calls to distinct parents. Transfer both words
and addresses along the chosen edges. Impose zero words and
identity addresses on disabled slots and on unused parents.
Check the prescribed flag counts. The matching algorithm is
deterministic with fixed ties, so a valid original assignment has
exactly one extension through this circuit. Checking its computation
trace, including the fixed advice, takes $m h^{O(1)}=o(mR_i)$
trivalent gates per cell since $g_i\ge(\log h)^2$.
The bounded-degree switches and copies require $O(mR_i)$ more.
The individual flags are internal wires, never descriptor bits.

Insert the catalyst identities by the arrangement below and apply
Lemma~\ref{mp:routing} to the full product with these $r,m,g_i$.
Append its descriptor. In retained products the next first children
have enabled volume at most $100U_i\le200B_i$ and physical volume
$O(B_i)$, with the latter constant independent of $C$ and of the
precision. The delayed calls from all previous steps due next
have volume $o(B_i)$, since the little-oh estimate is uniform and
$\sum_{j\le i} B_j=O(B_i)$. Thus $2^{13}/16>200$ propagates the
enabled bound, and choosing $C$ sufficiently large once propagates
the physical bound. Every merger uses identical hardware and adds
the prescribed counts. The count restrictions remain in the
trivalent part even when calls are removed.

\smallhead{Placing the catalyst pairs}
Each cell now owns $E/r$ of the original rails, including both
open pins of each. Let $N_c$ be the number of catalyst bits per
parent at this step. Divide the cells into rows of $Q$ columns
with $Q$ a power of two satisfying
\[
          Q\asymp B_i/E,\qquad
          (Q-1)E/r\ \ge\ mN_c .
\]
This is possible since $N_c=O(R_i)$ and $rmR_i\le 2B_i$.
For example choose the next power of two above
$2+C'B_i/E$ with $C'$ a sufficiently large structural constant.
In each row, each cell assigns its $mN_c$ pairs to distinct rails
owned by the other cells in that row. The same rail can be assigned
once in each of several different cells. Use identical assignments
in the different rows.

For each rail, in order from its left exterior pin to its right
exterior pin, visit the columns that use it and the column owning
it. In a using column the two ports are a new catalyst pair.
In the owning column the two ports are the two old open rail pins
of the block, without any equality requirement between them.
Join successive ports of distinct visits by equality wires, and
join the two ends of this chain to the exterior pins. Before
substitution each catalyst pair has the identity tensor. Hence
the two exterior bits propagate independently to the two old
pins, and every intervening bit is forced. This operation preserves
the entire tensor.

Each row forms a block after substitution. Earlier wiring is internal
to the new cell and no connections join different rows. At each step
$d_b Q$ is polynomial in $h$ since $Y/E=O(h^A)$.
Including the first merger in Lemma~\ref{mp:speed}, the product
of the merger factors is at most $2^{O((\log h)^2)}$.
All the divisions of block counts used here are exact. Indeed
the counts and factors are powers of two, and
$\log T=(\log h)^4$ leaves more than enough bits even after
the full list of mergers.

\smallhead{A cut through the substituted cells}
Fix a descriptor set aside by Lemma~\ref{mp:routing} and fix
the nonrail pins. If any cell tensor vanishes, there is nothing
to prove. For cell $v$ and side $\epsilon\in\{-,+\}$ let
$b_{v,\epsilon}$ be the logarithm of the matrix rank obtained
by separating that side's $mN_c$ catalyst ports from the other
catalyst ports and all noncatalyst ports of this cell tensor.
The discarded-term bound gives
\[
 \sum_v\big((mN_c-b_{v,-})+(mN_c-b_{v,+})\big)\ge U_i/(2M).
\]
Consequently one column and one side in that column have total
deficit at least $U_i/(4MQ)$, summed over all rows.

For the minus side, cut all rows just before that column.
The visits along each rail are wired in increasing column order.
Hence exactly one bit wire crosses per rail, including rails with
no visit in that column. For every cell in the
chosen column, replace the $mN_c$ crossing wires entering its
left catalyst ports by a rank factorization of its left flattening.
The left factor takes precisely those wires and the right factor
has all the remaining ports, so only an index of dimension
$2^{b_{v,-}}$ now crosses there. The sets of wires thus replaced
are disjoint. The plus side uses the cut just after the column and
the right flattenings. In either case all old circuitry, including
earlier splicings, is entirely on one side of the cut within each
cell. Factoring through the crossing indices proves
\[
     \log\operatorname{rank}\le E-\frac{U_i}{4MQ}
                              \le(1-\delta)E
\]
for a fixed $\delta>0$ since $U_i/Q\gg E$. The descriptor permutation
of labels only permutes the left and right exterior indices separately.
This proof accounts for the identities already present in the
discarded-term estimate without any extra cost for those wires.

\smallhead{Controlling the errors under contraction}
A descriptor records the mergers and permutations, the settings
and the successive exponent changes. At most $T$ cell records
of $O(h)$ additional bits occur in a step. Deterministic sorting
of the block records, choice of assignments and computation of
the new settings use only $V^{o(1)}$ Boolean operations, since
$T^{O(1)}=V^{o(1)}$ and the fixed wiring for each row needs no
individual rail settings. This estimate also holds for the full
list of steps.

Before each simultaneous substitution cut the parents and new
identity tensors, and also the pending calls. Count nonzero
assignments to the remaining network with all exterior pins free,
including all old descriptors, before multiplication by the old
scalar. This count is at most $2^{C_1 B_i}$ for some $C_1$
independent of the requested precision. The initial tagged stage
has $o(B_0)$ incidences. At previous step $j$ the exposed
retained hardware contributed at most $O(U_j)$ to the logarithm
of this count, by Lemma~\ref{mp:routing}. Compaction and the
new connections use $O(B_j)$ additional incidences, also at the
current step. Identification of wires cannot increase the count.
The descriptor contribution to its logarithm is $V^{o(1)}$.
Summing these bounds gives the assertion. This argument uses the
bound on assignments with calls removed, since the total number
of trivalent gates need not have a precision-independent constant.

Fix one integer $c>C_1+5000$ in Lemma~\ref{mp:routing} for all
steps. Retain at step $i$ only old exponents $j$ in the interval
\[
             -2048E-(C_1+2)B_i\ \le j<2048E .
\]
Above it, entire terms are divisible by $2^{2048E}$ by integrality.
Below it, their absolute sum in any entry is bounded by
$2^{-2048E-2B_i}$. For a retained old exponent the divisible part
of the routing error stays divisible by $2^{2048E}$ since
$cU_i+j\ge2048E$ using $U_i\ge B_i\ge E$. The small part summed
over all assignments has absolute value at most
\[
                 2^{C_1B_i+2048E-cU_i}\le2^{-2048E}.
\]
In this bound the new descriptor sum has already been performed
in the routing identity, so only assignments of the old network
are counted. Substitution changes the exponent by $O_c(U_i)$.
Thus every resulting exponent is $O_c(B_i)$ in absolute value,
and in particular at most $V^3$ for all large $h$. The common
denominator for all set-aside terms divides a power of two of
exponent $eh^{O(1)}$. There are at most $2^{V^{o(1)}}$ such
terms including the sum over steps. Telescoping the errors over
$O(\log h)$ substitutions and the original compression step
gives the claimed divisibility and absolute bounds.

\smallhead{Termination}
The accumulated retained hardware uses
$O_c(B_{J-1}(\log h)^{O(1)})$ gates by the geometric growth of
the budgets. The physical volume left below the cutoff is
$O(B_{J-1})$. To execute an exact call of height $g<(\log h)^2$,
sort the output words by their attached addresses. Require the
addresses in sorted order to be exactly the full consecutive
list and require the words to match the corresponding input words.
For a disabled call enforce the prescribed inactive data.
These are deterministic checks.

For completeness a comparator circuit of depth $O(g^2)$ suffices.
Sort two halves in opposite orders and merge their concatenation
by comparing antipodal positions, moving the smaller entries to
the first half and recursively merging each half. To check the
merge, threshold the keys at any value. The ones of the resulting
binary sequence form a cyclic interval. After the antipodal
comparisons the first half has the intersections of the paired
ones and the second half their unions. In each half the ones
still form a cyclic interval, and either the first half has no
ones or the second has no zeros. Induction sorts every threshold
and hence the original keys, since thresholding commutes with
comparisons. The depth of a merge is $g$, proving the asserted
total depth. Passing the full records through a comparator takes
$O(w(g)+g)$ trivalent gates, so the exact calls cost only
$(\log h)^{O(1)}$ times their volume. All auxiliary bits have
unique valid extensions. The final size is therefore
$O_c(Dh^{3\kappa}(\log h)^{O(1)})\le Dh^{4\kappa}$ for large $h$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mp:accelerate}]
Choose $0<\kappa<\min(1,a/10,\epsilon/8)$, then choose $K$
as in Lemma~\ref{mp:speed}. Begin with one factor per block,
exponent zero and size bound $TV=eh^A$. Use Lemma~\ref{mp:descent}
as long as the size bound exceeds $eh^{\epsilon/2}$. The normalized
bound $y=Y/e$ changes by $y\mapsto h^{-(a-4\kappa)}y+h^{4\kappa}$.
After $j$ steps it is at most
\[
 h^{A-j(a-4\kappa)}
       +\frac{h^{4\kappa}}{1-h^{-(a-4\kappa)}} .
\]
For a fixed $j>A/(a-4\kappa)$ this is $o(h^{\epsilon/2})$.
While a step is required its input bound stays between $e$
and $TV$ since the recursion strictly reduces the bound in that
range above the stopping threshold. The total factor count
per block still has logarithm $O((\log h)^2)$. Summing the
divisible and small errors over a bounded number of steps gives
the stated bounds $2^{1000E}$ and $2^{-1000E}$. The matrix $C$
formed by the remaining errors has the asserted common denominator
and satisfies
\[
       \operatorname{rank} C
             \le 2^{V^{o(1)}}2^{(1-\delta)E}
             \le 2^{(1-\delta/2)E}.
\]
The two-terminal value $2\log\operatorname{rank}C$ is therefore
at most $(2-\delta)E$, with the convention that the zero matrix
has value $-\infty$.

\smallhead{A fixed network for the slot permutations}\label{mp:benes}
There are enough final identical blocks to group them in batches
of $H$, as $H$ and the block count are powers of two and
$\log H=K\log h$. In numbering the internal elementary slots use
the low $\log H$ bits for the replica index, and use the same
convention on the exterior. Bundle corresponding pins, including
configuration pins, and carry the $P$ pins of one factor as one
record.

Any permutation of $T$ records can be realized by $O(\log T)$
layers pairing addresses that differ in one prescribed bit.
Indeed, pair on the same bit in the first and last layers and
use two half-size networks in between. Draw one edge per record
from its input pair to its requested output pair. In this
bipartite multigraph every vertex has degree two. Alternating
two colors on each even cycle sends exactly one record of each
pair to each inner network. Recurse on the remaining bits.
This gives the binary Bene\v{s} network and a deterministic
polynomial-size Boolean procedure for the switch settings, by
using the least unvisited edge to start each cycle.

A layer on a replica bit accesses its partner by the corresponding
exclusive-or displacement. A layer on another bit connects equal
replica indices at distinct base addresses. Each record switch
uses the same circuit in all copies, with only its setting supplied
through a pin. This is precisely the required replication.
The additional cost $O(TP\log T)=O(e(\log h)^4)$, together with
the previous size $eh^{\epsilon/2}$, is at most $eh^\epsilon$
for large $h$. The settings, validity tests, exponent calculations
and bundle padding require only $V^{o(1)}$ bits and Boolean gates.
\end{proof}

\subsection{Programming the accelerated contraction}\label{mp:controller}
We finish the planar argument by making the original product compute
a compressed version of its replacement plus an identity. This is the
self-application step of \cite{ATG}, here with one rail direction. We
keep each rail interval in its original position within a bundle.
For this purpose we balance several coordinates at once. There are
only $h^{.05}$ such positions, and the number of resulting classes
is still $V^{o(1)}$.

\smallhead{The two computations}
Use Lemma~\ref{mp:compressor} with its constant $a$, and choose
a rational $0<\epsilon<a/10$ in Theorem~\ref{mp:accelerate}. Throughout this argument
a basic overhead has a fixed exponent independent of $K,A$ and
the precision ratios. Take an integer $c$ larger than the exponents
of all the finitely many basic overheads below, including products of
them, with at least one unit of slack. Then choose $K>100c$
sufficiently large and $A>10c$ sufficiently large. The elementary factor is a universal signed machine on
$128h$-bit words with a program field of $h^2$ bits and step limit
$L=\lfloor V/h^{c_0}\rfloor$, for a sufficiently large absolute
$c_0<c$. It reads its other pins as data. It fits in $V$ trivalent
vertices. Indeed, guess a chronological trace, check the instructions
and sort accesses by address and time. Check the first value against
initialization and each later value against its predecessor. These
checks give exactly one trace per accepting path, with unused bits
fixed. Comparisons, simulation, initialization of the $P$ pins and
a sorting network cost $(L+P)h^{O(1)}$ gates. All tables are fixed
before choosing which program to load.

Here one may sort $n$ records, padded to a power of two, in
$O(\log^2(2n))$ layers, each pairing by a single bit flip. Recursively
sort the halves in opposite orders, then merge by comparing opposite
positions and merging the resulting halves the same way. To verify
the merge, threshold at any key. Ones then form a circular interval.
The comparisons put all ones into the upper half if they fit,
otherwise they fill that half. The remaining nonconstant half again
has its ones in a circular interval. Induction and all thresholds
prove correctness. A fixed tie rule makes every operation deterministic.

Fix the accelerator for this universal factor, leaving all its
program bits among the free pins. Let $\delta>0$ be a uniform saving in the exponent of the rank bound
in Theorem~\ref{mp:accelerate}, so that it is at most $(1-\delta)E$ in binary
logarithms. With $\sigma$ a sufficiently small fixed power of two set
\[
 \lambda=\sigma e<\min(E/100,\delta E/4),\qquad
 p_w=16\lambda/T,\qquad 2p+p_w<P .
\]
Use the three budgets
\[
 D=e h^{-K+c},\qquad B=e h^{-K+10c},\qquad m=e h^{-K+20c}
\]
for fixed advice, writable auxiliary pins and controller steps,
respectively. All capacities involving $H$ here are powers of two divisible
by $H$ for large $h$. Fix the exterior rail order once and for all.
Group the $E$ consecutive pairs into bundles of $H$, each consisting
of $U_0$ consecutive intervals of $Q=H/U_0$ pairs. A pair always
has its first end on the row side and its second on the column side.

For now allow any deterministic program $u$ of $h^2$ bits. Supply
public parameters and read-only inputs $Y,u,d$, where the advice
$Y$ has at most $D$ bits and will be fixed independently of $u$.
The selector $d$ ranges over all binary strings of length at most $m$,
with its length supplied. Reject nondeterministic instructions and
use the controller only to produce unsigned data.
Use only accepting runs within $m$
steps with the following legal outputs.
\begin{itemize}
\item Specify an integer $|j_d|\le100E$ and $B/T$ bits per factor
including that factor's program.
\item Assign the fixed rail intervals to factors, keeping both ends
together, preserving their sides and the order within each interval.
Each factor receives exactly $p/H$ intervals of each position in a
bundle. The routing procedure below determines their order at the
destination.
\item Choose a multiple $\ell$ of $H$ between zero and $\lambda$.
For a string $w$ of $\ell$ bits take two copies, each padded with
zeros to length $\lambda$, then extend the array with zeros to
$Tp_w$. Allocate whole bundles of this array to factors, $p_w/H$
bundles per factor.
\end{itemize}
Use fixed disjoint pin fields and zero-fill all other pins. Write $Z(u)$
for the sum of the resulting products over $d,w$ weighted by $2^{j_d}$.
The two exterior indices are the two lists of $E$ rail bits. Let
$\widehat Z(u)$ use the same assignments in the accelerated sum.
For each fixed $d,w$ the rail matching only reorders rows and columns.
Subadditivity of rank and the bound of $2^{m+1+\lambda}$ summands give
\begin{equation}\label{mp:difference}
 Z(u)-\widehat Z(u)=C+G+L_0,\qquad
                \operatorname{rank} C\le2^{(1-\delta/2)E}.
\end{equation}
Indeed $m=o(E)$. The entries of $C$ have common dyadic denominator
exponent $eh^{O(1)}$ at most. Multiplication by $2^{j_d}$ loses at
most $100E$ in either precision. Thus the original precision $1000E$
gives $G$ divisible by $2^{100E}$ and $\|L_0\|_\infty\le 2^{-100E}$,
even after summation.

\smallhead{A router preserving interval positions}
We give the routing detail since a general permutation of all the
individual bits would be too expensive. On $n$ ports, $n$ a power
of two, we first construct a fixed linear-size network that matches
any two equally large selected subsets on opposite sides in an order
chosen by the network planner. Precomputed graphs are allowed.
All switch settings can be computed in linear work on port records.

For this, fix a sufficiently small constant $\alpha>0$. A constant
number $d$ of independent uniform perfect matchings suffices to hit
every pair of opposite sets of size $\lceil\alpha n\rceil$, since
$4^n(1-\alpha)^{d\alpha n}<1$ for large enough $d$. Greedily match
along these edges. Fewer than $\lceil\alpha n\rceil$ selected ports
remain on either side. Each side can be injected into $n/2$ ports
on a fixed graph with eight choices per input. Indeed choose the
eight destinations independently with replacement. For $1\le j\le
\alpha n$, the probability of some $j$ inputs having at most $4j$
neighbors is bounded by
\[
 \binom nj\binom{n/2}{4j}(8j/n)^{8j}
       \le\big(\mathrm e^5 8^4(j/n)^3\big)^j .
\]
Choose $\alpha$ so the sum over $j$ is less than one. In every
remaining nonempty subset of inputs some destination has exactly
one incident selected edge. Assign it and delete that input. A
queue of degree-one destinations and incidence counters give linear
work. Fixed fan-in trees realize even high-degree destinations with
linear total size, by selecting a single signal and fixing unused
values. Reverse this construction at the output side. Recurse on
$n/2$ ports, ending at one port. The geometric series proves the
size and work bounds. Use fixed priorities throughout.

Apply this construction to bundles, independently for each interval
position. Split by the next destination factor bit, making two
copies for the two halves. At each position exactly half of the
current bundles must go to each half, by the quotas. Route the
corresponding selected inputs to those output ports. Iterate for
$\log T$ levels. The two rail ends use identical settings. Shared
strings use the same procedure with a whole bundle as one interval.
All positions use identical topology. Broadcast one control bit
per interval by successive doublings within the interval, starting
from a single designated lane with zeros elsewhere and using OR
with XOR partners. These are deterministic trivalent circuits. Route the
two copies of an input through their respective subnetworks with
the unselected branch masked to zero. Fix all unused signals and
switch settings deterministically. Each routing therefore has one
internal realization for the prescribed data.
For each group of $H$ factors transpose the $H$ rows of $H$ lanes
at each bundle location to get the required pin order. To exchange
one row and column address bit, the output at a position with
unequal bits takes its input from the other row and the lane displaced
by that bit. Equal bits use the original position. Two candidate
edges, fixed copies and a selector depending on lane and base
address implement this exchange. Doing this for all bits costs
$O(\log H)$ layers.
The router therefore has replicated topology of size
$e(\log h)^{O(1)}$, with $(e/Q)(\log h)^{O(1)}$ control bits and
$(e/H)h^{O(1)}$ description and planning work. The last bound counts
records of intervals, never their individual bits.
\smallhead{Separating the long sum from the short records}
Build one replicated graph containing the accelerated hardware and
routers. Pair the two ends of each open rail at one base vertex
with the four-index table $\ind_{a=x}\ind_{b=y}$ connecting them
independently to their continuations. A free bit at each of the
first $\ell$ shared positions, copied once, sums over $w$ internally.
Make this graph independent of $\ell$ by exposing activity controls
per bundle, forcing inactive positions and unused pins to zero.
Expose the $B$ auxiliary bits, the accelerator settings and the
designated switch and activity controls. All fixed zeros are imposed
locally. In particular a control bundle needs only its designated
bits as transmitted data, even when represented by a full bundle of
open pins. All graphs and orders here are independent of $u$. The total size fits
$S=H\lceil e h^{2\epsilon}/H\rceil$, with $s=S/H$ base vertices.

For fixed rail bits $r$, let $A_0(r,b)$ denote this contraction on
the remaining pins $b$. At each $|j_0|\le V^4$ the exterior linear
map takes the sum
\[
  (\mathcal L_{u,j_0}A_0)(r)=
  \sum_{\substack{d,\theta\ \mathrm{valid}\\ j_d+j(\theta)=j_0}}
                    A_0(r,b_{u,d,\theta}).
\]
Here validity includes checking $u$ on its selector and the accelerator
on descriptor $\theta$, and the pins include all switch controls.
Each pair contributes separately, also when the pin assignments
agree. Canonical encoding gives at most $2^{m+V^{o(1)}}$ terms.
The weighted sum over $j_0$ with weights $2^{j_0}$ is $\widehat Z(u)$.

We specify the order of the choices. Apply Lemma~\ref{mp:compressor}
to this one graph block with exterior setting $j_0$ and take
\[
 N=\left\lceil\log(256 C_S S/\lambda)\right\rceil,\qquad
 X_*=C_S S/2^N,\qquad z=20E .
\]
Then $s\ge V^{.9}$, $S\le V^{1.2}$,
$1\le N\le a\log h$, $\lambda/512<X_*\le\lambda/256$,
$h\le z=O_\sigma(X_*)$ and $m+V^{o(1)}=o(X_*)$.
The compression may be chosen simultaneously for all the indicated
exterior maps. Indeed its substitutions are made inside the graph.
The proof of Lemma~\ref{mp:compressor} uses only the common bound on
the number of exterior summands in its absolute error and path
estimates. Its exponent tests use $j_0$. No value of an exterior
map enters the templates, dictionary, plans or checks.

We can therefore fix $Y$ now, including the base graph, routing
graphs, orders and control locations, the accelerator's configuration
circuits and the compressor's dictionary and fixed data. These
require $s h^{O(1)}+V^{o(1)}\le D$ bits. Given $d,\theta,j_0$, the
side computation checks the controller run by a fixed interpreter,
checks the quotas and the required exponent, and computes all
transmitted pins in $m h^{O(1)}$ steps. It processes only the $B$
auxiliary bits, $V^{o(1)}$ accelerator settings and
$(e/Q)(\log h)^{O(1)}$ sparse controls, with basic overhead. The
$\ell$ freely summed bits stay inside the graph.

Retain only public settings $v=(j_0,\xi,\tau_1)$ of exponent
$-30E\le j'_v<20E$. Higher terms are divisible by $2^{20E}$.
Lower terms together have absolute value at most
$2^{-30E+X_*+o(X_*)}\le 2^{-21E}$ by the path bound.
For the resulting sum $F(u)$, entrywise,
\begin{equation}\label{mp:remaining}
 F(u)-\widehat Z(u)\in2^{20E}\Z+[-2^{-19E},2^{-19E}].
\end{equation}

\smallhead{Verifying the exterior map}
Each surviving public setting describes a main task graph with the
original pin intervals. Attach a trace verifier summing over
$d,\theta$ for the exterior map. Its instructions, memory accesses
and final output reads have $m h^{O(1)}$ rows of $O(h)$ bits.
Reserve consecutive rows for initialization from $Y,u,j_0$ and the
public parameters, guesses of canonical encodings of $d,\theta$,
deterministic execution, and a trailing read for each transmitted
pin. Order the reads by destination bundle, using the corresponding
output addresses. Include program fetches and all memory accesses,
with one access per row and a unique time index. Check successive
processor states. In the list sorted by address and time require a
zero initial value at each address, consistency of consecutive values
and unchanged contents on reads. Require acceptance and prescribe
all padding and unused fields uniquely. A failed check gives zero.
The only choices on a successful trace are the pair $d,\theta$.

To keep the individual caps small, pad the trace to a power of two
and split it into aligned tiles of $2^{\lfloor .4h\rfloor}$ rows.
Each tile handles its own rows. Adjacent tiles exchange boundary
records for chronology and sorted memory checks. In a sorting
layer across tiles a whole tile exchanges records with its XOR
partner. Each task verifies the data it sends and computes its
own output rows from the two inputs. The tile plan follows from
its address and layer numbers. Each tile has work and communication
$V^{.4}h^{O(1)}$. Deliver dense pin outputs in the prescribed bundle
order by splitting the output list at tile and interval boundaries.
Deliver sparse controls only once and impose the remaining zeros
locally. Each accepted pair gives exactly one checked trace.
The open rail intervals stay with the main tasks, the two ends of
an interval assigned together by the compressor.

We record the bounds paid even for a public setting whose tasks
subsequently reject. The setting fits in $D$ bits, and the full plan
of caps, connections and intervals takes $D h^{O(1)}$ work and bits.
Indeed the main plan uses $s h^{O(1)}+V^{o(1)}$, there are at most
$V^{.7}$ tile addresses, and splitting dense outputs introduces at
most the sum of the numbers of old boundaries. There are at most
$4S/Q$ dense intervals and $(e/Q)(\log h)^{O(1)}$ sparse controls.
The fixed initialization data cost $D h^{O(1)}$. The length of
messages, counted once each, is at most
\[
 X_*+Sh^{-.01}+m h^{O(1)}<\lambda/64.
\]
Total work is $Sh^{O(1)}$ and each task uses at most $V^{.5}$ steps,
including its actual reads. Each task description includes its
header, a nonzero length allowance, and $O(h)$ bits per connection
or incident interval for indices and offsets.

\smallhead{Packing the instructions}
Assign to a task the following coordinates. Use its work cap, incident
message length counting both endpoints, description length, and the
number of rails it receives at each of the $U_0$ interval positions.
Count rails in pairs, so the mean at one position is $p/U_0$.
Record zero separately and bin positive coordinates geometrically
with ratio $1+\rho$, for a small fixed rational $\rho>0$. There are
at most $(O_\rho(h))^{U_0+3}=V^{o(1)}$ joint classes. Sorting the
records by class and cycling through the $T$ factors within each
class gives for each coordinate the estimate
\[
               |z_i-\bar z|\le\rho\bar z+V^{.7}.
\]
Indeed paired tasks of two factors in one class differ by at most
$\rho$ times the second load, and at most one task remains unpaired,
with coordinates at most $V^{.6}$. For this last bound, every
incident bit or rail is covered by the task's work cap, and a tile
has at most $V^{.4}h^{O(1)}$ bits of initial data and port records.
Main tasks have at most $Hh^{O(1)}$ such bits. Sum over classes and average over
the second factor. Only occupied classes need listing, and their
records, including the $U_0$ coordinates, have basic processing cost. For example the
rational endpoints through the last occupied bin have $O_\rho(h)$
bits, so direct comparisons and sorting require only basic work per
record.

For each position move whole rail intervals from excess factors to
deficient ones, without moving the tasks. The quota $p/H$ intervals
is integral. Always match a surplus with a deficit until one is exhausted,
so no factor both gives and receives intervals in one position.
Forward both ends of a moved interval from its new factor to the
original task by messages checked against the new factor's rail
pins. Each factor thus
adds at most $2(\rho p+U_0 V^{.7})\le\lambda/(16T)$ incident bits
for sufficiently small $\rho$, since $\lambda/(pT)$ is fixed and
$T=V^{o(1)}$. The old mean was at most $\lambda/(32T)$, so every
new incident load is at most $\lambda/T$. Pack the messages in
order for each ordered pair of factors, including equal factors.
Pad each string by checked zeros to a multiple of $H$. This gives
$\ell\le\lambda/2+T^2H\le\lambda$, and incident length at most
$\lambda/T+2TH<p_w$. Send one copy of each bundle to its sender
and the other to its receiver, filling unused slots from the zero
tail. The two copies determine a single assignment of all messages.
All wire checks therefore count such assignments exactly once.

Use the actual computed router order in the instructions. Cutting
strings at both message and bundle boundaries adds at most the sum
of their boundary counts. The extra forwarding needs $O(P/Q)$
ports per factor. With the common code and dictionary each factor
fits, since its description length and execution cap are at most,
respectively,
\[
 \begin{aligned}
 &(D/T)h^{O(1)}+V^{.8}+(P/Q)h^{O(1)}=o(B/T),\\
 &(S/T)h^{O(1)}+V^{.8}+P h^{O(1)}=o(L).
 \end{aligned}
\]
The first bound includes the balanced headers. Indeed
$D/B=h^{-9c}$, $(P/Q)/(B/T)=U_0 h^{-10c}$ and $B/T=V^{1+o(1)}$.
For the second use $S/T=O(P h^{2\epsilon})$, $P=V/h^A$ and
$A>10c>c_0+c+2\epsilon$. The second bound includes
gathering and checking all bits, performing the tasks in separate
memory regions and multiplying their signs. Addresses and clocks
fit the stated machine words since all array lengths are less
than $V^4$. The controller uses $(D+B)h^{O(1)}=o(m)$ steps for
public checks, allocations, route planning and writing the
instructions. Here $T^2=o(D)$, $e/Q\le D$ and $B/m=h^{-10c}$. The controller
writes interval addresses and lengths without processing the
individual rail and message bits. These are basic overheads, with
$c,K,A$ chosen in the stated order.

\smallhead{A fixed program}
Now load the program performing exactly this planning algorithm.
Its fixed interpreters use the public parameters and read-only
advice, so its code fits the $h^2$ bits for large $h$. Reject all
other selector encodings, checking the supplied length first.
One branch accepts one selector with exponent and shared length zero,
and assigns every factor the program testing equality along each
of its rails. This gives the identity $I$. The other branch accepts
one canonically encoded selector of length at most $D+1$ per valid retained public setting
$v$, emitting $j'_v$ and the packed instructions. In describing
the initial rows of the side trace it copies the $h^2$ bits of
its own read-only input. To make the dependence precise, first
write this algorithm with an arbitrary $h^2$-bit argument $x$ for
those initialization rows. It writes the instructions testing $x$
and never runs the trace being checked. The program can therefore
be finished before setting $x$ equal to its own padded code $u$.
The same $Y$, accelerator and main task plans work for this choice.
The trace executes the controller only to verify its output data.
The programs specified by those data are not run inside that trace.

If $N'_v$ denotes the main task tensor without its scalar, the
second branch for $v$ contributes precisely
$2^{j'_v}(\mathcal L_{u,j_0}N'_v)(r)$ at rail bits $r$. The old
selector guessed in the side trace is independent of the public
selector. The trace and padding rules preserve even the multiplicity
of repeated pin assignments. Consequently $Z(u)=I+F(u)$ exactly.
Combining \eqref{mp:difference} and \eqref{mp:remaining} gives
\[
      I-C\in2^{20E}\Z+[-2^{-18E},2^{-18E}]
                       \quad\text{entrywise}.
\]
The denominator exponent is at most $eh^{O(1)}=E^{1+o(1)}$.
The rank bound in Lemma~\ref{mp:rank} contradicts
$\operatorname{rank} C\le2^{(1-\delta/2)E}$. This proves the
existence of the modular plane.

\smallhead{Return to the analytic normalization}
The proof of Theorem~\ref{mp:flat} is complete. Multiplying the
binary log values by the natural logarithm of two restores
\eqref{eq:soft} with natural logs and the same metric and widths.
Modular inequalities are unchanged by this normalization.

\clearpage
\section{The square construction and the height bound}\label{app:square}
We prove the finite-prime height bound in two stages. First we
convert an alleged violation into a comparison of tensors on a
square. The order used in this comparison keeps all matrix operations
on groups of bounded size. This allows us to replace the operations
separately at each prime and combine them by an integer trace.
We then remove the cost of shared binary labels by parity checks.
We develop the rational case of \cite[Sections A2--A6 and A8]{ACH}
and the binary code argument of \cite[Appendix A]{ATG}.

\subsection{Comparison on bounded blocks}\label{sq:blocks}

Logarithms are natural again. We work over $\Q$. In the order of
Section~\ref{mp:pre} an individual matrix can involve all copies of
its input. Here we will need to choose coefficients separately on
bounded groups of copies. We give the rational argument of
\cite[Appendix A2]{ACH}. A prescribed initial partition is essential
because the common coarsening of two partitions into pairs can have
arbitrarily large parts.

\smallhead{The test}
On a fixed set of at least two parties choose integral representatives
of $X,Y$. Write $X\preceq_b Y$ if the following holds for every
$\epsilon>0$ and all integers $c,s\ge1$. For every sufficiently
large $n$ and every partition of $[n]$ into sets of size at most $s$,
called \emph{seeds}, require
\begin{equation}\label{sq:test}
 \begin{gathered}
 X^n=P_n+G_n+L_n,\qquad
 (G_n)_i\in 2^{cn}\Z,\qquad |(L_n)_i|\le 2^{-cn},\\
 P_n=\sum_{\nu=1}^{N_n}\lambda_\nu
 \bigotimes_{D\in\mathcal D_\nu}
 \left[\left(\bigotimes_v A_{\nu,D,v}\right)Y^{|D|}\right],
 \qquad N_n\le e^{\epsilon n}.
 \end{gathered}
\end{equation}
The errors are entrywise. Each $\mathcal D_\nu$ is a partition
coarsening the seeds. At party $v$ the integral map $A_{\nu,D,v}$
has the output format of $X$ on the positions in $D$. The factors
in the formula are put back in their original positions. Block
sizes are bounded and the maps come from a finite list.
The $\lambda_\nu$ are dyadic of absolute value at most $e^{O(n)}$
and denominator dividing $2^{O(n)}$. All bounds, the list and the
threshold for $n$ may depend on $X,Y,\epsilon,c,s$ but are uniform
in $n$ and in the seeds.

One may first use finitely many rational maps and real scalars of
at most exponential size, allowing a margin in the low error.
Clear denominators block by block into each scalar. The unscaled
integral terms have entries bounded by $2^{O(n)}$, even after
summing their absolute values over $\nu$. Rounding the scalars to
multiples of $2^{-an}$ therefore costs at most $2^{O(n)-an}$ per
entry. Choose the integer $a$ last. This changes only the low error.

\begin{lemma}\label{sq:pre}
Blocked comparison is a semiring preorder extending rational
restriction. It is preserved by grouping parties and adjoining
trivial legs, and $X\preceq_b Y$ implies $X\le_M Y$.
\end{lemma}
\begin{proof}
Apply exact restriction maps separately at every position, taking
their products on the seeds and rounding as above. In
any blocked test with singleton seeds take the product of the
block maps at each party and absorb each scalar at one party.
For binary rate $\epsilon$ use term rate $\epsilon\ln 2$ in
\eqref{sq:test}. Before tensoring, the matrices are from a fixed
finite integral list. Their tensor products have at most exponential
entry size. Including the scalar keeps the dyadic heights $O(n)$.
Putting the maps side by side gives a restriction from at most
$2^{\epsilon n}$ direct copies of $Y^n$, with precisely the same
two errors. This is \eqref{mp:def}. In particular $X\preceq_b0$ forces $X=0$ by
Lemma~\ref{mp:order}.

For transitivity take an outer test for $X\preceq_b Y$ at rate
$\epsilon/2$ and accuracy $c+1$. Its maps including the scalars
have common denominator dividing $2^{Cn}$ and their sum of
absolute row sums over the terms is at most $2^{Cn}$ for some
fixed integer $C$. In each term use its blocks as the seeds of a
test for $Y\preceq_b U$ at rate $\epsilon/2$ and accuracy $c+C+2$.
The new high errors remain divisible by $2^{cn}$ and the new low
errors together cost at most $2^{-(c+2)n}$. The inner blocks are
unions of outer blocks, so composing the maps within them again
gives a finite list. Term counts multiply. This proves transitivity
and hence independence of representatives. Grouping parties or
adding trivial legs works on every block. Tensoring with an integral
tensor $V$ uses the identity on the corresponding factors of $V^n$,
increasing the starting accuracy to absorb their exponential size.

For addition suppose $X\preceq_b Y$ with $Y\ne0$, and adjoin $V$.
Choose a large fixed $d\ge s$ with $\log(3d+1)/d<\epsilon/3$.
Collect seeds until the size reaches $d$, repeating and attaching
a final short remainder to the preceding group. Group sizes are in
$[d,3d]$. Sort the words of $(X\oplus V)^n$ by the counts of
first-summand positions in these groups. There are at most
$(3d+1)^{n/d}$ patterns.

Fix a pattern with total count $j\ge\theta n$, where $\theta>0$
will be fixed below. Use the test for $X^j$ from $Y^j$ at rate
$\epsilon/3$, using the nonempty sets of first positions in the
groups as seeds in their common order. Choose its accuracy $c'$
so that $2^{-c'j}\max(1,\|V\|_{\max})^{n-j}\le 2^{-(c+1)n}$ and
$c'j\ge cn$, where $\|V\|_{\max}$ is the largest absolute entry.
A single term works for every word with this pattern. Enlarge
each block to include the whole groups supplying its seeds, leaving
zero-count groups separate. At each party, read the local summand
tags, reject incorrect counts, order the first positions within
each group, apply the chosen map and restore the positions and tags,
passing the other positions unchanged. These are bounded integral
block maps from a finite list. The input tags agree at all parties
and distinct output words have disjoint support, so the error
bounds hold entrywise without a factor for the number of words.

For $j<\theta n$ write $X$ exactly as a sum of $R$ rational
restrictions of $Y$, possible by extracting a nonzero entry and
expanding $X$ in coordinates. Use the same tag rule with at most
$R^j$ terms, taking $\theta$ so small that $\theta\log R<\epsilon/3$.
Rounding last, the total rate including the patterns is below
$\epsilon$. The case $Y=0$ was settled above.
\end{proof}

Call a spectral point \emph{blocked} when it is monotone for
$\preceq_b$. These points form a compact family and contain all
points monotone for $\le_M$, in particular all nontrivial
flattening ranks by Lemma~\ref{mp:order}.

\smallhead{Batching without splitting seeds}
We record the argument also for a single test. Suppose $Y\ne0$.
For given $\epsilon,c,s$ it suffices to find integers $h,r\ge1$
with $\log r<\epsilon h/3$ and tests of $X^h$ from $rY^h$ in
units of length $h$, with rate $\epsilon h/3$, accuracy $(c+1)h$
and seed bound $s$. Here $r$ denotes direct copies. These tests
must work for all sufficiently large numbers of units.

Indeed, batch seeds of the same size $u$ in groups of $h$. Align
their first positions to make one unit, their second positions
to make another, and so on. The $u$ units together form one new
seed. Fewer than $h\sum_{u=1}^s u$ positions remain. Apply the
test on the $m$ units so obtained, where $hm=n-O(1)$. Expanding
the copy tags gives at most $r^m$ choices per term, each obtained
by inclusions on the individual blocks. The resulting blocks
respect every original seed in the batches. On the remaining
positions tensor the equality with the actual integral target,
expressing that factor in the main term by a bounded sum of
rational restrictions from the corresponding power of $Y$.
Keep the remaining seeds together as a single block if needed.
Integrality preserves the high error and the bounded loss on the
low error leaves room to round last. Since $(c+1)hm\ge cn+n/2$
for large $n$, both precisions hold. The number of terms is at
most $O(1)e^{\epsilon hm/3}r^m\le e^{\epsilon n}$.

\begin{lemma}[Blocked comparison]\label{sq:order}
For tensors on the same party set,
\[
 X\preceq_b Y \quad\Longleftrightarrow\quad
 F(X)\le F(Y)\quad\text{for every blocked spectral point }F .
\]
\end{lemma}
\begin{proof}
Only the reverse implication needs proof. The zero cases follow
from restriction and flattening ranks. For nonzero tensors the
separation and strict comparison proofs of
Lemmas~\ref{sp:cone} and~\ref{sp:strict} apply with the preorder
of Lemma~\ref{sq:pre}, just as in Lemma~\ref{mp:order}. Indeed
each nonzero class lies between $1$ and a positive integer,
addition and multiplication preserve the order, and a flattening
rank witnesses the ordinary order on integers. For each fixed
$a\ge1$ the tensor $2Y^a$ strictly dominates $X^a$ at every
blocked point. Thus for an integer $C_a$ independent of $j$,
\[
 X^{aj}\preceq_b (C_a2^j)Y^{aj}\qquad(j\ge1).
\]
Choose $a$ and then $j$ large enough that
$\log(C_a2^j)/(aj)<\epsilon/3$. Batching with $h=aj$ proves
the required test.
\end{proof}

\subsection{A minimal plane for blocked comparison}\label{sq:plane}

A spectral space is blocked if its spectral points on every finite
set of positive width are blocked. The property passes to sublists
and repetitions by Lemmas~\ref{sq:pre} and~\ref{sp:scale}, and
to completions and pointed ultralimits by Lemma~\ref{sp:limit},
since the extra inequalities are closed.

\begin{lemma}\label{sq:extend}
Every finite blocked spectral space has a complete geodesic
$\mathrm{CAT}(0)$ blocked extension retaining all old values.
\end{lemma}
\begin{proof}
Use the midpoint criterion \eqref{eq:midcond} with the compact
family of blocked points on $B\cup\{p\}$. In the notation of
Section~\ref{gm:middle}, its premise gives
$L^2\preceq_b U^2Z^{2k}$ by Lemma~\ref{sq:order}. As in
Lemma~\ref{mp:geodesic} we remove $p$, this time separately
on each block. On a block of length $l$ the target at $p$ is
one-dimensional, so the map there is an integral covector.
Formula~\eqref{eq:midreplace} with $r=kl$ realizes the contraction
of $Z^{2kl}$ by this covector from $P^{kl}$ using only zeros,
ones and covector entries. Tensor these maps with the identities
on $U^{2l}$ and compose with the old maps on the block. The list
remains finite and integral. Seeds, scalar, term count and both
errors are unchanged. Hence
\[
                        L^2\preceq_b U^2P^k
\]
on $B$. Applying the old log values gives \eqref{eq:midcond}.
Insert the midpoints of all current pairs in successive finite
rounds and complete as in Lemma~\ref{gm:extension}. The curvature
inequality is Lemma~\ref{gm:curvature}.
\end{proof}

\begin{lemma}\label{ac:min}
There is a homogeneous blocked spectral functional $H$ on the
Euclidean plane such that any blocked spectral functional $\Psi$
on that plane with $\Psi\le H$ equals $H$.
\end{lemma}
\begin{proof}
The modular plane of Theorem~\ref{mp:flat} is blocked by
Lemma~\ref{sq:pre}. Multiplying its binary log values by $\log2$
gives natural log values with the same metric. For any blocked
plane $\Phi$ and any $t>0$ put
\[
                    \Phi_t(T;x)=t^{-1}\Phi(T;tx)
\]
for a nonzero tensor $T$ at a list $x$ of sites. This again
gives a blocked plane with the Euclidean metric. Convexity
along simultaneous segments and the zero value at coincidence
give $0\le\Phi_s(T;x)\le\Phi_t(T;x)$ for $0<s<t$.
Thus $\Phi_0=\lim_{t\downarrow0}\Phi_t$ exists pointwise,
is homogeneous by rescaling $t$, and satisfies $\Phi_0\le\Phi$.

All these limits preserve the spectral rules. Indeed the widths
on finite sets are fixed by Lemma~\ref{gm:width}, and the rules
at fixed widths, including the blocked inequalities, are closed.
The values on each placement are bounded by moving all legs to
the origin in \eqref{sp:travel}. Thus homogeneous blocked planes
form a nonempty compact space for pointwise convergence. For
each decreasing chain the closed sets of lower bounds of its
individual members have the finite intersection property. The
maximal principle gives a pointwise minimal homogeneous member
$H$. If $\Psi\le H$ is any blocked plane, then
$\Psi_0\le\Psi\le H$. Minimality gives $\Psi_0=H$, proving the
claim.
\end{proof}

\subsection{The obstruction at a finite set of primes}\label{sq:prepare}
We write $H$ for the minimal homogeneous evaluation of
Lemma~\ref{ac:min}. In the remainder of this appendix $\|\,\cdot\,\|_p$
denotes the maximum of the $p$-adic norms of the entries. At infinity
$\|\,\cdot\,\|_\infty$ will mean the Euclidean norm $\|\,\cdot\,\|_{\rm E}$.
Both norms multiply on tensor products. In this part superscripts on
tensors denote tensor powers.

\begin{lemma}[Finite-prime height bound]\label{sq:unlabelled}
Let $X\ne0$ be a placed integer tensor. Fix a finite list $P$ of
distinct primes, positive numbers $\beta_p$ and $\eta>0$. Suppose
that for arbitrarily large common integers $m$ there exist rational
tensors $Z_{p,m}$ of the same format as $X^m$, satisfying
\[
  H(Z_{p,m})\le m(H(X)-\eta),\qquad
  \log\|X^m-Z_{p,m}\|_p\le-m\beta_p\qquad(p\in P).
\]
Then $\sum_{p\in P}\beta_p\le\log\|X\|_{\rm E}$.
\end{lemma}

We prove the lemma in several steps, following the square construction
of \cite[Sections A3--A6]{ACH}. At the real place the whole tensor
can be made small. This observation will let us work with an elementary
integer trace in a polynomial ring.

\smallhead{One scalar for all the norms}
Suppose the inequality fails. We can assume $2\in P$, adjoining it
with $\beta_2=0$ and $Z_{2,m}=0$ if necessary. Choose $a>0$ with
\[
              \sum_{p\in P}\beta_p-\log\|X\|_{\rm E}>(|P|+1)a.
\]
We may first suppose the positions integral, with one at the origin.
Indeed the movement bound \eqref{sp:travel} for $X^m$ and the
nonzero subtractions costs at most $m$ times a fixed constant times
the largest position error. Approximation by rational positions
thus retains half the gap. A common dilation and translation give
the assertion with an adjusted positive $\eta$.

For an allowed $m$ put
\[
 d_m=\prod_{p\in P}p^{-\lfloor m(\beta_p-a)/\log p\rfloor},
 \qquad T=d_m X^m .
\]
Use the decomposition $T=E_p+Z_p$ with $Z_p=d_m Z_{p,m}$.
At infinity use $Z_\infty=0$ and $E_\infty=T$.
Then $T$ is integral outside $P$ and, for $v\in\Sigma=P\cup\{\infty\}$,
\[
 \log\|E_v\|_v\le-am+O(1),\qquad \log\|Z_v\|_v\le O(m).
\]
The finite upper bound on the second norm follows from
$\|Z_{p,m}\|_p\le1$. Geometrically, writing $S$ for the sites,
\[
 H(Z_v)\le H(T)-m\eta,\qquad
 H(E_v)\le H(T)+W(S)\log2 .
\]
The second inequality follows by folding the two terms in $T-Z_v$.
Let $W_*=1+4l$, where $l$ is the length of a fixed spanning tree
on $S$. First choose a sufficiently small rational $0<\alpha<1$,
then fix one sufficiently large allowed $m$. For all $v\in\Sigma$ we have
\begin{equation}\label{sq:tile}
 \begin{aligned}
 (1-t)\log\|E_v\|_v+t\log\|Z_v\|_v&\le-100
                 &&(0\le t\le\alpha),\\
 (1-t)H(E_v)+tH(Z_v)&\le H(T)-100W_*
                 &&(\alpha\le t\le1).
 \end{aligned}
\end{equation}
Only factors of positive frequency occur, and a product with a zero
factor can be dropped. We call $T$ with its placement a tile.
We use many translates of this one fixed tile. The number of tiles
will be quadratic in the side of a grid, whereas the total number
of coordinates needed to describe the retained tensor grows only
linearly on a logarithmic scale.

\subsection{Two estimates on a square}\label{sq:section}
We prove the rational case of \cite[Lemma A.7]{ACH}. A common
average over the length of a displacement will let us work at scale
$1/J$ without assuming any rate of convergence to a Euclidean square.

Take the minimal blocked plane $H$ of Lemma~\ref{ac:min}. It is
translation invariant by Lemma~\ref{lem:motion} and has widths $W$
by Lemma~\ref{gm:width}. Any blocked plane on the same Euclidean
metric with values everywhere at most $H$ agrees with $H$.
Fix a nonzero tensor $T$ on a finite set $S\subset\Z^2$ containing
the origin $O$ and a finite list of nonzero alternatives $L$ in the
same format, such as
the nonzero $E_v,Z_v$. Let $W_*=1+4l$ for the length $l$ of a spanning
tree on $S$. Use the unit square $K=[0,1]^2$ with two lists of parties.
Retain the dyadic mesh $B$ of step $2^{-b}$. The hidden parties are
the grid $K\cap J^{-1}\Z^2$, distinct from the retained parties even
at the same coordinates. Construct $G_J$ as follows.
\begin{itemize}
\item For each grid origin $x$ with $x+S/J\subset K$, put a copy of
$T$ on those hidden parties. There are $J^2+O_S(J)$ such tiles.
\item On each horizontal and vertical grid line list the hidden parties
in order, adjoining the nearest retained party to each end. Partition
the path into consecutive pieces of $\asymp\sqrt J$ edges, sharing
endpoints. Put a diagonal of size $q_0$ on each piece. Denote the
product of these diagonals by $D_J$.
\end{itemize}
There are $O(J^{3/2})$ pieces and only $O(J)$ meet $B$. Thus for
fixed integer $q_0\ge2$ and $A=\log q_0$ the log Euclidean norm of $D_J$ is $o(J^2)$
and the sum of the log dimensions on $B$ is $O(J)$.
Scale ordinary log spectral points on $B$ to width $W(B)$.
An extension must preserve all values on $B$ at this scale.
Thus if a full log functional has positive boundary width $w'$,
multiply its values by $W(B)/w'$ before restricting. Sites of zero
mutual distance may be identified by \eqref{sp:travel}.

\begin{lemma}[Square estimates]\label{sq:estimate}
One can fix $A$, $B$ and a neighborhood $\mathcal U$ of $H|_B$
in the ordinary spectrum at this scale so that, with $N=2A+H(T)>2$,
the following hold for all sufficiently large $J$.
\begin{enumerate}
\item Every blocked extension $p$ of a member of $\mathcal U$
satisfies $p(G_J)\ge (N-1)J$.
\item Every member of $\mathcal U$ has an ordinary extension $p$
with $p(D_J)\le(2A+1)J$, width at most $W_*/J$ on each tile, and
\[
             Jp(L;x+S/J)\le H(L)+e_x
\]
for all alternatives, where $e_x\ge0$ have average at most one
over the tile origins.
\end{enumerate}
\end{lemma}
\begin{proof}
We work in the complete geodesic extensions, using joint convexity,
\eqref{gm:cn} and \eqref{sp:travel}. All limits below allow the
target spaces and their log evaluations $p$ to vary.

\smallhead{Averaging a placement}
For a finitely supported random point $Y$, let $b$ minimize
$V(z)=\mathbb E d(z,Y)^2$. The midpoint case of \eqref{gm:cn}
makes every minimizing sequence Cauchy. By completeness $b$ exists,
and applying the same inequality at a fraction tending to zero
from $b$ toward $z$ gives
\[
                    V(z)\ge V(b)+d(z,b)^2 .
\]
A continuous jointly convex function at the marginal minimizers of
a finite joint law is bounded by its mean. Indeed, take independent
samples of that law and, in each coordinate, move the current average
toward sample $n$ by fraction $1/n$, starting at sample one.
In one coordinate, if $a_n$ is the expected squared distance of this
average to $b$, conditioning on the previous average gives
\[
 a_n\le (1-1/n)^2 a_{n-1}+V(b)/n^2
       \le V(b)/n .
\]
This follows from \eqref{gm:cn} and the preceding variance bound.
The averages converge in probability to the marginal minimizers,
and convexity bounds their function value by the sample mean, which
converges in probability to its expectation by the variance formula.
This proves the assertion. In particular distance between two such
averages is bounded by expected distance under any coupling.

\smallhead{Smoothing}
As $b\to\infty$ choose neighborhoods $\mathcal U_b$ enforcing distance
errors $\le 2^{-b}$ on the whole mesh and value convergence on every
fixed dyadic configuration. Use successively longer finite parts of
the countable list of rational tensors on dyadic sites. Write $a(x)$
for a nearest retained party in the reference square. Thus
$d(a(x),a(y))=|x-y|+O(2^{-b})$ uniformly.
Suppose $f$ is a finite-valued step map on $K$ with
$\int_K d(f,a)=o(1)$. Smooth it to $g(x)$ by averaging $f(x+z)$
as above with a smooth radial nonincreasing probability density
of fixed small support radius, at centers whose support stays in $K$.

Then $d(g(x),a(x))=o(1)$ uniformly. Indeed replacing $f$ by $a$
costs $o(1)$ by coupling identical translates. For the anchor law
the squared distance objective at $a(x)$ is $\mathbb E|z|^2+O(2^{-b})$.
At any point the objective is at least
$\tfrac14\mathbb E d(a(x+z),a(x-z))^2=\mathbb E|z|^2+O(2^{-b})$
by symmetry and the triangle inequality. Apply the variance bound.
Moreover $g$ has Lipschitz constant $1+o(1)$. Couple the common mass
of the densities at $x,x+h$ identically and reflect the excess across
the perpendicular bisector. All displacements are nonnegative
multiples of $h$, so their mean length is $|h|$. The excess densities
are $O(|h|)$ by smoothness. Thus the additive distance error and
the two errors $d(f,a)$ cost only $o(1)|h|$ in this coupling.
By \eqref{sp:travel} and dyadic approximation the log values at
images under $g$ of fixed configurations converge to $H$.

\smallhead{Short displacements}
More generally suppose $g$ is defined on a fixed open square, is
$(1+o(1))$-Lipschitz and has the preceding convergence on fixed
configurations as $J\to\infty$. The convergence is uniform on compact
sets for each tensor by \eqref{sp:travel}. For $x$ uniform on a closed
interior subsquare and any fixed nonzero rational tensor $U$ at
rational vectors $w_i$, we claim
\begin{equation}\label{sq:micro}
 \mathbb E_x\big(Jp(U;(g(x+w_i/J))_i)-H(U;(w_i)_i)\big)_+=o(1).
\end{equation}
Pair distances multiplied by $J$ converge in mean to $|w_i-w_j|$.
For blocked targets \eqref{sq:micro} also holds with absolute value.

To see this, set $h=1/J$ and average also over $r$ uniform in
$[\delta,2\delta]$, with $\delta>0$ small enough for all shifts.
For one vector $w$ put
\[
 F(x,r)=d(g(x),g(x+rw)),\qquad
 D=\frac{F(x,r)-F(x+hw,r-h)}{h}.
\]
In the integral of this difference the two translated boxes cancel
except on strips of volume $O(h)$. Thus replacing $F$ by its uniform
limit $r|w|$ changes the mean of $D$ by $o(1)$. Consequently
\[
 \mathbb E D=|w|+o(1),\qquad
 D\le h^{-1}d(g(x),g(x+hw))\le(1+o(1))|w|.
\]
Both bounded quantities converge to $|w|$ in mean. Translating the
starting box by $hw_i$ gives the pair assertion for $w=w_j-w_i$.

Let $y$ be the point at fraction $t=h/r$ from $g(x)$ to $g(x+rw)$.
Applying \eqref{gm:cn} and substituting $F(x+hw,r-h)=F-hD$ gives
\[
 h^{-2}d(g(x+hw),y)^2
 \le (1-t)(1+o(1))|w|^2-2FD/r+tD^2+F^2/r^2 .
\]
The right side tends to zero in mean. Use the same $r$ for all $w_i$.
Moving to these interpolated positions costs $o(1)$ in mean at
scale $J$. Joint convexity from coincidence bounds their scaled value
by $p(U;(g(x+rw_i))_i)/r$, tending uniformly to $H(U;(w_i)_i)$
by translation invariance and homogeneity. This proves \eqref{sq:micro}.

In the blocked case, a persistent deficit would occur on a set of
area bounded below, since the scaled values are bounded for fixed
tests by \eqref{sp:travel}. Along a subsequence choose points in this
set where the upper and distance estimates hold with errors tending
to zero on growing finite lists of all rational configurations and
rational tensors. This is possible by convergence in mean.
In the pointed limit at $g(x)$ with distances and values multiplied
by $J$, Lemma~\ref{sp:limit} yields a blocked rational plane dominated
by $H$ with strict inequality on the test in question. Completion
gives the same on the real plane, contradicting minimality.

\smallhead{Choosing the ordinary extension}
Fix $A$ and let $b,J$ tend to infinity. Smooth $f=a$ and precompose
$g$ with a contraction about the center of ratio $r<1$ close to one.
Choose the smoothing radius small enough for the composite to be
defined on a slightly enlarged square. After scaling the target by
$1/r$ the hypotheses of \eqref{sq:micro} hold. In the original scale
the upper limits are $rH(L)\le H(L)$. Place the hidden grid by this
composite after a common uniform shift in $[0,1/J]^2$. The expected
average of the maximum positive excess over the finite list tends to
zero by \eqref{sq:micro}, since the translated origin cells have disjoint
interiors and total area tending to one. Choose a shift with average
at most one. Lemma~\ref{sp:scale} and the tile tree give the width
bound. The sum of piece widths along each line is at most the path
length, bounded by $1+O(1-r)+o(1)$ including the two jumps to the
anchors. Taking $r$ close enough to one at fixed $A$ proves the
second assertion. In particular it holds for all sufficiently fine
meshes and all sufficiently large $J$, since otherwise a violating
sequence could be chosen.

\smallhead{Forcing the blocked lower bound}
If the two assertions could never be achieved together, take
$A\to\infty$, choosing $b$ large enough for the second assertion,
with $A2^{-b}\to0$, and blocked violations of the first for
arbitrarily large $J$. Take $J\to\infty$. Along a line the sum of
piece diameters is at least the distance $1+O(2^{-b})$ between its
two anchors. Thus $p(D_J)\ge (2A-o(1))J$ by Lemma~\ref{sp:scale}.
The mean excess of those diameter sums over endpoint distances is
$O(1/A)+o(1)$, by the assumed upper bound on $p(G_J)$ and
nonnegativity of the tile values.

At a grid point the triangle excess through that point between
the two anchors is at most the line excess plus the diameter of
its piece. The latter has mean $O(J^{-1/2})$ over grid points, since
each piece meets $O(\sqrt J)$ points and the mean diameter sum
is bounded. Hence in both directions the point approaches its
endpoint segment in measure. Indeed for distances $a,b$ to the
endpoints at distance $c$ apart, \eqref{gm:cn} at fraction
$a/(a+b)$ bounds squared distance to the segment by
$((a+b)^2-c^2)/4$. Every point of that segment is uniformly
$o(1)$ from the anchor at the same fraction of the reference line,
by \eqref{gm:cn} and the mesh distance estimates. The two reference
lines intersect at the given grid coordinate, so proximity to both
segments and the mesh distance estimates imply proximity to its own
anchor in measure. The distance is bounded by a constant plus the
horizontal line excess, giving convergence in mean as well.

Use the hidden point at the lower left of each grid cell for $f$.
Then $\int_K d(f,a)=o(1)$. Smooth with a fixed radius small enough
to apply \eqref{sq:micro} on a closed interior square $Q$ satisfying
$(1-|Q|)H(T)<1/2$. By the blocked assertion and joint convexity,
\[
 |Q|H(T)+o(1)
 =J\int_Q p(T;(g(x+w/J))_{w\in S})\dd x
 \le J^{-1}\sum_{\text{tiles }y}p(T;y+S/J).
\]
Indeed use the same smoothing shift for all legs. The integral offsets
in grid units make the unsmoothed value constant on each origin cell
and each cell receives integrated weight at most $J^{-2}$.
Adding the bound for $D_J$ contradicts $p(G_J)<(N-1)J$.
\end{proof}

\smallhead{Choosing the boundary tensors}
We give the rational construction of \cite[Section A5]{ACH}.
Fix the data in Lemma~\ref{sq:estimate}, with $N>2$, and write
$h_J=(1+o(1))J^2$ for the number of tiles in $G_J$. We call the product $D_J$
of the shared labels the scaffold. Let $K_B$ be
the compact space of ordinary spectral functionals on $B$ at scale
$w=W(B)>0$. Its reference point is $p_0=H|_B$.

For an integer $m_0\ge1$ and a nonzero tensor $C$ on $B$, set
\[
 R=G_J^{m_0}C^J,\qquad a=m_0h_J.
\]
At a fixed $v\in\Sigma$, a \emph{chunk} of length $\ell\ge1$ is a
summand of $R^\ell$ obtained as follows. Keep the scaffold and
boundary factors. For each of the $a$ tile positions $u$ in $R$,
replace $T^\ell$ by the indicated coefficient, with a separate
choice of $i_u$ at each position,
\[
 [z^{i_u}](E_v+z Z_v)^{\otimes\ell},\qquad 0\le i_u\le\ell .
\]
The weight of this chunk is $\sum_u(i_u-\alpha\ell)$.
A \emph{closure} is any rational restriction of the chunk leaving
only the legs on $B$. We retain the length and weight as part of
the data of a closure.

\begin{lemma}[Boundary comparison]\label{sq:boundary}
There are nonzero integral tensors $C,D,Y$ on $B$ and an integer
$m_0\ge1$ such that, for every sufficiently large $J$,
\[
 H(Y)<H(D),\qquad D^J\preceq_b R .
\]
For each $v\in\Sigma$, let $Q$ be a nonzero product of closures at
$v$ of total length $L>0$ and nonnegative total weight. Then
\[
                   p(Q)<JL\,p(Y)\qquad(p\in K_B).
\]
\end{lemma}
\begin{proof}
First we bound the cost of the closures uniformly in $C,m_0$.
For $p\in\mathcal U$ use the ordinary extension in
Lemma~\ref{sq:estimate}. At a given tile, each word contributing
to the coefficient of degree $i$ has the same value, by permuting
copies locally. Folding a direct sum of $\binom{\ell}{i}$ such words
onto their sum adds at most
$(W_*/J)\ell\log2$ to this value. This uses the width on the tile
alone. In the bound for the words themselves, each origin $x$
occurs $m_0L$ times, so the mean of the errors $e_x$ is at most one.
The overall proportion of $Z_v$ is at least $\alpha$.
Thus \eqref{sq:tile} and the scaffold bound give
\[
 \frac{p(Q)-JL\,p(C)}{m_0JL}
 \le 2A+1+\frac{h_J}{J^2}
       \bigl(H(T)-100W_*+1+W_*\log 2\bigr)
 \le N-10
\]
for large $J$, since $W_*\ge1$. Only words with nonzero factors
are needed here. If a tile factor vanishes, its count in any such
word is zero.

On all of $K_B$ the left hand side is bounded above by a constant
$M>N$ independent of $J,C,m_0$. Indeed, apply the covectors at the
hidden points first. They leave $C^{JL}$ untouched. All tile legs
are hidden, and the scaffold has only $O(J)$ incidences with $B$
per copy of $G_J$. Hence the remaining tensor apart from $C^{JL}$
has product of leg dimensions at most $\exp(O(m_0JL))$. This
bounds its rank, and its log value is at most $w$ times the log
rank. The maps at $B$ can only decrease the value.

\smallhead{A finite test for the boundary}
Choose nonzero tensors $X_1,\ldots,X_k$ on $B$ and $\delta>0$
so that
\[
  \sum_i|p(X_i)-p_0(X_i)|<\delta\quad\Longrightarrow\quad
  p\in\mathcal U.
\]
This is possible by the definition of the pointwise topology.
Write $\Delta=\Delta_B(2)$ and $c=w\log2$. For a large integer $r$
take $b_i$ nearest to $r p_0(X_i)/c$ and put
\[
 U=\prod_i (X_i^r\oplus_B\Delta^{b_i})^2,\qquad
 V=\prod_i \bigl(\Delta^2 X_i^r\Delta^{b_i}\bigr),\qquad
 f(p)=\frac{p(U)-p(V)}r .
\]
The centered eñe product \eqref{eq:mtest} gives $f\ge0$. By
\eqref{eq:mabs} at width $w$, followed by rounding the $b_i$,
\[
 \left|f(p)-\sum_i|p(X_i)-p_0(X_i)|\right|
       \le \frac{5kc}{2r}.
\]
Thus $f(p_0)=O(1/r)$ and $f\ge\delta/2$ off $\mathcal U$ for large $r$.

Choose an integer $l_0$ with $l_0\delta/2>\max(N,M-N+6)$, then take
$r$ sufficiently large. Choose nonnegative integers $a_0,a_1,a_2$
so that $c(a_1-a_0)/r$ and $c(a_2-a_0)/r$ approximate $N-2$
and $N-5$, respectively, to within $c/r$. Take
\[
 m_0=r,\qquad C=(UV)^{l_0}\Delta^{a_0},\qquad
 D=V^{2l_0}\Delta^{a_1},\qquad Y=U^{2l_0}\Delta^{a_2}.
\]
Clear scalar denominators, which preserves all geometric values.
Then
\[
 d=\frac{p(D)-p(C)}r=N-2-l_0 f(p)+O(1/r),\qquad
 y=\frac{p(Y)-p(C)}r=N-5+l_0 f(p)+O(1/r).
\]
At $p_0$ we have $y<d$, so $H(Y)<H(D)$. Everywhere $d<N-1$
and $y>N-10$. Outside $\mathcal U$ we have $d<0$ and $y>M$.
The two bounds on $y$ give the assertion about closures.

Finally, at a full blocked spectral functional of positive width
on $B$, rescale to width $w$ there and denote its restriction by
$p$. If $p\in\mathcal U$, Lemma~\ref{sq:estimate} gives
$m_0p(G_J)\ge m_0J(N-1)>m_0Jd$, using the same letter for the
full functional. Outside $\mathcal U$ the factor $C^J$ suffices. At
zero boundary width the target has log value zero. Thus
Lemma~\ref{sq:order} gives $D^J\preceq_b R$.
\end{proof}

\begin{lemma}[Simulation on bounded blocks]\label{sq:simulate}
Fix such a $J$, a place $v\in\Sigma$ and a finite list of closures
with output formats $D^{J\ell}$ for their respective lengths $\ell$.
For $\epsilon>0$, any product from the list of total length $L$
and nonnegative total weight is a sum of at most
$C_\epsilon e^{\epsilon L}$ terms obtained from $Y^{JL}$.
Each term uses integral restrictions from a finite list on bounded
blocks of whole chunks, possibly nonconsecutive, and a rational
scalar of absolute value at most $e^{O(L)}$ with denominator
dividing $b^{O(L)}$ for some fixed positive integer $b$.
\end{lemma}
\begin{proof}
Multiply all weights by a common denominator, possible since
$\alpha$ is rational. Add an auxiliary symbol of weight $-1$ and
let $k$ bound all absolute weights, including its own. Complete any
admissible multiset to weight zero by auxiliary symbols. Split it
into minimal nonempty zero-sum submultisets. Each has size at most
$2k+1$. Indeed, order its elements by starting anywhere and always
taking a weight of sign opposite to the current nonzero partial sum.
Such a weight remains because the final sum must be zero. All partial
sums lie in $[-k,k]$, and those before the last, including the initial
zero, are distinct by minimality. Removing auxiliary symbols from
each part now gives finitely many generators for the admissible
multiplicities.

For each generator $g$ of length $L_g$ let $Q_g$ be its product.
A zero product can be omitted from consideration since the entire
output would vanish. By Lemmas~\ref{sq:boundary} and~\ref{sp:strict},
$Q_g^t$ is a rational restriction of $c_g$ direct copies of
$Y^{JL_gt}$ for every $t\ge1$, with $c_g$ independent of $t$.
Choose $t_g$ so that $\log c_g\le\epsilon t_gL_g$. Form batches
of $t_g$ occurrences of $g$ and one possible smaller remainder.
Splitting each direct sum into its copies expands a batch into at
most $c_g$ terms. The full batches contribute at most $e^{\epsilon L}$
choices, the remainders at most $\prod_g c_g$. Undoing permutations
returns every chunk to its assigned positions. Only finitely many
batch and remainder maps occur up to this relabeling. Clearing their
denominators yields integral maps and one of finitely many rational
multipliers per block, proving the scalar bounds.
\end{proof}

\smallhead{Separating the small terms}
For $v\in\Sigma$ expand all $an$ tiles in $R^n$. Write
\[
 R^n=F_{v,n}+C_{v,n},\qquad
 C_{v,n}=\sum_{\# Z_v\ge\alpha an}\text{expanded term}.
\]
In every partition of the $n$ copies into chunks the latter sum
consists exactly of the products of nonnegative total weight, since
the counts add. In a nonzero term of $F_{v,n}$ the log norm from
the tiles is at most $-100an$ by \eqref{sq:tile} and multiplicativity
of the local norms. The scaffold has $O(J^{3/2})$ labels per copy
of $G_J$ and each has bounded log norm. The boundary factor
contributes $O(Jn)$ since $C$ is fixed. With at most $2^{an}$ terms
we obtain, uniformly for $n\ge1$ and all sufficiently large $J$,
\[
 \log\|F_{v,n}\|_v
 \le -(100-\log 2)an+O(m_0J^{3/2}n+Jn)
 \le -10J^2n ,
\]
where $\log 0=-\infty$. Outside $\Sigma$ the tensor $R$ is integral.
At infinity $Z_\infty=0$ forces $C_{\infty,n}=0$, so this bound
applies to $R^n$ itself.

\subsection{An integer trace for rational tensors}\label{sq:trace}
We need to apply local maps that may have very large entries to a tensor
whose Euclidean norm is small. One evaluation of the maps must reproduce
the original entries. For all other evaluations we arrange cancellation
in mean square. We give an elementary form of the lifting step in
\cite[Section A6]{ACH}.

\begin{lemma}[Simultaneous rounding]\label{sq:lift}
Given $B'>0$ and $\delta>0$, there is an integer $r\ge2$ and a commutative
ring $A$ whose additive group is free of rank $r$, with evaluations
$\sigma_0,\ldots,\sigma_{r-1}:A\to\C$ such that
$\sigma_0$ is real and $\operatorname{Tr}=\sum_i\sigma_i$ has integer
values. For every sufficiently large $\ell$ and every real $x$ one can
choose a random $a\in A$ with finite support so that
\[
 |\sigma_0(a)-x|\le e^{-B'\ell},\qquad
 \mathbb E\sigma_i(a)=0,\quad |\sigma_i(a)|\le e^{\delta\ell}
                                     \quad(1\le i<r).
\]
For $|x|\le e^{C\ell}$ all coordinates of $a$ in the fixed basis
are bounded by $e^{O_C(\ell)}$, with the ring and tolerances fixed.
\end{lemma}
\begin{proof}
Take $A=\Z[z]/(z^r-4z^{r-1}-1)$, with evaluations at the roots.
On the unit circle $|z^{r-1}(z-4)|\ge3$. Thus $r-1$ roots lie
inside it by Rouché's theorem and the last is real in $(4,5)$.
The derivative shows the roots are simple. For every inner root
$\omega$, $|\omega|^{-1}=|\omega-4|^{1/(r-1)}\le5^{1/(r-1)}$.
The sum of evaluations is the matrix trace of multiplication in
the power basis, as is seen by diagonalizing over $\C$.
The element $z$ is a unit with inverse $z^{r-2}(z-4)$.

Put $k=\lceil(B'+1)\ell/\log4\rceil$ and use the integral basis
$z^{-k},\ldots,z^{r-1-k}$. In the outer evaluation all its entries
are at most $5^r4^{-k}$ in modulus. In each inner evaluation
they are at most $5^{k/(r-1)}$. Choose $r$ large enough that
$(B'+1)\log5/((r-1)\log4)<\delta$. Express the target vector
$(x,0,\ldots,0)$ in this basis over $\R$, possible by Vandermonde
inversion and conjugation symmetry. Round each coordinate to a
neighboring integer with its mean unchanged. The two bounds follow
by summing over the fixed $r$ basis vectors. Inverting the fixed
evaluation matrix in the original power basis gives the last assertion.
\end{proof}

\begin{proof}[Conclusion of the proof of Lemma~\ref{sq:unlabelled}]
Use the notation of Lemma~\ref{sq:boundary}. We will obtain
$D\preceq_b Y$, contradicting $H(Y)<H(D)$. Fix a requested
accuracy $c$ and rate $0<\epsilon<1$ in the blocked order.
Set $\tau=\epsilon/100$. We can work with $D^J,Y^J$ as units,
at accuracy $(c+1)J$ and rate $\epsilon/2$, for a sufficiently large
fixed $J$. Indeed, batch $J$ seeds of equal size, aligning the first
positions of each seed, then the second positions, and so forth.
Each batch now forms one seed in units of $J$. Only boundedly many
positions remain. On these use a bounded sum of restrictions of
the corresponding power of $Y$ to supply $D$ exactly, rounding
the final scalars with the spare accuracy. This is the batching
argument for Lemma~\ref{sq:order}.

\smallhead{The two scales}
Put $h=(c+4)J$. Take $J$ so large that
$100h\le J^2$ and the number of entries of $D^J$ is at most
$e^{J^2/100}$. This is possible since $D$ was chosen before $J$.
Fix the seed bound and apply $D^J\preceq_b R$ at accuracy $2h$
and rate $\tau$. For all sufficiently large $n$ we obtain
\[
                 D^{Jn}=P_n+E_{\rm high}+E_{\rm low}.
\]
Here $P_n$ has at most $e^{\tau n}$ terms on $R^n$, with integral
block maps from a finite list and a scalar of absolute value
$\le e^{C n}$ per term. The factor clearing denominators of $R$
is included in this scalar. Recall that $R$ is integral outside
$P$, and $Z_\infty=0$ gives
\[
             \|R^n\|_{\rm E}=\|F_{\infty,n}\|_{\rm E}
                        \le e^{-10J^2n}.
\]
The term bound alone need not control the effect of the maps,
since $C$ can depend on the comparison.

In each term combine its blocks into chunks with lengths
$d\le\ell\le3d$ by successive grouping and merging a final short
remainder. Here $d$ will exceed the original block bound. The
dimensions and the entries of all the original maps on one chunk
are bounded by $e^{C\ell}$ after increasing $C$ independently of
$d$. The same form of bound holds for products over the fixed
number $s$ of sites and for the dimensions and entries of $R^\ell$.

\smallhead{Recovering one evaluation}
Choose small positive $\theta,\delta$, then large $B'$, then the
ring in Lemma~\ref{sq:lift}, and finally large $d$. Lift each scalar
at length $n$ and each entry of each site map at its chunk length
independently, even for repeated occurrences of one map. Use the same
lifts throughout the expansion of a given product. Write $M_j$
for the product of the original site maps
on chunk $j$ and $\widetilde M_j$ for the product of their lifts.
Expand
\[
            \bigotimes_j\big(\widetilde M_j+
                            (M_j-\widetilde M_j)\big)
\]
retaining only choices of differences whose total chunk length
is at most $\theta n$. Reexpand each retained difference into its
two terms. With the lifted scalar this gives at most $3^{n/d}$
terms per original term. Apply them to $R^n$ and sum, giving a
tensor $P'_n$ over $A\otimes\Q$.

At $\sigma_0$ the difference on a chunk has entries of size
$e^{-B'\ell+O(\ell)}$ by telescoping over sites. Thus discarded
products have a factor at most $e^{-B'\theta n}$, and the change
of scalar gives a factor $e^{-B'n}$. The other sizes, summation
dimensions and term counts together contribute at most $e^{C_1 n}$
with $C_1$ independent of $B',d$ and the chosen ring. For $B'$
large this proves
\[
                 \|\sigma_0(P'_n)-P_n\|_{\max}\le 2^{-2hn}.
\]

\smallhead{Bounding all other evaluations}
In any expanded term, original maps occur only on chunks of
total length at most $\theta n$. Apply those maps first. The Euclidean
norm increases by at most $e^{C_2\theta n}$, by their dimensions and
entry bounds. At $\sigma_i$, $i>0$, each remaining site matrix has
independent centered entries. For a fixed output coordinate, distinct
input indices differ in at least one such matrix entry. Consequently
all mixed terms in the expected squared modulus vanish. The diagonal
terms, including the lifted scalar, give a root mean square bound
\[
        \exp\big((-10J^2+C_2\theta+(s+1)\delta)n\big).
\]
The constant $C_2$ depends only on the original data. Choose
$\theta,\delta$ with $C_2\theta+(s+1)\delta<J^2$, and require
$3^{1/d}\le e^\tau$. The triangle inequality in $L^2$ costs at
most $e^{2\tau n}$ for all expanded terms. The second-moment
inequality and a union bound over the $r-1$ evaluations and at most
$e^{J^2n/100}$ coordinates therefore give one realization with
$\|\sigma_i(P'_n)\|_{\max}\le e^{-3J^2 n}$ for all $i>0$.
For this realization
\[
 U_n=\operatorname{Tr} P'_n,\qquad
 \|U_n-P_n\|_{\max}\le 2^{-hn}.
\]
The trace has no normalizing divisor. In particular $U_n$ is
rational and integral outside $P$.

\smallhead{One approximation at all finite primes}
For $p\in P$ form $V_{p,n}$ by using $C_{p,n}$ in place of
$R^n$ in the expression for $U_n$. All the maps and scalars
before taking the trace are integral over $\Z$, including the
original maps in the reexpanded terms. Indeed, the only original
scalars outside the maps were replaced by lifts. Since the trace
takes integral values on $A$, the ultrametric inequality gives
\[
           \|U_n-V_{p,n}\|_p\le e^{-10J^2n}.
\]
In each term expand $C_{p,n}$ with its own partition into chunks.
There are at most $(3d+1)^{an/d}$ count patterns. Next expand the
maps at each site of each chunk in the original power basis of
$A$, in at most $r^{sn/d}$ ways. Both counts are at most $e^{\tau n}$
by choosing $d$ large after fixing $J,a,s,r$. The basis factors
combine with the scalar under the trace. The remaining maps are
integral, with only finitely many possibilities up to reordering
since the chunk lengths, original maps and rounding choices
on each chunk are from finite lists. At sites outside $B$ the
output is a scalar. We have therefore produced products of closures
of nonnegative total weight as in Lemma~\ref{sq:simulate}.

Apply that lemma at rate $\tau$. For each $p$ we obtain $V_{p,n}$
as a sum of at most $O(e^{5\tau n})$ terms on $Y^{Jn}$, with
bounded blocks coarsening the chunks and hence the seeds. All
maps are from fixed finite lists. The rational multipliers are
bounded by $e^{O(n)}$ and have denominators dividing $b^{O(n)}$
for one fixed $b$. Indeed the trace of the product of the basis
vectors and the lifted scalar has exponential size by the bounds
on all its evaluations.

For each multiplier at $p$ choose a rational number within
$2^{-2hn}$ of it at $p$, within $2^{-2hn}$ of zero at the other
primes of $P$, and integral elsewhere. To see the size bound,
take a common denominator $b_n=b^{O(n)}$ clearing all the multipliers.
Prescribe the numerator modulo
\[
                 p^{\operatorname{ord}_p b_n+
                     \lceil 2hn\log 2/\log p\rceil}
\]
at each $p\in P$, using the corresponding target multiplied by
$b_n$. Require divisibility by the part of $b_n$ prime to $P$.
The Chinese remainder theorem gives representatives of at most
exponential size. Sum the resulting expressions for all $p$ to
obtain $V_n$. Integrality of $Y$ and the maps gives
$\|V_n-V_{p,n}\|_p\le2^{-2hn}$ for each $p$.

Now $U_n-V_n$ is integral at every prime and has $2$-adic norm
at most $2^{-hn}$ since $2\in P$. This is an allowed high error.
Over $\R$ we have
\[
          P_n=(U_n-V_n)+V_n+(P_n-U_n).
\]
Round the multipliers of $V_n$ to dyadics as in \eqref{sq:test},
with an additional entrywise error at most $2^{-hn}$. Including
the original errors of accuracy $2h$, we meet accuracy $(c+1)J$.
The finite sum over the primes still gives fewer than
$e^{\epsilon n/2}$ terms for large $n$. This proves the claimed
blocked comparison and completes the contradiction.
\end{proof}

\subsection{Removing binary labels by parity checks}\label{sq:parity}

We use the parity checks of \cite[Lemma A.11]{ACH}. We shall apply
Lemma~\ref{sq:unlabelled} to the resulting integral tensor. This
requires its Euclidean norm only once, before making any
approximations at the primes.

\smallhead{A directional bound for binary codes}
Here is the part of the Gaussian cut formula of
\cite[Appendix A]{ATG} that we need. For a binary linear code
$C\le\F_2^J$ of dimension $k$, put
\[
 B_C=\sum_{c\in C}\bigotimes_{j\in J}e_{c_j}
\]
over $\Q$, with leg $j$ at $y_j$. An information set is a set of
$k$ coordinates on which projection is bijective onto $\F_2^k$.
For almost every unit vector $u$, choose an information set $I(u)$,
constant in each open sector cut out by finitely many lines through
the origin. Then
\begin{equation}\label{sq:information}
 \cH(B_C)\ \ge\ (\log 2)\int_{\mathbb S^1}
               \sum_{j\in I(u)}u\cdot y_j\dd\mu(u).
\end{equation}

To prove this, include the two coordinate axes among the lines.
For one normal $a$ per line take the Minkowski sum $K$ of the
segments $[-a,a]$. Each sector exposes a single vertex $v$ of $K$
by choosing the maximizing endpoints. Vertices of different sectors
are distinct since at least one endpoint choice is strictly worse
in the other sector. Write $V$ for the vertex set, $\Gamma_v$ for
its open sector of exposure and $I_v$ for the corresponding information
set. Dilate $K$ until $h_K(u)>\max_j|u\cdot y_j|$ on the unit circle.
The zero-dimensional code is immediate, so we may assume $k>0$.

For $t>0$ form the tensor with each $c_j$ repeated on $y_j+tV$.
Its value is at most
\[
                  \cH(B_C)+tkW(K)\log 2 .
\]
Indeed, convexity from Lemma~\ref{lem:motion} and homogeneity imply
subadditivity in the list of positions of a fixed tensor. Split the
list $y_j+tv$ into $y_j$ and $tv$. In the first placement local
duplication is reversible. In the second, a whole word of $C$ is
shared on $tV$.

For each $v$ send the bits $j\in I_v$ to $(t+1)v$. By
Lemma~\ref{lem:reveal} the extra cost for one such bit, divided by
$\log 2$, is at most
\[
 \int_{\mathbb S^1}
 \big[t(u\cdot v-h_K(u))+u\cdot(v-y_j)\big]_+\dd\mu(u)
 \ \longrightarrow\
 \int_{\Gamma_v}(h_K(u)-u\cdot y_j)\dd\mu(u).
\]
Indeed the integrand is bounded by $|v-y_j|$ and tends to zero
off the closed sector. Each receiving vertex now decodes the
whole word. Forgetting the other registers gives a diagonal of
value $(t+1)kW(K)\log 2$. Subtract $tkW(K)\log 2$ and let $t$
increase without bound. The $k$ support terms on each sector
cancel the remaining width, giving \eqref{sq:information}.

\begin{lemma}[Free binary labels]\label{sq:labelled}
Let $\cH=H$ be the homogeneous evaluation fixed in
Lemma~\ref{ac:min}. Let $T=T_0D$, where $T_0$ is a nonzero integral tensor and
$D$ is a product of independent binary diagonals on nonempty sets
of points. Let $\mathcal P$ be a finite set of primes. Suppose
$\eta>0$, $\beta_p>0$ and for arbitrarily large common $n$ there
are rational tensors $Z_{p,n}$ integral at $p$ with
\[
 \cH(Z_{p,n})\le n(\cH(T)-\eta),\qquad
 \log\|T^n-Z_{p,n}\|_p\le -n\beta_p
                   \qquad(p\in\mathcal P).
\]
Then $\sum_{p\in\mathcal P}\beta_p\le\log\|T_0\|_{\rm E}$.
\end{lemma}
\begin{proof}
With no labels this is Lemma~\ref{sq:unlabelled}. Otherwise
take one basis vector $e_x$ of $\Z^d$ for each distinct label
point $x$ and let $L$ be the linear map $e_x\mapsto x$.
Take $M=R^d$ copies of $T$, translated by $L(a)$ for
$a\in F=\{1,\ldots,R\}^d$. Keep separate registers whenever
lattice points have the same image.

Consider one diagonal $\Delta_S(2)$. In copy $a$ it places a bit
$b_a$ at each $a+e_x$, $x\in S$, in lattice coordinates. At each
$w$ of $G=\bigcup_{x\in S}(F+e_x)$ impose even parity on one bit
of each kind $x\in S$. Use $b_{w-e_x}$ when $w-e_x\in F$ and
an external register at $L(w)$ otherwise. This is a local matrix
with entries zero or one, indexed by the internal and external
bits. There are $O(R^{d-1})$ external registers, since none are
needed on $\{2,\ldots,R\}^d$ and $G\subset\{1,\ldots,R+1\}^d$.

For generic $u$ let $x_+$ maximize $u\cdot x$ on $S$. At each
check take the bit of kind $x_+$ as output and the others as
inputs. Process the checks by decreasing $u\cdot L(w)$. Every
internal input of kind $x$ has already been produced at
$w-e_x+e_{x_+}$, strictly higher in this order. Every internal
bit is produced exactly once. Hence arbitrary external inputs
determine a unique assignment of all remaining bits by linear
rules over $\F_2$. The external tensor is $B_C$ for a binary
linear code with all nonzero coefficients one. The external
inputs form an information set $I(u)$, fixed on the sectors of
the comparisons in $S$. A singleton $S$ gives the scalar one.

To sum the projections of these inputs subtract all internal
inputs from all inputs. With $y_j$ the external positions, this
gives
\[
\begin{aligned}
 \sum_{j\in I(u)} u\cdot y_j
   &=(|S|-1)\sum_{w\in G}u\cdot L(w)
     -\sum_{a\in F}\sum_{x\in S\setminus\{x_+\}}
                           u\cdot(L(a)+x)\\
   &= M h_S(u)+u\cdot v_S
\end{aligned}
\]
with $v_S$ independent of $u$. The linear part integrates to
zero. Thus \eqref{sq:information} gives at least $MW(S)\log 2$.
The local checks give at most this value since we began with
$M$ translated diagonals. Hence the lower bound is exact for
these codes. Also $\|B_C\|_{\rm E}=2^{\dim C/2}$.

Perform the checks independently on each label, leaving $T_0$
untouched. The resulting nonzero integral tensor $U$ satisfies
\[
 \cH(U)=M\cH(T),\qquad
 \log\|U\|_{\rm E}=M\log\|T_0\|_{\rm E}+O(R^{d-1}).
\]
It remains to retain the precision at the primes on the scale $M$.

Fix $R$ and $0<\alpha<1$. For a common $n$ and a prime $p$ write
$T^n=Z_{p,n}+E_p$. If $P$ is the placement of $T$, then
\eqref{eq:fold} gives
$\cH(E_p)\le n\cH(T)+W(P)\log 2$.
Expand the $M$ translated copies of this sum and apply the
$n$th tensor power of the local checks, regrouping the copies
to obtain $U^n$. Let $Y_p$ be the sum of the resulting terms
with at least $\alpha M$ factors $Z_{p,n}$. All maps are integral,
so $Y_p$ is integral at $p$. Every omitted term has more than
$(1-\alpha)M$ factors $E_p$. Consequently
\[
 \log\|U^n-Y_p\|_p\le -n(1-\alpha)M\beta_p .
\]
For the retained terms use monotonicity and fold at most $2^M$
terms on the full translated placement $P_R$. This gives
\[
 \cH(Y_p)\le n\cH(U)-n\alpha M\eta
                +M\big(W(P)+W(P_R)\big)\log 2.
\]
At fixed $R$ the gap is at least $n\alpha M\eta/2$ for all
sufficiently large admissible $n$. Lemma~\ref{sq:unlabelled}
therefore gives
\[
          (1-\alpha)M\sum_{p\in\mathcal P}\beta_p
                   \le\log\|U\|_{\rm E}.
\]
Divide by $M$, let $R$ tend to infinity and then let $\alpha$
decrease to zero.
\end{proof}

\clearpage
\section{Local evaluations for rational arrays}\label{app:local}
Fix the homogeneous evaluation $\cH=H$ of Lemma~\ref{ac:min}.
We finish the proof of Theorem~\ref{in:adelic} using the local
construction of \cite[Sections A7--A8]{ACH}. We apply
Lemma~\ref{sq:labelled} directly to approximations extracted from
the decompositions at the chosen primes. The parameters may vary
in this step. We fix a common parameter for the final selection.

\subsection{The cost of a decomposition}
Fix a finite set $S$ of sites, $w=W(S)$, a prime $p$ and $\lambda>0$.
Put $s_w(a_i)=w\log\sum_i e^{a_i/w}$ for $w>0$ and use the maximum
for $w=0$. Terms of value $-\infty$ can be deleted.
In \cite[Section A7]{ACH} the preliminary width includes
an additional $\lambda$ to cover ordinary addition at infinity.
Here the valuation of a sum at $p$ is bounded below by the least
valuation of a term. Thus width $w$ already suffices.
On rational arrays set
\[
 d(X)=\cH(X)+\lambda\log\|X\|_p,\quad
 r(X)=\inf_{X=\sum_i Y_i}s_w(d(Y_i)),\quad
 P(X)=\lim_{n\to\infty}\frac{r(X^{\otimes n})}{n}.
\]
The decompositions are ordinary sums in the given format. Set all
three values at zero to $-\infty$. Powers and juxtaposition in this
appendix are tensor products unless specified otherwise.

\begin{lemma}\label{loc:envelope}
The limit exists. For $X\ne0$ it satisfies
\[
 \lambda\log\|X\|_p\le P(X)\le d(X).
\]
The functional
$P$ is subadditive on products, has $P(X^j)=jP(X)$ for positive
integers $j$, respects integral point maps and satisfies the scalar
law. Ordinary sums are bounded above by $s_w$ of the values.
\end{lemma}
\begin{proof}
The ultrametric inequality and $\cH(Y)\ge0$ for nonzero $Y$ give
the first lower bound already for $r$. The one-term representation
gives the upper bound. For $w>0$ encode a decomposition $\mathcal D=(Y_i)$ by
\[
 K_p(\mathcal D)=\prod_i\tte{\exp(d(Y_i)/w)},\qquad
 s_w(d(Y_i))=w\log\g1 K_p(\mathcal D).
\]
Concatenation multiplies series, and tensoring lists takes their
eñe product by \eqref{eq:ene}. Thus costs combine by $s_w$ and
by addition, respectively. For $w=0$ the maxima have the same
two properties. In particular $r$ is subadditive on products.
For $r(X^n)/n$ the limit is its infimum
by division into blocks of any fixed length and a bounded remainder.
Taking powers now gives product subadditivity and exact powers
for $P$. Apply an integral map to each term, or scale each term and
then scale back, to obtain the asserted map and scalar properties.
The same reasoning applies to regrouping indices and padding.

For every $\epsilon>0$ one has
$r(X^j)\le j(P(X)+\epsilon)+O_{\epsilon,X}(1)$ for all $j\ge0$,
and similarly for $Y$. Expand $(X+Y)^n$, use product subadditivity
on each word, and concatenate the decompositions. The binomial sum
at width $w$ gives
\[
 r((X+Y)^n)\le n s_w(P(X),P(Y))+n\epsilon+O(1).
\]
At width zero this is the maximum over words. Divide by $n$ and
let $\epsilon$ decrease.

\end{proof}

\subsection{The labelled height inequality from the first ghost}
Write $P_{p,t}$ for the functional $P$ of Lemma~\ref{loc:envelope}
at parameter $t>0$. For a nonzero integer tensor $T$ put $h=\cH(T)$
and define the local saving per unit of the parameter by
\begin{equation}\label{loc:rate}
 b_p(T)=\sup_{t>0}\frac{h-P_{p,t}(T)}{t}\in[0,\infty].
\end{equation}
The one-term decomposition gives $P_{p,t}(T)\le h$.

\begin{theorem}[Labelled height inequality]\label{ac:product}
Let $T=T_0D$, where $T_0$ is a nonzero integer tensor and $D$ is
a product of independent binary diagonals on nonempty subsets of
the sites. The empty product is allowed. Then
\begin{equation}\label{loc:total}
                 \sum_p b_p(T)\le\log\|T_0\|_{\rm E}.
\end{equation}
In particular, for every finite set of primes $\mathcal P$ and
common $\lambda>0$,
\begin{equation}\label{ac:bound}
 0\le \sum_{p\in\mathcal P}\big(\cH(T)-P_{p,\lambda}(T)\big)
                   \le\lambda\log\|T_0\|_{\rm E}.
\end{equation}
\end{theorem}
\begin{proof}
Fix a finite set of primes with $b_p(T)>0$ and choose
$0<\beta_p<b_p(T)$ at each of them. By \eqref{loc:rate} we can
choose parameters $t_p>0$ separately and then a common $\eta>0$
such that
\[
             P_{p,t_p}(T)+t_p\beta_p+2\eta<h .
\]
For every sufficiently large common $n$, at each such $p$ take a
decomposition $T^n=\sum_i Y_i$ of cost at most
$n(P_{p,t_p}(T)+\eta)$ at parameter $t_p$. Put
\[
 I_p=\{i:\log\|Y_i\|_p>-n\beta_p\},\qquad
 Z_{p,n}=\sum_{i\in I_p}Y_i .
\]
The omitted terms give $\log\|T^n-Z_{p,n}\|_p\le-n\beta_p$
by ultrametricity. Thus $Z_{p,n}$ is integral at $p$ since $T$ is.
Put $d_i=\cH(Y_i)+t_p\log\|Y_i\|_p$. For $i\in I_p$ we have
$\cH(Y_i)\le d_i+nt_p\beta_p$. Folding the retained terms gives
\[
 \cH(Z_{p,n})\le s_w((d_i)_{i\in I_p})+nt_p\beta_p
 \le n\big(P_{p,t_p}(T)+\eta+t_p\beta_p\big)<n(h-\eta).
\]
The second inequality uses positivity of the summands in the first
ghost, or the maximum when $w=0$. An empty sum has value $-\infty$.

Lemma~\ref{sq:labelled} now gives $\sum_p\beta_p\le\log\|T_0\|_{\rm E}$
on the chosen set. Singletons first show that every $b_p(T)$ is
finite. Let the $\beta_p$ increase independently to $b_p(T)$, then
take the supremum over finite sets. This proves \eqref{loc:total}.
The choice $t=\lambda$ in \eqref{loc:rate} gives \eqref{ac:bound}.
\end{proof}

\smallhead{The finite degree}
With $\deg[p]=\log p$ the effective sum
\begin{equation}\label{loc:divisor}
 \mathcal D_T=\sum_p\frac{b_p(T)}{\log p}[p],\qquad
 \deg\mathcal D_T=\sum_p b_p(T)
\end{equation}
belongs to the completion of the real divisors for the norm
$\|\sum_p a_p[p]\|=\sum_p |a_p|\log p$. For a positive integer $c$
the scalar law gives $b_p(cT)=b_p(T)+v_p(c)\log p$, so scalar
content contributes its usual divisor. A realization by lengths of
local modifications is given in \cite[\S\S5--7]{WLS}. The argument
for \eqref{loc:total} is independent of that realization.

\subsection{Local evaluations from finite differences}
Fix a common $\lambda>0$ and write $P_p=P_{p,\lambda}$.
We use the mixed products of \cite[Lemma A.10]{ACH}. On a finite
list of tensors we can replace differentiation in real exponents by
an average of second differences in integer exponents. The same
product will select all the local evaluations.

\begin{lemma}[Simultaneous selection]\label{loc:tilt}
Fix a finite set $S$ of sites, a finite set $\mathcal P$ of primes,
a nonzero integer tensor $T$ on $S$, and put
\[
           D=\bigotimes_{\varnothing\ne B\subseteq S}\Delta_B(2).
\]
There are functionals $L_p\le P_p$ on $S$ with the properties of
Lemma~\ref{loc:envelope}, additive on products, such that
\[
 L_p(D)=\cH(D),\qquad
 \sum_{p\in\mathcal P}(\cH(T)-L_p(T))\le\lambda\log\|T\|_{\rm E}.
\]
\end{lemma}
\begin{proof}
For nonzero $U,X$ define
\[
 d_{p,U}(X)=P_p(UX)-P_p(U),\qquad
 \lambda\log\|X\|_p\le d_{p,U}(X)\le P_p(X).
\]
The lower bound extracts an entry of $X$ of largest $p$-adic norm.
The upper bound is product subadditivity. For a fixed $U$ these
differences inherit the scalar law, the integral map inequality and
the ordinary sum inequality at width $w$. Set $d_{p,U}(0)=-\infty$.
Along each sequence $UX^j$ the increments are nondecreasing, since
\[
       2P_p(UX^j)\le P_p(UX^{j-1})+P_p(UX^{j+1})
                     \qquad(j\ge1)
\]
by exact powers and product subadditivity.

Fix a finite list $X_1,\ldots,X_r$ of nonzero rational tensors on $S$.
We may clear denominators in each since the scalar law cancels
the change in every additivity test. With these integral factors put
\[
        U=D^{n^3}T^{n^2}\prod_{i=1}^r X_i^{k_i},
          \qquad 2\le k_i\le n+1.
\]
Write $U/X$ for deletion of a displayed factor. We may choose
one tuple of integers $k_i$ such that for every $p,i$,
\begin{equation}\label{loc:curvature}
 0\le P_p(UX_i^2)+P_p(U/X_i^2)-2P_p(U)=O(1/n).
\end{equation}
Indeed, hold the other exponents fixed and sum over $k_i$.
The sum telescopes to the last two increments of step two minus
the first two. Each is bounded independently of $n$ by the bounds
on $d_{p,U}(X_i^2)$, applied at the corresponding starting tensor.
Thus the average over the box of the sum over $p,i$ is $O(1/n)$.
All summands are nonnegative, so a single tuple works.

For this tuple put $f_p=d_{p,U}$. By monotonicity of the successive
increments, \eqref{loc:curvature} implies
\[
 P_p(UX_i^2)=P_p(U)+2f_p(X_i)+O(1/n),\qquad
 P_p(U/X_i^2)=P_p(U)-2f_p(X_i)+O(1/n).
\]
Now $2P_p(UX_iX_j)\le P_p(UX_i^2)+P_p(UX_j^2)$. The corresponding
upper bound after deleting the factors, together with
$2P_p(U)\le P_p(UX_iX_j)+P_p(U/(X_iX_j))$, gives the reverse
estimate to the same accuracy. Thus
\[
                f_p(X_iX_j)=f_p(X_i)+f_p(X_j)+O(1/n).
\]

\smallhead{One height bound for both factors}
Take $(B,j)=(T,n^2)$ or $(D,n^3)$. Since $B$ and $U/B^j$ are
integral, $P_p$ is at most $\cH$ on each. The next increment
is at least the average of the preceding $j$ increments, so
\[
  0\le j\bigl(\cH(B)-f_p(B)\bigr)
   \le j\cH(B)-P_p(U)+P_p(U/B^j)\le\cH(U)-P_p(U).
\]
Apply \eqref{ac:bound} once to $U$, with labels $D^{n^3}$.
As the list is fixed and $k_i\le n+1$, this gives
\[
  j\sum_{p\in\mathcal P}\bigl(\cH(B)-f_p(B)\bigr)
       \le \lambda n^2\log\|T\|_{\rm E}+O(n).
\]
For $B=T$ division gives the desired bound up to $O(1/n)$.
For $B=D$ each nonnegative gap is $O(1/n)$.
Take a cluster point in the compact product of the intervals for
$d_{p,U}(X)$. This gives the two displayed requirements of the
lemma and additivity on every pair from the finite list.
All constraints are closed. The finite intersection property as
the list varies gives additivity everywhere.
\end{proof}

\smallhead{Calibrating all subset widths}\phantomsection\label{loc:binary}
Each binary factor of $D$ has $L_p$ at most its geometric value.
Since the values add to $\cH(D)$, equality holds on every factor.
Bounding $r^n$ between consecutive powers of two as in
Lemma~\ref{sp:scale} gives
$L_p(\Delta_B(r))=W(B)\log r$ for every $r$.

For nonzero $U,V$ on $B\subseteq S$, Lemma~\ref{sp:binomial}
now gives \eqref{eq:soft} at width $\sigma=W(B)$. Its ordinary
sum bound holds with $W=w$ and the coordinate maps are integral.
Finally take the compact product over
all placements and impose the rules on each finite set. Every finite
list of demands uses only a finite union of sites, and the coordinate
bounds are independent of that union. This produces the required
witnesses on rational arrays at arbitrary real positions.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{\protect\numberline{}References}

\end{document}